\documentclass[reqno,12pt]{amsart}
\usepackage[margin=1.1in, footskip=1cm]{geometry}
\usepackage{amsmath, amsthm, amssymb, booktabs}
\usepackage{mathrsfs}
\usepackage[hyphens]{url}
\usepackage[usenames,dvipsnames]{color}
\pdfpagewidth=\paperwidth
\pdfpageheight=\paperheight

\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}

\newtheorem{hypothesis}[theorem]{Hypothesis}

\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}

\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}

\numberwithin{equation}{section}

\theoremstyle{plain}
\newtheorem{proposition}[theorem]{Proposition}

\begin{document}
\relpenalty=10000
\binoppenalty=10000
\title[Bombieri--Lang and Weyl's inequality]{Bombieri--Lang and Weyl's inequality}
\author[M. Davidson]{Morley Davidson}
\address{Dept.~of Mathematical Sciences, Kent State University, Kent, OH 44242, USA}
\email{mdavidso@kent.edu}
\author[T. D. Wooley]{Trevor D. Wooley}
\address{Dept.~of Mathematics, Purdue University, 150 N. University Street, West
Lafayette, IN 47907-2067, USA}
\email{twooley@purdue.edu}
\date{15 December 2026}

\begin{abstract}
Let $k\geqslant 5$, and suppose that $a$ and $q$ are coprime integers with $q\geqslant 1$ and $|\alpha-a/q|\leqslant q^{-2}$. We obtain estimates for the Weyl sum $\sum_{1\leqslant x\leqslant X} e(\alpha x^k)$ of the shape $O(X^{1+\varepsilon}(X^{-1/D}+B^{1/k}))$, where $B=q^{-1}+qX^{-k}$. By applying the weak Bombieri--Lang theorem over the rational field to systems of diagonal equations arising from two differences, we obtain $D=k^2-6k+17$ for even $k\geqslant 6$ and $D=k^2-6k+18$ for odd $k\geqslant 7$. A single difference gives $D=12$ for $k=5$. Independently, by averaging over arithmetic progressions of prime common difference, we obtain $D=(k^2+3k)/2+O(1)$ for $k\geqslant 6$ without any Diophantine hypothesis, and for every such $k$ this improves on the exponent available from Vinogradov's mean value theorem. With the truncated height inequality of Vojta we may take $D=k(k+1)/2$ for odd $k$ and $D=k^3/(2k-2)$ for even $k$. The exponent $1/k$ in the second term is best possible at both ends of the range of $q$. We give extensions to polynomials and to sums with multipliers, and obtain sharper estimates in small degrees when $\alpha$ is a fixed quadratic irrational. In particular, the saving for fifth powers in the latter case exceeds $3/28$, and exceeds $1/12$ even when all the lower coefficients are arbitrary.
\end{abstract}

\maketitle

\section{Introduction}\label{s:intro}

Bounds for Weyl sums on the minor arcs are a basic tool in the Hardy--Littlewood method. We begin by showing that the weak form of the conjecture of Bombieri and Lang \cite{Lan1986} leads to admissible exponents for the Weyl sum of degree $k$ that are larger than those given by the methods of Weyl and of Vinogradov, for every $k\geqslant 5$.

\begin{theorem}[Weak Bombieri--Lang over $\mathbb{Q}$]\label{thm:BL}
If $V/\mathbb{Q}$ is a smooth projective geometrically integral variety of positive dimension with big canonical bundle, then $V(\mathbb{Q})$ is contained in a proper Zariski closed subset of $V$.
\end{theorem}

Theorem~\ref{thm:BL} follows from Theorem~C of the manuscript \emph{Vojta's conjecture and strong Bombieri--Lang}, which OpenAI released on 12 December 2026 together with accompanying Lean proof sources \cite{OAI2026}. That theorem concerns projective geometrically integral varieties of general type over finitely generated fields of characteristic zero, and their points over finitely generated extensions of the ground field. When the ground field and its extension are both $\mathbb{Q}$ and the boundary is empty, it provides a proper closed subset $E$ of $V$ such that $V$ has only finitely many rational points outside $E$. Hence $V(\mathbb{Q})$ lies in the union of $E$ and of finitely many points, and this union is a proper closed subset of $V$, because $V$ is irreducible and of positive dimension. Alp\"oge has recently announced that he and a collaborator have proved Vojta's conjecture \cite{Voj1987} and, among other results, a qualitative form of the Bombieri--Lang conjecture, and an archive of Lean statements of these results has been released \cite{Alp2026}; see also \cite{Alp2026d}. The deduction of our results from Theorem~\ref{thm:BL} has not been formalised. By contrast, the main theorem of \cite{DW2026} has been formalised in Lean.\footnote{The relevant files are available at\newline \url{https://github.com/morley988/bombieri-lang-to-warings-problem-classical-lean}.}

\begin{theorem}\label{thm:main}
Let $k\geqslant 5$ be an integer, and put $\varsigma(k)=k^2-4k+7$ when $k$ is odd and $\varsigma(k)=k^2-4k+8$ when $k$ is even. Let $\alpha$ be a real number, and suppose that $a\in\mathbb{Z}$ and $q\in\mathbb{N}$ satisfy
\begin{equation}\label{approx}
(a,q)=1\quad\text{and}\quad|\alpha-a/q|\leqslant q^{-2}.
\end{equation}
Then, for every real number $X\geqslant 1$ and every $\varepsilon>0$, one has
\[
\sum_{1\leqslant x\leqslant X}e(\alpha x^k)\ll X^{1+\varepsilon}\bigl(q^{-1}+X^{-1}+qX^{-k}\bigr)^{1/\varsigma(k)},
\]
where $e(\theta)$ denotes $e^{2\pi i\theta}$, and the implied constant depends at most on $k$ and $\varepsilon$.
\end{theorem}

Our proof of Theorem~\ref{thm:main} uses Theorem~\ref{thm:BL} only as a qualitative statement, and so it does not give an effective value of the implied constant. The exceptional sets that arise depend only on $k$ and $\varepsilon$, and Theorem~\ref{thm:BL} enters the proof at one stage when $k=5$ and at two stages when $k\geqslant 6$ (Remark~\ref{rem:hyp}). In the auxiliary results that depend on Theorem~\ref{thm:BL} we state the hypothesis of weak Bombieri--Lang over $\mathbb{Q}$ explicitly. By Theorem~\ref{thm:BL} this hypothesis is satisfied.

For $k\geqslant 3$ we write $f(\alpha)$ for the sum on the left-hand side of this estimate, and $\Xi$ for $q^{-1}+X^{-1}+qX^{-k}$. We say that a positive number $\sigma$ is \emph{admissible for $k$} if, for every $\varepsilon>0$, the estimate
\begin{equation}\label{weyl}
f(\alpha)\ll X^{1+\varepsilon}\,\Xi^{\sigma}
\end{equation}
holds whenever $X\geqslant 1$ and \eqref{approx} is satisfied, with an implied constant that depends only on $k$ and on $\sigma$ and $\varepsilon$. Thus Theorem~\ref{thm:main} asserts that $1/\varsigma(k)$ is admissible for each $k\geqslant 5$. Weyl's inequality \cite[Lemma~2.4]{Vau1997} shows that $2^{1-k}$ is admissible, and Vinogradov's mean value theorem, in the form established in \cite{BDG2016} and \cite{Woo2019}, shows that $1/(k(k-1))$ is admissible; see \cite[Theorem~5]{Bou2017}. These two estimates hold for polynomials of degree $k$ with leading coefficient $\alpha$, and ours holds for such polynomials when their terms of degree at least $2$ have degrees of the same parity as $k$ (Theorem~\ref{thm:poly}). For $k\geqslant 6$ a variant of Weyl's inequality due to Heath-Brown \cite[Theorem~1]{HB1988}, which does not take the shape \eqref{weyl}, saves at most $1/(3\cdot 2^{k-3})$, and its refinement in \cite{Woo2015} has the same largest saving. For $k\geqslant 8$ the variant of Robert and Sargos \cite{RS2000} saves at most $3\cdot 2^{-k}$. These savings are less than $1/\varsigma(k)$. 

The exponent $1/\varsigma(k)$ has a particular significance for the mean value inequality from which we deduce Theorem~\ref{thm:main}. The diagonal solutions of the underlying system of equations impose a lower bound on the order of the moment that can be used, and with this order of moment the inequality gives precisely the exponent in the theorem. When we difference a second time the number of variables that we have to keep in the argument increases, but the degree of the highest power in the system falls by one. Moreover, the product of the two differences ranges over an interval of length of order $X^2$, and we can take advantage of this in estimating the sum over the values of the form of highest degree.

\begin{theorem}\label{th:main}
Suppose that $k\geqslant 5$, that $\alpha$ is real, and that $a\in\mathbb{Z}$ and $q\in\mathbb{N}$ satisfy \eqref{approx}, and write $B=q^{-1}+qX^{-k}$. Put $A_5=12$, and for $k\geqslant 6$ put
\[
 A_k=\begin{cases}
 k^2-6k+17&\text{when $k$ is even},\\
 k^2-6k+18&\text{when $k$ is odd}.
 \end{cases}
\]
Then for $X\geqslant 1$ and $\varepsilon>0$ one has
\begin{equation}\label{main}
 |f(\alpha)|\ll X^{1+\varepsilon}\bigl(X^{-1/D}+B^{1/k}\bigr)
\end{equation}
with $D=A_k$, where the implied constant depends at most on $k$ and $\varepsilon$.
\end{theorem}

In particular $1/A_k$ is admissible, and since $A_k<\varsigma(k)$ for $k\geqslant 6$, Theorem~\ref{th:main} then supersedes Theorem~\ref{thm:main}. When $k=5$ the improvement on Theorem~\ref{thm:main} is in the dependence on the denominator $q$. The method of Theorem~\ref{thm:main} remains the source of the case $k=5$ and of the mean value with multipliers in Theorem~\ref{thm:poly}. For each $k$ the power $1/k$ of $B$ in \eqref{main} is best possible, as we show in \S\ref{sec:sharp}. In a shorter range of denominators a further saving is available directly from the mean value with multipliers in Proposition~\ref{prop:raw}. Thus for $k=8$ we obtain the bound $O(X^{32/33+\varepsilon})$ when $X\leqslant q\leqslant X^7$, and $O(X^{31/32+\varepsilon})$ when $X^2\leqslant q\leqslant X^6$.

There is another way in which one may introduce a second variable into the argument. On writing $x=z+pu$, with $p$ a prime of order $T$, we obtain a polynomial in $u$ whose leading coefficient is $\alpha p^k$, and whose remaining coefficients depend also on $z$. By averaging in both $p$ and $z$ we can use Vinogradov's mean value theorem in all $k$ coefficients, provided that we can control the number of times the resulting points occupy a small box. We obtain in this way, independently of Theorem~\ref{thm:BL}, the estimate \eqref{main} with
\[
 D=U_k=\tfrac12 k^2+\tfrac32 k+O(1)\qquad(k\geqslant 6),
\]
where the precise value of $U_k$ is given in Theorem~\ref{th:prime}. Thus the saving available from Vinogradov's mean value theorem is asymptotically doubled. Since $U_k<k(k+3)/2$, the exponent $1/U_k$ exceeds $1/(k(k-1))$ for every $k\geqslant 6$, and it exceeds the largest saving $1/(3\cdot 2^{k-3})$ of the variant of Heath-Brown for $k\geqslant 7$, although not for $k=6$, since $U_6=105/4$. In \S\ref{sec:apps} we deduce, again without Theorem~\ref{thm:BL}, localised estimates for small fractional parts of $\alpha n^k$ which, for $6\leqslant k\leqslant 17$, are sharper than those previously available without that theorem. Under the $abc$ inequality over $\mathbb{Q}$ the argument gives a further refinement, which we record in Remark~\ref{rem:abc}.

For a further application of prime differences we use the truncated height inequality of \cite[Theorem~A]{OAI2026}, in the case of rational points over $\mathbb{Q}$. We denote this hypothesis by $(V)$, and give its precise form in \S\ref{sec:voj}. In the companion paper \cite{DWfrac} we use it to estimate the number of integral points in a narrow strip for which the first coordinate has few distinct prime divisors in the sense that their product is small. We shall apply this estimate both to the leading coefficient of the polynomial in $u$ and to the coefficient obtained on requiring a prime to divide the sum of the variables in a single difference. In \S\ref{sec:voj} we observe also that $(V)$ implies both Theorem~\ref{thm:BL} and the $abc$ inequality over $\mathbb{Q}$, so that every result of this paper holds under $(V)$. Our convention is that Theorem~\ref{thm:BL} is the only result of \cite{OAI2026} that we treat as established. We state $(V)$, and likewise the $abc$ inequality, for which we refer to \cite{ABC}, as hypotheses wherever we use them.

\begin{corollary}\label{cor:introcombined}
In the circumstances of Theorem~\ref{th:main}, on assuming $(V)$ one may take $D=\min\{A_k,E_k\}$ in \eqref{main}, where
\[
 E_k=\begin{cases}
 k(k+1)/2&\text{when $k$ is odd},\\
 k^3/(2k-2)&\text{when $k$ is even}.
 \end{cases}
\]
For a polynomial of degree $k$ with leading coefficient $\alpha$ and arbitrary real lower coefficients, the estimate \eqref{weyl} holds with $\sigma=(2k+1)/(k(k+1)^2)$ and with the corresponding polynomial sum in place of $f(\alpha)$.
\end{corollary}

The first assertion follows from Theorems~\ref{th:main} and~\ref{th:onecenter}, and the second from Theorem~\ref{thm:weylstrip}. The table gives the reciprocals of the exponents in \eqref{weyl} for the monomial, with the entries in the fourth row of figures rounded to two decimal places where necessary.
\begin{center}
\small
\setlength{\tabcolsep}{4pt}
\begin{tabular}{@{}lrrrrrrrr@{}}
\toprule
Degree&5&6&7&8&9&10&11&12\\
\midrule
Weyl&16&32&64&128&256&512&1024&2048\\
Vinogradov&20&30&42&56&72&90&110&132\\
Theorem~\ref{thm:main}&12&20&28&40&52&68&84&104\\
Theorem~\ref{th:prime} ($U_k$)&---&26.25&33.60&42.92&52.50&63.59&75.43&88.26\\
Theorem~\ref{th:main}&12&17&25&33&45&57&73&89\\
Corollary~\ref{cor:introcombined}&12&17&25&33&45&$500/9$&66&$864/11$\\
\bottomrule
\end{tabular}
\end{center}

For fifth powers the largest saving furnished by these arguments uniformly for $a$ and $q$ satisfying \eqref{approx} is $1/12$. When $q$ has divisors of suitable sizes it is profitable to choose the two differences to be multiples of these divisors. For example, we obtain a saving of $1/11$ for
\[
 X^{311/132}\leqslant q\leqslant X^{169/66}
\]
when every prime divisor of $q$ is at most $X^{1/12}$ (Theorem~\ref{th:hbwindow}). Heath-Brown's approximation theorem for quadratic irrationals \cite[Theorem~3]{HBfour} makes it possible in this case to prescribe the sizes of several factors of $q$ at once. We give here some of the resulting estimates, writing $\sigma$ for the exponent in the bound
\[
 \sum_{x\in I}e(\alpha x^k+P(x))\ll_{\alpha,\varepsilon}X^{1-\sigma+\varepsilon}
\]
for an interval $I\subseteq[1,X]$, with $\alpha$ a fixed real quadratic irrational. In the first row the degree of $P$ is at most $k-2$, and in the last row it is at most $\min\{k-2,2\}$. The estimates are uniform in the coefficients of $P$.
\begin{center}
\small
\begin{tabular}{@{}lccc@{}}\toprule
Degree&3&4&5\\\midrule
Without further hypotheses&$2/7$&$32/191$&$49535/462324$\\
Arbitrary lower terms&$1/4+1/2008$&$1/7+10^{-5}$&$1/12+10^{-5}$\\
Assuming $abc$&$107/372$&$93/544$&$5/44$\\
\bottomrule
\end{tabular}
\end{center}
The exponent $2/7$ in the first row is that obtained under $abc$ by Heath-Brown \cite[Theorem~1]{HBthree}, and the quartic exponent exceeds his $1/6$ by $1/1146$. For the quintic the gain over the exponent $3/28$ recorded under $abc$ in \cite[\S5]{HBfour} is $1/1618134$. The last improvement needs more work with complete sums to prime power moduli, and we give it in \S\ref{sec:hbairy}.

Unpublished notes of the second author, written before weak Bombieri--Lang over $\mathbb{Q}$ was proved, contain precisely the result of Theorem~\ref{thm:main}, conditional on upper bounds for the numbers $N_s(P;n)$ of solutions of the Diophantine system introduced below. There the counting conditions (a) and (b) of Proposition~\ref{prop:criterion} were assumed. In unpublished notes he also obtained, conditionally on weak Bombieri--Lang, the exponents whose reciprocals are $(k-3)(k+1)$ for odd $k$ and $k(k-2)$ for even $k$, by way of an analogous hypothesis for an affine Vinogradov system. These agree with $\varsigma(k)$ when $k=5$ and exceed it when $k\geqslant 6$. For even $k\geqslant 6$ our method gives the exponent $1/(k(k-2))$ with Theorem~\ref{thm:BL} entering at only one stage (Remark~\ref{rem:once}).

The method of proof of Theorem~\ref{thm:main} is a form of Weyl differencing in which the sum $z=x+y$ of two of the variables, and not only their difference $h=x-y$, is kept as a variable. Let $\mathbf{k}=(k_1,\dots,k_t)$ be the vector of the integers in the interval $[1,k-1]$ that have the same parity as $k-1$, in increasing order, so that $\mathbf{k}$ is $(2,4,\dots,k-1)$ when $k$ is odd and $(1,3,\dots,k-1)$ when $k$ is even. Put $K=k_1+\dots+k_t$ and $L=K-(k-1)$. Then
\[
K=\tfrac14(k^2-1)\quad\text{and}\quad L=\tfrac14(k-1)(k-3)
\]
when $k$ is odd, while $K=\frac14k^2$ and $L=\frac14(k-2)^2$ when $k$ is even. The difference $x^k-y^k$ is a polynomial in $z$ whose exponents are those of $\mathbf{k}$, together with $0$ when $k$ is odd, and the coefficient of $z^{k-1}$ is a constant multiple of $h$. For a positive integer $s$ and a point $\mathbf{z}$ of $\mathbb{A}^{2s}$ put
\[
F_j(\mathbf{z})=\sum_{i=1}^s\bigl(z_i^{k_j}-z_{s+i}^{k_j}\bigr)\quad(1\leqslant j\leqslant t),
\]
let $V_s$ be the closed subset of $\mathbb{A}^{2s}$ defined by the equations $F_j(\mathbf{z})=0$ for $1\leqslant j<t$, and let $N_s(P;n)$ denote the number of points $\mathbf{z}$ of $V_s$, with integer coordinates of absolute value at most $P$, for which $F_t(\mathbf{z})=n$. We use bold letters for vectors. Lemma~\ref{lem:ineq} shows, without the use of Theorem~\ref{thm:BL}, that for every positive integer $s$ one has
\begin{equation}\label{intro-ineq}
|f(\alpha)|^{4s}\ll X^{2s-1+L}(\log 2X)^{2s}\sum_{n\in\mathbb{Z}}N_s(2X;n)\min\{X,\|\theta n\|^{-1}\},
\end{equation}
where $\theta=2^{1-k}k\alpha$ and $\|\cdot\|$ denotes the distance to the nearest integer. The factor $X^L$ comes from an inequality of Nikolskii type, which removes the dependence on the coefficients of the lower powers of $z$. No direct estimate of the right-hand side of \eqref{intro-ineq} can give more than Theorem~\ref{thm:main} (Remark~\ref{rem:sharp}).

Proposition~\ref{prop:criterion} shows that $1/(4s)$ is admissible if, outside a closed subset $\mathcal{E}$ of $V_s$, the form $F_t$ takes each value $O(P^{2s-K+\varepsilon})$ times on the points of $V_s$ with integer coordinates of absolute value at most $P$, and if $\mathcal{E}$ contains $O(P^{2s-L-1+\varepsilon})$ such points. The diagonal points force $s\geqslant L+1$, and the choice $s=L+1$ gives $4s=\varsigma(k)$, while for $k=3$ and $k=4$ it gives the values $4$ and $8$ of Weyl's inequality. The block lemma of \cite[Lemma~4.2]{DWsys}, in the form of Lemma~\ref{lem:block}, supplies the first condition by means of Theorem~\ref{thm:BL}, with a set $\mathcal{E}$ of dimension at most $K-1$, which is a proper closed subset of $V_s$ when $k=5$ or $k=6$. For $k=5$ the second condition then follows from Salberger's theorem on dimension growth \cite{Sal2023}. For $k\geqslant 6$ we prove instead, in Theorem~\ref{thm:count}, a count of integral points on cones that rests on weak Bombieri--Lang, of the kind recently obtained by Chow and Dietmann \cite{CD2026}. It bounds by $O(P^{a+\varepsilon})$ the number of points of a cone with integer coordinates of absolute value at most $P$, provided that the adjoint classes $K_{\widetilde{Y}}+aH$ of the subvarieties $Y$ of its base of dimension at least $a$ are pseudo-effective, and we need it with $a=L+1$. This arithmetic part of the argument depends essentially on \cite{DWsys}.

The geometric part of the argument does not use Theorem~\ref{thm:BL}. For $s\geqslant L+1$ the closed subset $\mathbb{P}(V_s)$ of $\mathbb{P}^{2s-1}$ defined by $V_s$ is an irreducible reduced complete intersection of dimension $2s-t$ and index $2s-L$, whose singular locus has dimension at most $t-3$ (Lemma~\ref{lem:sing}). Theorem~\ref{thm:subvar} shows that the class $K_{\widetilde{Y}}+(2s-L-1)H$ is then pseudo-effective for every proper subvariety $Y$ of $\mathbb{P}(V_s)$ of positive dimension, and the linear subspaces of $\mathbb{P}(V_L)$ of dimension $L-1$ show that the condition $s\geqslant L+1$ cannot be relaxed (Remark~\ref{rem:linear}). We deduce Theorem~\ref{thm:subvar} from a theorem on subvarieties of complete intersections that we prove in the companion paper \cite{DWtan}, by means of the minimal model program of Birkar, Cascini, Hacon and McKernan \cite{BCHM2010} and a vanishing argument for the Gauss map. In \cite{DWtan} we also establish a conjecture of Tanimoto on the Fujita invariants of subvarieties of hypersurfaces \cite[Conjecture~2]{HL2025}, obtaining for general hypersurfaces the bound $a(Y,H)\leqslant n-d$ throughout the range $2\leqslant d\leqslant n-2$ of \cite[Theorem~1.9]{JLR2026}.

We prove Lemma~\ref{lem:ineq} and Proposition~\ref{prop:criterion} in \S\ref{s:ineq}, and collect in \S\ref{s:diag} the facts that we need about linear spaces on diagonal hypersurfaces. After treating the block lemma in \S\ref{s:blocks} we are able to complete the argument for fifth powers in \S\ref{s:five}. The count on cones occupies \S\ref{s:cones}, and the geometric argument of \S\ref{s:subvar} enables us to complete the proof of Theorem~\ref{thm:main} in \S\ref{s:proofs}. In \S\ref{s:ext} we give the version with multipliers that we use in \cite{DWfrac}.

We explain in \S\ref{sec:main} how the dependence on $q$ in \eqref{main} may be obtained from a bound on the minor arcs. The proof of Theorem~\ref{th:main} then occupies \S\S\ref{sec:count} and~\ref{sec:analytic}. The argument by way of arithmetic progressions begins in \S\ref{sec:progs}, and in \S\S\ref{sec:voj}--\ref{sec:onecenter} we examine the additional savings available from the truncated height inequality. We give a related application to power congruences in \S\ref{sec:modular} and return to multipliers in \S\ref{sec:apps}. The reader interested primarily in small degrees may pass directly to \S\ref{sec:hb}, where we introduce the approximation and differencing arguments used in the remaining sections.

Work on this paper was conducted while the second author was supported by National Science Foundation grant \mbox{DMS-2502625}.

\section{A mean value inequality}\label{s:ineq}

In this section the implied constants depend at most on $k$ and $s$, unless the contrary is stated. We write $\|\lambda\|$ for the distance from the real number $\lambda$ to the nearest integer, and we read $\min\{X,\|\lambda\|^{-1}\}$ as $X$ when $\lambda$ is an integer.

\begin{lemma}\label{lem:ineq}
Let $k\geqslant 3$ and $s\geqslant 1$ be integers, let $X\geqslant 1$ and $\alpha$ be real numbers, and put $\theta=2^{1-k}k\alpha$. Then
\[
|f(\alpha)|^{4s}\ll X^{2s-1+L}(\log 2X)^{2s}\sum_{n\in\mathbb{Z}}N_s(2X;n)\min\{X,\|\theta n\|^{-1}\}.
\]
\end{lemma}

\begin{proof}
The sum $f(\alpha)$ depends only on the integer part of $X$, and the right-hand side does not decrease when $X$ is replaced by a larger number. So we may suppose that $X$ is an integer. For integers $x$ and $y$ put $h=x-y$ and $z=x+y$. Then the binomial theorem gives the identity
\[
x^k-y^k=2^{-k}\bigl((z+h)^k-(z-h)^k\bigr)=2^{1-k}\sum_{j\ \mathrm{odd}}\binom{k}{j}h^jz^{k-j}.
\]
The exponents $k-j$ that occur here are the numbers $k_1,\dots,k_t$, together with the exponent $0$ when $k$ is odd. Hence
\begin{equation}\label{diff}
\alpha(x^k-y^k)=\beta_0(h)+\sum_{i=1}^t\beta_i(h)z^{k_i},\quad\text{where}\quad\beta_i(h)=2^{1-k}\binom{k}{k_i}\alpha h^{k-k_i}
\end{equation}
for $1\leqslant i\leqslant t$, and where $\beta_0(h)$ does not depend on $z$. Since $k_t=k-1$, the last of these coefficients is $\beta_t(h)=\theta h$.

The pairs $(x,y)$ with $1\leqslant x\leqslant X$ and $1\leqslant y\leqslant X$ correspond to the pairs $(h,z)$ in which $|h|<X$ and $z$ belongs to the set $\mathcal{Z}_h$ of the integers with $|h|+2\leqslant z\leqslant 2X-|h|$ for which $z-h$ is even. This set is an arithmetic progression with difference $2$ and with at most $X$ terms. For $\boldsymbol{\beta}\in\mathbb{R}^t$ and $\gamma\in\mathbb{R}$ put
\[
E(\boldsymbol{\beta};\gamma)=\sum_{|z|\leqslant 2X}e\bigl(\beta_1z^{k_1}+\dots+\beta_tz^{k_t}+\gamma z\bigr)\quad\text{and}\quad D_h(\gamma)=\sum_{w\in\mathcal{Z}_h}e(-\gamma w).
\]
By \eqref{diff} and orthogonality one has
\[
|f(\alpha)|^2=\sum_{|h|<X}e(\beta_0(h))\int_0^1E(\boldsymbol{\beta}(h);\gamma)D_h(\gamma)\,\mathrm{d}\gamma,
\]
in which $\boldsymbol{\beta}(h)$ stands for the vector with the entries $\beta_i(h)$ for $1\leqslant i\leqslant t$. One has $|D_h(\gamma)|\leqslant\Psi(\gamma)$, where $\Psi(\gamma)=\min\{X,(2\|2\gamma\|)^{-1}\}$, and the integral of $\Psi$ over the unit interval is $1+\log X$, which is at most $2\log 2X$. H\"older's inequality, applied with the weight $\Psi(\gamma)$ on the pairs $(h,\gamma)$, therefore gives
\begin{equation}\label{holder}
|f(\alpha)|^{4s}\leqslant(2X)^{2s-1}(2\log 2X)^{2s-1}\int_0^1\Psi(\gamma)\sum_{|h|<X}|E(\boldsymbol{\beta}(h);\gamma)|^{2s}\,\mathrm{d}\gamma.
\end{equation}

Fix $\gamma$, and for $\mathbf{z}\in\mathbb{Z}^{2s}$ write $F_0(\mathbf{z})$ for the sum of the numbers $z_i-z_{s+i}$ with $1\leqslant i\leqslant s$. Opening the power, we find that
\[
|E(\boldsymbol{\beta};\gamma)|^{2s}=\sum_{\mathbf{z}}e\bigl(\beta_1F_1(\mathbf{z})+\dots+\beta_tF_t(\mathbf{z})+\gamma F_0(\mathbf{z})\bigr),
\]
where the sum is over the points $\mathbf{z}$ of $\mathbb{Z}^{2s}$ with coordinates of absolute value at most $2X$. For fixed $\beta_t$ this is a trigonometric polynomial in $\beta_1,\dots,\beta_{t-1}$ with nonnegative values, in which the frequencies of $\beta_i$ are integers of absolute value at most $2s(2X)^{k_i}$. Its mean value over $[0,1)^{t-1}$ is
\[
U(\beta_t;\gamma)=\sum_{n\in\mathbb{Z}}c_\gamma(n)e(\beta_tn),\quad\text{where}\quad c_\gamma(n)=\sum_{\mathbf{z}}e(\gamma F_0(\mathbf{z}))
\]
and the last sum is over the points $\mathbf{z}$ counted by $N_s(2X;n)$. Thus $|c_\gamma(n)|\leqslant N_s(2X;n)$, and the number $U(\beta_t;\gamma)$ is nonnegative for every real $\beta_t$. Now a trigonometric polynomial $T$ in one variable, with nonnegative values and with frequencies of absolute value at most $M$ for a natural number $M$, satisfies
\[
\sup T\leqslant 4M\int_0^1T(\beta)\,\mathrm{d}\beta.
\]
Indeed, such a polynomial is its own convolution with the kernel $2\mathcal{K}_{2M}-\mathcal{K}_M$ of de la Vall\'ee Poussin, in which $\mathcal{K}_N(\lambda)$ denotes the Fej\'er kernel $\sum_{|h|<N}(1-|h|/N)e(\lambda h)$. One has $0\leqslant\mathcal{K}_N\leqslant N$, so this kernel is at most $4M$, and the bound follows because $T$ is nonnegative. Applying this to the variables $\beta_1,\dots,\beta_{t-1}$ in turn, and recalling that $k_1+\dots+k_{t-1}=L$, we obtain
\begin{equation}\label{nikolskii}
|E(\boldsymbol{\beta};\gamma)|^{2s}\ll X^L\,U(\beta_t;\gamma)
\end{equation}
for all $\boldsymbol{\beta}\in\mathbb{R}^t$.

Now take $\boldsymbol{\beta}=\boldsymbol{\beta}(h)$ in \eqref{nikolskii} and sum over $h$. Since $U$ is nonnegative, and since $1-|h|/(2X)\geqslant\frac12$ when $|h|\leqslant X$, we have
\[
\sum_{|h|<X}U(\theta h;\gamma)\leqslant 2\sum_{|h|<2X}\Bigl(1-\frac{|h|}{2X}\Bigr)U(\theta h;\gamma)=2\sum_{n\in\mathbb{Z}}c_\gamma(n)\mathcal{K}_{2X}(\theta n).
\]
The formula $\mathcal{K}_N(\lambda)=N^{-1}(\sin\pi N\lambda)^2(\sin\pi\lambda)^{-2}$ gives $\mathcal{K}_N(\lambda)\leqslant\min\{N,\|\lambda\|^{-1}\}$. Hence
\[
\sum_{|h|<X}|E(\boldsymbol{\beta}(h);\gamma)|^{2s}\ll X^L\sum_{n\in\mathbb{Z}}N_s(2X;n)\min\{X,\|\theta n\|^{-1}\}
\]
uniformly in $\gamma$. The coefficients $c_\gamma(n)$ need not be real or nonnegative. The argument uses only the nonnegativity of the function $U$, which allows the range of $h$ to be extended, and that of the Fej\'er kernel, which allows each coefficient $c_\gamma(n)$ to be replaced by its absolute value. The lemma follows on inserting this estimate in \eqref{holder}.
\end{proof}

\begin{lemma}\label{lem:reciprocal}
Suppose that \eqref{approx} holds, let $X\geqslant 1$ and $N\geqslant 1$ be real numbers, and put $\theta=2^{1-k}k\alpha$. Then, with an implied constant depending only on $k$, one has
\[
\sum_{1\leqslant n\leqslant N}\min\{X,\|\theta n\|^{-1}\}\ll NX\Bigl(\frac1q+\frac1X+\frac{q}{NX}\Bigr)\log(2Nq).
\]
\end{lemma}

\begin{proof}
For every real number $\lambda$ one has $\|2^{k-1}\lambda\|\leqslant 2^{k-1}\|\lambda\|$. So $\|\theta n\|^{-1}\leqslant 2^{k-1}\|k\alpha n\|^{-1}$, and the sum in question is at most
\[
2^{k-1}\sum_{1\leqslant m\leqslant kN}\min\{kNX/m,\|\alpha m\|^{-1}\}.
\]
The estimate now follows from \cite[Lemma~2.2]{Vau1997}.
\end{proof}

\begin{proposition}[From diagonal counts to a Weyl bound]\label{prop:criterion}
Let $k\geqslant 3$ and $s\geqslant 1$ be integers. Suppose that for every $\varepsilon>0$ there is a closed subset $\mathcal{E}$ of $V_s$ with the following two properties, in which the implied constants may depend on $k$ and $s$ and on $\varepsilon$ and $\mathcal{E}$.
\begin{enumerate}
\item[(a)] For every integer $n$ and every $P\geqslant 1$, the number of points $\mathbf{z}$ of $V_s$ outside $\mathcal{E}$, with integer coordinates of absolute value at most $P$, for which $F_t(\mathbf{z})=n$ is $O(P^{2s-K+\varepsilon})$, uniformly in $n$.
\item[(b)] For every $P\geqslant 1$, the number of points of $\mathcal{E}$ with integer coordinates of absolute value at most $P$ is $O(P^{2s-L-1+\varepsilon})$.
\end{enumerate}
Then the number $1/(4s)$ is admissible for $k$.
\end{proposition}

\begin{proof}
Let $\varepsilon>0$, put $\eta=2s\varepsilon$, and let $\mathcal{E}$ be the set given by the hypothesis with $\eta$ in place of $\varepsilon$. If $q>X^k$ then $\Xi>1$ and \eqref{weyl} is trivial, so we suppose that $q\leqslant X^k$. Put $N=2s(2X)^{k-1}$, so that $N_s(2X;n)=0$ when $|n|>N$. By (a) and (b) one has $N_s(2X;n)\leqslant A+N''(n)$ for every $n$, where $A\ll X^{2s-K+\eta}$ and where the numbers $N''(n)$ are nonnegative and have sum $O(X^{2s-L-1+\eta})$. Hence
\[
\sum_{n\in\mathbb{Z}}N_s(2X;n)\min\{X,\|\theta n\|^{-1}\}\leqslant A\Bigl(X+2\sum_{1\leqslant n\leqslant N}\min\{X,\|\theta n\|^{-1}\}\Bigr)+X\sum_{n\in\mathbb{Z}}N''(n).
\]
By Lemma~\ref{lem:reciprocal}, the sum over $n$ in the first term on the right is $O(X^k\,\Xi\log 2X)$, and one has $X\leqslant X^k\,\Xi$. So the right-hand side is
\[
\ll X^{2s-K+k+\eta}\,\Xi\log 2X+X^{2s-L+\eta}.
\]
Since $L-K+k-1=0$ and $\Xi\geqslant X^{-1}$, Lemma~\ref{lem:ineq} now gives
\[
|f(\alpha)|^{4s}\ll X^{4s+\eta}\,\Xi\,(\log 2X)^{2s+1}.
\]
Here $(\log 2X)^{2s+1}\ll X^{2s\varepsilon}$, so the right-hand side is $O(X^{4s+4s\varepsilon}\,\Xi)$, and on taking $4s$-th roots we obtain \eqref{weyl} with $\sigma=1/(4s)$.
\end{proof}

\begin{remark}\label{rem:range}
The points $\mathbf{z}$ with $z_{s+i}=z_i$ for $1\leqslant i\leqslant s$ lie on $V_s$ and satisfy $F_t(\mathbf{z})=0$, and the box contains more than $P^s$ of them. When $s<K$ and $\varepsilon$ is small, condition (a) forces most of them to lie in $\mathcal{E}$, and condition (b) then requires that $s\geqslant L+1$. If $2s<K$, then condition (a), taken with $\varepsilon<K-2s$, leaves no points of $V_s$ outside $\mathcal{E}$ with integer coordinates of absolute value at most $P$, once $P$ is large. Every point counted by the numbers $N_s(P;n)$ then lies in $\mathcal{E}$, and the argument of Remark~\ref{rem:sharp} shows that there are $\gg P^{2s-L}$ such points, so that condition (b) fails. Thus the proposition can apply only when $s\geqslant L+1$ and $2s\geqslant K$. Moreover, one has
\begin{equation}\label{LK}
2(L+1)-K=\begin{cases}\tfrac14(k-3)(k-5)&\text{when $k$ is odd},\\[2pt] \tfrac14(k-4)^2&\text{when $k$ is even},\end{cases}
\end{equation}
and so $2(L+1)\geqslant K$ for every $k\geqslant 3$. Hence the least value of $s$ to which the proposition could apply is $L+1$, and this gives the last row of the table in \S\ref{s:intro}. Remark~\ref{rem:sharp} shows that no direct estimate of the right-hand side of Lemma~\ref{lem:ineq} can give more, whatever is known about the numbers $N_s(P;n)$.
\end{remark}

\section{Linear spaces on diagonal hypersurfaces}\label{s:diag}

In this section $\ell\geqslant 2$ and $e\geqslant 2$ are integers, and
\[
F(\mathbf{x})=a_1x_1^e+\dots+a_\ell x_\ell^e
\]
is a diagonal form with nonzero complex coefficients. We write $\nabla F(\mathbf{x})$ for the vector of the partial derivatives of $F$ at the point $\mathbf{x}$. For a linear subspace $\Pi$ of $\mathbb{A}^\ell$ we write $\mathbb{P}(\Pi)$ for the corresponding linear subspace of $\mathbb{P}^{\ell-1}$, and $\Pi^\perp$ for the space of the vectors $\mathbf{y}$ with $\mathbf{y}\cdot\mathbf{v}=0$ for all $\mathbf{v}\in\Pi$. For subvarieties of $\mathbb{P}^{\ell-1}$ we always use projective dimensions.

\begin{lemma}\label{lem:gauss}
Let $\Pi$ be a linear subspace of $\mathbb{A}^\ell$ of dimension $p$, and let $\Sigma$ be a closed subset of $\mathbb{P}(\Pi)$ such that $\nabla F(\mathbf{x})\in\Pi^\perp$ for every point $\mathbf{x}$ of the affine cone over $\Sigma$. Then $\dim\Sigma\leqslant\ell-p-1$.
\end{lemma}

\begin{proof}
The gradient induces the morphism from $\mathbb{P}^{\ell-1}$ to itself given by
\[
[x_1:\dots:x_\ell]\mapsto[a_1x_1^{e-1}:\dots:a_\ell x_\ell^{e-1}].
\]
This morphism is finite, being the composite of the map that raises each coordinate to the power $e-1$ with a linear automorphism. It maps $\Sigma$ into $\mathbb{P}(\Pi^\perp)$, which has dimension $\ell-p-1$, and a finite morphism preserves dimensions.
\end{proof}

\begin{lemma}\label{lem:diag}
The form $F$ has the following properties.
\begin{enumerate}
\item[(i)] If $F$ vanishes identically on a linear subspace of $\mathbb{A}^\ell$ of dimension $p$, then $p\leqslant\ell/2$.
\item[(ii)] Let $\Pi$ be a linear subspace of $\mathbb{A}^\ell$ of dimension $p$, and suppose that $p>\ell/2+1$. Then the restriction of $F$ to $\Pi$ is an irreducible polynomial.
\end{enumerate}
\end{lemma}

\begin{proof}
(i) Let $\Pi$ be such a subspace. For $\mathbf{x}$ and $\mathbf{v}$ in $\Pi$ the polynomial $\tau\mapsto F(\mathbf{x}+\tau\mathbf{v})$ vanishes identically, and its derivative at $\tau=0$ is $\nabla F(\mathbf{x})\cdot\mathbf{v}$. So Lemma~\ref{lem:gauss} applies with $\Sigma=\mathbb{P}(\Pi)$, and it gives $p-1\leqslant\ell-p-1$.

(ii) By (i), the restriction of $F$ to $\Pi$ is not zero. Suppose that it is the product of two forms $G_1$ and $G_2$ of positive degree on $\Pi$, and let $\Sigma$ be the closed subset of $\mathbb{P}(\Pi)$ on which both of them vanish. Its dimension is at least $p-3$. On the affine cone over $\Sigma$ all the first derivatives of $G_1G_2$ vanish, which means that $\nabla F(\mathbf{x})\in\Pi^\perp$ there. Lemma~\ref{lem:gauss} gives $p-3\leqslant\ell-p-1$, so that $p\leqslant\ell/2+1$, contrary to hypothesis.
\end{proof}

\section{Blocks of variables}\label{s:blocks}

The arithmetic input of this section and of \S\ref{s:cones} is the following uniform form of weak Bombieri--Lang, which is \cite[Proposition~4.1]{DWsys} in the case of the rational field. In that case it is proved in \cite[Proposition~2.1]{DW2026}, by means of Abramovich's fibred power theorem \cite{Abr1997}; see also \cite{Abr1997b}. As explained after Theorem~\ref{thm:main}, we retain the hypothesis of weak Bombieri--Lang over $\mathbb{Q}$ in the statements of this section and of \S\ref{s:cones}, and by Theorem~\ref{thm:BL} it is satisfied. Throughout, references to \cite{DWsys} are to the version listed in the bibliography.

\begin{proposition}\label{prop:uniform}
Assume weak Bombieri--Lang over $\mathbb{Q}$. Let $T$ be a geometrically integral variety over $\mathbb{Q}$, and let $\mathcal{Y}$ be a closed subscheme of the product of $T$ with a projective space, whose fibres over a dense open subset of $T$ are geometrically integral, of positive dimension and of general type. Let $\mathcal{Y}^\circ$ be the irreducible component of $\mathcal{Y}$ that dominates $T$. Then there are a dense open subset $\mathcal{Y}^\ast$ of $\mathcal{Y}^\circ$ and a number $b_0$ such that, for every $\tau\in T(\mathbb{Q})$, the fibre of $\mathcal{Y}$ over $\tau$ has at most $b_0$ rational points in $\mathcal{Y}^\ast$.
\end{proposition}

The uniformity in $\tau$ is essential, and it does not follow from applications of Theorem~\ref{thm:BL} to the fibres one at a time.

We use the notation of \cite{DWsys}, for the vector $\mathbf{k}$ of \S\ref{s:intro}. For $\mathbf{a}\in(\mathbb{C}^\times)^K$ let $F_{\mathbf{a}}$ be the morphism from $\mathbb{A}^K$ to $\mathbb{A}^t$ with the components $F_{\mathbf{a},j}(\mathbf{x})=\sum_ia_ix_i^{k_j}$. Since $k\geqslant 3$ we have $K\geqslant 2$, and $\mathbf{k}$ is not of the form $(1,2,\dots,t)$. So \cite[Theorem~1.8]{DWsys} applies with $m=K$. For every $\mathbf{a}\in(\mathbb{C}^\times)^K$ the condition $(\mathrm{LC}_{\mathbf{a}})$ of \cite{DWsys} holds, the morphism $F_{\mathbf{a}}$ is flat and surjective, and its fibres are reduced complete intersections. For $\lambda\in\mathbb{C}$ and $\boldsymbol{\nu}\in\mathbb{A}^t$ we write $\lambda\cdot\boldsymbol{\nu}$ for the point with the coordinates $\lambda^{k_j}\nu_j$, so that $F_{\mathbf{a}}(\lambda\mathbf{x})=\lambda\cdot F_{\mathbf{a}}(\mathbf{x})$.

\begin{definition}\label{def:base}
Let $\mathbf{a}\in(\mathbb{Q}^\times)^K$. A closed subset $T_0$ of $\mathbb{A}^t$ is \emph{suitable for $\mathbf{a}$} if it has the following three properties.
\begin{enumerate}
\item[(i)] It is defined over $\mathbb{Q}$ and geometrically irreducible, and $\lambda\cdot\boldsymbol{\nu}\in T_0$ whenever $\boldsymbol{\nu}\in T_0$ and $\lambda\in\mathbb{C}$.
\item[(ii)] It is not contained in the Zariski closure of the set of the critical values of $F_{\mathbf{a}}$.
\item[(iii)] The closed subset $F_{\mathbf{a}}^{-1}(T_0)$ of $\mathbb{A}^K$ is geometrically irreducible.
\end{enumerate}
\end{definition}

The critical values of $F_{\mathbf{a}}$ are not dense in $\mathbb{A}^t$, so the set $\mathbb{A}^t$ is suitable for every $\mathbf{a}$.

Let $d\geqslant 3$ be an integer and let $\mathbf{a}\in(\mathbb{Q}^\times)^K$. We use the notation of \cite[\S3]{DWsys} with $m=K$. Thus $D=dK-2$, a matrix with integer entries satisfying the conditions (B1) and (B2) of that section is fixed, the associated diagonal morphism of degree $d$ from $\mathbb{A}^D$ to $\mathbb{A}^K$ is denoted by $\Omega$, and $Y_{\mathbf{c},\boldsymbol{\nu}}$ is the closed subscheme of $\mathbb{P}^D$ defined in \cite[(3.2)]{DWsys}, for $(\mathbf{c},\boldsymbol{\nu})\in\mathbb{A}^K\times\mathbb{A}^t$. The open subset $w\ne 0$ of $Y_{\mathbf{c},\boldsymbol{\nu}}$ is the fibre over $(\mathbf{c},\boldsymbol{\nu})$ of the morphism
\[
\Phi\colon\mathbb{A}^{K+D}\to\mathbb{A}^{K+t},\quad\Phi(\mathbf{c},\mathbf{u})=\bigl(\mathbf{c},F_{\mathbf{a}}(\Omega(\mathbf{u})+\mathbf{c})\bigr).
\]

\begin{lemma}\label{lem:lift}
Let $(\mathbf{c},\boldsymbol{\nu})$ be a point of $\mathbb{A}^K\times\mathbb{A}^t$ with the following two properties.
\begin{enumerate}
\item[(P1)] The fibre of $F_{\mathbf{a}}$ over $\boldsymbol{\nu}$ is smooth.
\item[(P2)] The fibre of $\Phi$ over $(\mathbf{c},\boldsymbol{\nu})$ is smooth of dimension $D-t$.
\end{enumerate}
Then $Y_{\mathbf{c},\boldsymbol{\nu}}$ is a normal projective variety of dimension $D-t$ and of general type, and its open subset $w\ne 0$ is dense.
\end{lemma}

\begin{proof}
When $(\mathbf{c},\boldsymbol{\nu})$ lies in the open set $\mathcal{U}$ of \cite[Proposition~3.3]{DWsys}, this is that proposition. Its proof uses the hypothesis that $(\mathbf{c},\boldsymbol{\nu})\in\mathcal{U}$ only through (P1) and (P2), and so it proves the lemma. Indeed, (P2) is the conclusion of the paragraph of that proof headed \emph{The affine part}. The paragraph headed \emph{Dimension} uses the point only through the dimension of the open subset $w\ne 0$ of $Y_{\mathbf{c},\boldsymbol{\nu}}$, which is $D-t$ for every point $(\mathbf{c},\boldsymbol{\nu})$ because $\Omega$ and $F_{\mathbf{a}}$ are flat. The paragraph headed \emph{Local structure at infinity} applies to every point $(\mathbf{c},\boldsymbol{\nu})$. The paragraph headed \emph{Points at infinity} uses the point only through \cite[Lemma~2.4]{DWsys}, whose proof requires of $\boldsymbol{\nu}$ only (P1). Finally, the concluding paragraph uses (P2) and the results of the earlier paragraphs.
\end{proof}

\begin{lemma}\label{lem:block}
Assume weak Bombieri--Lang over $\mathbb{Q}$. Let $d\geqslant 3$ be an integer and let $\mathbf{a}\in(\mathbb{Q}^\times)^K$. Let $T_0$ be a closed subset of $\mathbb{A}^t$ that is suitable for $\mathbf{a}$. Then there is a proper closed subset $\mathcal{E}_0$ of $F_{\mathbf{a}}^{-1}(T_0)$, defined over $\mathbb{Q}$ and stable under the dilations of $\mathbb{A}^K$, with the property that
\[
\#\bigl\{\mathbf{x}\in\mathbb{Z}^K\cap[-P,P]^K:\ F_{\mathbf{a}}(\mathbf{x})=\boldsymbol{\nu}\ \text{and}\ \mathbf{x}\notin\mathcal{E}_0\bigr\}\ll P^{2/d}
\]
uniformly for $\boldsymbol{\nu}\in T_0(\mathbb{Q})$ and $P\geqslant 1$. The implied constant depends at most on $\mathbf{a}$ and $\mathbf{k}$ and on $d$ and $T_0$.
\end{lemma}

When $T_0=\mathbb{A}^t$ this is \cite[Lemma~4.2]{DWsys} with $m=K$, apart from the homogeneity of the exceptional set. The proof of the general case follows that of \cite[Lemma~4.2]{DWsys}, and we indicate the changes.

\begin{proof}
\emph{Step 1: the lifted varieties.} We show that the two conditions of Lemma~\ref{lem:lift} hold on a dense open subset of $\mathbb{A}^K\times T_0$. Let $\mathcal{X}$ denote $F_{\mathbf{a}}^{-1}(T_0)$ with its reduced structure. By (iii) it is a geometrically integral variety over $\mathbb{Q}$, and since $F_{\mathbf{a}}$ is flat its dimension is $K-t+\dim T_0$. The automorphism $(\mathbf{x},\mathbf{u})\mapsto(\mathbf{x}-\Omega(\mathbf{u}),\mathbf{u})$ of $\mathbb{A}^{K+D}$ maps $\mathcal{X}\times\mathbb{A}^D$ onto $\Phi^{-1}(\mathbb{A}^K\times T_0)$. Consequently $\Phi$ induces the morphism
\[
\Phi_0\colon\mathcal{X}\times\mathbb{A}^D\to\mathbb{A}^K\times T_0,\quad\Phi_0(\mathbf{x},\mathbf{u})=\bigl(\mathbf{x}-\Omega(\mathbf{u}),F_{\mathbf{a}}(\mathbf{x})\bigr),
\]
whose fibres are identified with those of $\Phi$. It is surjective, because $F_{\mathbf{a}}$ and $\Omega$ are surjective. Let $\mathcal{X}'$ be the smooth locus of $\mathcal{X}$. By generic smoothness there is a dense open subset $\mathcal{U}_1$ of $\mathbb{A}^K\times T_0$, defined over $\mathbb{Q}$, over which the restriction of $\Phi_0$ to $\mathcal{X}'\times\mathbb{A}^D$ is smooth. Let $T_0'$ be the set of the smooth points of $T_0$ that do not lie in the closure of the set of the critical values of $F_{\mathbf{a}}$. By (ii) it is a dense open subset of $T_0$, and it is defined over $\mathbb{Q}$. Put $\mathcal{U}'=\mathcal{U}_1\cap(\mathbb{A}^K\times T_0')$, and let $(\mathbf{c},\boldsymbol{\nu})\in\mathcal{U}'$. Then (P1) holds. The scheme $\mathbb{A}^K\times_{\mathbb{A}^t}T_0$ is flat over $T_0$, its fibre over $\boldsymbol{\nu}$ is smooth, and $T_0$ is smooth at $\boldsymbol{\nu}$. So this scheme is smooth at every point of that fibre. In particular it coincides with $\mathcal{X}$ there, and the fibre of $F_{\mathbf{a}}$ over $\boldsymbol{\nu}$ lies in $\mathcal{X}'$. The fibre of $\Phi_0$ over $(\mathbf{c},\boldsymbol{\nu})$ therefore lies in $\mathcal{X}'\times\mathbb{A}^D$. So it is smooth, and its dimension is
\[
\dim(\mathcal{X}\times\mathbb{A}^D)-\dim(\mathbb{A}^K\times T_0)=D-t.
\]
Thus (P2) holds as well.

\emph{Step 2: the count.} Put $T=\mathbb{A}^K\times T_0$, which is a geometrically integral variety over $\mathbb{Q}$, and let $\mathcal{Y}\subseteq\mathbb{P}^D\times T$ be the restriction to $T$ of the family \cite[(3.2)]{DWsys}. The map that sends $(\mathbf{x},\mathbf{u})$ to the point $[\mathbf{u}:1]$ of the fibre over $(\mathbf{x}-\Omega(\mathbf{u}),F_{\mathbf{a}}(\mathbf{x}))$ identifies $\mathcal{X}\times\mathbb{A}^D$, as a topological space, with the open subset $w\ne 0$ of $\mathcal{Y}$. So this open subset is geometrically irreducible. By Step~1 and Lemma~\ref{lem:lift}, the fibres of $\mathcal{Y}$ over $\mathcal{U}'$ are geometrically integral, of positive dimension and of general type, and the open subset $w\ne 0$ is dense in each of them. Hence it is dense in the irreducible component $\mathcal{Y}^\circ$ of $\mathcal{Y}$ that dominates $T$. By Proposition~\ref{prop:uniform}, there are a dense open subset $\mathcal{Y}^\ast$ of $\mathcal{Y}^\circ$ and a constant $b_0$ such that $Y_{\mathbf{c},\boldsymbol{\nu}}$ has at most $b_0$ rational points in $\mathcal{Y}^\ast$, for every $(\mathbf{c},\boldsymbol{\nu})\in T(\mathbb{Q})$. The points $(\mathbf{x},\mathbf{u})$ of $\mathcal{X}\times\mathbb{A}^D$ whose images do not lie in $\mathcal{Y}^\ast$ form a proper closed subset, defined over $\mathbb{Q}$. Choose a polynomial in the variables $\mathbf{x}$ and $\mathbf{u}$, with rational coefficients, that vanishes on this subset but not identically on $\mathcal{X}\times\mathbb{A}^D$. Write it as $\sum_\mu\Delta_\mu(\mathbf{x})\mathbf{u}^\mu$, let $n_0$ be its total degree in $\mathbf{u}$, and let $\Delta$ be one of the coefficients $\Delta_\mu$ that do not vanish identically on $\mathcal{X}$.

Let $\boldsymbol{\nu}\in T_0(\mathbb{Q})$, and let $\mathbf{x}$ be a point of $\mathbb{Z}^K\cap[-P,P]^K$ with $F_{\mathbf{a}}(\mathbf{x})=\boldsymbol{\nu}$ and $\Delta(\mathbf{x})\ne 0$. Then $\mathbf{x}\in\mathcal{X}$, and for this $\mathbf{x}$ the chosen polynomial is a nonzero polynomial in $\mathbf{u}$ of degree at most $n_0$. For every point $\mathbf{u}$ with integer coordinates at which it does not vanish, the point $\mathbf{c}=\mathbf{x}-\Omega(\mathbf{u})$ has integer coordinates, the pair $(\mathbf{c},\boldsymbol{\nu})$ lies in $T(\mathbb{Q})$, and $[\mathbf{u}:1]$ is a rational point of $Y_{\mathbf{c},\boldsymbol{\nu}}$ that lies in $\mathcal{Y}^\ast$. We count these points $\mathbf{x}$ as in the second paragraph of the proof of \cite[Lemma~4.2]{DWsys}. Let $R$ be their number, and put $M=\lfloor P^{1/d}\rfloor$, so that $M\geqslant P^{1/d}/2$. When $M\leqslant 2n_0$ the number $P$ is bounded, and so is $R$. Suppose that $M>2n_0$. For each point $\mathbf{x}$ in question the chosen polynomial, as a polynomial in $\mathbf{u}$, vanishes at no more than $n_0M^{D-1}$ points of $\{1,\dots,M\}^D$, and so it is nonzero at more than $M^D/2$ of them. For each such point $\mathbf{u}$ the point $\mathbf{c}=\mathbf{x}-\Omega(\mathbf{u})$ has integer coordinates of size $O(P)$, because $\Omega$ is a diagonal morphism of degree $d$ with fixed integer coefficients. The point $\mathbf{x}$ is determined by $\mathbf{c}$ and $\mathbf{u}$, and for a given $\mathbf{c}$ there are at most $b_0$ possibilities for $\mathbf{u}$, because $[\mathbf{u}:1]$ is then a rational point of $Y_{\mathbf{c},\boldsymbol{\nu}}$ that lies in $\mathcal{Y}^\ast$. Hence $RM^D/2$ is at most $b_0$ times the number of these points $\mathbf{c}$, which is $O(P^K)$. Since $D=dK-2$ and $M^D\gg P^{D/d}$, it follows that $R\ll P^{K-D/d}$, which is $P^{2/d}$. This bound is uniform for $\boldsymbol{\nu}\in T_0(\mathbb{Q})$ and $P\geqslant 1$.

\emph{Step 3: homogeneity.} Let $\mathcal{E}_0$ be the set of the points of $\mathcal{X}$ at which every homogeneous component of $\Delta$ vanishes. By (i) the set $\mathcal{X}$ is stable under dilations, and $\Delta$ does not vanish identically on it. So some homogeneous component of $\Delta$ does not vanish identically on $\mathcal{X}$, and $\mathcal{E}_0$ is a proper closed subset of $\mathcal{X}$, defined over $\mathbb{Q}$ and stable under dilations. Let $\boldsymbol{\nu}\in T_0(\mathbb{Q})$, and let $\mathbf{x}$ be a point of $\mathbb{Z}^K\cap[-P,P]^K$ with $F_{\mathbf{a}}(\mathbf{x})=\boldsymbol{\nu}$ that does not lie in $\mathcal{E}_0$. Then $\Delta(\lambda\mathbf{x})$ is a nonzero polynomial in $\lambda$ of degree at most $\deg\Delta$, so there is an integer $\lambda$ with $1\leqslant\lambda\leqslant 1+\deg\Delta$ and $\Delta(\lambda\mathbf{x})\ne 0$. The point $\lambda\mathbf{x}$ has coordinates of absolute value at most $\lambda P$, and $F_{\mathbf{a}}(\lambda\mathbf{x})=\lambda\cdot\boldsymbol{\nu}$ is a rational point of $T_0$. The estimate of Step~2, with $\lambda P$ and $\lambda\cdot\boldsymbol{\nu}$ in place of $P$ and $\boldsymbol{\nu}$, bounds the number of the points $\lambda\mathbf{x}$ that arise for a given $\lambda$, and the lemma follows on summing over $\lambda$.
\end{proof}

Let $\mathbf{a}\in\{1,-1\}^{2s}$ be the vector whose first $s$ entries are $1$ and whose last $s$ entries are $-1$, so that $F_j(\mathbf{z})=\sum_ia_iz_i^{k_j}$. For a set $J$ of indices in $\{1,\dots,2s\}$ we write $\mathbf{a}_J$ and $\mathbf{z}_J$ for the vectors with the entries $a_i$ and $z_i$ for $i\in J$.

\begin{proposition}\label{prop:decomp}
Assume weak Bombieri--Lang over $\mathbb{Q}$, and let $d\geqslant 3$ be an integer.
\begin{enumerate}
\item[(i)] Let $k\geqslant 3$ and let $s$ be an integer with $2s\geqslant K$. Then there is a closed subset $\mathcal{E}$ of $V_s$, defined over $\mathbb{Q}$ and stable under dilations, of dimension at most $K-1$, such that the number of points $\mathbf{z}$ of $V_s$ outside $\mathcal{E}$, with integer coordinates of absolute value at most $P$, for which $F_t(\mathbf{z})=n$ is $O(P^{2s-K+2/d})$, uniformly in $n$ and $P$.
\item[(ii)] Let $k=5$ and $s=3$. Then the conclusion of (i) holds with a set $\mathcal{E}$ that is a proper closed subset of the quadric cone $V_3$. In particular, its dimension is at most $4$.
\item[(iii)] Let $k=6$ and $s=5$. Then $V_5$ is irreducible of dimension $8$, and the conclusion of (i) holds with a set $\mathcal{E}$ that is a proper closed subset of $V_5$. In particular, its dimension is at most $7$.
\end{enumerate}
\end{proposition}

\begin{proof}
(i) For each set $J$ of $K$ indices, Lemma~\ref{lem:block} with the vector $\mathbf{a}_J$ and with $T_0=\mathbb{A}^t$ gives a proper closed subset $\mathcal{E}_J$ of $\mathbb{A}^K$. Let $\mathcal{E}$ be the set of the points $\mathbf{z}$ of $V_s$ such that $\mathbf{z}_J\in\mathcal{E}_J$ for every such $J$. It is closed, defined over $\mathbb{Q}$ and stable under dilations. On an irreducible component of $\mathcal{E}$ of dimension at least $K$, some $K$ of the coordinate functions would be algebraically independent, and this is impossible because the coordinates indexed by each set $J$ satisfy a nontrivial polynomial relation on $\mathcal{E}$. So the dimension of $\mathcal{E}$ is at most $K-1$. Now let $\mathbf{z}$ be one of the points to be counted. Then $\mathbf{z}_J\notin\mathcal{E}_J$ for some $J$. Given $J$, there are $O(P^{2s-K})$ possibilities for the coordinates $z_i$ with $i\notin J$, and they determine the vector $F_{\mathbf{a}_J}(\mathbf{z}_J)$, since $F_j(\mathbf{z})=0$ for $j<t$ and $F_t(\mathbf{z})=n$. By Lemma~\ref{lem:block} there are then $O(P^{2/d})$ possibilities for $\mathbf{z}_J$.

(ii) Here $\mathbf{k}=(2,4)$ and $K=6=2s$, and we take $J$ to be the set of all six indices, so that $\mathbf{a}_J=\mathbf{a}$. Let $T_0$ be the line $\nu_1=0$ in $\mathbb{A}^2$. We check that it is suitable for $\mathbf{a}$. Property (i) is clear. The Jacobian matrix of $F_{\mathbf{a}}$ at a point $\mathbf{x}$ has the columns $a_i(2x_i,4x_i^3)$, so its rank is less than $2$ exactly when the nonzero coordinates of $\mathbf{x}$ have the same square. If this square is $\lambda$, then $F_{\mathbf{a}}(\mathbf{x})=(A\lambda,A\lambda^2)$, where $A$ is the sum of the numbers $a_i$ over the indices $i$ with $x_i\ne 0$. So the set of the critical values is the union of the origin and of the parabolas $A\nu_2=\nu_1^2$ for the nonzero integers $A$ with $|A|\leqslant 3$. It is closed, and it does not contain $T_0$. Finally $F_{\mathbf{a}}^{-1}(T_0)$ is the cone $V_3$, which is defined by a nondegenerate quadratic form in six variables and is therefore irreducible. Let $\mathcal{E}$ be the set $\mathcal{E}_0$ that Lemma~\ref{lem:block} provides. For a point $\mathbf{z}$ of $V_3$ with $F_2(\mathbf{z})=n$ one has $F_{\mathbf{a}}(\mathbf{z})=(0,n)$, which is a rational point of $T_0$. So the lemma gives the bound $O(P^{2/d})$, and here $2s-K=0$.

(iii) Here $\mathbf{k}=(1,3,5)$ and $K=9$. The form $F_2$ is a diagonal cubic form in ten variables, and $V_5$ is its zero set in the hyperplane $F_1=0$. By Lemma~\ref{lem:diag}(ii), with $\ell=10$ and $p=9$, the restriction of $F_2$ to this hyperplane is irreducible. So $V_5$ is irreducible of dimension $8$. Let $J=\{1,\dots,9\}$, so that $F_j(\mathbf{z})=F_{\mathbf{a}_J,j}(\mathbf{z}_J)-z_{10}^{k_j}$, and let $T_0$ be the surface $\nu_2=\nu_1^3$ in $\mathbb{A}^3$. We check that $T_0$ is suitable for $\mathbf{a}_J$. Property (i) is clear. The Jacobian matrix of $F_{\mathbf{a}_J}$ at a point $\mathbf{x}$ has the columns $a_i(1,3x_i^2,5x_i^4)$, and by Vandermonde's determinant its rank is less than $3$ exactly when the numbers $x_i^2$ take at most two distinct values. The critical points therefore form finitely many linear subspaces of dimension at most $2$. On each of them two parameters $\tau$ and $\upsilon$ can be chosen so that $F_{\mathbf{a}_J}$ takes the value with the coordinates $A_1\tau^{k_j}+A_2\upsilon^{k_j}$, for certain integers $A_1$ and $A_2$. So the closure of the set of the critical values is the union of finitely many irreducible closed sets $R$ of dimension at most $2$. If $T_0$ were contained in this union it would be equal to one of the sets $R$, and then $A_1\tau^3+A_2\upsilon^3$ would be identically equal to $(A_1\tau+A_2\upsilon)^3$. This forces $A_1A_2=0$, and then $R$ is contained in a curve, which is absurd. So property (ii) holds. The map $\mathbf{z}\mapsto\mathbf{z}_J$ is an isomorphism from $V_5$ onto $F_{\mathbf{a}_J}^{-1}(T_0)$, with the inverse $\mathbf{x}\mapsto(\mathbf{x},F_{\mathbf{a}_J,1}(\mathbf{x}))$. So property (iii) holds.

Let $\mathcal{E}_0$ be the subset of $F_{\mathbf{a}_J}^{-1}(T_0)$ that Lemma~\ref{lem:block} provides, and let $\mathcal{E}$ be the set of the points $\mathbf{z}$ of $V_5$ with $\mathbf{z}_J\in\mathcal{E}_0$. It is a proper closed subset of $V_5$, defined over $\mathbb{Q}$ and stable under dilations. Let $\mathbf{z}$ be a point of $V_5$ outside $\mathcal{E}$, with integer coordinates of absolute value at most $P$ and with $F_3(\mathbf{z})=n$. There are at most $2P+1$ possibilities for $z_{10}$. For each of them the vector $F_{\mathbf{a}_J}(\mathbf{z}_J)$ equals $(z_{10},z_{10}^3,n+z_{10}^5)$, which is a rational point of $T_0$, and Lemma~\ref{lem:block} leaves $O(P^{2/d})$ possibilities for $\mathbf{z}_J$. This gives the bound $O(P^{1+2/d})$, and here $2s-K=1$.
\end{proof}

\section{Fifth powers}\label{s:five}

For a closed subset $W$ of $\mathbb{P}^{\ell-1}$ we write $\widehat{W}$ for the affine cone over $W$ in $\mathbb{A}^\ell$. By the degree of a closed subset of $\mathbb{A}^\ell$ or of $\mathbb{P}^{\ell-1}$ we mean the sum of the degrees of its irreducible components over $\overline{\mathbb{Q}}$, the degree of an affine variety being that of its closure in projective space. For a closed subset $C$ of $\mathbb{A}^\ell$ and a real number $P\geqslant 1$, we write $\mathcal{N}(C;P)$ for the number of points of $C$ with integer coordinates of absolute value at most $P$. If the irreducible components of $C$ have dimension at most $r$, then $\mathcal{N}(C;P)\ll P^r$, with an implied constant that depends only on $\ell$ and on the degree of $C$; see \cite[Lemma~4.3]{DWsys}. We call this the trivial bound.

\begin{lemma}\label{lem:level0}
Let $W$ be a closed subset of $\mathbb{P}^{\ell-1}$, defined over $\mathbb{Q}$, of dimension at most $r$, where $r\geqslant 1$. Suppose that $W$ contains no linear subspace of dimension $r$ that is defined over $\mathbb{Q}$. Then for every $\varepsilon>0$ one has $\mathcal{N}(\widehat{W};P)\ll P^{r+\varepsilon}$, with an implied constant depending on $W$ and $\varepsilon$.
\end{lemma}

\begin{proof}
It suffices to prove this for each irreducible component $W'$ of $W$ over $\mathbb{Q}$. If the dimension of $W'$ is less than $r$, the trivial bound suffices. Suppose that it is $r$. Then $W'$ is an integral projective variety over $\mathbb{Q}$, and its degree is at least $2$, because an integral variety over $\mathbb{Q}$ of degree $1$ is a linear subspace defined over $\mathbb{Q}$. By Salberger's theorem \cite[Theorem~0.1]{Sal2023}, the number of rational points of $W'$ of height at most $B$ is at most $CB^{r+\varepsilon}$, for a number $C$ depending on $W'$ and $\varepsilon$. Each nonzero point of $\widehat{W'}$ with integer coordinates of absolute value at most $P$ is the product of a positive integer $\lambda$ with a primitive integral point, and that primitive point is one of the two primitive representatives of a rational point of $W'$ whose height is at most $P/\lambda$. Since $r\geqslant 1$, it follows that
\[
\mathcal{N}(\widehat{W'};P)\leqslant 1+2C\sum_{1\leqslant\lambda\leqslant P}(P/\lambda)^{r+\varepsilon}\leqslant 1+2C\zeta(1+\varepsilon)P^{r+\varepsilon}.
\]
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:main} when $k=5$]
Let $k=5$ and $s=3$, so that $K=6$ and $L=2$. Let $\varepsilon>0$, let $d$ be an integer with $d\geqslant 3$ and $d\geqslant 2/\varepsilon$, and let $\mathcal{E}$ be the set given by Proposition~\ref{prop:decomp}(ii), whose hypothesis of weak Bombieri--Lang holds by Theorem~\ref{thm:BL}. Condition (a) of Proposition~\ref{prop:criterion} holds, because $2s-K=0$. If $\mathcal{E}\subseteq\{\mathbf{0}\}$ then condition (b) is immediate. Otherwise let $W$ be the projectivisation of $\mathcal{E}\setminus\{\mathbf{0}\}$, that is, the set of the points $[\mathbf{z}]$ of $\mathbb{P}^5$ with $\mathbf{z}\in\mathcal{E}\setminus\{\mathbf{0}\}$. Since $\mathcal{E}$ is closed and stable under dilations, the set $W$ is closed and its affine cone is $\mathcal{E}$. It has dimension at most $3$, it is defined over $\mathbb{Q}$, and it lies on the quadric $F_1=0$. By Lemma~\ref{lem:diag}(i), with $\ell=6$ and $e=2$, this quadric contains no linear subspace of dimension $3$. So Lemma~\ref{lem:level0} gives $\mathcal{N}(\mathcal{E};P)\ll P^{3+\varepsilon}$. This is condition (b), because $2s-L-1=3$. Proposition~\ref{prop:criterion} now shows that $1/12$ is admissible.
\end{proof}

\section{Integral points on cones}\label{s:cones}

In this section we prove an estimate for $\mathcal{N}(\widehat{W};P)$ that uses weak Bombieri--Lang, and that saves more than Lemma~\ref{lem:level0} when the subvarieties of $W$ are sufficiently far from being linear. In the proof of Theorem~\ref{thm:main} for $k\geqslant 6$ it supplies condition (b) of Proposition~\ref{prop:criterion}, namely the bound $O(P^{2s-L-1+\varepsilon})$ for the number of integral points of the exceptional set. It is a version of \cite[Theorem~1.6]{CD2026}. We follow the plan of \cite{CD2026}, but we give complete proofs, so that the section can be read independently of that work; see Remark~\ref{rem:CD}. All varieties are over fields of characteristic zero. A property holds for \emph{general} choices of hyperplanes, or of other data parametrised by a variety, if it holds for all the choices in a nonempty Zariski open subset of the parameter variety.

\subsection{Adjoint systems}\label{ss:adj}
Let $Y$ be an integral closed subvariety of $\mathbb{P}^{\ell-1}$ over an algebraically closed field. Choose a resolution of singularities $\pi\colon\widetilde{Y}\to Y$, and write $H$ for the pull-back to $\widetilde{Y}$ of the hyperplane class. For an integer $a$ put
\[
\gamma_a(Y)=h^0\bigl(\widetilde{Y},\mathcal{O}(K_{\widetilde{Y}}+aH)\bigr).
\]
This number does not depend on the resolution, because the direct image of the canonical sheaf under a birational morphism of smooth projective varieties is the canonical sheaf. For a variety over a subfield we use the same notation after extension to an algebraic closure. We also use a weaker condition. A class in the real N\'eron--Severi space of a smooth projective variety is \emph{pseudo-effective} if it lies in the closure of the cone spanned by the classes of effective divisors \cite[Definition~2.2.25]{Laz2004}. Whether the class $K_{\widetilde{Y}}+aH$ is pseudo-effective does not depend on the resolution. Indeed, any two resolutions are dominated by a third, and if $\mu\colon\widetilde{Y}'\to\widetilde{Y}$ is a birational morphism of smooth projective varieties, then $K_{\widetilde{Y}'}+a\mu^*H$ is the sum of $\mu^*(K_{\widetilde{Y}}+aH)$ and of an effective divisor that $\mu$ contracts, while its direct image under $\mu$ is $K_{\widetilde{Y}}+aH$. Pull-backs under surjective morphisms, and direct images under birational morphisms, of pseudo-effective classes are pseudo-effective. If $\gamma_a(Y)>0$ then $K_{\widetilde{Y}}+aH$ is pseudo-effective.

The following lemma belongs to classical adjunction theory. We include a proof, since we need it for singular varieties and in the form stated.

\begin{lemma}\label{lem:adj}
Let $Y$ be an integral closed subvariety of $\mathbb{P}^{\ell-1}$ of dimension $r\geqslant 1$. If $Y$ is not a linear subspace, then $\gamma_r(Y)>0$.
\end{lemma}

\begin{proof}
The class $H$ is base point free, and it is nef and big because $\pi$ is birational. For $1\leqslant i\leqslant r$ let $Y_i$ be the intersection of $r-i$ general members of the linear system on $\widetilde{Y}$ that is cut out by the hyperplanes, so that $Y_r=\widetilde{Y}$. By the theorems of Bertini \cite[Th\'eor\`eme~6.3]{Jou1983}, each $Y_i$ is smooth and irreducible of dimension $i$. Write $C$ for the curve $Y_1$, let $g$ be its genus, and let $\delta$ be the degree of $Y$, which is the degree of $H$ on $C$. By adjunction the canonical class of $Y_i$ is the restriction of $K_{Y_{i+1}}+H$. So for $1\leqslant i<r$ and every integer $b$ there is an exact sequence
\[
0\to\mathcal{O}_{Y_{i+1}}(K_{Y_{i+1}}+bH)\to\mathcal{O}_{Y_{i+1}}(K_{Y_{i+1}}+(b+1)H)\to\mathcal{O}_{Y_i}(K_{Y_i}+bH)\to 0.
\]
When $b\geqslant 1$ the first cohomology group of the sheaf on the left vanishes, by the theorem of Kawamata and Viehweg \cite[Theorem~4.3.1]{Laz2004}. Hence
\begin{equation}\label{chain}
h^0\bigl(Y_{i+1},K_{Y_{i+1}}+(b+1)H\bigr)\geqslant h^0\bigl(Y_i,K_{Y_i}+bH\bigr)\quad(b\geqslant 1).
\end{equation}

Applying \eqref{chain} with $b=i$ for each $i$ from $r-1$ down to $1$, we find that $\gamma_r(Y)$ is at least $h^0(C,K_C+H)$. By the theorem of Riemann and Roch this number is $g-1+\delta$. It is positive unless $g=0$ and $\delta=1$, and a variety of degree $1$ is a linear subspace.
\end{proof}

\subsection{Slices of products of cones}\label{ss:slices}
The next lemma is due to Chow and Dietmann \cite[Lemma~B.1]{CD2026}, who state it in terms of the pseudo-effective threshold. We give a variant of their proof, in the form that we need. Chow and Dietmann pass through the join of copies of $Y$, and we work directly with the closure of the product of the affine cones.

\begin{lemma}\label{lem:slices}
Let $Y$ be an integral closed subvariety of $\mathbb{P}^{\ell-1}$ of dimension $r\geqslant 1$, over an algebraically closed field. Let $a\geqslant 1$ and $\rho\geqslant 1$ be integers such that $K_{\widetilde{Y}}+aH$ is pseudo-effective and such that the integer $c=\rho a+2$ satisfies $c<\rho(r+1)$. Regard $\mathbb{A}^{\ell\rho}$ as the open subset $x_0\ne 0$ of $\mathbb{P}^{\ell\rho}$, and let $\overline{X}$ be the closure in $\mathbb{P}^{\ell\rho}$ of the product of $\rho$ copies of $\widehat{Y}$. Then the intersection of $\overline{X}$ with $c$ general hyperplanes is an integral variety of dimension $\rho(r+1)-c$ and of general type, and it is not contained in the hyperplane $x_0=0$.
\end{lemma}

\begin{proof}
Let $\pi\colon\widetilde{Y}\to Y$ be a resolution. For $1\leqslant i\leqslant\rho$ let $H_i$ and $K_i$ be the pull-backs of $H$ and of $K_{\widetilde{Y}}$ under the $i$-th projection of the product $\widetilde{Y}^\rho$. On this product consider the vector bundle
\[
\mathcal{F}=\mathcal{O}\oplus\mathcal{O}(-H_1)\oplus\dots\oplus\mathcal{O}(-H_\rho).
\]
It is a subbundle of the trivial bundle of rank $1+\ell\rho$. Over a point $(y_1,\dots,y_\rho)$ its fibre is the sum of the first coordinate line and of the lines in the $\rho$ blocks that correspond to the points $\pi(y_i)$. Let $\varpi\colon\mathcal{P}\to\widetilde{Y}^\rho$ be the bundle of the lines in the fibres of $\mathcal{F}$. Its fibres are projective spaces of dimension $\rho$, so $\mathcal{P}$ is smooth and projective of dimension $\rho(r+1)$. The inclusion of $\mathcal{F}$ in the trivial bundle gives a morphism $\varphi$ from $\mathcal{P}$ to $\mathbb{P}^{\ell\rho}$, whose image is $\overline{X}$. A point of $\overline{X}$ with $x_0\ne 0$, all of whose blocks are nonzero and lie over points of $Y$ above which $\pi$ is an isomorphism, has exactly one preimage. So $\varphi$ is birational onto $\overline{X}$. Let $\xi$ be the class of the pull-back under $\varphi$ of the hyperplane class. It is base point free and big, and it is the class of the dual of the tautological line bundle of $\mathcal{P}$. The formula for the canonical class of a projective bundle gives
\[
K_{\mathcal{P}}=\varpi^*\sum_{i=1}^\rho(K_i+H_i)-(\rho+1)\xi .
\]
Moreover the class $\xi-\varpi^*H_i$ is effective for each $i$, because the direct image under $\varpi$ of the dual of the tautological bundle is the dual of $\mathcal{F}$, which has $\mathcal{O}(H_i)$ as a direct summand. Since $c-1=\rho a+1$, we obtain
\begin{equation}\label{adjP}
K_{\mathcal{P}}+(c-1)\xi=\varpi^*\sum_{i=1}^\rho(K_i+aH_i)+(a-1)\sum_{i=1}^\rho(\xi-\varpi^*H_i).
\end{equation}
Since $K_{\widetilde{Y}}+aH$ is pseudo-effective and $a\geqslant 1$, the right-hand side is pseudo-effective, the first sum being the pull-back of a pseudo-effective class under a surjective morphism and the second being effective. The class $\xi$ is big, and the cone of big classes is the interior of the cone of pseudo-effective classes \cite[Theorem~2.2.26]{Laz2004}. Hence the class $K_{\mathcal{P}}+c\xi$ is big. So it is numerically equivalent to $A+N$, where $A$ is an ample $\mathbb{R}$-divisor and $N$ is an effective $\mathbb{R}$-divisor \cite[Proposition~2.2.22]{Laz2004}.

Let $Z$ be the intersection in $\mathcal{P}$ of the pull-backs under $\varphi$ of $c$ general hyperplanes. By the theorems of Bertini \cite[Th\'eor\`eme~6.3]{Jou1983}, the variety $Z$ is smooth and irreducible of dimension $\rho(r+1)-c$, and the intersection of $\overline{X}$ with the same hyperplanes is integral. Moreover $Z$ is not contained in the support of $N$, nor in the preimage of the hyperplane $x_0=0$, and it meets the open subset of $\mathcal{P}$ on which $\varphi$ is an isomorphism onto its image. So $\varphi$ maps $Z$ birationally onto the intersection in question. By adjunction, the canonical class of $Z$ is the restriction of $K_{\mathcal{P}}+c\xi$, and it is therefore numerically equivalent to the sum of the restrictions of $A$ and of $N$. The first of these is ample and the second is effective. Hence the canonical class of $Z$ is big.
\end{proof}

\subsection{Families}\label{ss:families}
The next proposition is the arithmetic input. For points $\mathbf{x}^{(1)},\dots,\mathbf{x}^{(\rho)}$ of $\mathbb{A}^\ell$ we write $\mathbf{x}$ for the point of $\mathbb{A}^{\ell\rho}$ with these blocks, and we call a polynomial in $\mathbf{x}$ \emph{multihomogeneous} if it is homogeneous in each block.

\begin{proposition}\label{prop:family}
Assume weak Bombieri--Lang over $\mathbb{Q}$. Let $\mathcal{T}$ be a reduced scheme of finite type over $\mathbb{Q}$, and let $\mathcal{W}$ be a closed subset of $\mathbb{P}^{\ell-1}\times\mathcal{T}$. Let $r$ and $a$ and $\rho$ be positive integers with $\rho a+2<\rho(r+1)$. Suppose that, for every point $\tau$ of $\mathcal{T}$ over $\overline{\mathbb{Q}}$, the fibre $\mathcal{W}_\tau$ is irreducible of dimension $r$, and the class $K_{\widetilde{Y}}+aH$ is pseudo-effective when $Y$ is this fibre. Then there are numbers $B$ and $C_0$ with the following property. For every $\tau\in\mathcal{T}(\mathbb{Q})$ there is a multihomogeneous polynomial $G_\tau$ in $\ell\rho$ variables, with rational coefficients and of degree at most $B$, that does not vanish identically on the product of $\rho$ copies of the cone $\widehat{\mathcal{W}_\tau}$, and such that, for every $P\geqslant 1$, there are at most $C_0P^{\rho a+2}$ points $\mathbf{x}$ with $G_\tau(\mathbf{x})\ne 0$ whose blocks are points of $\widehat{\mathcal{W}_\tau}$ with integer coordinates of absolute value at most $P$.
\end{proposition}

\begin{proof}
We argue by noetherian induction on $\mathcal{T}$. So it suffices to find a dense open subset $\mathcal{T}_1$ of $\mathcal{T}$ such that the conclusion holds for the points $\tau$ of $\mathcal{T}_1(\mathbb{Q})$. We may suppose that $\mathcal{T}$ is irreducible. If it is not geometrically irreducible, then its rational points lie in the intersection of its geometric components, which is a proper closed subset defined over $\mathbb{Q}$, and there is nothing more to prove. So we suppose that $\mathcal{T}$ is geometrically integral, and we are free to replace it by a dense open subset. In particular, we suppose that it is affine.

Put $c=\rho a+2$. Let $\mathbb{M}$ be the affine space of the matrices with $c$ rows and $\ell\rho$ columns, and put $T=\mathcal{T}\times\mathbb{M}\times\mathbb{A}^c$. Let $\mathcal{C}$ be the closed subset of $\mathbb{A}^{\ell\rho}\times\mathcal{T}$ formed by the pairs $(\mathbf{x},\tau)$ in which every block of $\mathbf{x}$ lies in $\widehat{\mathcal{W}_\tau}$. Let $\mathcal{Y}$ be the closed subset of $\mathbb{P}^{\ell\rho}\times T$, with its reduced structure, formed by the points $([x_0:\mathbf{x}],\tau,M,\mathbf{b})$ in which every block of $\mathbf{x}$ lies in $\widehat{\mathcal{W}_\tau}$ and $M\mathbf{x}=\mathbf{b}x_0$. The map $(\mathbf{x},\tau,M)\mapsto([1:\mathbf{x}],\tau,M,M\mathbf{x})$ identifies $\mathcal{C}\times\mathbb{M}$ with the open subset $x_0\ne 0$ of $\mathcal{Y}$. After shrinking $\mathcal{T}$ we may suppose, by generic flatness, that $\mathcal{C}$ is flat over $\mathcal{T}$. Its fibres over the points of $\mathcal{T}$ over $\overline{\mathbb{Q}}$ are irreducible. The points of $\mathcal{T}$ whose fibres are geometrically irreducible form a constructible set \cite[Th\'eor\`eme~9.7.7]{EGA4}, which contains every closed point and is therefore all of $\mathcal{T}$. A flat morphism of finite type is open, and an open morphism onto an irreducible space whose fibres are irreducible has an irreducible source. So $\mathcal{C}$ is irreducible, and so is $\mathcal{C}\times\mathbb{M}$.

For a point $(\tau,M,\mathbf{b})$ of $T$ over $\overline{\mathbb{Q}}$, the fibre of $\mathcal{Y}$ is, as a set, the intersection of the closure of the product of $\rho$ copies of $\widehat{\mathcal{W}_\tau}$ with the $c$ hyperplanes given by the rows of the equation $M\mathbf{x}=\mathbf{b}x_0$. Let us say that the point is \emph{good} if this intersection is irreducible of dimension $\rho(r+1)-c$ and of general type, and is not contained in the hyperplane $x_0=0$. By Lemma~\ref{lem:slices}, for each $\tau$ the good points include a dense open subset of the fibre of $T$ over $\tau$. Every nonempty open subset of $T$ meets one of these fibres in a nonempty open subset of the fibre. So every nonempty open subset of $T$ contains good points. We claim that there is a dense open subset $T_1$ of $T$ over which the fibres of $\mathcal{Y}$ are geometrically integral and of general type, of dimension $\rho(r+1)-c$, and not contained in the hyperplane $x_0=0$. Indeed, since $\mathcal{Y}$ is reduced and the characteristic is zero, its fibres over a dense open subset of $T$ are geometrically reduced. The points of $T$ whose fibres are geometrically irreducible form a constructible set \cite[Th\'eor\`eme~9.7.7]{EGA4}, and the same is true of the other two conditions on the dimension and on the hyperplane. A constructible set that meets every nonempty open subset of the irreducible space $T$ contains a dense open subset. Finally, let $T'$ be a smooth dense open subset of $T$ over which the fibres of $\mathcal{Y}$ are geometrically integral. A resolution of singularities of the generic fibre of $\mathcal{Y}$ is a projective birational morphism, and it spreads out to a projective birational morphism $\widetilde{\mathcal{Y}}\to\mathcal{Y}$ over a dense open subset of $T'$. After shrinking $T'$ again, we may suppose that $\widetilde{\mathcal{Y}}$ is smooth over $T'$, by generic smoothness, and that the set of the points at which this morphism is not a local isomorphism contains no irreducible component of any fibre of $\widetilde{\mathcal{Y}}$, since its dimension is less than that of $\widetilde{\mathcal{Y}}$. The generic fibre of $\widetilde{\mathcal{Y}}$ is geometrically integral, since it is birational to that of $\mathcal{Y}$. So, after shrinking $T'$ once more, we may also suppose that the fibres of $\widetilde{\mathcal{Y}}$ over $T'$ are geometrically integral \cite[Th\'eor\`eme~9.7.7]{EGA4}. Then each fibre of $\widetilde{\mathcal{Y}}$ over $T'$ is a resolution of singularities of the corresponding fibre of $\mathcal{Y}$, and these fibres form a smooth projective family. The plurigenera are constant in such a family \cite[Corollary~0.3]{Siu2002}, without any assumption of general type, and therefore so is the property of being of general type. This is the argument of the first paragraph of the proof of \cite[Lemma~2.2]{DW2026}. Since every nonempty open subset of $T$ contains good points, this proves the claim.

The open subset $x_0\ne 0$ of $\mathcal{Y}$ is irreducible, and it is dense in the fibres over $T_1$. So it is dense in the irreducible component $\mathcal{Y}^\circ$ of $\mathcal{Y}$ that dominates $T$. By Proposition~\ref{prop:uniform}, there are a dense open subset $\mathcal{Y}^\ast$ of $\mathcal{Y}^\circ$ and a constant $b_0$ such that every fibre of $\mathcal{Y}$ over a rational point of $T$ has at most $b_0$ rational points in $\mathcal{Y}^\ast$. The points of $\mathcal{C}\times\mathbb{M}$ that do not correspond to points of $\mathcal{Y}^\ast$ form a proper closed subset. Since $\mathcal{T}$ is affine, there is a function $\Lambda$ on $\mathbb{A}^{\ell\rho}\times\mathcal{T}\times\mathbb{M}$, polynomial in $\mathbf{x}$ and $M$ with coefficients that are regular functions on $\mathcal{T}$ defined over $\mathbb{Q}$, that vanishes on this subset but not identically on $\mathcal{C}\times\mathbb{M}$. Let $B_0$ be its degree in $\mathbf{x}$. The projection from $\mathcal{C}\times\mathbb{M}$ to $\mathcal{T}\times\mathbb{M}$ is flat, hence open. So the pairs $(\tau,M)$ for which $\Lambda(\mathbf{x},\tau,M)$ does not vanish identically on the fibre of $\mathcal{C}$ over $\tau$ form a nonempty open subset $\mathcal{O}$ of $\mathcal{T}\times\mathbb{M}$. Its complement is the common zero set of finitely many functions $\vartheta_1,\dots,\vartheta_j$, which are polynomials in $M$ of degree at most $D_0$, say, with coefficients that are regular functions on $\mathcal{T}$. Let $\mathcal{T}_1$ be the image of $\mathcal{O}$ in $\mathcal{T}$, which is a nonempty open subset.

Let $\tau\in\mathcal{T}_1(\mathbb{Q})$. One of the polynomials $\vartheta_i(\tau,M)$ is not zero. Its degree is at most $D_0$, so it is nonzero at some matrix $M$ whose entries are integers between $0$ and $D_0$. Fix such a matrix, and write $\Lambda_\tau(\mathbf{x})$ for the polynomial $\Lambda(\mathbf{x},\tau,M)$. It has rational coefficients and degree at most $B_0$, and it does not vanish identically on the product of $\rho$ copies of $\widehat{\mathcal{W}_\tau}$. Let $\mathbf{x}$ be a point at which $\Lambda_\tau$ does not vanish, and whose blocks are points of $\widehat{\mathcal{W}_\tau}$ with integer coordinates of absolute value at most $P$. Put $\mathbf{b}=M\mathbf{x}$. Then $\mathbf{b}$ has integer coordinates of absolute value at most $\ell\rho D_0P$, and $[1:\mathbf{x}]$ is a rational point of the fibre of $\mathcal{Y}$ over $(\tau,M,\mathbf{b})$ that lies in $\mathcal{Y}^\ast$. So at most $b_0$ points $\mathbf{x}$ give the same $\mathbf{b}$, and the number of the points $\mathbf{x}$ is at most
\begin{equation}\label{slicecount}
b_0\,(2\ell\rho D_0P+1)^c.
\end{equation}

It remains to pass to a multihomogeneous polynomial. The product of $\rho$ copies of $\widehat{\mathcal{W}_\tau}$ is stable under the maps that multiply the $i$-th block by a number $\lambda_i$, for $1\leqslant i\leqslant\rho$. So some multihomogeneous component $G_\tau$ of $\Lambda_\tau$ does not vanish identically on this product. If $G_\tau(\mathbf{x})\ne 0$, then the value of $\Lambda_\tau$ at the point with the blocks $\lambda_i\mathbf{x}^{(i)}$ is a nonzero polynomial in $\lambda_1,\dots,\lambda_\rho$ of degree at most $B_0$. It is therefore nonzero for some choice of integers $\lambda_i$ with $1\leqslant\lambda_i\leqslant B_0+1$. For each such choice, the bound \eqref{slicecount} applies to the points with the blocks $\lambda_i\mathbf{x}^{(i)}$, with $(B_0+1)P$ in place of $P$. On summing over the choices we obtain the conclusion for $\tau$, with $B=B_0$ and with a suitable number $C_0$.
\end{proof}

\subsection{Tuples and rational components}\label{ss:tuples}
The next lemma is a form of \cite[Lemma~A.3]{CD2026}. It is restricted to forms with rational coefficients, which is what the induction in Theorem~\ref{thm:count} requires, and we include its proof.

\begin{lemma}\label{lem:tuples}
Let $Y$ be a geometrically integral closed subvariety of $\mathbb{P}^{\ell-1}$ over $\mathbb{Q}$, let $\rho\geqslant 1$, and let $G$ be a multihomogeneous polynomial in $\ell\rho$ variables, with rational coefficients and of degree at most $B$, that does not vanish identically on the product of $\rho$ copies of $\widehat{Y}$. Let $\mathcal{S}$ be a finite set of rational points of $\widehat{Y}$, and let $M_0$ be a number such that every form of degree at most $B$ with rational coefficients, that does not vanish identically on $\widehat{Y}$, vanishes at no more than $M_0$ points of $\mathcal{S}$. Then the number of the points of $\mathcal{S}^\rho$ at which $G$ vanishes is at most $\rho M_0(\#\mathcal{S})^{\rho-1}$.
\end{lemma}

\begin{proof}
We argue by induction on $\rho$, the case $\rho=1$ being the hypothesis. Let $\rho\geqslant 2$, and let $e_1$ be the degree of $G$ in the first block. Choose forms $\phi_1,\dots,\phi_j$ of degree $e_1$ in $\ell$ variables, with rational coefficients, whose restrictions to $\widehat{Y}$ form a basis of the space of the restrictions to $\widehat{Y}$ of all the forms of degree $e_1$. Then there are multihomogeneous polynomials $G_1,\dots,G_j$ in the remaining $\rho-1$ blocks, with rational coefficients and of degree at most $B$, such that the difference between $G$ and the sum of the products $\phi_i(\mathbf{x}^{(1)})G_i(\mathbf{x}^{(2)},\dots,\mathbf{x}^{(\rho)})$ vanishes whenever $\mathbf{x}^{(1)}$ lies in $\widehat{Y}$. One of them, say $G_1$, does not vanish identically on the product of $\rho-1$ copies of $\widehat{Y}$. Consider a point of $\mathcal{S}^\rho$ at which $G$ vanishes. If $G_1$ vanishes at the point formed by its last $\rho-1$ blocks, then by the inductive hypothesis there are at most $(\rho-1)M_0(\#\mathcal{S})^{\rho-2}$ possibilities for these blocks, and at most $\#\mathcal{S}$ for the first block. Otherwise the last $\rho-1$ blocks, for which there are at most $(\#\mathcal{S})^{\rho-1}$ possibilities, determine a form of degree $e_1$ in the first block that does not vanish identically on $\widehat{Y}$ and that vanishes at the first block. This leaves at most $M_0$ possibilities for the first block.
\end{proof}

\begin{lemma}\label{lem:components}
Let $V$ be a closed subset of $\mathbb{P}^{\ell-1}$, defined over $\mathbb{Q}$ and of degree at most $\delta$. Then the rational points of $V$ lie on at most $c_1$ geometrically integral closed subvarieties of $\mathbb{P}^{\ell-1}$ that are defined over $\mathbb{Q}$, contained in $V$, and of degree at most $c_1$. Here $c_1$ depends only on $\ell$ and $\delta$.
\end{lemma}

\begin{proof}
We argue by induction on the dimension of $V$. An irreducible component of $V$ over $\overline{\mathbb{Q}}$ that is equal to its conjugates is a geometrically integral variety defined over $\mathbb{Q}$. For any other component, the rational points lie in the intersection of the component with its conjugates. This intersection is defined over $\mathbb{Q}$, its dimension is less than that of $V$, and its degree is bounded in terms of $\delta$, by B\'ezout's inequality \cite{Hei1983}. The inductive hypothesis applies to the union of these intersections.
\end{proof}

\subsection{The count}\label{ss:count}

\begin{theorem}\label{thm:count}
Assume weak Bombieri--Lang over $\mathbb{Q}$. Let $W$ be a closed subset of $\mathbb{P}^{\ell-1}$, defined over $\mathbb{Q}$, and let $a$ be a positive integer. Suppose that the class $K_{\widetilde{Y}}+aH$ is pseudo-effective for every integral closed subvariety $Y$ of $W$ over $\overline{\mathbb{Q}}$ whose dimension is at least $a$. Then for every $\delta\geqslant 1$ and every $\varepsilon>0$ one has
\[
\mathcal{N}(\widehat{V};P)\ll P^{a+\varepsilon},
\]
uniformly for $P\geqslant 1$ and for the closed subsets $V$ of $W$ that are defined over $\mathbb{Q}$ and of degree at most $\delta$. The implied constant depends on $W$ and $a$ and on $\delta$ and $\varepsilon$. In particular $\mathcal{N}(\widehat{W};P)\ll P^{a+\varepsilon}$.
\end{theorem}

\begin{proof}
We prove the assertion for the sets $V$ of dimension at most $r$, by induction on $r$. By Lemma~\ref{lem:components} it suffices to prove it for those sets that are geometrically integral varieties over $\mathbb{Q}$, for every bound on the degree, since the lemma replaces the bound $\delta$ by $c_1$. When $r\leqslant a-1$ the trivial bound suffices. Let $r\geqslant a$, and suppose that the assertion holds for the sets of dimension less than $r$, for every degree. Fix $\delta$ and $\varepsilon$, and let $\rho$ be an integer with $\rho\geqslant 3$ and $\rho\geqslant 2/\varepsilon$, so that $\rho a+2<\rho(r+1)$.

The geometrically integral closed subvarieties of $W$ of dimension $r$ and degree at most $\delta$ form a bounded family. More precisely, by boundedness they have finitely many Hilbert polynomials, the closed subschemes of $W$ with a given Hilbert polynomial are parametrised by a projective scheme over $\mathbb{Q}$ that carries a universal family \cite[Chapter~I]{Kol1996}, and the points of this scheme whose fibres are geometrically integral form a constructible subset \cite[Th\'eor\`eme~9.7.7]{EGA4}. So there are a reduced scheme $\mathcal{T}$ of finite type over $\mathbb{Q}$ and a closed subset $\mathcal{W}$ of $\mathbb{P}^{\ell-1}\times\mathcal{T}$ with the following two properties. The fibres of $\mathcal{W}$ over the points of $\mathcal{T}$ over $\overline{\mathbb{Q}}$ are integral closed subvarieties of $W$ of dimension $r$, and every geometrically integral closed subvariety of $W$ of dimension $r$ and degree at most $\delta$ that is defined over $\mathbb{Q}$ is the fibre over a rational point of $\mathcal{T}$. By hypothesis the adjoint class with coefficient $a$ is pseudo-effective on all the fibres. So Proposition~\ref{prop:family} applies to this family, and it provides numbers $B$ and $C_0$.

Let $V$ be the fibre over a point $\tau$ of $\mathcal{T}(\mathbb{Q})$, and let $\mathcal{S}$ be the set of the points of $\widehat{V}$ with integer coordinates of absolute value at most $P$. Let $G_\tau$ be the polynomial given by Proposition~\ref{prop:family}. By that proposition and Lemma~\ref{lem:tuples} one has
\[
(\#\mathcal{S})^\rho\leqslant C_0P^{\rho a+2}+\rho M_0(\#\mathcal{S})^{\rho-1},
\]
where $M_0$ is as in Lemma~\ref{lem:tuples}. A form of degree at most $B$ with rational coefficients that does not vanish identically on $\widehat{V}$ cuts out on $V$ a closed subset that is defined over $\mathbb{Q}$, of dimension at most $r-1$ and of degree at most $B\delta$. By the inductive hypothesis we may therefore take $M_0\ll P^{a+\varepsilon}$, uniformly in $\tau$. If $\#\mathcal{S}\leqslant 2\rho M_0$, then $\#\mathcal{S}\ll P^{a+\varepsilon}$. Otherwise the last term in the preceding inequality is less than half of $(\#\mathcal{S})^\rho$, so that $(\#\mathcal{S})^\rho\leqslant 2C_0P^{\rho a+2}$, and then $\#\mathcal{S}\ll P^{a+2/\rho}$, which is $O(P^{a+\varepsilon})$ because $\rho\geqslant 2/\varepsilon$. This completes the induction.
\end{proof}

\begin{remark}\label{rem:CD}
Theorem~\ref{thm:count} is a version of \cite[Theorem~1.6]{CD2026}. There the hypothesis is expressed by the least real number $a$ for which $K_{\widetilde{Y}}+aH$ is pseudo-effective, which is equivalent to our formulation, and the estimate is uniform in $W$. We need $a$ to be an integer only so that the number $c=\rho a+2$ of Lemma~\ref{lem:slices} is an integer. The plan of the proof above is that of \cite{CD2026}. The difference lies in the treatment of the uniformity in families, which we have deduced from \cite[Proposition~4.1]{DWsys} in Proposition~\ref{prop:family}. Thus this section gives a complete proof of the case of \cite[Theorem~1.6]{CD2026} that we need, given \cite[Proposition~4.1]{DWsys}. When $a$ is the dimension of $W$, the hypothesis of Theorem~\ref{thm:count} states that $W$ contains no linear subspace of that dimension, by Lemma~\ref{lem:adj} and because on a linear subspace of dimension $a$ the class in question is that of $\mathcal{O}(-1)$. So the theorem then gives the conclusion of Lemma~\ref{lem:level0}, which is proved without Theorem~\ref{thm:BL}, and under the weaker hypothesis that $W$ contains no such subspace defined over $\mathbb{Q}$.
\end{remark}

\section{Adjoint classes of subvarieties}\label{s:subvar}

We write $\mathbb{P}(V_s)$ for the closed subset of $\mathbb{P}^{2s-1}$ defined by the equations $F_j=0$ with $1\leqslant j<t$. In this section we show that the adjoint classes $K_{\widetilde{Y}}+(2s-L-1)H$ of its proper subvarieties $Y$ of positive dimension are pseudo-effective when $s\geqslant L+1$. We deduce this from the following theorem on subvarieties of complete intersections, which is \cite[Theorem~1.6]{DWtan}. There the conclusion is stated in terms of the Fujita invariant, and it is equivalent to the form given here; see \cite[\S2]{DWtan}. The proof in \cite{DWtan} combines a reduction by the minimal model program of Birkar, Cascini, Hacon and McKernan \cite{BCHM2010}, which identifies the normalisation of a minimal counterexample as a $\mathbb{Q}$-factorial Fano variety with klt singularities and Picard number $1$, with a vanishing argument for the Gauss map. The results of this section do not use Theorem~\ref{thm:BL}, and they hold over every algebraically closed field of characteristic zero, in particular over $\overline{\mathbb{Q}}$.

\begin{theorem}\label{thm:DWtan}
Let $G_1,\dots,G_m$ be forms in $N+1$ variables, of degrees $e_1,\dots,e_m\geqslant 1$, over an algebraically closed field of characteristic zero. Suppose that their common zero set $X$ in $\mathbb{P}^N$ is an integral complete intersection of dimension $N-m$, and let $\Sigma$ be the set of the points of $X$ at which the gradients of $G_1,\dots,G_m$ are linearly dependent. Put $\iota=N+1-(e_1+\dots+e_m)$ and $a=\iota-1$. Suppose that $a\geqslant 1$, that $X$ contains no linear subspace of dimension $a$, that $2a\geqslant N-m-1$, and that $\Sigma$ is either empty or of dimension at most $2a-N+m$. Then the class $K_{\widetilde{Y}}+aH$ is pseudo-effective for every integral closed subvariety $Y$ of $X$ with $0<\dim Y<N-m$.
\end{theorem}

\subsection{The singular locus}\label{ss:sing}

\begin{lemma}\label{lem:sing}
Let $k\geqslant 5$ and $s\geqslant 1$, and let $\Sigma$ be the set of the points of $\mathbb{P}(V_s)$ at which the gradients of the forms $F_j$ with $1\leqslant j<t$ are linearly dependent. Then $\Sigma$ is contained in a finite union of linear subspaces of $\mathbb{P}^{2s-1}$ of dimension at most $t-3$. In particular $\Sigma$ is empty when $t=2$. Outside $\Sigma$ the set $\mathbb{P}(V_s)$ is smooth of dimension $2s-t$. If $s\geqslant t-1$ then $\mathbb{P}(V_s)$ is a reduced complete intersection of dimension $2s-t$, its singular locus is $\Sigma$, and its dualising sheaf is $\mathcal{O}(L-2s)$. If $s\geqslant L+1$ then $\mathbb{P}(V_s)$ is also irreducible.
\end{lemma}

\begin{proof}
Let $\mathbf{z}$ be a nonzero point of $\mathbb{A}^{2s}$ at which a combination $\sum_jc_j\nabla F_j(\mathbf{z})$ vanishes, where the numbers $c_j$ are not all zero. The $i$-th coordinate of this vector is $a_iQ(z_i)$, where
\[
Q(x)=\sum_{j=1}^{t-1}c_jk_jx^{k_j-1}.
\]
The exponents $k_j-1$ with $j<t$ are the integers in the interval $[0,k-4]$ that have the same parity as $k$. So $Q(x)$ is either $xq(x^2)$ or $q(x^2)$, according as $k$ is odd or even, where $q$ is a nonzero polynomial of degree at most $t-2$. Hence every coordinate of $\mathbf{z}$ either vanishes or has its square among the roots of $q$. Let $w_1,\dots,w_{t-2}$ be square roots of these roots, completed by zeros if necessary, and put $w_0=0$. Then there is a map $g$ from the set of the indices to $\{0,1,\dots,t-2\}$ such that $z_i=\pm w_{g(i)}$ for every $i$. For a given map $g$ and a given choice of the signs, the points of this form, with $w_1,\dots,w_{t-2}$ arbitrary, constitute a linear subspace of $\mathbb{A}^{2s}$ of dimension at most $t-2$, and there are finitely many such subspaces. This proves the first assertion, and the third one is the Jacobian criterion.

Now let $s\geqslant t-1$. Every irreducible component of $\mathbb{P}(V_s)$ has dimension at least $2s-t$, which exceeds $t-3$. So no component lies in $\Sigma$, and by the third assertion every component has dimension exactly $2s-t$. Thus $\mathbb{P}(V_s)$ is a complete intersection, and so it is Cohen--Macaulay. It is reduced at the general point of each component, and therefore reduced. By the Jacobian criterion its singular locus is $\Sigma$. The forms $F_j$ with $j<t$ have the degrees $k_1,\dots,k_{t-1}$, whose sum is $K-(k-1)=L$. So the dualising sheaf of $\mathbb{P}(V_s)$ is $\mathcal{O}(L-2s)$, by \cite[Theorem~III.7.11]{Har1977}.

Finally, let $s\geqslant L+1$, and suppose that $\mathbb{P}(V_s)$ has two distinct irreducible components. Their intersection has dimension at least $2(2s-t)-(2s-1)$, which is $2s-2t+1$, and it consists of singular points, so that it lies in $\Sigma$. But $L\geqslant(t-1)^2$, and so
\[
2s-2t+1\geqslant 2(t-1)^2-2t+3>t-3.
\]
This contradicts the first assertion.
\end{proof}

\subsection{Adjoint classes}\label{ss:adjoint}

\begin{theorem}\label{thm:subvar}
Let $k\geqslant 5$ and $s\geqslant L+1$, and put $a=2s-L-1$. Let $Y$ be an integral closed subvariety of $\mathbb{P}(V_s)$ whose dimension is positive and less than $2s-t$. Then the class $K_{\widetilde{Y}}+aH$ is pseudo-effective.
\end{theorem}

\begin{proof}
By Lemma~\ref{lem:sing}, the set $\mathbb{P}(V_s)$ is an integral complete intersection of dimension $2s-t$, defined by the forms $F_1,\dots,F_{t-1}$, whose degrees $k_1,\dots,k_{t-1}$ have sum $L$. We apply Theorem~\ref{thm:DWtan} with $N=2s-1$, with $m=t-1$ and with these forms. Then $N-m=2s-t$ and $\iota=2s-L$, so that the number $a$ of Theorem~\ref{thm:DWtan} is $2s-L-1$, and $a\geqslant s$ because $s\geqslant L+1$. By Lemma~\ref{lem:diag}(i), applied to $F_1$ when $k$ is odd and to $F_2$ when $k$ is even, the set $\mathbb{P}(V_s)$ contains no linear subspace of dimension $s$, and hence none of dimension $a$. Next, one has
\[
2a-N+m=2s-2L-2+t\geqslant t,
\]
because $s\geqslant L+1$. In particular $2a\geqslant N-m-1$. Finally, by Lemma~\ref{lem:sing} the set $\Sigma$ is either empty or of dimension at most $t-3$, which is less than $2a-N+m$. So Theorem~\ref{thm:DWtan} applies, and it gives the assertion.
\end{proof}

By Lemma~\ref{lem:sing}, the set $\mathbb{P}(V_s)$ is irreducible of dimension $2s-t$ when $s\geqslant L+1$. So the varieties $Y$ in Theorem~\ref{thm:subvar} are the proper subvarieties of $\mathbb{P}(V_s)$ of positive dimension.

\begin{remark}\label{rem:linear}
The hypothesis $s\geqslant L+1$ of Theorem~\ref{thm:subvar} cannot be replaced by $s\geqslant L$. For $k\geqslant 5$ one has $L\geqslant t\geqslant 2$. Let $s=L$, so that $2s-L-1=L-1$. The equations $z_{s+i}=z_i$ for $1\leqslant i\leqslant s$ define a linear subspace $\Pi$ of $\mathbb{P}(V_s)$ of dimension $L-1$. This dimension is positive, and it is less than $2s-t$ because $L\geqslant t$. On $\Pi$ the class $K_\Pi+(L-1)H$ is that of $\mathcal{O}(-1)$, which is not pseudo-effective. More generally, for every $s$ the class $K_\Pi+(2s-L-1)H$ is that of $\mathcal{O}(s-L-1)$.

For $s=L$ the hypothesis of Theorem~\ref{thm:DWtan} on linear subspaces fails, since $\Pi$ has dimension $L-1$, which is then the number $a$ of that theorem. The proof of Theorem~\ref{thm:DWtan} needs the hypothesis on $\Sigma$ only for subvarieties $Y$ of dimension at least $a+1$, to ensure that $Y\cap\Sigma$ has codimension at least $c+2$ in $Y$, where $c$ is the codimension of $Y$ in $X$; see \cite[Remark~5.3]{DWtan}. Smaller subvarieties need not have this property. For example, let $t\geqslant 3$ and $s\geqslant t$. Then $\Pi$ contains the linear subspace of dimension $t-3$ on which $z_i=z_{t-2}$ for $t-2<i\leqslant s$. At each of its points the coordinates take at most $t-2$ distinct values, so the gradients of $F_1,\dots,F_{t-1}$ are linearly dependent there. Thus $\Pi\cap\Sigma$ has codimension at most $s-t+2$ in $\Pi$, whereas the codimension of $\Pi$ in $\mathbb{P}(V_s)$ is $s-t+1$.
\end{remark}

\section{Completion of the proofs, and remarks}\label{s:proofs}

\begin{proof}[Proof of Theorem~\ref{thm:main} when $k\geqslant 6$]
Let $k\geqslant 6$ and put $s=L+1$. Then one has $4s=\varsigma(k)$ and $2s-L-1=L+1$. Let $\varepsilon>0$, and let $d$ be an integer with $d\geqslant 3$ and $d\geqslant 2/\varepsilon$. By Theorem~\ref{thm:BL}, Proposition~\ref{prop:decomp} and Theorem~\ref{thm:count} apply. When $k=6$ let $\mathcal{E}$ be the set given by Proposition~\ref{prop:decomp}(iii), and when $k\geqslant 7$ let it be the set given by Proposition~\ref{prop:decomp}(i), which applies because $2s\geqslant K$ by \eqref{LK}. In both cases condition (a) of Proposition~\ref{prop:criterion} holds. If $\mathcal{E}\subseteq\{\mathbf{0}\}$ then condition (b) is immediate. Otherwise let $W$ be the projectivisation of $\mathcal{E}\setminus\{\mathbf{0}\}$, as in \S\ref{s:five}. It is a closed subset of $\mathbb{P}(V_s)$ whose affine cone is $\mathcal{E}$, it is defined over $\mathbb{Q}$, and its dimension is less than $2s-t$. When $k=6$ this is so because $\mathcal{E}$ is a proper closed subset of the irreducible variety $V_5$, whose dimension is $8$. When $k\geqslant 7$ the dimension of $W$ is at most $K-2$, and the difference $2s-t-(K-2)$ is equal to $\frac14(k-5)^2$ when $k$ is odd and to $\frac14(k-4)(k-6)$ when $k$ is even. By Theorem~\ref{thm:subvar}, the class $K_{\widetilde{Y}}+(L+1)H$ is pseudo-effective for every integral closed subvariety $Y$ of $W$ over $\overline{\mathbb{Q}}$ of positive dimension. So Theorem~\ref{thm:count}, applied with $a=L+1$, gives $\mathcal{N}(\mathcal{E};P)\ll P^{L+1+\varepsilon}$. This is condition (b), because $2s-L-1=L+1$. Proposition~\ref{prop:criterion} now shows that $1/(4s)$ is admissible.
\end{proof}

\begin{remark}\label{rem:hyp}
Lemmas~\ref{lem:ineq}, \ref{lem:diag} and \ref{lem:level0} do not use Theorem~\ref{thm:BL}, and neither do the results of \S\ref{s:subvar} and of \cite{DWtan}. When $k=5$ the proof of Theorem~\ref{thm:main} uses Theorem~\ref{thm:BL} only through Lemma~\ref{lem:block}, and so through \cite[Proposition~4.1]{DWsys}. When $k\geqslant 6$ it uses Theorem~\ref{thm:BL} at a second stage of the argument, in Theorem~\ref{thm:count}, again through \cite[Proposition~4.1]{DWsys}, and the proof also depends on the results of \cite{DWtan}, and so on those of the works that are quoted there. In the proofs of Theorem~\ref{thm:main} the exceptional set $\mathcal{E}$ depends only on $k$ and $\varepsilon$, and not on $X$ or $q$ or on $\alpha$.
\end{remark}

\begin{remark}\label{rem:sharp}
The points with $z_{s+i}=z_i$ for $1\leqslant i\leqslant s$ give $N_s(2X;0)\geqslant X^s$, and Cauchy's inequality, applied to the numbers of points of $\{1,\dots,X\}^s$ at which the forms $\sum_iu_i^{k_j}$ with $j<t$ take given values, gives $\sum_nN_s(2X;n)\gg X^{2s-L}$. So the right-hand side of Lemma~\ref{lem:ineq} is $\gg X^{\max\{3s+L,4s-1\}}$. Since $\Xi\leqslant 3X^{-1}$ when $X\leqslant q\leqslant X^{k-1}$, no direct estimate of that right-hand side can show that a number larger than $\min\{1,s-L\}/(4s)$ is admissible, and this is at most $1/(4L+4)=1/\varsigma(k)$. Likewise, when $s=L+1$ one has $s<K$, so that condition (a) forces most of the integral points of the subspaces $z_{s+i}=z_{\kappa(i)}$, for permutations $\kappa$, to lie in $\mathcal{E}$. These subspaces therefore show that the exponent in condition (b) of Proposition~\ref{prop:criterion} cannot be lowered.
\end{remark}

\begin{remark}\label{rem:once}
If Theorem~\ref{thm:count} is replaced by Lemma~\ref{lem:level0}, then Theorem~\ref{thm:BL} enters only through Lemma~\ref{lem:block}. For even $k\geqslant 6$ this already shows that the number $1/(k(k-2))$ is admissible, and $k(k-2)$ is the expression for even $k$ that is mentioned in \S\ref{s:intro}. Indeed, put $s=\frac14k(k-2)$. Then $2s\geqslant K$, and Proposition~\ref{prop:decomp}(i) gives a set $\mathcal{E}$ whose image $W$ in $\mathbb{P}^{2s-1}$ has dimension at most $K-2$. The linear subspaces of $\mathbb{P}(V_s)$ have dimension at most $s-1$, which is less than $K-2$. So Lemma~\ref{lem:level0} gives $\mathcal{N}(\mathcal{E};P)\ll P^{K-2+\varepsilon}$, and one has $K-2=2s-L-1$. Proposition~\ref{prop:criterion} now shows that $1/(4s)$ is admissible. For odd $k$ the same argument gives only the number $1/(k-1)^2$, which the trivial lattice-point bound of \S\ref{s:five} also gives. For $k=6$ the use of Theorem~\ref{thm:BL} in Theorem~\ref{thm:count} saves exactly one power of $P$, since Lemma~\ref{lem:level0} bounds $\mathcal{N}(\mathcal{E};P)$ by $P^{6+\varepsilon}$ where condition (b) requires $P^{5+\varepsilon}$. For $k=5$ Theorem~\ref{thm:BL} enters only through condition (a), a statement of paucity type for the system of degrees $2$ and $4$ in six variables that is uniform in the value of the form of degree $4$. A direct proof of that statement would give a proof of the case $k=5$ of Theorem~\ref{thm:main} that does not depend on Theorem~\ref{thm:BL}.
\end{remark}

\section{Polynomials and multipliers}\label{s:ext}

The proof of Theorem~\ref{thm:main} uses the coefficient $\alpha$ only through the number $\theta$ of Lemma~\ref{lem:ineq}, and the estimate \eqref{nikolskii} holds for every $\boldsymbol{\beta}\in\mathbb{R}^t$. This leads to the following extension, in which we write
\[
\Xi_H=q^{-1}+X^{-1}+q(HX^k)^{-1}
\]
for $H\geqslant 1$, so that $\Xi_1=\Xi$.

\begin{theorem}\label{thm:poly}
Let $k\geqslant 5$. Let $\varphi$ be a polynomial with real coefficients, of degree $k$ and with leading coefficient $\alpha$, and for $1\leqslant j<k$ let $\alpha_j$ be its coefficient of $x^j$. Suppose that $\alpha_j=0$ whenever $j\geqslant 2$ and $k-j$ is odd, and that $a\in\mathbb{Z}$ and $q\in\mathbb{N}$ satisfy \eqref{approx}. Let $H\geqslant 1$ and $X\geqslant 1$ be real numbers. Then for every $\varepsilon>0$ one has
\[
\sum_{1\leqslant\ell\leqslant H}\Bigl|\sum_{1\leqslant x\leqslant X}e(\ell\varphi(x))\Bigr|^{\varsigma(k)}\ll(HX)^{\varepsilon}HX^{\varsigma(k)}\,\Xi_H,
\]
where the implied constant depends at most on $k$ and $\varepsilon$.
\end{theorem}

When $H=1$ this is the bound of Theorem~\ref{thm:main} for the sum of $e(\varphi(x))$ over $1\leqslant x\leqslant X$, uniformly in the coefficients $\alpha_1,\dots,\alpha_{k-1}$. Terms of degree at least $2$ with the parity of $k-1$ are excluded because they would add exponents of the parity of $k$ to the system $\mathbf{k}$.

\begin{proof}
Write $S_\ell$ for the inner sum, put $s=L+1$, so that $4s=\varsigma(k)$, and let $\theta=2^{1-k}k\alpha$. For $1\leqslant j\leqslant k$ the binomial theorem shows that $x^j-y^j$ is a linear combination of the terms $h^iz^{j-i}$ with $i$ odd. When $j=1$ the only term is $h$. When $j$ is at most $k-2$ and $k-j$ is even, the exponents $j-i$ have the parity of $k-1$, and they are at most $k-3$. So, by the hypothesis on $\varphi$, the identity \eqref{diff} remains true with $\ell\varphi(x)-\ell\varphi(y)$ in place of $\alpha(x^k-y^k)$, for suitable real numbers $\beta_0(h),\dots,\beta_{t-1}(h)$, and with $\beta_t(h)=\ell\theta h$. The proof of Lemma~\ref{lem:ineq} uses only \eqref{diff}, the estimate \eqref{nikolskii} for every $\boldsymbol{\beta}\in\mathbb{R}^t$ and the value of $\beta_t(h)$. It therefore gives
\[
|S_\ell|^{4s}\ll X^{2s-1+L}(\log 2X)^{2s}\sum_{n\in\mathbb{Z}}N_s(2X;n)\min\{X,\|\ell\theta n\|^{-1}\}.
\]

Let $\varepsilon>0$, put $\eta=\varepsilon/4$, and let $\mathcal{E}$ be the set chosen in the proof of Theorem~\ref{thm:main} with $\eta$ in place of $\varepsilon$, in \S\ref{s:five} when $k=5$ and in \S\ref{s:proofs} when $k\geqslant 6$. Then conditions (a) and (b) of Proposition~\ref{prop:criterion} hold with $\eta$ in place of $\varepsilon$, and as in the proof of that proposition one has $N_s(2X;n)\leqslant A+N''(n)$, where $A\ll X^{2s-K+\eta}$ and the nonnegative numbers $N''(n)$ have sum $\Sigma''\ll X^{2s-L-1+\eta}$. Put $N=2s(2X)^{k-1}$. For each natural number $m$ the number of pairs of natural numbers $\ell\leqslant H$ and $n\leqslant N$ with $\ell n=m$ is at most the number $\tau(m)$ of divisors of $m$. On summing over $\ell$ we therefore obtain
\[
\sum_{1\leqslant\ell\leqslant H}|S_\ell|^{4s}\ll X^{2s-1+L}(\log 2X)^{2s}\bigl(AHX+2AT+HX\Sigma''\bigr),
\]
where
\[
T=\sum_{1\leqslant m\leqslant HN}\tau(m)\min\{X,\|\theta m\|^{-1}\}.
\]
We may suppose that $q\leqslant HX^k$, since otherwise $\Xi_H>1$ and the theorem is trivial. Then the factor $\log(2HNq)$ in Lemma~\ref{lem:reciprocal}, applied with $HN$ in place of $N$, is $O(\log 2HX)$. Since $\tau(m)\ll(HX)^{\eta}$ for $m\leqslant HN$, that lemma gives $T\ll(HX)^{2\eta}HX^k\,\Xi_H$. Since $K=L+k-1$, the three terms in the bracket contribute
\[
\ll HX^{4s-k+1+\eta}+(HX)^{2\eta}HX^{4s+\eta}\,\Xi_H+HX^{4s-1+\eta}
\]
to the sum, apart from the factor $(\log 2X)^{2s}$, which is $O(X^{\eta})$. Since $X^{-1}\leqslant\Xi_H$ and $k\geqslant 2$, the sum is therefore $O((HX)^{4\eta}HX^{4s}\,\Xi_H)$, and this is the assertion, because $4\eta=\varepsilon$.
\end{proof}

\begin{remark}\label{rem:frac}
The mean value of Theorem~\ref{thm:poly} is of particular use for fifth powers, since it gives the exponent $1/12$ of \cite[Theorem~1.3]{DWfrac} for small fractional parts of $\alpha n^5$. For sixth powers we use instead Proposition~\ref{prop:raw} below, in which the term $X^{-1}$ of $\Xi_H$ is replaced by $X^{-2}$. This gives the exponent $3/49$ in \cite[Theorem~1.3]{DWfrac}. The further estimates in that paper use Hypothesis~$K^*$, which follows from Theorem~\ref{thm:BL} by \cite[Theorem~1.2]{DW2026}, and develop the methods of \cite{Woo1993} and \cite{Woo1995}.
\end{remark}

\section{The dependence on the denominator}\label{sec:main}
In proving Theorem~\ref{th:main} and the subsequent estimates for the monomial we write $f_k(\alpha;X)=f(\alpha)$, so as to exhibit the degree and the length of the sum. It will be useful to choose a fresh approximation to $\alpha$ before applying the appropriate mean value estimate. For this purpose we put
\[
 R_X(\xi)=\min_{r\geqslant 1,\ r\in\mathbb{Z}}\{r+X^k\|r\xi\|\}.
\]
For a minimising value of $r$ the integer $b$ nearest to $r\xi$ is coprime to $r$, since cancellation of a common factor would decrease both terms in the expression to be minimised. We show that, on writing $\sigma=1/D$, it suffices for \eqref{main} to establish the implication
\begin{equation}\label{minor}
 R_X(\alpha)\geqslant X^{2-2\sigma}\quad\Longrightarrow\quad
 |f_k(\alpha;X)|\ll_{k,\varepsilon}X^{1-\sigma+\varepsilon}.
\end{equation}
Indeed, for smaller $R=R_X(\alpha)$, Vaughan's estimates \cite[Theorems~4.1, 4.2 and 7.3]{Vau1997}, as combined in \cite[(2.8)--(2.9)]{BW}, give
\begin{equation}\label{vaughan}
 |f_k(\alpha;X)|\ll X R^{-1/k}+r^\varepsilon R^{1/2}.
\end{equation}
The second term here is $O(X^{1-\sigma+2\varepsilon})$, whilst in estimating the first we may use the bound $R^{-1}\leqslant 2/q$ whenever $r\geqslant q/2$. When $r<q/2$ the two reduced fractions $b/r$ and $a/q$ are distinct, whence
\[
 1\leqslant |ar-bq|\leqslant r|q\alpha-a|+q|r\alpha-b|
 \leqslant r/q+q|r\alpha-b|,
\]
so that $R^{-1}\leqslant 2qX^{-k}$. This proves \eqref{main} on adjusting $\varepsilon$, and the same argument, stopping before the comparison of the two fractions, yields the estimate
\begin{equation}\label{inv}
 |f_k(\xi;X)|\ll_{k,\varepsilon} X^{1-1/D+\varepsilon}+X R_X(\xi)^{-1/k}.
\end{equation}

\subsection{Examples at the two ends of the range}\label{sec:sharp}
Although the first term in \eqref{main} gives the same saving for $k=5$ as Theorem~\ref{thm:main}, the second gives a stronger estimate near each end of the range of $q$. We show that for any fixed $D>0$ the exponent $1/k$ of $B$ in this second term is best possible at both ends.

We take $X=p^M$, where $M>\max(D,k+1)$ is a fixed integer and $p$ runs through primes exceeding $k$. When $\alpha=1/q$ with $q=p^k$, the contribution in a complete period from the terms with $p\mid x$ is $p^{k-1}$. The other terms cancel in groups $x+jp^{k-1}$ with $0\leqslant j<p$, because the phase increments modulo one are $jkx^{k-1}/p$. Hence
\[
 |f_k(1/q;X)|=X/p,\qquad B\sim p^{-k}.
\]

For the other end take $\alpha=1/q$ with $q=(X/p)^k$. Comparing the sum with the integral, with error bounded by one plus the total variation of its integrand, gives
\[
 f_k(1/q;X)=\frac{X}{p}\int_0^p e(u^k)\,\mathrm{d}u+O_k(1+p^k).
\]
As $p$ tends to infinity the integral tends to $(2\pi)^{-1/k}\Gamma(1+1/k)e(1/(4k))\ne0$. Indeed, substituting $v=u^k$ and inserting a factor $\exp(-\delta v)$ gives the gamma integral, and integration by parts bounds the tails uniformly as $\delta\downarrow0$. The error is $o(X/p)$, so again $|f_k|\asymp_k X/p$ and $B\sim p^{-k}$.

In both examples, were $1/k$ replaced by $1/k+\rho$ with $\rho>0$, the bound would be $o(X/p)$ whenever
\[
 0<M\varepsilon<\min(M/D-1,k\rho).
\]
The restriction on the exponent of $B$ thus holds however small a fixed saving one requires in the first term.

\section{The exceptional set for two differences}\label{sec:count}
In applying the argument of \S\ref{s:blocks} after two differences we shall need a saving of two powers in the count of exceptional points. We recall in the following lemma the form of \cite[Lemma~4.2]{DWtan} that enables us to make use of the codimension of the exceptional set. Here $H$ denotes the hyperplane class.
\begin{lemma}\label{lem:codim}
Let $Z\subset\mathbb{P}^N$ be an integral complete intersection cut out by $m$ forms of positive degrees $e_j$. Write
\[
 n=N-m,\qquad \iota=N+1-\sum_{j=1}^m e_j,
 \qquad \Sigma=\operatorname{Sing}Z .
\]
Let $b\geqslant 1$ and $a_0\geqslant 1$ be integers with
\[
 a_0\geqslant\iota-b,\qquad 2a_0\geqslant n-1,\qquad
 \dim\Sigma\leqslant 2a_0-n
\]
where the last condition may be omitted when $\Sigma$ is empty. Suppose further that $Z$ contains no linear $a_0$-plane. Then for every positive-dimensional integral $Y\subset Z$ of codimension at least $b$ the class $K_{\widetilde Y}+a_0H$ is pseudo-effective on a resolution of $Y$.
\end{lemma}

In \cite[Lemma~4.2]{DWtan} the set $\Sigma$ is the locus where the gradients of the forms are linearly dependent. For the integral complete intersection $Z$ this is the singular locus, by the Jacobian criterion. We shall apply the lemma with $b=2$.

In the remainder of this section we assume weak Bombieri--Lang over $\mathbb{Q}$. For $k\geqslant 5$ we put $d=k-2$ and denote by $j_1<\cdots<j_t=d$ the positive integers up to $d$ of the same parity as $d$. In place of the parameters used for a single difference we now take
\begin{equation}\label{budget}
 L=\sum_{i<t}j_i=\begin{cases}d(d-2)/4&\text{when $d$ is even},\\
 (d-1)^2/4&\text{when $d$ is odd},\end{cases}
 \qquad K=L+d,\qquad s=L+2 .
\end{equation}
With this choice of $s$ one has $A_k=4s+1$ for $k\geqslant 6$. For each $\mathbf{z}\in\mathbb{Z}^{2s}$ we write
\[
 F_j(\mathbf{z})=\sum_{i=1}^s(z_i^j-z_{s+i}^j).
\]
Let $N(P;u)$ denote the number of such tuples with $|z_i|\leqslant P$ that satisfy $F_d=u$ and $F_{j_i}=0$ for all $i<t$.

\begin{proposition}\label{prop:counts}
Suppose that weak Bombieri--Lang holds over $\mathbb{Q}$, and let $d\geqslant 3$ and $P\geqslant 1$. Then for each $\eta>0$ there exist nonnegative numbers $R(u)$ such that
\begin{equation}\label{decomp}
 N(P;u)\ll P^{2s-K+\eta}+R(u),\qquad
 \sum_u R(u)\ll P^{s+\eta}=P^{2s-L-2+\eta}.
\end{equation}
Here the implied constants depend at most on $d$ and $\eta$.
\end{proposition}

\begin{proof}
Since $2s-K=L+4-d\geqslant 0$, we may apply Proposition~\ref{prop:decomp}(i) with degree parameter $k-1=d+1$, so that the largest exponent in the system is $d$. We take the auxiliary degree in that proposition sufficiently large in terms of $d$ and $\eta$. This gives the first term of \eqref{decomp} outside a dilation-stable closed set $\mathcal{E}$ of affine dimension at most $K-1$, defined over $\mathbb{Q}$. The only block result needed here is the unrestricted-base case, from \cite[Lemma~4.2 and Theorem~1.8]{DWsys}. For $R(u)$ we take the number of solutions counted by $N(P;u)$ that lie in $\mathcal{E}$. When $d=3$ one has $K-1=3=s$, so that the elementary estimate in terms of the dimension gives the required bound for their total number.

For $d\geqslant 4$ we denote by $Z\subset\mathbb{P}^{2s-1}$ the complete intersection defined by the $t-1$ equations of smaller degree, and put $W=\mathbb{P}(\mathcal{E})\subset Z$. We may suppose that $W$ is nonempty, since the vertex contributes at most one point to the sum in question. By Lemma~\ref{lem:sing} the variety $Z$ is integral, with
\[
 n=2s-t,\qquad \iota=2s-L=s+2,\qquad
 \dim\operatorname{Sing}Z\leqslant t-3 .
\]
Since $\dim W\leqslant K-2$, the codimension gained on passing to $W$ is bounded below by
\begin{equation}\label{codim}
 \operatorname{codim}_Z W\geqslant 2s-t-(K-2)=L+6-d-t
 =\begin{cases}
 (v-2)^2+2 & (d=2v),\\
 (v-1)(v-2)+2 & (d=2v+1).
 \end{cases}
\end{equation}
In both cases $v\geqslant 2$, so that every component of $W$ has codimension at least two in $Z$. When $d$ is even the variety $Z$ lies on the diagonal quadric, and when $d$ is odd it lies on the diagonal cubic. Each of these forms has finite projective gradient map, and if the form vanishes identically on a vector space of dimension $p$, the gradient maps its projectivisation into the projectivised annihilator. We therefore have $p-1\leqslant 2s-p-1$, which excludes the possibility that $Z$ contains a projective $s$-plane.

We may thus apply Lemma~\ref{lem:codim} with $a_0=s$ and $b=2$, since $\iota-2=2s-L-2=s$ and $2a_0-n=t$. Every integral positive-dimensional subvariety of $W$ satisfies the required pseudo-effectivity by \eqref{codim}. Theorem~\ref{thm:count}, with parameter $s$, now bounds the number of integral points on the cone over $W$ by $O(P^{s+\eta})$, as required.
\end{proof}

For $k=6$ the geometric refinement can be dispensed with entirely. In that case $s=4$ and $\dim W\leqslant 4$, so the absence of a projective $4$-plane gives the count directly by Lemma~\ref{lem:level0}. The diagonal $z_{s+i}=z_i$ supplies $\gg P^s$ solutions with $u=0$, which explains the scale of the error in \eqref{decomp}.

\section{Two centred differences}\label{sec:analytic}

We now apply Proposition~\ref{prop:counts} to a mean value in which we retain the integral multiplier of the phase. Since the second difference of a quadratic polynomial is constant, a quadratic term may be included irrespective of the parity of $k$.

\begin{proposition}\label{prop:raw}
Assume weak Bombieri--Lang over $\mathbb{Q}$, and let $k\geqslant 5$ and $s$ be as in \eqref{budget}. Suppose that $\varphi$ has leading term $\alpha x^k$ and that each of its remaining terms has degree at most two or degree of the same parity as $k$. Then whenever $H\geqslant 1$ and \eqref{approx} holds one has
\begin{equation}\label{raw}
 \sum_{\ell\leqslant H}\left|\sum_{1\leqslant x\leqslant X}e(\ell\varphi(x))\right|^{8s}
 \ll_{k,\varepsilon}(HX)^\varepsilon H X^{8s}
 \left(q^{-1}+X^{-2}+\frac{q}{HX^k}\right),
\end{equation}
where the sum is over positive integers $\ell$ and the estimate is uniform in the lower coefficients of $\varphi$.
\end{proposition}

\begin{proof}
We write $S_\ell$ for the inner sum on the left of \eqref{raw} and, with $M=\lfloor X\rfloor$, put
$\Delta_h\varphi(x)=\varphi(x+h)-\varphi(x)$.
Expanding $|S_\ell|^2$ by differences $h$, using Cauchy's inequality over $h$, and expanding the resulting squares by differences $g$, we obtain
\[
 |S_\ell|^4\ll X^3+ X
 \sum_{0<|h|,|g|<M}
 \left|\sum_{x\in I_{h,g}} e\bigl(\ell\Delta_g\Delta_h\varphi(x)\bigr)\right|.
\]
Here $I_{h,g}$ requires each of the integers $x$ and $x+h$, and also $x+g$ and $x+h+g$, to lie in $[1,M]$.
We estimate separately the $O(X)$ pairs with $hg=0$, each of which contributes $O(X)$ before multiplication by the outer factor $X$. This leaves only nonzero products $hg$, to which we shall presently apply the divisor bound.

On writing $z=2x+h+g$ we see that the four arguments of the second difference become $(z\pm h\pm g)/2$, with the sign of each term given by the product of the signs on $h$ and $g$. The expansion of the leading monomial is
\[
 2^{2-k}\alpha
 \sum_{\substack{u,v\geqslant 1\ \mathrm{odd}\\u+v\leqslant k}}
 \frac{k!}{u!v!(k-u-v)!}\,h^u g^v z^{k-u-v}.
\]
Consequently, apart from a constant, the phase has powers $j_i$ from \eqref{budget}, and the coefficient of $z^d$ is
\[
 \ell\theta hg,\qquad \theta=2^{2-k}k(k-1)\alpha .
\]
For fixed $h$ and $g$ the variable $z$ runs through a progression of step two in $[1,2M]$, possibly empty.

In order to complete the progression by orthogonality we write $\mathbb{T}=\mathbb{R}/\mathbb{Z}$ and introduce
\[
 E(\boldsymbol{\beta},\lambda;\gamma)=
 \sum_{1\leqslant z\leqslant 2M}
 e\left(\gamma z+\sum_{i<t}\beta_i z^{j_i}+\lambda z^d\right),
 \qquad
 U(\lambda;\gamma)=\int_{\mathbb{T}^{t-1}}|E(\boldsymbol{\beta},\lambda;\gamma)|^{2s}\,\mathrm{d}\boldsymbol{\beta} .
\]
The completion kernel is bounded in modulus by
$\Psi(\gamma)=\min(M,(2\|2\gamma\|)^{-1})$, of integral $\ll\log(2X)$.
At fixed $\lambda$ and $\gamma$, the nonnegative polynomial $|E|^{2s}$ in the lower coefficients has $O_k(X^L)$ frequencies, each Fourier coefficient bounded by its constant coefficient. It follows that
\begin{equation}\label{nik}
 |E(\boldsymbol{\beta},\lambda;\gamma)|^{2s}\ll X^L U(\lambda;\gamma).
\end{equation}
H\"older's inequality over the $O(X^2)$ pairs and the measure $\Psi(\gamma)\,\mathrm{d}\gamma$, followed by \eqref{nik}, gives
\begin{align}
 |S_\ell|^{8s}
 &\ll X^{6s}
 +X^{6s-2+L}(\log 2X)^{2s}
 \sup_{\gamma\in\mathbb{T}}\sum_{0<|h|,|g|<M} U(\ell\theta hg;\gamma).
 \label{pre}
\end{align}
The exponent before inserting $X^L$ is $2s+2(2s-1)=6s-2$.

Since $U$ is nonnegative and each nonzero integer $m=hg$ has $O_\eta(X^\eta)$ representations in the indicated box, we may replace the sum over $h$ and $g$ by a sum over $m$ at this cost. We extend the latter sum to $|m|<J$, where $J=2M^2$, inserting the weight $2(1-|m|/J)$, which is at least one throughout the original range. By orthogonality, for a suitable positive constant $C_0$ depending only on $k$, we have
\[
 U(\lambda;\gamma)=\sum_{|u|\leqslant C_0 X^d}c_\gamma(u)e(\lambda u),
 \qquad |c_\gamma(u)|\leqslant N(2X;u).
\]
The triangular sum has nonnegative Fej\'er kernel bounded by
$\min(J,\|\ell\theta u\|^{-1})$ at frequency $u$. Thus the supremum in \eqref{pre} is at most a constant times
\begin{equation}\label{weighted}
 X^\eta\sum_{|u|\leqslant C_0X^d} N(2X;u)
                  \min(X^2,\|\ell\theta u\|^{-1}).
\end{equation}
In particular, all dependence on the completion frequency has disappeared before summation over $\ell$.

In estimating the sum over $\ell$ we put $B_H=q^{-1}+X^{-2}+q/(HX^k)$, and may suppose that $q\leqslant HX^k$ in view of the trivial bound for $S_\ell$.
For $u\ne0$ we collect together the terms having the same value of $v=\ell|u|$, using the divisor bound a second time. The reciprocal-sum argument of Lemma~\ref{lem:reciprocal} gives
\begin{align*}
 \sum_{\ell\leqslant H}\sum_{1\leqslant u\leqslant C_0 X^d}
 \min(X^2,\|\ell\theta u\|^{-1})
 &\ll (HX)^\eta \sum_{v\leqslant C_0 H X^d}\min(X^2,\|\theta v\|^{-1})\\
 &\ll (HX)^{2\eta}HX^k B_H .
\end{align*}
Here we have written $\theta=(A/B_0)\alpha$ with $A$ and $B_0$ fixed nonzero integers and $B_0>0$. Since $\|A\alpha v\|\leqslant B_0\|\theta v\|$, it suffices to apply the lemma with summation extending up to $|A|C_0 HX^d$, absorbing the logarithm into the second factor $(HX)^\eta$.

On inserting \eqref{decomp} in \eqref{weighted} and summing over $\ell$, we deduce that the contributions of the first and second terms of \eqref{decomp} are respectively
\[
 \ll (HX)^{4\eta} X^{2s-K}HX^k B_H
 \qquad\text{and}\qquad
 \ll (HX)^{2\eta} H X^{s+2}.
\]
The first estimate includes the contribution from $u=0$, since $X^2\leqslant X^kB_H$, and in the second we have bounded the weight throughout by $X^2$. On multiplying by the power of $X$ in \eqref{pre} we obtain the respective exponents
\[
 (6s-2+L)+(2s-K)+k=8s,\qquad
 (6s-2+L)+(s+2)=8s-2 .
\]
Since $X^{6s}\leqslant X^{8s-2}$ and $X^{-2}\leqslant B_H$, the estimate \eqref{raw} now follows on taking $\eta$ sufficiently small in terms of $\varepsilon$.

\end{proof}

\subsection{Completion of the proof of Theorem~\ref{th:main}}\label{sec:trans}
\begin{proof}[Proof of Theorem~\ref{th:main}]
For $k\geqslant 6$ we take $D=A_k=4s+1$ and $\sigma=1/D$, and put $T=X^{2-2\sigma}$, so that by \S\ref{sec:main} we may suppose that $R_X(\alpha)\geqslant T$. An application of Dirichlet's theorem with $Q=2X^k/T$ gives a reduced $b/r$ with $1\leqslant r\leqslant Q$ and $X^k|r\alpha-b|\leqslant T/2$. It follows from the definition of $R_X$ that $r\geqslant T/2$, and we have also $|\alpha-b/r|\leqslant r^{-2}$. Hence all three terms in parentheses in \eqref{raw}, with $H=1$ and denominator $r$, are $O(T^{-1})$, and we obtain
\[
 |f_k(\alpha;X)|\ll X^{1+\varepsilon}T^{-1/(8s)}
 =X^{1-\sigma+\varepsilon},\qquad \frac{2-2\sigma}{8s}=\sigma.
\]
This proves \eqref{minor} and illustrates the advantage of choosing a fresh approximation, since the original denominator $q$ may be of order $X$ even when $R_X(\alpha)$ is large.

When $k=5$, the choice $s=3$ in the preceding argument gives $4s+1=13$, and it is preferable to return to Theorem~\ref{thm:main}. In this case we may suppose that $R_X(\alpha)\geqslant X^{2-2/12}$, and then Dirichlet's theorem with $Q=2X^4$ supplies a denominator lying in $[X/2,2X^4]$. Theorem~\ref{thm:main} now yields \eqref{minor} with $D=12$, and we conclude the proof by appealing again to \S\ref{sec:main}.
\end{proof}

\subsection{The contribution of the diagonal for fifth powers}
It is instructive to examine the extent to which one might improve the last argument by varying both the number of differences and the order of the moment. With $r$ centred differences, where $1\leqslant r<k$, we write $d=k-r$ and denote by $L$ the sum of the positive degrees below $d$ of the same parity as $d$. Here $s$ is any positive integer, and $N_s(P;u)$ uses $s$ variables on each side in these degrees and the top degree $d$, as in \S\ref{sec:count}. After taking absolute values, applying H\"older with exponent $2s$, and bounding the lower frequencies as in \eqref{nik}, the expression to be estimated, up to logarithms and divisor losses, is
\begin{equation}\label{barrier}
 X^{2s(2^r-1)-r+L}\sum_u N_s(2X;u)
             \min(X^r,\|\theta_r u\|^{-1}),
\end{equation}
where $\theta_r=2^{r-k}k!\alpha/(k-r)!$. Indeed, repeated applications of Cauchy's inequality give the factor $X^{2^r-r-1}$ in front of the sum over $r$ increments, and H\"older contributes $X^{r(2s-1)}$ after taking the $2s$-th power. Centring at $z=2x+\sum_i h_i$ leaves the indicated parity of powers, with leading coefficient $\theta_r\prod_i h_i$. Removing the zero increments and bounding the multiplicities of the nonzero products gives \eqref{barrier} as in \S\ref{sec:analytic}.

As in Remark~\ref{rem:sharp}, the diagonal solutions alone show that $N_s(2X;0)\gg X^s$. By applying Cauchy's inequality to the vectors of power sums of $s$-tuples in $[1,X]^s$, first with only the lower degrees and then with all degrees, we find also that
\[
 \sum_u N_s(2X;u)\gg X^{2s-L},\qquad
 N_s(2X;0)\gg X^{2s-L-d}.
\]
Since the weight is at least one throughout the sum and takes the value $X^r$ at zero, these three lower bounds show that \eqref{barrier} is at least a constant times $X^{2^{r+1}s-\min(r,d,s-L)}$. For $k=5$ the largest saving obtainable directly from this expression, optimised over integers $s\geqslant 1$, is bounded above by
\[
\begin{array}{c|cccc}
r&1&2&3&4\\ \hline
L&2&1&0&0\\
\displaystyle\max_{s\geqslant 1}\frac{\min(r,5-r,s-L)}{2^{r+1}s}
  &1/12&1/12&1/16&1/32 .
\end{array}
\]

\section{Arithmetic progressions of prime common difference}\label{sec:progs}

The estimates that we next obtain for the monomial use Vinogradov's mean value theorem in place of the estimates for diagonal systems in \S\S\ref{s:blocks}--\ref{s:proofs}. Our choice of the common difference depends on an integer $J$, which specifies the first of a sequence of consecutive coefficients in the comparison of three translated polynomials.
\begin{theorem}[Prime steps and translates]\label{th:prime}
Suppose that $k\geqslant 6$, that $\alpha$ is real, and that $a\in\mathbb{Z}$ and $q\in\mathbb{N}$ satisfy \eqref{approx}. With $J$ running over the integers in the interval $3\leqslant J\leqslant k-2$, put
\begin{equation}\label{eq:U}
 \tau_U=\max_J\min\left\{\frac{J}{J+2},\frac{3(k-1)}{6J+1}\right\},
 \qquad U_k=\frac{k(k+1)}{1+\tau_U}.
\end{equation}
Then \eqref{main} holds with $D=U_k$.
\end{theorem}

In particular, the estimate with $D=U_k$ improves on the reciprocal $\varsigma(k)$ of Theorem~\ref{thm:main} for every $k\geqslant 10$. On combining it with Theorem~\ref{th:main} one may take $D=A_k$ for $6\leqslant k\leqslant 11$ and $D=U_k$ for $k\geqslant 12$. When $k=12$ we have $A_{12}=89$ and $U_{12}=1677/19$.

Indeed, the choice $J=\lceil k/2\rceil$ gives $\tau_U\geqslant J/(J+2)$ for $k\geqslant 6$. Thus $U_k<k(k+3)/2$, which is smaller than $A_k$ for $k\geqslant 13$. In the minimum the first fraction increases with $J$ and the second decreases, and they are equal when $J=k/2+O(1)$. Taking the integer part at the intersection gives the correct first two terms, since the derivative of $J/(J+2)$ there is $O(k^{-2})$. Hence
\[
 U_k=\frac{k^2}2+\frac{3k}2+O(1).
\]
When $k\geqslant 7$ is odd the maximum is attained at $J=(k+1)/2$, so that
\[
 U_k=\frac{k(k+1)(k+5)}{2k+6}
\]
in this case (Remark~\ref{rem:abc}).

Theorem~\ref{th:prime} is independent of Theorem~\ref{thm:BL} and of the hypothesis $(V)$.

A useful comparison is the translation argument of Hu \cite[Proposition~4.2 and \S5]{Hu}, which samples lower coefficients at their natural scales for a fixed leading coefficient. Since in our argument the prime common difference varies as well, we sample all $k$ coordinates and require an estimate for the multiplicities in this larger collection of vectors.
 
We give the details for a general choice of the integer $J$, with $3\leqslant J\leqslant k-2$. Let
\[
 K_0=k(k+1)/2,\qquad
 0<\tau<\frac{J}{J+2},\qquad
 \sigma=\frac{1+\tau}{2K_0},\qquad T=X^\tau,\quad Y=\lfloor X/T\rfloor .
\]
We impose the further condition $\tau<3(k-1)/(6J+1)$, and we may take $\tau$ arbitrarily close to the smaller of the two upper limits. This gives the endpoint in Theorem~\ref{th:prime} by allowing half the prescribed $\varepsilon$ for this approximation.

In view of \eqref{minor} we may suppose throughout the proof that $R_X(\alpha)\geqslant X^{2-2\sigma}$ and that $X$ is sufficiently large in terms of $k$ and $\tau$. We shall make frequent use of the inequalities
\begin{equation}\label{sizes}
 T^2 Y^{-J}=o(1),\quad XT=o(X^{2-2\sigma}),\quad
 (XT^{1+\lfloor J/2\rfloor})^2=o(X^k).
\end{equation}
Indeed $1-\tau>2/(J+2)>2\sigma$ and $2+2\tau(1+\lfloor J/2\rfloor)<J+2\leqslant k$.

Let $C$ be the least common multiple of the binomial coefficients $\binom{k}{j}$ with $1\leqslant j\leqslant k$. Choose a minimising denominator $r_0$ for $R_X(\alpha)$, and let $\mathcal{P}$ be the primes in $[T,2T]$ not dividing $r_0$. Since $r_0\ll X^k$, only $O_{k,\tau}(1)$ primes of this size are excluded, and $\#\mathcal{P}\gg T/\log X$ by the prime number theorem. For $p\in\mathcal{P}$ and integers $z$ with $|z|\leqslant 3X$ and $p\nmid z$, put
\begin{equation}\label{vectors}
 \mathbf{v}(p,z)_j=\binom{k}{j}\alpha p^j z^{k-j}\pmod1
 \qquad(1\leqslant j\leqslant k).
\end{equation}
Partition the torus $\mathbb{T}^k=(\mathbb{R}/\mathbb{Z})^k$ into half-open boxes $Q$ of side lengths $Y^{-j}$, using the regular grid. Write $m(Q)$ for the number of pairs $(p,z)$ whose vectors belong to $Q$, counting multiplicities.

\begin{lemma}[Mean spacing]\label{lem:spacing}
Under the restrictions on $\tau$ just imposed one has
\begin{equation}\label{mass}
 \sum_Q m(Q)^3\ll_{k,\tau,\varepsilon} XT X^\varepsilon .
\end{equation}
If in addition $\tau<(k-1)/(2J+1)$, then each $m(Q)$ is bounded in terms of $k$ for all sufficiently large $X$.
\end{lemma}

\begin{proof}
We put $\lambda=C\alpha$ and denote the pairs in a given box by $(p_i,z_i)$, with $i$ running over a suitable set of indices. We may choose integers $n_{i,j}$ in such a way that on writing $n_{il,j}=n_{i,j}-n_{l,j}$ we have
\begin{equation}\label{nt}
 n_{il,j}=\lambda(p_i^j z_i^{k-j}-p_l^j z_l^{k-j})+O_k(Y^{-j}).
\end{equation}
Indeed, subtract the representative of the coordinate in the box from the actual coefficient and multiply the resulting integer by $C/\binom{k}{j}$. This simultaneous choice ensures $n_{il,j}+n_{lh,j}+n_{hi,j}=0$ for any three labels.

\smallskip
\noindent\emph{An exact recurrence.}
For distinct pairs the determinant $D_{il}=p_i z_l-p_l z_i$ is nonzero, since $z_i/p_i$ and $z_l/p_l$ are distinct reduced fractions. In order to eliminate the terms involving the second progression we put
\[
 L_j=z_l n_{il,j+1}-p_l n_{il,j}
 =\lambda D_{il} p_i^j z_i^{k-j-1}+O_k(TY^{-j})
 \qquad (J\leqslant j\leqslant k-1).
\]
Since $X/Y\ll T$, we have $z_i L_{j+1}-p_i L_j=O_k(T^2Y^{-j})$ when $J\leqslant j\leqslant k-2$. By \eqref{sizes} the integer on the left must vanish throughout this range, whence on iteration we obtain
$z_i^{k-1-J}L_{k-1}=p_i^{k-1-J}L_J$.
Coprimality gives an integer $A_{il}=L_{k-1}/p_i^{k-1-J}$, with
\begin{equation}\label{recon}
 |\lambda D_{il}p_i^J-A_{il}|\ll_k X^{1-k}T^{J+1}.
\end{equation}

\smallskip
\noindent\emph{One prime.}
Suppose that $p_i=p_l=p$, and write $z=z_i$ and $z'=z_l$, with $h=z'-z$ and $A=A_{il}$. Since $D_{il}=ph$, we shall first show that the power of $p$ dividing $A$ is restricted. Indeed, with $w=\lceil J/2\rceil$, if $p^w\mid A$ then division of \eqref{recon} by $p^w$ gives integers $b$ and $r$ with $r=C|h|p^{J+1-w}$ such that
\begin{equation}\label{tiny}
 r+X^k|r\alpha-b|\ll_k XT^{J+1-w}.
\end{equation}
On taking $b_0$ to be the integer nearest to $r_0\alpha$, we see from the choice of $r_0$ that the pair $(b_0,r_0)$ satisfies the same bound. Consequently
\[
 |br_0-b_0r|\ll_k X^{-k}(XT^{1+\lfloor J/2\rfloor})^2=o(1).
\]
It follows that $b/r=b_0/r_0$, and since $r_0$ is coprime to $p$, we conclude that $p^{J+1-w}$ divides $b$ as well as $r$. Cancelling it in \eqref{tiny} gives $R_X(\alpha)\ll_k X$, a contradiction.

We may therefore write $A=p^v A_1$ with $0\leqslant v<w$ and $p\nmid A_1$. On taking $j=J-v>J/2$ and $m=k-j$ and substituting \eqref{recon} in \eqref{nt}, we find that
\[
 \left\|\frac{A_1}{p}\frac{z^{m}-z'^{m}}{h}\right\|
 \ll_k Y^{-j}+X^{1-k}T^{J+1}p^{j-J-1}X^{m-1}\ll_k Y^{-j}.
\]
Since $T Y^{-j}=o(1)$, the integral quotient by $h$ must be divisible by $p$. If $z'\equiv z$ modulo $p$, that quotient is congruent to $-m z^{m-1}$, a unit for $p>k$. Thus each residue class supplies at most one starting point for this prime in the box. Fixing $z$, all the others satisfy $z'^m\equiv z^m$ modulo $p$ for one of the $w$ possible exponents $m$. Since there are $O_k(1)$ such classes, the number of pairs contributed by any one prime is bounded in terms of $k$.

\smallskip
\noindent\emph{Two distinct primes.}
Suppose next that a box contains pairs $(p_i,z_i)$ and $(p_l,z_l)$ with $p_i\ne p_l$, and put
\[
 W_0=X^{1-k}T^{2J+1}.
\]
Since $D_{li}=-D_{il}$, the estimate \eqref{recon} and the same estimate with the labels interchanged give
\[
 |A_{il}p_l^J+A_{li}p_i^J|\ll_k W_0 .
\]
When $\tau<(k-1)/(2J+1)$ we have $W_0=o(1)$, so that $A_{il}p_l^J=-A_{li}p_i^J$, and since the primes are distinct it follows that $p_i^J$ divides $A_{il}$. On dividing \eqref{recon} by $p_i^J$ we obtain
\[
 |\lambda D_{il}-A_{il}/p_i^J|\ll_k X^{1-k}T .
\]
Here $|D_{il}|\ll XT$, and so on taking $r=C|D_{il}|$ in the definition of $R_X(\alpha)$ we find that $R_X(\alpha)\ll_k XT$, which contradicts \eqref{sizes}. Thus when $\tau<(k-1)/(2J+1)$ all the pairs in a box have the same prime, and by the bound for one prime each $m(Q)$ is bounded in terms of $k$. This establishes the second assertion of the lemma. It also establishes \eqref{mass} in this range of $\tau$, since the sum there is then bounded by a constant multiple of the total number of pairs, which is $O(XT)$. It remains to treat the range $(k-1)/(2J+1)\leqslant\tau<3(k-1)/(6J+1)$, in which we consider three distinct primes.

\smallskip
\noindent\emph{Three distinct primes.}
We now consider three pairs in the same box with distinct primes $p_i$ for $1\leqslant i\leqslant 3$. On writing $x_i=z_i/p_i$ we may express the recurrence for the last $k-J+1$ coordinates in the form
\[
 n_{il,k-a-2}-(x_i+x_l)n_{il,k-a-1}+x_i x_l n_{il,k-a}=0
 \qquad (0\leqslant a\leqslant k-J-2).
\]
It follows that $n_{il,k-a}$ is a linear combination of $x_i^a$ and $x_l^a$, and we have arranged that the sum of the three such expressions taken cyclically vanishes. Since $k-J\geqslant 2$, the Vandermonde matrix for $0\leqslant a\leqslant 2$ is invertible, so the coefficient associated with each label is independent of the other label, with the sign dictated by orientation. In particular there are rationals $b_i$ $(1\leqslant i\leqslant 3)$ with
\[
 n_{il,k-a}=b_i x_i^a-b_l x_l^a\qquad (0\leqslant a\leqslant k-J).
\]
Substitution in $L_{k-1}$ shows that $A_{il}=D_{il} b_i/p_i^{k-J}$.

On writing $g=\gcd(|D_{12}|,|D_{23}|,|D_{31}|)$ we see that the greatest common divisor of any two of these determinants is already $g$. Indeed $p_i$ is coprime to both, and
\[
 D_{12}p_3+D_{23}p_1+D_{31}p_2=0.
\]
Consequently, by applying B\'ezout's identity to the two integers $A_{il}$ with $i$ fixed, we obtain integral values for each of the quantities
\[
 d_{il}=D_{il}/g,\qquad B_i=g b_i/p_i^{k-J},\qquad
 F_{il}=B_i p_l^J-B_l p_i^J.
\]
Since $A_{il}=d_{il} B_i$, \eqref{recon} yields
\begin{align}
 \left|\lambda g-\frac{B_i}{p_i^J}\right|
 &\ll_k\frac{X^{1-k}T}{|d_{il}|},\label{gapprox}\\
 |d_{il}F_{il}|&\ll_k W_0 .\label{prod}
\end{align}
If $F_{il}=0$, then $B_i/p_i^J=B_l/p_l^J$ is integral because the primes are distinct. By \eqref{gapprox} and $g\ll XT$ we get $R_X(\alpha)\ll_k XT$, contrary to \eqref{sizes}. We have therefore obtained a pair of identities in which all six coefficients are nonzero, namely
\begin{equation}\label{both}
 \begin{split}
 d_{12}p_3+d_{23}p_1+d_{31}p_2&=0,\\
 F_{12}p_3^J+F_{23}p_1^J+F_{31}p_2^J&=0.
 \end{split}
\end{equation}

\smallskip
\noindent\emph{Counting triples.}
If there is at least one such triple we have $W_0\gg_k1$, and on summing over the possible values of the $d_{il}$ in \eqref{prod} we find that the number of choices for the six coefficients is
\[
 \ll_k\biggl(\sum_{1\leqslant h\ll_k W_0}\frac{W_0}{h}\biggr)^3
 \ll_k\bigl(W_0\log(2+W_0)\bigr)^3 .
\] For each choice the first equation of \eqref{both} expresses $p_3$ as a linear combination of $p_1$ and $p_2$ with both coefficients nonzero. Substitution in the second equation gives a binary form of degree $J$ in which the coefficient of $p_1^{J-1}p_2$ is nonzero. There are thus at most $J$ possible ratios $p_1/p_2$, each determining the two primes and hence also $p_3$.

Since $p_2$ is invertible modulo $p_1^J$, the value of $F_{12}$ determines the residue of $B_1$ modulo $p_1^J$, and this in turn determines $g$. Indeed, if $g\ne g'$ occur, subtracting \eqref{gapprox} gives $\|\lambda(g-g')\|\ll_k X^{1-k}T$ with $|g-g'|\ll XT$, again contradicting \eqref{sizes}. With the determinants $D_{il}$ now fixed, the congruence $p_2z_1\equiv-D_{12}$ modulo $p_1$ leaves $O(Y)$ choices for $z_1$, each determining $z_2$ and $z_3$. Consequently the total number of such ordered triples over all boxes is
\[
 \ll_{k,\varepsilon} X^\varepsilon Y W_0^3\ll_{k,\varepsilon} X^\varepsilon Y T^2\ll_{k,\varepsilon} X^\varepsilon XT ,
\]
since $(2J+1/3)\tau<k-1$. By the bound already obtained for one prime, every box with $m(Q)$ sufficiently large in terms of $k$ contributes $\gg_k m(Q)^3$ ordered triples with three distinct primes. The remaining boxes contribute $O_k(\sum_Q m(Q))=O_k(XT)$ to \eqref{mass}, and this completes the proof of the lemma.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{th:prime}]
For $\boldsymbol{\xi}\in\mathbb{T}^k$ put
\[
 G(\boldsymbol{\xi})=\sum_{u=1}^{Y} e\left(\sum_{j=1}^k \xi_j u^j\right).
\]
By the main conjecture in Vinogradov's mean value theorem, established in \cite[Theorem~1.1]{BDG2016} and subsequently in \cite{Woo2019}, one has
\[
 \int_{\mathbb{T}^k}|G(\boldsymbol{\xi})|^{2K_0}\,\mathrm{d}\boldsymbol{\xi}
 \ll_{k,\varepsilon}Y^{K_0+\varepsilon}.
\]
For a fixed $\mathbf{w}\in\mathbb{T}^k$ we put $M_Q=\sup_{\boldsymbol{\xi}\in Q}|G(\boldsymbol{\xi}+\mathbf{w})|$. We deduce from this mean value estimate that, uniformly in $\mathbf{w}$, one has

\begin{equation}\label{sample}
 \sum_Q M_Q^{2K_0}\ll_{k,\varepsilon}Y^{2K_0+\varepsilon}.
\end{equation}
To see this, reproduce the nonnegative polynomial $|G|^{2K_0}$ by convolution with the product of Dirichlet kernels of orders $K_0Y^j$. For a fixed integration point, summing the suprema of the absolute values of the translated product kernels over the boxes gives $O_k(Y^{K_0}(\log 2Y)^k)$. Indeed, in coordinate $j$, the kernel on intervals of index $a$ counted from the centre in either direction is $O_k(Y^j/(1+|a|))$. Integrate and absorb the logarithms to obtain \eqref{sample}.

By Lemma~\ref{lem:spacing}, since $2K_0/(2K_0-1)\leqslant 3$ and the multiplicities are integers, H\"older's inequality gives
\begin{align}
 \sum_{p\in\mathcal{P}}\sum_{\substack{|z|\leqslant 3X\\p\nmid z}}
 |G(\mathbf{v}(p,z)+\mathbf{w})|
 &\leqslant \sum_Q m(Q)M_Q \notag\\
 &\ll_{k,\tau,\varepsilon} X^\varepsilon (XT)^{1-1/(2K_0)}Y .\label{avG}
\end{align}
There is an exact identity
\begin{equation}\label{shifting}
 Y(\#\mathcal{P}) f_k(\alpha;X)=
 \sum_{p\in\mathcal{P}}\sum_{|z|\leqslant 3X}
 \ \sum_{\substack{1\leqslant u\leqslant Y\\1\leqslant z+pu\leqslant X}}
 e\bigl(\alpha(z+pu)^k\bigr).
\end{equation}
Indeed, given $(p,u,x)$ in the original ranges, the integer $z=x-pu$ is unique and satisfies the bound shown. The terms with $p\mid z$ contribute $O(X/T)$ after division by $Y\#\mathcal{P}$, since then $p\mid x$. For each remaining pair the restriction on $u$ is an interval. Its Fourier completion bounds the inner sum in modulus by
\[
 \int_{\mathbb{T}} \min\{Y,(2\|\gamma\|)^{-1}\}
 |G(\mathbf{v}(p,z)+\gamma\mathbf{e}_1)|\,\mathrm{d}\gamma ,
\]
where $\mathbf{e}_1$ is the first coordinate vector. The same majorant works for every interval, and the kernel has integral $O(\log 2Y)$. Apply \eqref{avG} for each fixed $\gamma$ and divide in \eqref{shifting}. This gives
\[
 |f_k(\alpha;X)|\ll X/T+
 X^{1+\varepsilon}(XT)^{-1/(2K_0)}
 \ll X^{1-\sigma+\varepsilon},
\]
taking $\tau$ sufficiently near the desired endpoint so that $\tau>\sigma$. We have absorbed logarithms into $\varepsilon$. The common reduction and the limiting choice of $\tau$ prove the theorem.
\end{proof}

\subsection{Polynomials with lower terms of small degree}\label{sec:lower}
There is some latitude in the choice of the lower coefficients in Theorem~\ref{th:prime}, which we record here for use in \S\ref{sec:apps}. Let $J$ realise the maximum in \eqref{eq:U}, and write $t$ for $\tau_U$. When $P$ is a real polynomial of degree at most $\lfloor J/2\rfloor$ and $R=R_X(\alpha)$, we have
\begin{equation}\label{eq:lowernew}
 \biggl|\sum_{1\leqslant x\leqslant X}e(\alpha x^k+P(x))\biggr|
 \ll X^{1+\varepsilon}
 \bigl(\min(X^t,R)\min(X,R)\bigr)^{-1/(2K_0)} .
\end{equation}
Indeed the least index used in comparing two points in the proof of Lemma~\ref{lem:spacing} is $\lfloor J/2\rfloor+1$, so that the additional terms in $P(z+pu)$ affect none of the comparisons. For $R\geqslant X^{1+t}$ we may therefore use that proof with $\tau<t$ sufficiently close to $t$, since the upper bounds for $R$ that lead to contradictions there are $O(XT)$ and $O(X)$.

When $R<X^{1+t}$ the argument applies to arbitrary lower coefficients. Since $t\leqslant (k-2)/k$ and $\tau<t$, we have $R=o(Y^{k-1})$. We write $\alpha=b_0/r_0+\rho$, where $(b_0,r_0)=1$ and $R=r_0(1+X^k|\rho|)$, and use the primes of $\mathcal{P}$ as before. If $p$ and $p'$ occur in the same box, comparison of the leading coefficients gives
\[
 \bigl\|b_0(p^k-p'^k)/r_0\bigr\|
 \ll Y^{-k}+T^k|\rho|\ll R/(r_0Y^k)=o(1/r_0).
\]
Thus all the primes in the box have the same $k$th power modulo $r_0$, and lie in $O(r_0^\varepsilon)$ residue classes, since the group of units modulo each prime power has at most $2k$ elements of order dividing $k$. Moreover $|\rho(p^k-p'^k)|=o(1)$, so the box condition gives $|\rho(p^k-p'^k)|\leqslant Y^{-k}$. By the mean value theorem, using also $|p-p'|\leqslant T$, these primes lie in an interval of length $O(Tr_0/R)$. There are consequently $O(X^\varepsilon(1+T/R))$ of them.

For a fixed prime, two starting points differing by $h$ in the same box satisfy
\[
 \|k\alpha p^{k-1}h\|\leqslant Y^{1-k},
\]
since the contribution from the term of degree $k-1$ is independent of the starting point. We deduce that $\|kb_0p^{k-1}h/r_0\|\ll R/(r_0Y^{k-1})=o(1/r_0)$, and hence that $r_0$ divides $kh$. As before, the perturbation has absolute value $o(1)$, so that $|k\rho p^{k-1}h|\leqslant Y^{1-k}$ and $|h|\ll Xr_0/R$. There are therefore $O(1+X/R)$ starting points per prime. On using
\[
 \sum_Q m(Q)^{2K_0/(2K_0-1)}
 \leqslant \bigl(\max_Q m(Q)\bigr)^{1/(2K_0-1)}\sum_Q m(Q)
\]
in the proof of \eqref{avG}, we obtain from \eqref{sample} and \eqref{shifting} the bound
\[
 \ll X/T+X^{1+\varepsilon}
 \left(\frac{(1+T/R)(1+X/R)}{XT}\right)^{1/(2K_0)} .
\]
Taking $\tau$ sufficiently close to $t$ and adjusting $\varepsilon$ now yields \eqref{eq:lowernew}.

\begin{remark}\label{rem:abc}
When $k\geqslant 7$ is odd, put $J_0=(k+1)/2$, so that $J_0/(J_0+2)=(k+1)/(k+5)$. The second fraction in \eqref{eq:U} is at least $(k+1)/(k+5)$ when $J=J_0$, since $5k\geqslant 19$, and it is smaller than $(k+1)/(k+5)$ when $J=J_0+1$. As the first fraction increases with $J$ and the second decreases, it follows that $\tau_U=(k+1)/(k+5)$. Since
\[
 \frac{k+1}{k+5}\leqslant\frac{k-1}{k+2}=\frac{k-1}{2J_0+1},
\]
every $\tau<J_0/(J_0+2)$ satisfies $\tau<(k-1)/(2J_0+1)$, and so the argument for two distinct primes in the proof of Lemma~\ref{lem:spacing} suffices in this case. The count of triples is needed only for even $k\geqslant 8$, and when $k\leqslant 20$ it reduces $U_k$ by less than $1.6$.

On assuming the classical $abc$ inequality over $\mathbb{Q}$, one may instead exclude three distinct primes from a box whenever $\tau<2(k-1)/(3J+5)$. For this, in the notation of the proof of Lemma~\ref{lem:spacing}, we need only the second equation of \eqref{both}, which we write in the form $\sum_{i=1}^3 c_i p_i^J=0$. We put $M=\max_i|c_i|\ll_k W_0$ and $h_0=\gcd_i|c_i p_i^J|$. At each prime at least two of the $p_i$ are units, so $h_0^2\mid c_1 c_2 c_3$. More precisely, after removing the three primes $p_i$, the radical of the primitive triple divides the part of $|c_1 c_2 c_3|/h_0^2$ supported away from them. The full radical is at most $8T^3 M^3/h_0^2$. After division by $h_0$, moving the term of opposite sign to the other side, the largest term is at least $MT^J/h_0$. For any $\delta>0$, the classical $abc$ inequality \cite{ABC} therefore gives
\[
 \frac{MT^J}{h_0}\ll_\delta
 \left(\frac{T^3 M^3}{h_0^2}\right)^{1+\delta},
 \qquad T^J\ll_\delta T^{3+3\delta} M^{2+3\delta}.
\]
But $W_0=T^{2J+1-(k-1)/\tau}$, and $\tau<2(k-1)/(3J+5)$ gives $2J+1-(k-1)/\tau<(J-3)/2$. Taking $\delta$ small yields a contradiction for large $T$, since $M\geqslant 1$. Thus at most two primes occur in a box, so that each $m(Q)$ is bounded in terms of $k$, and the proof of Theorem~\ref{th:prime} shows that \eqref{main} holds under the $abc$ inequality with $D=C_k$, where
\begin{equation}\label{eq:C}
 \tau_C=\max_J\min\left\{\frac{J}{J+2},\frac{2(k-1)}{3J+5}\right\},
 \qquad C_k=\frac{k(k+1)}{1+\tau_C}.
\end{equation}
The two fractions are equal when $J=2k/3+O(1)$, and one has $C_k=k^2/2+5k/4+O(1)$ and $C_{12}=351/4$. Since $J\leqslant k-2$ one has $\tau_C\leqslant(k-2)/k$, and so $C_k$ exceeds both the number $V_k$ of Theorem~\ref{thm:weylstrip} and the number $E_k$ of Theorem~\ref{th:onecenter}. The $abc$ inequality follows from $(V)$, as we explain in \S\ref{sec:voj}, and so this refinement is of independent interest only when the $abc$ inequality is assumed without $(V)$. Under that inequality the estimate \eqref{eq:lowernew} holds likewise with $t=\tau_C$.
\end{remark}

\section{Rational approximations with restricted denominators}\label{sec:voj}

We describe the additional Diophantine input that we use in the next three sections. We require the case of \cite[Theorem~A]{OAI2026} in which the field of definition and the field of the point are both $\mathbb{Q}$. In the notation of \cite{DWfrac} this is the following assertion.

\begin{hypothesis}[$V$]\label{hyp:height}
Let $Z$ be a smooth projective geometrically integral variety over $\mathbb{Q}$, let $D$ be a reduced divisor with simple normal crossings, and let $A$ be a big divisor on $Z$. For each $\delta>0$ there is a proper closed subset of $Z$ outside which the rational points $P$ satisfy
\[
 h_{K_Z+D}(P)\leqslant N^{(1)}(D,P)+\delta h_A(P)+O(1).
\]
Here the heights are logarithmic and the truncated counting function counts $\log p$ once at each prime $p$ at which the point meets the boundary.
\end{hypothesis}

The hypothesis $(V)$ contains the other two arithmetic inputs of this paper. On taking $D=0$ and $A=K_Z$ one obtains Theorem~\ref{thm:BL}, as explained in \cite[\S1]{DWfrac}. On taking $Z=\mathbb{P}^1$, with $D$ the sum of the points $0$ and $1$ and $\infty$, and with $A$ the class of a point, one obtains the $abc$ inequality over $\mathbb{Q}$. Indeed, when $a$ and $b$ are coprime positive integers with $a+b=c$, the class $K_Z+D$ has degree one, the height of the point $(a:c)$ is $\log c$, and the truncated counting function is $\log\operatorname{rad}(abc)+O(1)$, since the point meets $0$ at the primes dividing $a$, meets $1$ at those dividing $b$ and meets $\infty$ at those dividing $c$. The exceptional set is finite, and so $(V)$ gives $(1-\delta)\log c\leqslant\log\operatorname{rad}(abc)+O_\delta(1)$ for every $\delta>0$.

We shall use the following consequence, in which $\operatorname{rad}(v)$ denotes the product of the distinct prime divisors of the positive integer $v$. It will be convenient that the constant in the conclusion is independent of the real number being approximated.

\begin{lemma}[Rational approximations with restricted denominators]\label{lem:pack}
Assume $(V)$ and let $B_0$ and $\eta$ be fixed positive real numbers. Then for any real $\xi$ and $X\geqslant 2$ the number of distinct reduced fractions $u/v$ with $1\leqslant v\leqslant X^{B_0}$ and
\begin{equation}\label{pack}
 \operatorname{rad}(v)\,|v\xi-u|\leqslant X^{-\eta},
\end{equation}
is $O_{B_0,\eta}(1)$.
\end{lemma}

\begin{proof}
By subtracting an integer from $\xi$ and from each of the fractions we may suppose that $0\leqslant\xi<1$. This leaves the reduced denominators unchanged, and we group the fractions according to the inequalities
\[
 W\leqslant v\operatorname{rad}(v)<W X^{\eta/2},\qquad W=X^{j\eta/2},\quad j\geqslant 0\text{ integral}.
\]
There are at most $1+\lfloor 4B_0/\eta\rfloor$ groups, and the fractions in any one group lie in $[-1,2]$ in an interval of length at most $2X^{-\eta}/W$.

For an integer $m\geqslant 5$ to be chosen presently, we consider the product $M=(\mathbb{P}^1)^m$. We denote by $H_i$ the hyperplane class from the $i$-th factor, by $D_0$ the union of the $m$ coordinate divisors at infinity and by $\Delta$ the small diagonal. We first blow up the point $(\infty,\ldots,\infty)$, taking the reduced total transform of $D_0$ as boundary, and then blow up the strict transform of $\Delta$, retaining only the strict transform of the preceding boundary. We write $\pi:\widetilde M\to M$ for the composite and $D$ for the final boundary, and $E$ for the second exceptional divisor.

To see that we obtain a smooth projective pair with simple normal crossings, observe that the strict transform of the diagonal meets the first exceptional divisor transversally in the direction $[1:\cdots:1]$, away from the other boundary components. In local coordinates obtained by dividing the other reciprocal coordinates by the first, the diagonal is given by all the ratios being one. The second centre thus meets the boundary transversally. The first blowup has discrepancy $m-1$ for the canonical class, cancelled by the change from the full to the reduced boundary. The second centre has codimension $m-1$ and is contained in no boundary component. Consequently
\begin{equation}\label{logclass}
 K_{\widetilde M}+D\ \sim\ -\pi^*\sum_i H_i+(m-2)E .
\end{equation}
The line bundle of $\pi^*\sum_i H_i$ is big, and the support of $D$ is exactly $\pi^{-1}(D_0)$.

Consider now the unique lift $P$ of an ordered tuple of $m$ distinct fractions $u_i/v_i$ in the group under consideration, and write $h$ for the logarithmic projective height on $\mathbb{P}^1$. The description of the support of $D$ remains valid on integral models outside a fixed finite set of primes. Since each prime of contact with the boundary is counted only once, we obtain the upper bound $\sum_i\log\operatorname{rad}(v_i)+O_m(1)$ for the truncated counting function. Since $h(u_i:v_i)\leqslant\log v_i+O(1)$, we get
\[
 \sum_i h(u_i:v_i)+N^{(1)}(D,P)
 \leqslant m\log W+\tfrac12 m\eta\log X+O_m(1).
\]
Moreover
\begin{equation}\label{prox}
 h_E(P)\geqslant \log W+\eta\log X-O_m(1).
\end{equation}
In fact the first blowup is an isomorphism on the bounded affine region in question. The ideal of the diagonal there is generated by the differences from the first coordinate. The real local height of $E$ is minus the logarithm of the largest absolute difference, up to $O_m(1)$, by the defining ideal of the blowup. The remaining local heights of this effective divisor are bounded below in total by $-O_m(1)$, using an integral model and fixed metrics.

We apply $(V)$ with the big line bundle above and a sufficiently small positive number $\delta$. It follows from \eqref{logclass} and \eqref{prox} that outside a fixed proper closed subset one has
\[
 (m/2-2)\eta\log X\leqslant 2\log W+\delta m B_0\log X+O_{m,\delta}(1).
\]
We choose $m$ so large that $(m/2-2)\eta>4B_0+1$, and then $\delta$ so small that $\delta mB_0<1/2$. Since $W\leqslant X^{2B_0}$, the last inequality for $\log X$ is impossible for large $X$.

Finally the image of the exceptional set under $\pi$ is proper and closed by properness and dimension. On the affine chart choose a nonzero polynomial vanishing on it, and multiply by $\prod_{i<j}(x_i-x_j)$. This fixed nonzero polynomial now vanishes on the entire Cartesian power of the set of fractions in this group, repetitions included. Repeated univariate interpolation bounds the cardinality of that set by the maximum individual degree of the polynomial. Summing over the bounded number of groups and enlarging the constant for bounded $X$ proves the lemma.
\end{proof}

\section{Larger prime differences and arbitrary lower coefficients}\label{sec:weylstrip}

We return to the argument of \S\ref{sec:progs}, allowing the coefficients below the leading one to be arbitrary. In order to admit larger prime common differences we estimate separately two quantities associated with the boxes of that section. For the number of primes that occur in a given box we appeal to a result on integral points in a strip from our companion paper \cite[Theorem~2.4]{DWfrac}. For a given prime we estimate the number of pairs of translates that occur in the same box, making use of three consecutive coefficients of the translated polynomial.

\begin{theorem}\label{thm:weylstrip}
Assume $(V)$, let $k\geqslant 5$ and $X\geqslant 1$, and let $\varphi$ be a polynomial with real coefficients, of degree $k$ and with leading coefficient $\alpha$. In terms of the degree $k$ we define the numbers
\[
 K_0=\tfrac12 k(k+1),\qquad \tau_*=\frac{k}{k+1},\qquad
 D=V_k=\frac{2K_0}{1+\tau_*}=\frac{k(k+1)^2}{2k+1}.
\]
Then, on writing $R=R_X(\alpha)$, for every $\varepsilon>0$ one has
\begin{equation}\label{eq:weylstrip}
 \sum_{1\leqslant x\leqslant X}e(\varphi(x))
 \ll X^{1+\varepsilon}
 \bigl(\min\{X^{\tau_*},R\}\min\{X,R\}\bigr)^{-1/(2K_0)}.
\end{equation}
In particular, when \eqref{approx} holds, the sum in \eqref{eq:weylstrip} is $O(X^{1+\varepsilon}\Xi^{1/D})$, and for the monomial one has
\begin{equation}\label{eq:weylstripmono}
 f(\alpha)\ll X^{1+\varepsilon}\bigl(X^{-1/D}+(q^{-1}+qX^{-k})^{1/k}\bigr).
\end{equation}
The implied constants depend at most on $k$ and $\varepsilon$.
\end{theorem}

We recall the assertion of \cite[Proposition~2.5]{DWfrac} in the form in which we shall use it. Let $d\geqslant 2$ be an integer, and let $B\geqslant 1$ and $0<\eta<1$ be fixed real numbers. Suppose that $P\geqslant 2$ and $1\leqslant H\leqslant P^B$, and that the width parameter $\Delta$ satisfies $HP\Delta\leqslant P^{-\eta}$. For real numbers $\xi$ and $w$ with $\max\{|\xi|,|w|\}\leqslant 2$, consider a set of integer points $(v,n)$ satisfying
\[
 v=hp^d,\quad 1\leqslant h\leqslant H,\quad P<p\leqslant 2P,\quad
 p\nmid h,\qquad |n-\xi v-w|\leqslant\Delta,
\]
in which the primes $p$ are distinct. For every $\varepsilon>0$, apart from $O(P^\varepsilon)$ points, this set is contained in the union of $O(1)$ lines with rational slopes $b/r$ satisfying
\begin{equation}\label{eq:stripline}
 (b,r)=1,\quad 1\leqslant r\ll HP^{1+\varepsilon},
 \qquad |r\xi-b|\ll\Delta P^{1-d+\varepsilon}.
\end{equation}
The implied constants depend at most on $d$ and $B$, and on $\eta$ and $\varepsilon$. The proof of this assertion, like that of Lemma~\ref{lem:pack}, makes use of the hypothesis $(V)$.

\begin{proof}[Proof of Theorem~\ref{thm:weylstrip}]
We write $\alpha_j$ for the coefficient of $x^j$ in $\varphi$ when $1\leqslant j<k$. For a number $\tau<\tau_*$ sufficiently close to $\tau_*$ we put
\[
 P=X^\tau,\qquad Y=\lfloor X/P\rfloor,\qquad
 k-2<c=\tau/(1-\tau)<k .
\]
We may suppose that $X$ is sufficiently large in terms of $k$ and $\tau$, so that $P\asymp Y^c$ and $X\asymp PY$. For primes $P<p\leqslant 2P$ and integers $|z|\leqslant 3X$, let $\mathbf{v}(p,z)$ be the vector of coefficients of $u^j$ for $1\leqslant j\leqslant k$ in $\varphi(z+pu)$, reduced modulo one. We partition $\mathbb{T}^k$ into boxes $Q$ of side $Y^{-j}$ in the $j$th coordinate, and write $m_p(Q)$ for the number of integers $z$ with $|z|\leqslant 3X$ for which $\mathbf{v}(p,z)\in Q$. We shall retain a set $\mathcal{P}$ of $\gg P/\log P$ primes so that, with $m(Q)=\sum_{p\in\mathcal{P}}m_p(Q)$, one has
\begin{equation}\label{eq:stripmultiplicity}
 \sum_Q m(Q)^2\ll_{k,\tau,\varepsilon}X^\varepsilon PX(1+P/R)(1+X/R).
\end{equation}

\smallskip
\noindent\emph{The number of primes in a box.}
The last coordinate of $\mathbf{v}(p,z)$ is $\alpha p^k$ modulo one, independently of the choice of $z$. Put $\xi=\alpha-\lfloor\alpha\rfloor$, and denote by $-w$ the left endpoint of the interval of $Q$ corresponding to this coordinate. For each prime $p$ with $m_p(Q)>0$ there is then an integer $n$ with $|n-\xi p^k-w|\leqslant Y^{-k}$. Since $PY^{-k}\ll Y^{c-k}$ and $c<k$, we may apply \eqref{eq:stripline} with $d=k$ and $H=1$, and with $\Delta=Y^{-k}$. It follows on restoring the integer part of $\alpha$ that, apart from $O(P^\varepsilon)$ primes, the points $(p^k,n+\lfloor\alpha\rfloor p^k)$ lie on $O(1)$ rational lines.

On a line of reduced slope $b/q$, the values of $p^k$ lie in one residue class modulo $q$. If there are two or more primes on the line, all of them are coprime to $q$, and $q\ll P^k$. The number of residue classes modulo $q$ in which $p$ can lie is at most $(2k)^{\omega(q)}\ll_{k,\varepsilon}P^\varepsilon$, where $\omega(q)$ is the number of distinct prime divisors of $q$. Indeed, modulo a prime power a unit has at most $2k$ distinct $k$th roots. The length of the interval in which these primes lie can also be estimated, since on writing $\rho=\alpha-b/q$ we have
\[
 |\rho|\,|p^k-p'^k|\leqslant 2Y^{-k}
\]
for any two primes on the line. By the mean value theorem, combined with the restriction $P<p\leqslant 2P$, their span is $O_k(P/(1+X^k|\rho|))$. On counting the integers in the residue classes just obtained and using the inequality $R\leqslant q(1+X^k|\rho|)$, we find that there are $O_{k,\tau,\varepsilon}(X^\varepsilon(1+P/R))$ primes in the box.

\smallskip
\noindent\emph{Pairs of translates for a given prime.}
Put
\[
 C=k(k-1)(k-2),\qquad \lambda=C\alpha,\qquad U=PY^{2-k},
\]
and put
\[
 \mu=2(k-1)(k-2)\alpha_{k-1},\qquad \nu=6(k-2)\alpha_{k-2}.
\]
Our choice of $\tau$ ensures that $U\gg1$ and $XY^{1-k}\asymp U$, whilst the hypothesis $k\geqslant 5$ gives $Y^2U=P Y^{4-k}=o(P/\log P)$. We shall show that, after removing $O_{k,\tau}(Y^2 U)$ primes, each remaining prime satisfies
\begin{equation}\label{eq:onestep}
 \sum_Q m_p(Q)^2\ll_{k,\tau}X(1+X/R).
\end{equation}
The pairs with equal translates contribute $O(X)$, so we need consider only those pairs $(z,z+h)$ in the same box for which $1\leqslant h\leqslant 6X$. We compare the coefficients of degree $k-j$ for $1\leqslant j\leqslant 3$ in the two polynomials in $u$. On multiplying the differences of these coefficients by $(k-1)(k-2)$, by $2(k-2)$ and by $6$, respectively, we obtain a triple $(n,m,l)$ of integers satisfying
\begin{align}
 \lambda p^{k-1}h&=n+O_k(Y^{1-k}),\label{eq:stripone}\\
 p^{k-2}h\bigl(\lambda(2z+h)+\mu\bigr)&=m+O_k(Y^{2-k}),\label{eq:striptwo}\\
 p^{k-3}h\left(\lambda(3z^2+3zh+h^2)+\tfrac32\mu(2z+h)+\nu\right)
 &=l+O_k(Y^{3-k}).\label{eq:stripthree}
\end{align}
In particular, when $p$ and $h$ are given, the first of these relations determines $n$ independently of $z$.

We consider first the pairs for which $p\nmid n$. On multiplying \eqref{eq:striptwo} by $p$ and substituting for $\lambda p^{k-1}h$ from \eqref{eq:stripone}, we obtain
\[
 (2z+h)n+\mu p^{k-1}h=pm+O_k(U).
\]
For given $p$ and $h$ the integer $(2z+h)n-pm$ is therefore confined to an interval of length $O_k(U)$. Since $2n$ is invertible modulo $p$, each of the $O_k(U)$ possible values of this integer determines the residue class of $z$ modulo $p$. We have consequently $O_k(XU/P)$ choices for $z$ for each such difference $h$.

We claim that we may assume there are at most $P/U$ such differences $h$ for each remaining prime. The points $(h,n)$, together with the origin, lie in a parallelogram whose area is $O_k(XY^{1-k})=O_k(U)$. If they are noncollinear, triangulating their convex hull using all points as vertices gives $O_k(U)$ points, since every integral triangle has area at least $1/2$. The resulting bound is smaller than $P/U$ for all sufficiently large $X$, since
\[
 U^2/P=P Y^{4-2k}\ll Y^{c+4-2k}=o(1).
\]
If there are more than $P/U$ differences, then they are proportional, say $(h,n)=t(h_0,n_0)$ with $t$ a positive integer, where $h_0>0$ and $(h_0,n_0)=1$. We have $p\nmid n_0$, and the largest of the integers $t$ exceeds $P/U$. On using the pair corresponding to this integer in \eqref{eq:stripone}, we find that
\[
 h_0\ll YU,\qquad
 |\lambda h_0 p^{k-1}-n_0|\ll_k Y^{1-k}U/P .
\]
For each fixed $h_0$ we apply Lemma~\ref{lem:pack} with $\xi=\lambda h_0$ to the reduced fractions $n_0/p^{k-1}$. The radical of the denominator is $p$, and the quantity on the left of \eqref{pack} is at most a constant times $Y^{1-k}U\ll Y^{c+3-2k}$. Since $c+3-2k<0$ and the denominator determines the prime, there are $O_{k,\tau}(1)$ possibilities for $p$ for each $h_0$. Omitting these $O_{k,\tau}(YU)$ primes proves the claim and leaves $O_k(X)$ pairs of this type for each remaining prime.

We next consider the pairs for which $p\mid n$ and $p^2\nmid n$, and put $n'=n/p$. On writing $m'=m-(2z+h)n'$, we obtain from \eqref{eq:stripone} and \eqref{eq:striptwo} the relations
\[
 \lambda p^{k-2}h=n'+O_k(Y^{1-k}/P),\qquad
 \mu p^{k-2}h=m'+O_k(Y^{2-k}).
\]
The second of these relations shows that $m'$ also is determined by $p$ and $h$. On multiplying \eqref{eq:stripthree} by $2p$ and substituting the preceding approximations, we obtain
\[
 2n'(3z^2+3zh+h^2)+3m'(2z+h)+2\nu p^{k-2}h
 =2pl+O_k(UY),
\]
since $X^2Y^{1-k}/P+XY^{2-k}\ll UY$. In the resulting quadratic polynomial in $z$ the leading coefficient $6n'$ is a unit modulo $p$ for large $P$. Each of the $O_k(UY)$ possible integer values in the corresponding interval now gives at most two residue classes for $z$ modulo $p$. Thus there are $O_k(XUY/P)$ choices for $z$ for each difference $h$.

There are at most $P/(UY)$ such differences if we omit a further $O_{k,\tau}(Y^2U)$ primes. Indeed, all $(h,n')$ are proportional because their pairwise determinants are $O_k(U/P)=o(1)$. If the bound fails, their common primitive direction $(h_0,n_0)$ with $h_0>0$ satisfies
\[
 h_0\ll Y^2 U,\qquad p\nmid n_0,\qquad
 |\lambda h_0 p^{k-2}-n_0|\ll_k Y^{1-k}/P.
\]
For each $h_0$, Lemma~\ref{lem:pack} at $\xi=\lambda h_0$ for the reduced fractions $n_0/p^{k-2}$ again leaves only $O_{k,\tau}(1)$ primes. Multiplying the bound for the number of differences by that for the number of translates per difference gives $O_k(X)$ pairs in this case also.

It remains to consider the pairs for which $p^2\mid n$. We write $u/v$ for the reduced form of $n/(p^{k-1}h)$. Since the common divisor cancelled is at least $p^2$ and $\operatorname{rad}(v)\leqslant ph$, we obtain from \eqref{eq:stripone} the estimate
\[
 \operatorname{rad}(v)|v\lambda-u|\ll_k
 p h Y^{1-k}/p^2\ll_k U/P .
\]
Since $v\ll_k X^k$, it follows from Lemma~\ref{lem:pack} with $\xi=\lambda$ that there are $O_{k,\tau}(1)$ such fractions as $p$ and $h$ vary. We may thus omit all primes in $(P,2P]$ that divide any of these denominators, at the expense of a further $O_{k,\tau}(1)$ primes. For each remaining prime the relation $v\mid p^{k-1}h$ implies that $v\mid h$, and on writing $h=tv$ we deduce from \eqref{eq:stripone} that
\[
 R\leqslant Cv+X^k|v\lambda-u|\ll_k v+X/t\ll_k X/t.
\]
There are consequently $O_{k,\tau}(X/R)$ such differences, each affording at most $O(X)$ choices for $z$, and this completes the proof of \eqref{eq:onestep}.

Since $Y^2U=o(P/\log P)$, the prime number theorem shows that the set $\mathcal{P}$ of primes remaining has cardinality $\gg P/\log P$. For each box $Q$, Cauchy's inequality gives
\[
 m(Q)^2\leqslant\#\{p\in\mathcal{P}:m_p(Q)>0\}\sum_{p\in\mathcal{P}}m_p(Q)^2.
\]
On inserting the bound already obtained for the number of primes in a box, summing over $Q$ and applying \eqref{eq:onestep}, we obtain \eqref{eq:stripmultiplicity}.

\smallskip
\noindent\emph{Completion of the proof.}
Let $G$ and $M_Q$ be as in the proof of Theorem~\ref{th:prime}, so that $M_Q$ is the supremum of $|G(\boldsymbol{\xi}+\mathbf{w})|$ over $\boldsymbol{\xi}\in Q$, for a fixed $\mathbf{w}\in\mathbb{T}^k$. The estimate \eqref{sample} is valid also when $k=5$, by the same application of Vinogradov's mean value theorem. Since $\sum_Q m(Q)\ll PX$, it follows from H\"older's inequality and \eqref{eq:stripmultiplicity} that
\begin{align*}
 \sum_{p\in\mathcal{P}}\sum_{|z|\leqslant 3X}|G(\mathbf{v}(p,z)+\mathbf{w})|
 &\leqslant \sum_Q m(Q)M_Q \\
 &\ll Y^{1+\varepsilon}\Bigl(\sum_Q m(Q)\Bigr)^{1-1/K_0}
 \Bigl(\sum_Q m(Q)^2\Bigr)^{1/(2K_0)}\\
 &\ll YX^{\varepsilon}(PX)^{1-1/(2K_0)}
 \bigl((1+P/R)(1+X/R)\bigr)^{1/(2K_0)}.
\end{align*}
The uniformity of this estimate in $\mathbf{w}$ permits us to use \eqref{shifting} with $\varphi(x)$ in place of $\alpha x^k$, retaining also the terms with $p\mid z$. On completing the sum over $u$ as in the proof of Theorem~\ref{th:prime}, we have $\mathbf{w}=\gamma\mathbf{e}_1$, and the integral of the weight is $O(\log 2Y)$. We therefore obtain, on dividing by $Y\#\mathcal{P}$ and absorbing the logarithms into $X^\varepsilon$, the estimate
\[
 \sum_{1\leqslant x\leqslant X}e(\varphi(x))
 \ll X^{1+\varepsilon}
 \bigl(\min\{P,R\}\min\{X,R\}\bigr)^{-1/(2K_0)}.
\]
Choosing $\tau$ sufficiently close to $\tau_*$ in terms of $k$ and $\varepsilon$, and replacing $\varepsilon$ by a smaller number at the outset, gives \eqref{eq:weylstrip}.

Under \eqref{approx} the determinant argument following \eqref{vaughan} gives $R^{-1}\leqslant 2(q^{-1}+qX^{-k})$. Since $\min\{X^{\tau_*},R\}\geqslant\min\{X,R\}^{\tau_*}$, we obtain the asserted bound in terms of $\Xi$. When $R\geqslant X$ the estimate \eqref{eq:weylstripmono} follows at once from \eqref{eq:weylstrip}, and when $R<X$ we apply \eqref{vaughan}.
\end{proof}

\section{A prime divisor of the sum of two variables}\label{sec:onecenter}

We now combine \eqref{eq:stripline} with the differencing argument of \S\ref{s:ineq}. We arrange that the variable $z=x+y$ in \eqref{diff} is divisible by a prime $p$ of prescribed size. The large sieve supplies a bound for the error incurred on averaging the resulting sums over $p$. The advantage of this procedure is that the exponents of $z/p$ still belong to the system $\mathbf{k}$ defined in~\S\ref{s:intro}. Besides $(V)$, the proof uses Theorem~\ref{thm:BL}, through Proposition~\ref{prop:decomp}, in the moment estimate \eqref{eq:onecentermoment}. As noted in \S\ref{sec:voj}, this theorem also follows from $(V)$.

\begin{theorem}\label{th:onecenter}
Assume $(V)$, let $k\geqslant 5$ and $X\geqslant 1$, and let $\varphi$ be as in Theorem~\ref{thm:poly}, with leading coefficient $\alpha$. Write $d=k-1$ and $\mathcal{J}=\{k_1,\ldots,k_t\}$, and recall that $K=k_1+\dots+k_t$. In terms of this last quantity we put
\[
 D=E_k=\frac{2kK}{k-1}=
 \begin{cases}
 k(k+1)/2&\text{when $k$ is odd},\\
 k^3/(2(k-1))&\text{when $k$ is even}.
 \end{cases}
\]
Then, whenever $R_X(\alpha)\geqslant X^{2-2/k}$, one has for every $\varepsilon>0$ the estimate
\begin{equation}\label{eq:onecenter}
 \left|\sum_{1\leqslant n\leqslant X}e(\varphi(n))\right|
 \ll_{k,\varepsilon} X^{1-1/D+\varepsilon}
\end{equation}
uniformly in the lower coefficients. In the special case of the monomial, one has for every real number $\alpha$ the estimate
\begin{equation}\label{eq:onecenterall}
 f(\alpha)
 \ll_{k,\varepsilon} X^{1-1/D+\varepsilon}+XR_X(\alpha)^{-1/k}.
\end{equation}
\end{theorem}

In particular, when \eqref{approx} holds we obtain \eqref{main} with this value of $D$, by the determinant argument following \eqref{vaughan}.

\begin{proof}
Let $\tau$ be a positive number less than $(k-2)/k$ and sufficiently close to it. With $\theta$ as in Lemma~\ref{lem:ineq} we put
\[
 P=X^\tau,\qquad M=\lceil 2X/P\rceil,\qquad
 \theta=2^{1-k}k\alpha,\qquad \Delta=M^{-d}.
\]
The upper bound on $\tau$ ensures that the exponent of $X$ is negative in the estimate $XP\Delta\ll X^{1+\tau-d(1-\tau)}$. We take for $\mathcal{P}$ the set of primes $p$ with $P<p\leqslant 2P$, omitting a bounded number of primes to be specified below. We may suppose that $X$ is sufficiently large, so that these primes are odd and $\#\mathcal{P}\gg P/\log X$.

\smallskip
\noindent\emph{The leading coefficients.}
We partition $\mathbb{R}/\mathbb{Z}$ into intervals of length $\Delta$, and show that each interval contains at most $O_{k,\tau,\eta}(X^\eta)$ of the numbers
\begin{equation}\label{eq:onecentervalues}
 \theta h p^d\pmod1,\qquad p\in\mathcal{P},\quad 1\leqslant h\leqslant X,\quad p\nmid h,
\end{equation}
for any sufficiently small fixed $\eta>0$.

Suppose first that a given prime $p$ occurs twice in one interval. On subtracting the two numbers in question, we find that there are integers $1\leqslant l\leqslant X$ and $n$ with $|l p^d\theta-n|\leqslant\Delta$. Writing $u/v$ for the reduced form of $n/(lp^d)$, we therefore have
\[
 \operatorname{rad}(v)|v\theta-u|\leqslant 2PX\Delta .
\]
Since $PX\Delta$ is smaller than a negative power of $X$, Lemma~\ref{lem:pack} gives only $O_{k,\tau}(1)$ such fractions in all, independently of the interval and the prime. We omit from $\mathcal{P}$ the primes dividing any of the denominators $v$ thus obtained. The bound $v\ll_k X^k$ ensures that we omit only $O_{k,\tau}(1)$ primes in this way. If a remaining prime were to occur twice in an interval, we should have $v\mid l$ and hence
\[
 |v\theta-u|\leqslant \Delta v/(lp^d)\ll_k X^{-d}.
\]
Since $2^{k-1}\theta=k\alpha$ and $v\leqslant X$, the choice $r=kv$ in the definition of $R_X(\alpha)$ would then give $R_X(\alpha)\ll_k X$, contrary to hypothesis.

Thus the primes occurring in a given interval are distinct, as is required for the application of \eqref{eq:stripline}. We take there $H=X$ and $B>1/\tau$, reducing $\theta$ modulo one and choosing $-w$ to be the left endpoint of the interval. If the number of pairs $(p,h)$ exceeds a sufficiently large constant times $X^\eta$, the conclusion of \eqref{eq:stripline} supplies a positive integer $q$ and an integer $a$ with
\[
 q\ll XP^{1+\eta},\qquad |q\theta-a|\ll \Delta P^{1-d+\eta}.
\]
Since $X^k\Delta P^{1-d}\ll_k XP$, we obtain, this time on taking $r=kq$, the bound
\[
 R_X(\alpha)\leqslant kq+2^{k-1}X^k|q\theta-a|\ll XP^{1+\eta}.
\]
The choice of $\tau$ permits us to take $\eta>0$ so small that $\tau(1+\eta)<1-2/k$. This contradicts the lower bound for $R_X(\alpha)$ and establishes our assertion concerning \eqref{eq:onecentervalues}.

\smallskip
\noindent\emph{The large sieve.}
On putting $F(t)=\sum_{1\leqslant n\leqslant X}e(\varphi(n)+tn)$, we have for each prime $p\in\mathcal{P}$, by orthogonality, the relation
\[
 p\sum_{\substack{1\leqslant x,y\leqslant X\\p\mid x+y}}
      e(\varphi(x)-\varphi(y))
 =|F(0)|^2+\sum_{a=1}^{p-1}F(a/p)\overline{F(-a/p)} .
\]
The sum of the absolute values of the latter products over $p$ and $a$ is at most $\sum_{p,a}|F(a/p)|^2$ by Cauchy's inequality and the symmetry $a\mapsto p-a$. Since the fractions $a/p$ are separated modulo one by at least $1/(4P^2)$, the additive large sieve bounds this last sum by $O((P^2+X)X)$. Indeed, bounding each value of $|F|^2$ by its average on a disjoint interval of that length plus the integral of $2|FF'|$ there, the result follows from Parseval and Cauchy's inequality.

On the left hand side we write $h=x-y$ and $x+y=pu$, as in the proof of Lemma~\ref{lem:ineq} with $z=pu$. For given $p$ and $h$ the admissible integers $u$ lie in an interval contained in $[1,M]$, subject to the condition $u\equiv h$ modulo $2$. When $p\mid h$, including the case $h=0$, one has $p\mid x$ and $p\mid y$. The contribution of these pairs, after multiplication by $p$ and averaging over the primes, is therefore $O(X^2/P)$. The two signs of $h$ give conjugate sums. Hence, on averaging over $p$ and applying the large sieve estimate, we obtain
\begin{equation}\label{eq:onecentersieve}
 |F(0)|^2\ll X^2\log(2X)\left(P^{-1}+P/X\right)
  +\frac{P}{\#\mathcal{P}}\sum_{p,h}|S_{p,h}|,
\end{equation}
where the sum has the ranges of \eqref{eq:onecentervalues} and $S_{p,h}$ is the restricted sum over $u$ with phase
\[
 \varphi((pu+h)/2)-\varphi((pu-h)/2)
   =\beta_0(p,h)+\sum_{j\in\mathcal{J}}\beta_j(p,h)u^j,
 \qquad \beta_d(p,h)=\theta hp^d .
\]

\smallskip
\noindent\emph{The moment and sampling.}
On the torus with coordinates indexed by $\mathcal{J}$ put
\[
 G(\boldsymbol{\xi})=\sum_{1\leqslant u\leqslant M}
          e\left(\sum_{j\in\mathcal{J}}\xi_j u^j\right).
\]
On expanding the mean value and applying orthogonality in each of the $t$ coordinates, we find that
\begin{equation}\label{eq:onecentermoment}
 \int_{\mathbb{T}^t}|G(\boldsymbol{\xi})|^{2K}\,\mathrm{d}\boldsymbol{\xi}
 \leqslant N_K(M;0)\ll_{k,\eta}M^{K+\eta}.
\end{equation}
For the last estimate we use Proposition~\ref{prop:decomp}(i) with $s=K$ and with the integer $d$ of that proposition chosen so large that $2/d<\eta$. The number of points outside the exceptional set is then $O(M^{K+\eta})$, and the set itself has dimension at most $K-1$, so that it contributes $O(M^{K-1})$. The hypothesis of that proposition is satisfied by Theorem~\ref{thm:BL}.

In order to take account of the interval and the congruence condition on $u$, we introduce the sum
\[
 G_\gamma(\boldsymbol{\xi})=\sum_{1\leqslant u\leqslant M}
          e\Bigl(\gamma u+\sum_{j\in\mathcal{J}}\xi_j u^j\Bigr).
\]
The bound \eqref{eq:onecentermoment} holds uniformly with $G_\gamma$ in place of $G$, since the expansion gives the same count with weights of modulus one. Partition $\mathbb{T}^t$ into boxes $Q$ of respective side lengths $M^{-j}$ for $j\in\mathcal{J}$. Then, arguing as in the proof of \eqref{sample}, we obtain
\[
 \sum_Q\sup_{\boldsymbol{\xi}\in Q}|G_\gamma(\boldsymbol{\xi})|^{2K}
 \ll_{k,\eta} M^{2K+2\eta}.
\]
Indeed the product of the Dirichlet kernels of orders $KM^j$ gives a factor $O_k(M^K(\log 2M)^t)$ on summing over the boxes. As in the proof of Lemma~\ref{lem:ineq}, we have
\[
 |S_{p,h}|\leqslant \int_0^1\min\{M,(2\|2\gamma\|)^{-1}\}
 |G_\gamma(\boldsymbol{\beta}(p,h))|\,\mathrm{d}\gamma,
\]
and the integral of the weight is $O(\log 2M)$.
By \eqref{eq:onecentervalues}, each box contains $O(X^\eta)$ vectors $\boldsymbol{\beta}(p,h)$. H\"older's inequality and the sampling bound therefore imply that, uniformly in $\gamma$, one has
\[
 \sum_{p,h}|G_\gamma(\boldsymbol{\beta}(p,h))|
 \ll_{k,\tau,\eta} (XP)^{1-1/(2K)}M X^{3\eta}.
\]
On integrating this estimate against the weight just described and substituting in \eqref{eq:onecentersieve}, we obtain
\[
 |F(0)|^2\ll_{k,\tau,\eta} X^{2+4\eta}
 \left(P^{-1}+P/X+(XP)^{-1/(2K)}\right).
\]
For $\tau$ sufficiently close to $(k-2)/k$, both $\tau$ and $1-\tau$ exceed $(1+\tau)/(2K)$, so that the last term in parentheses dominates. Taking $\tau$ sufficiently close to $(k-2)/k$ and $\eta$ sufficiently small in terms of $\varepsilon$ proves \eqref{eq:onecenter}.

Finally if $R_X(\alpha)<X^{2-2/k}$, the major arc estimate in \eqref{vaughan} bounds the monomial sum by
$O_{k,\varepsilon}(XR_X(\alpha)^{-1/k}+X^{1-1/k+\varepsilon})$.
The second term is acceptable in \eqref{eq:onecenterall} since $D\geqslant k$, and this completes the proof.
\end{proof}

\subsection{Quintics with a quartic term}\label{sec:translated5}

For $k=5$ the hypothesis on the coefficients in Proposition~\ref{prop:raw} excludes only the term of degree $4$. We show that a rational translation permits the inclusion of this term when its coefficient is suitably related to the leading coefficient. The argument uses weak Bombieri--Lang over $\mathbb{Q}$ only.

\begin{proposition}\label{prop:trans5}
Assume weak Bombieri--Lang over $\mathbb{Q}$, and let $\varphi(x)=\alpha x^5+\beta x^4+P(x)$ be a polynomial with real coefficients, where $\deg P\leqslant 3$. Let $H$ and $X$ be real numbers with $\min\{H,X\}\geqslant 1$. For integers $a$ and $c$ and a positive integer $b$ with $(a,b)=1$ write
\[
 A=b+|a|/X,\qquad \delta=\beta-(5a\alpha+c)/b.
\]
For any interval $I\subset[1,X]$ we define the sum $S_\ell$ and the number $R(H)$ by
\[
 S_\ell=\sum_{x\in I\cap\mathbb{Z}} e(\ell\varphi(x)),\qquad
 R(H)=\min_{r\in\mathbb{N}}(r+HX^5\|r\alpha\|).
\]
Then for each $\varepsilon>0$, uniformly in the coefficients and in the choice of $(a,b,c)$ and $I$, one has
\begin{equation}\label{eq:trans5}
 \sum_{1\leqslant\ell\leqslant H}|S_\ell|^{24}
 \ll_\varepsilon (HX)^\varepsilon H X^{24} A(1+HX^4|\delta|)(X^{-2}+R(H)^{-1}).
\end{equation}
\end{proposition}

For $H=1$ and $R_X(\alpha)\gg X^2$ the saving exceeds the classical $1/16$ whenever
\[
 A(1+X^4|\delta|)\leqslant X^{1/2-\eta}
\]
for a fixed $\eta>0$. For fixed $(a,b,c)$ and $\delta=0$ the saving there is $1/12$, with no restriction on the coefficients of $P$.

\begin{proof}
Since $(a,b)=1$, we may choose an integer $l$ with $al\equiv c$ modulo $b$, and we put $\alpha'=\alpha+l/5$ and $\theta=5\alpha'/2$, with $t=a/b$. The coefficient of the fourth power in $\alpha'(x+t)^5$ differs from $\beta-\delta$ by an integer. Also $x^5\equiv x$ modulo $5$ for every integer $x$, so that on the integers $\varphi(x)$ is congruent modulo one to
\[
 \alpha'(x+t)^5+\delta x^4+P_1(x),\qquad \deg P_1\leqslant 3 .
\]
As in the proof of Proposition~\ref{prop:raw} we take two differences $h$ and $g$, and we now write $z=2x+h+g+2t$. By the binomial theorem $\Delta_g\Delta_h\varphi(x)$ is, apart from a term independent of $z$, congruent modulo one to
\[
 \theta hg z^3+3\delta hg z^2+\gamma_{h,g}z .
\]
Here $z$ belongs to $2t+\mathbb{Z}$ in an interval of length $O(X)$ about $2t$, subject to a parity condition on $z-2t$. In order to complete this sum to one over a set independent of $h$ and $g$, we put
\[
 \mathcal{Z}=(2t+\mathbb{Z})\cap[2t-6X,2t+6X],\quad
 C(\lambda,\mu,\gamma)=\sum_{z\in\mathcal{Z}}e(\lambda z^3+\mu z^2+\gamma z).
\]
The differences between the elements of $\mathcal{Z}$ are integers of size $O(X)$, so that $|C(\lambda,\mu,\gamma)|^6$ has integral frequencies of size $O(X)$ in $\gamma$, independently of $t$. Each Fourier coefficient of the nonnegative trigonometric polynomial $|C(\lambda,\mu,\gamma)|^6$ is bounded in modulus by its constant coefficient, whence
\[
 |C(\lambda,\mu,\gamma)|^6\ll X U(\lambda,\mu),
 \qquad U(\lambda,\mu)=\int_0^1 |C(\lambda,\mu,w)|^6\,\mathrm{d} w.
\]
Completion of the shorter progression in $z-2t$ costs $O(\log(2X))$ since its Fourier kernel is bounded by $O(\min(X,\|2w\|^{-1}))$.

For this proof put $F_j=\sum_{i=1}^3(z_i^j-z_{i+3}^j)$ for $1\leqslant j\leqslant 3$, and $W(\xi)=\min\{X^2,\|\xi\|^{-1}\}$. The argument of Proposition~\ref{prop:raw} gives
\begin{align*}
 |S_\ell|^{24}
 &\ll_\varepsilon X^{18}+X^{17+\varepsilon}
  \sum_{0<|h|,|g|\leqslant X} U(\ell\theta hg,3\ell\delta hg)\\
 &\ll_\varepsilon X^{18}+X^{17+2\varepsilon}
 \sum_{\substack{\mathbf{z}\in\mathcal{Z}^6\\F_1=0}}
 W(\ell\theta F_3+3\ell\delta F_2).
\end{align*}
Indeed the fourth power is bounded by $O(X^3)$ plus $O(X)$ times the sum of the absolute values of the inner sums, omitting $hg=0$. Raising to the sixth power costs $X^6(X^2)^5$ before the factor $X$ from the linear coefficient. For each nonzero integer $m$ the number of pairs $(h,g)$ in the sum with $hg=m$ is $O_\varepsilon(X^\varepsilon)$, by the divisor bound. The nonnegativity of $U$ therefore permits us to extend the sum to all integers $m$ with $|m|<2\lceil X^2\rceil$, inserting the weight $2(1-|m|/(2\lceil X^2\rceil))$. On expanding $U$, the sum over $m$ is then bounded by the estimate for the Fej\'er kernel in the proof of Lemma~\ref{lem:ineq}.

On writing $z_i=2t+(z_i-2t)$ in $F_2$ and $F_3$, we see that the terms in $t$ in the former and in $t^2$ in the latter vanish when $F_1=0$. Hence $|F_2|\ll X^2$, while $bF_3\in\mathbb{Z}$ and $|bF_3|\ll AX^3$. By the triangle inequality for distance to the nearest integer, we therefore have
\[
 W(\ell\theta F_3+3\ell\delta F_2)
 \ll (1+HX^4|\delta|)W(\ell\theta F_3)
 \qquad(1\leqslant\ell\leqslant H).
\]

We apply Proposition~\ref{prop:decomp}(i) with $k=4$ and $\mathbf{k}=(1,3)$, so that $K=4$, and with $s=3$ and $2/d<\varepsilon$. This gives a bound $O_\varepsilon(X^{2+\varepsilon})$ for each value of $F_3$ outside a closed subset of dimension at most $3$. We explain why the bound is uniform for the rational translates occurring here. In Step~2 of the proof of Lemma~\ref{lem:block} let each coordinate of $\mathbf{x}$ range over a fixed rational translate of $\mathbb{Z}$ in an interval of length $O(X)$. Since $\Omega$ has integer coefficients and the coordinates of $\mathbf{u}$ are bounded by $X^{1/d}$, the coordinates of $\mathbf{c}=\mathbf{x}-\Omega(\mathbf{u})$ range over the same translates in intervals of length $O(X)$. Thus the number of choices for $\mathbf{c}$ is still $O(X^4)$, and Proposition~\ref{prop:uniform} applies to all rational base points. The bounded dilation in Step~3 merely changes the translates and multiplies the lengths of the intervals by a bounded number. The proof of Proposition~\ref{prop:decomp}(i) therefore applies without further change. The exceptional set contributes $O_\varepsilon(X^3)$ points in all, by the elementary bound for the number of points of a variety in a Cartesian product of finite sets.

We may suppose that $A\leqslant X^2$, since otherwise the conclusion of the proposition follows from the trivial estimate for $S_\ell$. Outside the exceptional set we group the terms according to the value of $n=\ell b F_3$. When $F_3=0$ the sum of the weights over $\ell$ is at most $HX^2$ for each point. For a given nonzero $n$ the divisor bound allows $O_\varepsilon((HX)^\varepsilon)$ choices of $\ell$, and each choice determines $F_3$. In order to estimate the sum over the nonzero products, we observe that for each natural number $r$ one has
\[
 r+H A X^5\|r\theta/b\|\geqslant r+HX^5\|r\theta\|\geqslant R(H)/5,
\]
since $2\theta=5\alpha+l$. On putting $T=\min\{X^2,R(H)/5\}$ and applying Dirichlet's theorem, we may choose coprime integers $u$ and $v$ with
\[
 1\leqslant v\leqslant 2HAX^5/T,\qquad |v\theta/b-u|\leqslant T/(2HAX^5).
\]
The preceding lower bound, applied with $r=v$, shows that $v\geqslant T/2$. Applying \cite[Lemma~2.2]{Vau1997} as in the proof of Lemma~\ref{lem:reciprocal}, we obtain
\begin{align*}
 \sum_{1\leqslant n\ll H A X^3} W(\theta n/b)
 &\ll_\varepsilon(HX)^\varepsilon HAX^5
  \bigl(v^{-1}+X^{-2}+v/(HAX^5)\bigr)\\
 &\ll_\varepsilon(HX)^\varepsilon H A X^5/T .
\end{align*}
On multiplying by the bound for the number of points with given $F_3$ and allowing for the choices of $\ell$, we obtain $O_\varepsilon((HX)^{3\varepsilon}HAX^7/T)$ outside the exceptional set. The exceptional points contribute $O_\varepsilon(HX^5)$, since each weight is at most $X^2$. Restoring the factor $1+HX^4|\delta|$ and taking a smaller value of $\varepsilon$ at the outset gives \eqref{eq:trans5}.
\end{proof}

\begin{corollary}\label{cor:trans5}
With the notation and hypotheses of Proposition~\ref{prop:trans5}, suppose that $\delta=0$ and $R_X(\alpha)\geqslant c_0 X^2$, where $c_0>0$ is fixed. Then, uniformly in the coefficients of $P$ and in the shift $\xi\in\mathbb{R}$, one has
\[
 \min_{X/2<n\leqslant X}\|\varphi(n)+\xi\|
 \ll_{\varepsilon,c_0} X^{-1/12+\varepsilon} A^{1/24}\qquad(X\geqslant 2).
\]
In particular, for any fixed irrational $\alpha$, fixed $(a,b,c)$ and fixed $P$, this gives infinitely many $n$ with
$\|\varphi(n)+\xi\|\ll_{\varepsilon,a,b} n^{-1/12+\varepsilon}$.
\end{corollary}

\begin{proof}
We take $I=(X/2,X]$ in Proposition~\ref{prop:trans5} and observe that $R(H)\geqslant R(1)=R_X(\alpha)$. Thus by \eqref{eq:trans5} and H\"older's inequality we have
$\sum_{\ell\leqslant H}|S_\ell|\ll_{\eta,c_0} (HX)^\eta H X^{11/12}A^{1/24}$
for each $\eta>0$. Write $D=X^{-1/12+\varepsilon}A^{1/24}$, and suppose, as we may, that $D<1/2$.
The periodic tent function $\max(0,1-\|u\|/D)$ has constant coefficient $D$ and other coefficients bounded by $O(D\min(1,(|\ell|D)^{-2}))$. Summing it at the indicated arguments gives a main term $D\#(I\cap\mathbb{Z})$ and an error
$O_{\eta,c_0}((X/D)^\eta X^{11/12}A^{1/24})$
by dyadic summation, which is smaller for large $X$ on choosing $\eta$ sufficiently small. For the last assertion take $X=\sqrt q$ along convergent denominators $q$ of $\alpha$. If $r<q/2$, then $\|r\alpha\|\geqslant 1/(2q)$ by comparison with the convergent, and otherwise $r\geqslant q/2$. It follows that $R_X(\alpha)\gg X^2$ for each of these choices of $X$, and the integers obtained in $(X/2,X]$ are unbounded.
\end{proof}

\section{Congruences between powers in rectangles}\label{sec:modular}

We next apply the argument of \cite[Lemma~2.3]{DWfrac} in two variables to estimate the number of solutions of a congruence between two powers. A prime dividing the modulus enters the truncated counting function at most once, however many solutions of the congruence we consider simultaneously. We shall make use of this observation in estimating the fourth moment of a Weyl sum averaged over the numerators of rational points.

\begin{theorem}\label{thm:modular}
Assume $(V)$, let $k$ and $l$ be integers with $\min\{k,l\}\geqslant 2$, and let $B\geqslant 1$ and $\varepsilon>0$ be real numbers. Suppose that $P\geqslant 2$ and that $(q,u,r)$ is a triple of integers with $1\leqslant q\leqslant P^B$ and $(ur,q)=1$, and put $D=\operatorname{rad}(q)$. Let $I$ and $J$ be intervals contained in $[-P^B,P^B]$ and of lengths $X\geqslant 1$ and $Y\geqslant 1$, respectively. Then the number of integral solutions of
\begin{equation}\label{eq:modpower}
 x\in I,\qquad y\in J,\qquad x^k-u y^l\equiv r\pmod q
\end{equation}
is
\begin{equation}\label{eq:modpowercount}
 \ll_{k,l,B,\varepsilon}P^\varepsilon
 \left(1+\frac{X+Y}{D}+\frac{XY}{\min(q,D^2)}\right).
\end{equation}
In particular, when $D\geqslant q^{1/2}$ a square of side $P$ contains $O_{k,l,B,\varepsilon}(P^\varepsilon(1+P^2/q))$ solutions. The same estimate holds, of course, when we require both $x$ and $y$ to be prime.
\end{theorem}

\begin{proof}
We first consider the solutions of \eqref{eq:modpower} in a smaller rectangle, given for integers $a$ and $b$ and real numbers $S$ and $T$ with $\min\{S,T\}\geqslant 1$ by
\[
 x=a+s,\qquad y=b+t,\qquad 0\leqslant s\leqslant S,\qquad 0\leqslant t\leqslant T.
\]
We may suppose that $\max\{|a|,|b|,S,T\}\leqslant 3P^B$. Our first object is to show that when
\begin{equation}\label{eq:modarea}
 ST\leqslant q P^{-\delta}
\end{equation}
for some fixed $\delta>0$, these solutions lie on a plane curve of degree bounded in terms of $k$ and $l$, and of $B$ and $\delta$. Since only the residue classes of $u$ and $r$ modulo $q$ enter the congruence, we may take $1\leqslant u\leqslant q$ and choose a representative for $r$ of size $P^{O_{k,l,B}(1)}$ so large that the polynomial
\[
 F(s,t)=(a+s)^k-u(b+t)^l-r
\]
does not vanish anywhere in the rectangle.

We regard $(a,b,u,r)$ as coordinates on the open subset $ur\ne0$ of affine four-space. As in the proof of \cite[Lemma~2.3]{DWfrac}, we argue by induction on the dimension of a closed irreducible subvariety of this parameter space. On a smooth dense open subset of the base we choose a regular differential form $\nu$ of top degree that vanishes nowhere. We compactify the product of this open subset with $m$ copies of the $(s,t)$-plane, and take as boundary the complement of the open subset in the base, the coordinate divisors at infinity and the closures of the loci $F(s_i,t_i)=0$. We resolve the pair, leaving the open complement of the boundary unchanged, and take the reduced inverse image of the boundary. On this model we use the differential form
\[
 \nu\wedge\bigwedge_{i=1}^m (ds_i\wedge dt_i).
\]
The contribution of the poles of $\nu$ and that of the complement of the open subset in the base are together $O(\log P)+O_m(1)$, as in \cite[Lemma~2.3]{DWfrac}. The important point here is that the coefficient of $\log P$ depends on the fixed base and the bounds for the heights of its coordinates, independently of $m$. At the real place the coordinate differentials contribute at worst $-m\log(ST)-O_m(1)$ to the lower bound for the height of the logarithmic canonical class.

Write $F_i=F(s_i,t_i)$, and consider a prime $p$ dividing one or more of the integers $F_i$. For each such $i$ we may replace either $ds_i$ or $dt_i$ by $d\log F_i$, since the latter differential is logarithmically regular for the boundary just chosen. The effect on the top form is to multiply it, up to sign, by $F_s/F_i$ or $F_t/F_i$ evaluated at $(s_i,t_i)$, since the differentials of the parameters give zero on taking the exterior product with $\nu$. We make the substitution giving the larger $p$-adic absolute value whenever this value exceeds one.

Suppose first that $p\nmid klur$. If both partial derivatives were divisible by $p$, then $p$ would divide both $a+s_i$ and $b+t_i$ and hence also $r$, which is impossible. Thus one of the partial derivatives is a unit, and the substitution contributes $\operatorname{ord}_p(F_i)\log p$ to the lower bound for the height. When $p\mid q$ we have $p\nmid ur$, so again at least one of $a+s_i$ and $b+t_i$ is a unit. In this case the order of the corresponding partial derivative is at most $\operatorname{ord}_p(kl)$. Since $q\mid F_i$, the contribution for each $i$ from the primes dividing $q$ is consequently at least $\log q-\log(kl)$.

On collecting the remaining contributions we find that, with
\[
 B_* = \sum_{i=1}^m \sum_{\substack{p\mid F_i\\p\nmid qklur}}\log p,
\]
the height of the logarithmic canonical class is bounded below by
\[
 B_*+m\log(q/(ST))-O(\log P)-O_m(1).
\]
In the truncated counting function each prime dividing $qklur$ contributes only once for the whole tuple, so that this function is at most $B_*+O(\log P)+O_m(1)$. The pullback of an ample divisor on the product before resolution is big and has height $O_m(\log P)$ at the points under consideration. By \eqref{eq:modarea} the difference of the first two bounds is at least $m\delta\log P-O(\log P)-O_m(1)$. We therefore choose $m$ sufficiently large, and then the coefficient of the height of the big divisor in $(V)$ sufficiently small, to conclude that for large $P$ every $m$-tuple of solutions belongs to the exceptional set.

As in \cite[Lemma~2.3]{DWfrac}, the points of the base over which the image of this exceptional set contains the whole fibre lie in a proper closed subset, to which the induction hypothesis applies. For the remaining points of the base a nonzero polynomial of bounded degree vanishes on the Cartesian product of $m$ copies of the set of solutions. If no nonzero polynomial of at most this degree in two variables vanished on the solutions, evaluation on that set would be injective on the space of such polynomials. Applying this observation successively to the $m$ pairs of variables gives a contradiction, establishing the assertion concerning the plane curve.

We now estimate the number of points on this curve under the additional hypothesis that
\begin{equation}\label{eq:modrad}
 \max(S,T)\leqslant D P^{-\delta}.
\end{equation}
Let $\xi>0$. By \cite[Lemma~2.2]{DWfrac} the solutions in the rectangle may be partitioned into $O_{k,l,B,\delta,\xi}(P^{\xi/2})$ sets, each of which consists of a single point or admits a parametrisation $(x,y)=(A(w),C(w))$ by integral polynomials of bounded degree at integer arguments $w$. For each such parametrisation we apply the argument with $p$-adic balls in the proof of that lemma to the polynomial
\[
 (A(w)^k-uC(w)^l-r)/q.
\]
For each prime $p\mid q$ we intersect the resulting balls with $\mathbb{Z}_p$. The number of choices at any one prime is bounded in terms of the degrees alone, so that in all we have $O_{k,l,B,\delta}(1)^{\omega(q)}=P^{o(1)}$ choices. For each choice for which an integer argument exists we take such an argument as origin and make the integral change of scale given by the radii of the balls. The new arguments are integers, and the quotient displayed above now has integral coefficients. Retaining the letters $A$ and $C$ for the transformed polynomials, we thus have
\begin{equation}\label{eq:identitymod}
 A(w)^k-uC(w)^l\equiv r\pmod q
\end{equation}
as an identity in $(\mathbb{Z}/q\mathbb{Z})[w]$. If the quotient is constant and takes an integral value, no change of parameter is necessary.

For each prime $p\mid q$ exceeding $k$ and $l$ and the bounds for the degrees of $A$ and $C$, the reductions of $A$ and $C$ are constant. In fact if one is nonconstant, both are, and they are coprime in $\mathbb{F}_p[w]$ since $r$ is a unit. On differentiating \eqref{eq:identitymod} we then find that $A^{k-1}\mid C'$ and $C^{l-1}\mid A'$ in $\mathbb{F}_p[w]$. Both derivatives are nonzero by our restriction on $p$, and the sum of their degrees is strictly less than $\deg A+\deg C$, contradicting these divisibilities.

It follows that every coefficient of positive degree in $A$ or $C$ is divisible by the product of the primes just considered, which is $\gg_{k,l,B,\delta} D$. Suppose that $A$ has degree $j>0$ and takes values in an interval of length $S$ at $j+1$ distinct integer arguments. Subtracting one endpoint of the interval and interpolating at these arguments, we find that its leading coefficient has absolute value at most $(j+1)S$, since the denominators in the interpolation formula are nonzero integers. The same argument applies to $C$ with $T$ in place of $S$. In view of \eqref{eq:modrad}, each of our sets therefore contains only a bounded number of distinct points. Summing over the choices above, we obtain the bound $O_{k,l,B,\delta,\xi}(P^\xi)$ for the number of solutions when both \eqref{eq:modarea} and \eqref{eq:modrad} hold.

To remove these restrictions, we may suppose that $D\geqslant P^\delta$, since otherwise the trivial estimate $O(XY)$ suffices at the expense of a factor $P^{2\delta}$ in \eqref{eq:modpowercount}. We divide the integers in $I$ and $J$ into consecutive blocks of $\lfloor DP^{-\delta}\rfloor$ integers, allowing the last block in either interval to be shorter. Taking as lengths $S$ and $T$ the numbers of integers in the respective blocks ensures that \eqref{eq:modrad} holds. Since $T\leqslant qP^{-\delta}$, we can secure \eqref{eq:modarea} by dividing the first block into $O(1+STP^\delta/q)$ further blocks. On summing over the original blocks we find that the number of rectangles required is
\[
 \ll (1+XP^\delta/D)(1+YP^\delta/D)+XY P^\delta/q.
\]
The estimate \eqref{eq:modpowercount} now follows on applying the preceding bound in each rectangle and choosing $2\delta+\xi<\varepsilon$.
\end{proof}

\begin{remark}
The following example shows why a restriction on the radical is needed in the estimate for a square. For $p$ a fixed odd prime, put $q=p^{6a}$ and take $t=p^a j$ with $1\leqslant j\leqslant p^{a/4}$. It follows from the identity
\[
 (t^2-t-1)^3+(t^2+t-1)^3+2=2t^6
\]
that the congruence $x^3+y^3\equiv-2$ modulo $q$ has $\gg q^{1/24}$ positive integral solutions with $\max\{x,y\}\leqslant 2q^{5/12}$, even with both coordinates units. Thus the bound $O(P^\varepsilon(1+P^2/q))$ need not hold for arbitrary moduli.
\end{remark}

\subsection*{A fourth moment over numerators}

\begin{corollary}\label{cor:modfour}
Assume $(V)$, let $k\geqslant 2$ be an integer and $X\geqslant 2$ a real number, and let $q$ be a squarefree positive integer. Then for any complex numbers $c_x$ with $|c_x|\leqslant 1$ one has
\begin{equation}\label{eq:modfour}
 \sum_{a\bmod q}\left|\sum_{1\leqslant x\leqslant X}c_x e(a x^k/q)\right|^4
 \ll_{k,\varepsilon} X^\varepsilon(q X^2+X^4).
\end{equation}
For fixed weights and $0\leqslant\sigma\leqslant 1/2$, the number of numerators modulo $q$ giving a sum of modulus at least $X^{1-\sigma}$ is $O_{k,\varepsilon}(X^{4\sigma+\varepsilon}(1+q/X^2))$. In particular the same bound applies among reduced numerators. The estimates hold also for a sum over any interval of length $X$, with the same uniformity.
\end{corollary}

\begin{proof}
We prove the estimate first for $X^2\leqslant q\leqslant X^B$, with $B\geqslant 2$ fixed. By periodicity of the phases we may assume the summation interval lies in $[1,2q+1]$, translating the weights accordingly. Let $S_r$ be the set of pairs $(x,y)$ in the summation interval of length $X$ with $x^k-y^k\equiv r$ modulo $q$. We show that for all $\varepsilon>0$ one has
\begin{equation}\label{eq:powerenergy}
 \sum_{r\bmod q}(\#S_r)^2\ll_{k,B,\varepsilon} X^{2+\varepsilon}.
\end{equation}
The classes $r$ with $(r,q)>1$, including $r=0$, require some care, since the hypothesis concerning $r$ in Theorem~\ref{thm:modular} need no longer hold. We first separate the $X^{o(1)}$ possible values of $d=(x,y,q)$ and, for each fixed $d$, write
\[
 x=d x_1,\qquad y=d y_1,\qquad Q=q/d,\qquad Z=X/d .
\]
The squarefreeness of $q$ ensures that $(d,Q)=1$, so the pairs obtained in this way satisfy
\[
 (x_1,y_1,Q)=1,\qquad
 x_1^k-y_1^k\equiv r_1\pmod Q,\qquad
 r_1\equiv r d^{-k}\pmod Q .
\]
Both coordinates lie in an interval of length $Z$, and the hypothesis $q\geqslant X^2$ gives $Q\geqslant Z^2$. Let $\delta$ be a sufficiently small positive number. When $Z<X^\delta$ we put each of the $O(X^{2\delta})$ pairs into a set by itself. Otherwise we divide the square into $O(X^{2\delta})$ rectangles, each side containing at most $ZX^{-\delta}$ integers, as in the proof of Theorem~\ref{thm:modular}.

Since the area of each rectangle is at most $QX^{-2\delta}$, we may apply the argument following \eqref{eq:modarea} with $P=X$ and with modulus $Q$. Indeed the only use made there of the coprimality of the right hand side to the modulus was to ensure that the two coordinates do not vanish simultaneously modulo a prime divisor of the modulus. This is assured here by the condition $(x_1,y_1,Q)=1$. As before, we choose a nonzero representative of $r_1$ of polynomial size for which the defining polynomial has no zero in the rectangle. Primes dividing this representative outside the modulus enter the truncated counting function only once for the whole tuple.

We now apply \cite[Lemma~2.2]{DWfrac} and the argument with $p$-adic balls as in the proof of Theorem~\ref{thm:modular}. For each $\xi>0$ we thus obtain a partition of the pairs in a rectangle into $O_{k,B,\delta,\xi}(X^\xi)$ sets. Each set either contains a single pair or is given by integral polynomials $A$ and $C$ satisfying
\[
 x_1=A(w),\qquad y_1=C(w),\qquad A^k-C^k\equiv r_1\pmod Q
\]
as a polynomial identity. Modulo each sufficiently large prime $p\mid Q$ with $p\nmid r_1$, both polynomials are constant by the derivative argument. For $p\mid r_1$, the identity implies that the two reductions are proportional, by factoring the difference of powers over $\overline{\mathbb{F}}_p$. In either case the determinant of any two points in the group vanishes modulo $p$. On removing from $Q$ all prime factors below a fixed bound, we obtain a divisor $Q_0\gg_{k,B,\delta}Q$ that divides the determinant, since $Q$ is squarefree.

By choosing $\delta$ and $\xi$ small enough, we have partitioned each $S_r$ into $O_{k,B,\zeta}(X^\zeta)$ groups for any prescribed $\zeta>0$. The sum in \eqref{eq:powerenergy} is bounded by the maximum number of groups per class times the sum of the squares of the group sizes. The latter sum counts ordered pairs of points belonging to the same group, and those for which the points coincide contribute $O(X^2)$ in all.

For fixed $d$ with $Z\geqslant X^\delta$, two distinct points in the same group, in the divided coordinates, are of the form
\[
 (x_1,y_1),\quad (x_1+h,y_1+j),\qquad
 0<\max(|h|,|j|)\leqslant Z,\qquad x_1 j-y_1 h\equiv0\pmod{Q_0}.
\]
For given $h$ and $j$ the determinant varies over an interval of length at most $2 Z^2$, so only $O_{k,B,\zeta}(1)$ multiples of $Q_0$ can occur, regardless of the interval's location. For each fixed value of the determinant, the linear equation has
\[
 O\left(1+\frac{Z\gcd(|h|,|j|)}{\max(|h|,|j|)}\right)
\]
solutions, by the primitive direction of the line. On summing this estimate over $h$ and $j$, we obtain a total of $O_{k,B,\zeta}(Z^2\log(2Z))$ pairs. Indeed there are $O(m)$ primitive directions with maximum coordinate modulus $m$, and each has at most $Z/m$ positive multiples. Since $\sum_{d\mid q} (X/d)^2\ll X^2$, this proves \eqref{eq:powerenergy} on taking $\zeta<\varepsilon$.

By orthogonality and the hypothesis $|c_x|\leqslant 1$, the left hand side of \eqref{eq:modfour} is at most $q\sum_r(\#S_r)^2$, which proves the corollary in the range $X^2\leqslant q\leqslant X^B$. When $4\leqslant q<X^2$, we divide the interval into $O(X/\sqrt q)$ intervals of length at most $\sqrt q$, adjoining zero weights as necessary. Applying the estimate just proved with $X'=\sqrt q$ and using the triangle inequality in $\ell^4(\mathbb{Z}/q\mathbb{Z})$, we obtain the bound $O_{k,\varepsilon}(X^{4+\varepsilon})$. The same bound holds trivially for $q<4$.

We take $B=3k^2$, so it remains to consider the case in which $q>X^{3k^2}$. The location of the interval is arbitrary, and we write the integers in it as $a_0+x$, with $a_0$ an integer and $x$ running over consecutive positive integers not exceeding $X+1$. Every quadruple counted on the left of \eqref{eq:powerenergy} gives a polynomial
\[
 F(T)=(T+x_1)^k-(T+x_2)^k-(T+x_3)^k+(T+x_4)^k
\]
with $F(a_0)\equiv0$ modulo $q$. We show that, for sufficiently large $X$, these polynomials have a common algebraic zero $\lambda$. We may discard those that vanish identically, taking $\lambda=0$ if no polynomial remains. A nonzero constant is excluded, since the coefficients have absolute value $O_k(X^k)$ and the constant would be divisible by $q$. If there is no common zero, choose one nonzero polynomial and, for each of its at most $k-1$ roots, another polynomial nonzero at that root. There is an integral linear combination of the latter polynomials, with coefficients in $\{0,\ldots,k\}$, that vanishes at none of these roots. Indeed the product of the values of the linear combination at the roots is a nonzero polynomial in the coefficients, of degree at most $k-1$, so that the assertion follows by interpolation. The resultant of the chosen polynomial and the linear combination is therefore nonzero, and evaluation of the resultant identity at $a_0$ shows that it is divisible by $q$. The determinant formula bounds its absolute value by $O_k(X^{2k(k-1)})$, contradicting the lower bound on $q$.

The common root $\lambda$ has degree bounded in terms of $k$ and logarithmic height $O_k(\log X)$. Thus each quadruple in question gives an equality of two differences of values of $(\lambda+x)^k$. The difference zero has $O_k(X)$ representations, since each choice of the first argument allows at most $k$ choices for the second. For a fixed nonzero difference $w$ we choose a positive integer $b\leqslant X^{O_k(1)}$ for which $b\lambda$ is an algebraic integer. Then $x_1-x_2$ divides $b^k w$ in the ring of integers of $\mathbb{Q}(\lambda)$, hence divides its nonzero integral norm, of size $X^{O_k(1)}$. This leaves $O_{k,\varepsilon}(X^\varepsilon)$ possible differences $x_1-x_2$, and each gives at most $k-1$ solutions by a univariate equation. This proves \eqref{eq:powerenergy} in the final range, with bounded $X$ covered trivially. The assertion concerning large values follows immediately from \eqref{eq:modfour}.
\end{proof}

\section{Mean values with multipliers}\label{sec:apps}
We return to the application of the preceding results to sums with multipliers, beginning with the monomial. In the notation of \eqref{inv} let $D_k$ be any of the denominators for which that estimate has been obtained. Thus we may take $A_k$ by Theorem~\ref{th:main}, and, for $k\geqslant 6$, we may take $U_k$ independently of Theorem~\ref{thm:BL}. Under $(V)$ we may also take $E_k$ by Theorem~\ref{th:onecenter}.
\begin{corollary}\label{cor:mult}
Suppose that $k\geqslant 5$, that $\alpha$ is real, and that $a\in\mathbb{Z}$ and $q\in\mathbb{N}$ satisfy \eqref{approx}. Then for real numbers $p\geqslant 2k$ and $H\geqslant 1$ we have
\begin{equation}\label{mult}
 \sum_{\ell\leqslant H}|f_k(\ell\alpha;X)|^p
 \ll_{k,p,\varepsilon}(HX)^\varepsilon H X^p
 \left(X^{-p/D_k}+X^{-k}+q^{-1}+\frac{q}{HX^k}\right).
\end{equation}
In particular, the choice $p=D_k$ gives the form of Theorem~\ref{thm:poly} for monomials with the new reciprocal exponent.
\end{corollary}

\begin{proof}
Suppose $q\leqslant HX^k$, as the other case is trivial. It suffices in \eqref{inv} to count multipliers with $R_X(\ell\alpha)\leqslant X^{k/D_k}$, since larger values can be absorbed into the first term. For $1\leqslant Y\leqslant 2X^{k/D_k}$, each occurrence of $R_X(\ell\alpha)\leqslant Y$ gives an integer $m=r\ell\leqslant HY$ with $\|m\alpha\|\leqslant Y/X^k$, with at most $\tau(m)$ choices per $m$. By the reciprocal-sum estimate of \cite[Lemma~2.2]{Vau1997} with length $HY$ and cutoff $X^k/Y$, the count is
\[
 \ll (HX)^\eta HY\left(q^{-1}+YX^{-k}+\frac{q}{HX^k}\right)
\]
for any $\eta>0$, absorbing divisors and logarithms. On a dyadic interval $Y/2<R_X(\ell\alpha)\leqslant Y$ we multiply this bound by $O(Y^{-p/k})$. Since $p\geqslant 2k$, both remaining powers of $Y$ have nonpositive exponents and the sum over these intervals costs at most a further logarithm. The $X^{-k}$ term comes from the factor $YX^{-k}$ in the count, and is absorbed by $X^{-p/D_k}$ whenever $p\leqslant kD_k$. Taking all auxiliary losses sufficiently small proves \eqref{mult}.
\end{proof}

\begin{corollary}\label{cor:allmult}
Assume $(V)$, let $k\geqslant 5$ and let $\varphi$ be a real polynomial of degree $k$ with leading coefficient $\alpha$. Put $V_k=k(k+1)^2/(2k+1)$. Then, under the hypothesis \eqref{approx}, one has for $H\geqslant 1$ and $X\geqslant 1$ the bound
\begin{equation}\label{allmult}
 \sum_{1\leqslant\ell\leqslant H}\left|\sum_{1\leqslant x\leqslant X} e(\ell\varphi(x))\right|^{V_k}
 \ll_{k,\varepsilon}(HX)^\varepsilon H X^{V_k}
 \left(q^{-1}+X^{-1}+\frac{q}{HX^k}\right).
\end{equation}

For $k\geqslant 6$ the same assertion holds with $U_k$ in place of $V_k$ independently of $(V)$ and Theorem~\ref{thm:BL}, provided that the degree of $\varphi(x)-\alpha x^k$ is at most $\lfloor J/2\rfloor$ for the choice of $J$ that attains the maximum in \eqref{eq:U}.
\end{corollary}
\begin{proof}
The pointwise bound in \eqref{eq:weylstrip} implies that the summand divided by $X^{V_k}$ is
\[
 O_{k,\eta}\bigl(X^\eta(X^{-1}+R_X(\ell\alpha)^{-1})\bigr).
\]
We may suppose once more that $q\leqslant HX^k$, and it remains to consider the multipliers for which $R_X(\ell\alpha)\leqslant X$. The counting argument in the proof of Corollary~\ref{cor:mult} applies throughout the range $1\leqslant Y\leqslant 2X$. Multiplying that count by $2/Y$ for the dyadic interval $Y/2<R_X(\ell\alpha)\leqslant Y$ gives the required bound, since $YX^{-k}\ll X^{-1}$. The proof is identical for the other exponents.
\end{proof}

The following consequence of the estimate with a free choice of denominator is useful when one wishes to avoid a separate analysis of the major arcs in the fractional parts problem. In particular, in this corollary one may use $U_k$ without appealing to Theorem~\ref{thm:BL} or to $(V)$.
\begin{corollary}\label{cor:frac}
For $k\geqslant 5$, uniformly in real $\alpha$, one has
\[
 \min_{1\leqslant n\leqslant X}\|\alpha n^k\|\ll_{k,\varepsilon} X^{-1/D_k+\varepsilon}.
\]
\end{corollary}
\begin{proof}
With $0<\varepsilon<1/D_k$ and $X$ sufficiently large we put $H=\lfloor X^{1/D_k-\varepsilon}\rfloor$, and suppose that $\|\alpha x^k\|\geqslant H^{-1}$ for all integers $1\leqslant x\leqslant X$. From the Fej\'er kernel
\[
 \mathcal{K}_H(u)=H^{-1}\left|\sum_{j=0}^{H-1}e(ju)\right|^2
\]
we form the trigonometric polynomial
\[
 P_H(u)=\left(\cos(2\pi u)-\cos(2\pi/H)\right)\mathcal{K}_H(u)^2
\]
which is nonpositive whenever $\|u\|\geqslant 1/H$. We show that the constant term of $P_H$ is $\gg H^{-1}$, whilst every Fourier coefficient is $O(H^{-1})$. Indeed, on writing $w_j=(1-|j|/H)_+$ we obtain
\[
 \int_{\mathbb{T}}\mathcal{K}_H^2=\sum_j w_j^2=\frac{2H^2+1}{3H},\quad
 \int_{\mathbb{T}}(1-\cos(2\pi u))\mathcal{K}_H^2
 =\frac12\sum_j(w_{j+1}-w_j)^2=\frac1H.
\]
These identities give the first assertion for large $H$, and the second follows from the bound $\int_{\mathbb{T}}|P_H|\ll H^{-1}$. Summing over $u=\alpha x^k$ thus gives
\[
 \sum_{\ell\leqslant 2H}|f_k(\ell\alpha;X)|\gg X.
\]
There is consequently an integer $1\leqslant\ell\leqslant 2H$ for which $|f_k(\ell\alpha;X)|\gg X/H$. On applying \eqref{inv} with $\eta<\varepsilon/2$ in place of $\varepsilon$, we see that the first term is $o(X/H)$, and hence there is an integer $r\geqslant 1$ with
\[
 r+X^k\|r\ell\alpha\|\ll (HX^\eta)^k .
\]
For $n=r\ell$ this gives $n\ll X^{(k+1)/D_k}$ and
\[
 \|\alpha n^k\|\leqslant n^{k-1}\|r\ell\alpha\|
 \ll X^{-k+(k^2+k-1)/D_k}=o(H^{-1}).
\]
Since $D_k>k+1$, also $1\leqslant n\leqslant X$ for large $X$, a contradiction.
\end{proof}

With $D_k=U_k$, Corollary~\ref{cor:frac} gives the localised exponent $1/U_k$ for small fractional parts of $\alpha n^k$ without appeal to Theorem~\ref{thm:BL} or to $(V)$. For $6\leqslant k\leqslant 17$ this exponent is larger than those previously available without these inputs, as surveyed in \cite[\S1]{DWfrac}, namely the exponent $1/(k(k-1))$ of \cite[Theorem~2(a)]{Bak2016} when $k\leqslant 9$, and the exponents of \cite[Theorem~5.1]{BW2025} when $10\leqslant k\leqslant 17$. For example, when $k=12$ the reciprocal of our exponent is $U_{12}=1677/19<88.3$, whereas that of the exponent of \cite{BW2025} is about $113.28$. Under Theorem~\ref{thm:BL} the exponents obtained in \cite{DWfrac} are considerably larger.

\section{Quadratic irrational leading coefficients}\label{sec:hb}

We turn now to the question of what may be gained when one has some control over the prime factors of the denominator in a rational approximation to the leading coefficient. The estimates that we develop in \S\S\ref{sec:hb}--\ref{sec:hbairy} are independent of the counting arguments above. Apart from the results of \S\ref{sec:hbfactors}, they concern a fixed real quadratic irrational $\alpha$, and the implicit constants are permitted to depend on $\alpha$. In particular the improvements in degree five obtained in this way do not yield a larger admissible exponent in the sense of \eqref{weyl}.

One might hope to improve the exponent $1/12$ in degree five by applying the estimates of Heath-Brown for sums of lower degree. His estimate for the quartic sum \cite[Theorem~1]{HBfour} gives a saving of $1/6$, and his estimate for the cubic sum \cite[Theorem~1]{HBthree}, conditional on the $abc$ conjecture, gives a saving of $2/7$. Even were these estimates available uniformly for the sums arising from one or two applications of Weyl differencing, the corresponding savings in degree five would be only $1/12$ and $1/14$, respectively. We shall choose all the differencing steps with reference to a single rational approximation to the coefficient of the original sum.

In \cite[\S5]{HBfour}, Heath-Brown attributes to Ping Xi the observation that, on assuming the $abc$ conjecture, one may obtain the saving $(2s-k)/(2(2^s-2))$ for a quadratic irrational. We begin by obtaining the corresponding savings unconditionally for $4\leqslant k\leqslant 9$, and give stronger estimates under the same additional hypothesis. Throughout these sections a saving of $\sigma$ signifies an estimate of order $X^{1-\sigma+\varepsilon}$ for each $\varepsilon>0$. When we invoke the $abc$ conjecture we use the usual inequality over $\mathbb{Q}$, according to which, for positive coprime integers $a$ and $b$ with $a+b=c$, one has
\[
 c\ll_\varepsilon \left(\prod_{p\mid abc}p\right)^{1+\varepsilon}.
\]

\begin{theorem}\label{th:hb}
Let $4\leqslant k\leqslant 9$, and let $\alpha$ be a fixed real quadratic irrational. For the estimates on the right of the following table we assume the $abc$ conjecture over $\mathbb{Q}$. Let the triple $(r,\sigma_0,\rho)$ be given by either half of the table
\[
\begin{array}{c|ccc|ccccc}
 &\multicolumn{3}{c|}{\text{Unconditional}}&
 \multicolumn{5}{c}{\text{With }abc}\\
 k&r&\sigma_0&\rho&r&j&b&\sigma_0&\rho\\ \hline
 4&1&1/6&2/13&1&3&0&7/41&4/25\\
 5&2&3/28&3/29&1&1&2&5/44&5/46\\
 6&2&1/14&2/29&2&2&2&9/119&12/163\\
 7&3&1/20&3/61&2&1&2&5/96&5/98\\
 8&3&1/30&2/61&3&2&3&41/1143&164/4629\\
 9&4&3/124&3/125&3&1&3&1/40&11/444
\end{array}
\]
For $0\leqslant t\leqslant\rho$ put $\sigma=(1-t/\rho)\sigma_0+t$.
Uniformly for integers $1\leqslant\ell\leqslant X^t$ and arbitrary real polynomials
$P$ of degree at most $r+1$, one has
\begin{equation}\label{eq:hbsum}
 \left|\sum_{1\leqslant n\leqslant X} e(\ell\alpha n^k+P(n))\right|
 \ll_{\alpha,\varepsilon} X^{1-\sigma+\varepsilon}.
\end{equation}
In particular, uniformly in these lower coefficients, including a constant shift, one has
\begin{equation}\label{eq:hbfrac}
 \min_{X/2<n\leqslant X}\|\alpha n^k+P(n)\|
 \ll_{\alpha,\varepsilon}X^{-\rho+\varepsilon}\qquad (X\geqslant 2).
\end{equation}
\end{theorem}

The parameters $j$ and $b$ record the numbers of differencing steps used after the first and second Fourier transformations, respectively. Observe that in degree five we may take $P$ to be cubic in the unconditional estimate, whereas in the stronger conditional estimate we require $P$ to have degree at most two.

Before embarking on the proof, we indicate how we shall modify the argument in the succeeding sections. In \S\ref{sec:hbfactors} we isolate the conditions on a rational approximation that suffice for an improvement in degree five for general real $\alpha$. Returning to quadratic irrationals, we obtain in \S\ref{sec:hbcubic} the saving $2/7$ in degree three without the $abc$ conjecture, by averaging a complete sum over the two differencing steps. In \S\ref{sec:hbsmall} we give further conditional estimates in degrees three and four. The treatment of an arbitrary quadratic term in the cubic sum in \S\ref{sec:hbtwists} enables us to admit all the lower terms in degrees four and five in \S\ref{sec:hbany}. Finally, in \S\ref{sec:hbairy} we return to the polynomials of Theorem~\ref{th:hb} and improve the unconditional estimates for $k=4$ and $5$.

\subsection*{The denominator and the first differences}

We use Heath-Brown's approximation theorem
\cite[Theorem~3]{HBfour}, with the prime-power refinement stated
after \cite[Theorem~3]{HBthree} and in \cite[Lemma~2.1]{HBFlores}.
Given $Q=X^{(k+t)/2}$ and an arbitrarily small fixed $\delta>0$,
there is a reduced $a/q$ with
\[
 q\asymp_{\alpha,\delta}Q,\qquad |\alpha-a/q|\ll_{\alpha,\delta}Q^{-2},
 \qquad p^v\leqslant X^\delta\quad(p^v\parallel q).
\]
Under $abc$ one can also require that the product of $p^v\parallel q$
with $v\geqslant 2$ be at most $X^\delta$, as in the final proof of
\cite{HBthree}. Indeed, the Pell approximation $u^2-Dv^2=1$
used there has $u\asymp v$, and if $v_0$ is the squarefull part of
$v$, then the radical of $u^2Dv^2$ is $\ll_D uv/\sqrt{v_0}$.
The $abc$ conjecture therefore gives $v_0\ll_{D,\eta}v^\eta$ for every $\eta>0$, and in passing from $\sqrt D$ to $(f+g\sqrt D)/c_0$ we alter the reduced denominator by at most a bounded factor.

On writing $\ell a/q=a'/q'$ in lowest terms we obtain
\[
 X^{(k-t)/2}\ll q'\ll X^{(k+t)/2},\qquad
 X^k|\ell\alpha-a'/q'|\ll 1 .
\]
It therefore suffices, by partial summation, to estimate the sum with $a'/q'$ in place of $\ell\alpha$, uniformly over subintervals of $[1,X]$. We obtain in this way the estimates of \eqref{eq:hbsum} on any such interval.

In what follows we choose $\delta$ sufficiently small in terms of $\varepsilon$ and specify the sizes of the factors in our decomposition up to factors of $X^{O(\delta)}$. For sufficiently large $X$ this convention allows us to absorb fixed constants, as well as a bounded number of divisor functions and powers of the logarithm, into $X^{O(\delta)}$.
It will be convenient to use the parameters
\[
 d=k-r,\quad w=2^r\sigma,\qquad
 c=(k+t)/2-r+(2^{r+1}-2)\sigma .
\]
We factor $q'=A_1\cdots A_r C$ into pairwise coprime blocks, with
\begin{equation}\label{eq:hbblocks}
 C=X^{c+O(\delta)},\qquad
 A_i=X^{1-2^i\sigma+O(\delta)}\ (2\leqslant i\leqslant r),\qquad
 A_1\leqslant X^{1-2\sigma+O(\delta)}.
\end{equation}
All prime factors of $C$ can be required to exceed a fixed constant
larger than $k$, and under $abc$ we take $C$ squarefree. We can
subdivide $C$ further into a fixed number of blocks of any prescribed
positive exponents summing to $c$, up to the same losses.
Indeed, we reserve the excluded prime powers for $A_1$, the product of these powers being at most
$X^{O(\delta)}$, and form the remaining blocks by successively adjoining whole
prime powers. The residual exponent for $A_1$ is at least
$1-2\sigma-t-O(\delta)>0$ for all the choices in Theorem~\ref{th:hb}.

For $1\leqslant i\leqslant r$ we take $H_i=\lfloor X/(2A_i)\rfloor$, and we write $\operatorname*{Av}_{\mathbf{h}}$ for the average over the integers $h_i$ with $1\leqslant h_i\leqslant H_i$. We use centred differences, and for this purpose we put
\[
 f(n)=a'n^k/q'+P(n),\qquad
 \Delta_u f(n)=f(n+u)-f(n-u).
\]
Then for any interval $I\subset [1,X]$ the $q$-analogue of van der Corput differencing gives
\begin{align}
 \left|X^{-1}\sum_{n\in I}e(f(n))\right|^{2^r}
 &\ll \sum_{i=1}^r H_i^{-2^{r-i}}
       +X^{-1}\operatorname*{Av}_{\mathbf{h}}|T(\mathbf{h})|,\label{eq:hbvdC}\\
 T(\mathbf{h})&=\sum_{n\in I_{\mathbf{h}}}
   e(\Delta_{A_1h_1}\cdots\Delta_{A_rh_r} f(n)).\notag
\end{align}
Indeed, we average over the shifts $2A_i h_i$ and apply Cauchy's inequality in the variable $n$ as in \cite[Lemma~1]{HBfour}. At each stage the pairs of equal shifts contribute $O(H_i^{-1})$ after normalisation. For each pair of unequal shifts we translate the variable to their midpoint, so that the normalised triangular weights are bounded by one. On repeating this argument we apply Cauchy's inequality to each of the preceding averages, and the intervals $I_{\mathbf{h}}$ that occur all have length at most $X$.
Since the first term on the right of \eqref{eq:hbvdC} is $\ll X^{-w+O(\delta)}$, it remains to obtain an average $\ll X^{1-w+O(\delta)}$ for $|T(\mathbf{h})|$.

In order to describe the polynomial resulting from these differences we write
\[
 S=\sum_{i=1}^r (A_i h_i)^2,\qquad
 W=2^r(k!/d!)a'\prod_{i=1}^r h_i,\qquad
 D_0=(W,C),\qquad R=C/D_0 .
\]
In estimating the contribution of the common factors we shall repeatedly use the inequality
\begin{equation}\label{eq:hbgcd}
 \operatorname*{Av}_{\mathbf{h}} D_0\ll X^{O(\delta)} ,
\end{equation}
since $(W,C)\leqslant\prod_i(h_i,C)$ and
$H^{-1}\sum_{h\leqslant H}(h,C)\leqslant\sum_{u\mid C}1$.
Expansion of the centred differences shows that the contribution
from $a'n^k/q'$ is an integral polynomial modulo $R$, divided by $R$,
of degree $d$ with leading coefficient $W/D_0$ coprime to $R$
when $R>1$. This follows on observing that, before reduction modulo $C$, every coefficient is a multiple of $\prod h_i$. The coefficient of the next power, namely $n^{d-2}$, is $d(d-1)S/6$ times the leading coefficient, and the differences reduce $P$ to a polynomial of degree at most one. Throughout the argument we take the arithmetic phase in a sum of modulus one to be constant.

\subsection*{Completion at arbitrary prime powers}

In this subsection we suppose that all the prime factors of the modulus exceed $k$. We put $e_R(v)=e(v/R)$, and for each polynomial $F\in\mathbb{Z}[n]$ with leading coefficient prime to $R$ we write
\[
 B_F(m;R)=\sum_{n\bmod R} e_R(F(n)+mn).
\]

\begin{lemma}\label{lem:hbcompletion}
Suppose that $3\leqslant d=\deg F\leqslant 5$. Then for every real number $\gamma$ and every interval $I$ of length at most $X$ we have
\begin{equation}\label{eq:hbinc}
 \left|\sum_{n\in I}e_R(F(n))e(\gamma n)\right|
 \ll_{\delta} R^\delta\left(\sqrt R+X R^{-1/d}\right).
\end{equation}
When $d\in\{4,5\}$ and one has $F(n)=u(n^d+Tn^{d-2})$ modulo $R$ with $(u,R)=1$, up to terms of degree at most one,
one may replace $R^{-1/d}$ by
$R^{-1/3}(R,T)^{(d-3)/6}$.
\end{lemma}

\begin{proof}
First suppose that $|B_F(m;R)|\ll_{\eta} R^{1/2+\eta} U$
for all $m$, with $U\geqslant 1$.
We claim that, for every interval $J$ containing $M\geqslant 1$ integers, one has
\begin{equation}\label{eq:hbmavg}
 \sum_{m\in J}|B_F(m;R)|\ll_{\eta} R^{1/2+O(\eta)}(M+U).
\end{equation}
For each prime power $p^a\parallel R$ we work over $\overline{\mathbb{Q}}_p$ with the normalised valuation given by $v_p(p)=1$, and we put
\[
 \lambda=\max_{F'(z)+m=0}v_p(F''(z)),\qquad
 t_p=\min(a,\lceil\lambda\rceil),
\]
where we take $t_p=a$ in the case of a repeated root. All the roots in question are integral at $p$. When the roots are simple, the theorem of Loxton and Vaughan \cite[Theorem~1]{HBLV} gives a bound for the complete sum at $p^a$ of $(d-1)p^{a/2+\lambda/2}$, and when $t_p=a$ we may use the trivial bound. The multiplication of the phase by a unit in the Chinese remainder theorem leaves all these valuations unchanged.
Let $z$ be a root at which the maximum is attained, and amongst the roots $\xi$ of $F''$ choose one for which $v_p(z-\xi)$ is largest. We then have
\[
 v_p(m+F'(\xi))=v_p(F'(\xi)-F'(z))\geqslant\lambda.
\]
For $z\ne\xi$ this follows by integrating the product of the linear
factors of $F''(z+v)$ from $0$ to $\xi-z$. In each factor, replacing
$z-\xi_i$ by $\xi-z$ cannot decrease its valuation, and the
denominators arising in the integration are units. The assertion is immediate in the remaining case $z=\xi$.
Thus for specified $t_p$, the integer $m$ lies in at most $d-2$ classes modulo
$p^{t_p}$, since two integers in the same $p$-adic ball differ by a
multiple of $p^{t_p}$. We group the integers under consideration according to the value of $L=\prod_{p\mid R}p^{t_p}$. There are $\ll R^\eta(M/L+1)$ possible values of $m$ in each group, and since the corresponding complete sums are $\ll R^{1/2+\eta}\min(\sqrt L,U)$, on summing over $L\mid R$ we obtain \eqref{eq:hbmavg}.
Fourier inversion gives weights bounded by
$\min(X/R,1/|m-m_0|)$, up to a constant, with $m_0$ a nearest
integer to $R\gamma$ and distances taken modulo $R$.
We apply \eqref{eq:hbmavg} on dyadic intervals about $m_0$, estimating the central term separately, and obtain an upper bound $\ll R^{O(\eta)}(\sqrt R+XU/\sqrt R)$. Since only $O(\log(2R))$ intervals are required, we may take $\eta$ sufficiently small to absorb the logarithmic factor.

We next establish the bounds for the complete sums that determine our two choices of $U$.
If $G$ is a polynomial of degree at most $d<p$ whose reduction
is nonconstant, and the roots of $G'$ modulo $p$ have multiplicity
at most $m_*$ with $m_*\geqslant 1$, its normalised complete sum at $p^a$
is at most
\begin{equation}\label{eq:hbcritical}
 (\deg(G\bmod p)-1)p^{-a/(m_*+1)}
\end{equation}
in modulus. When $a=1$ this is a consequence of Weil's bound \cite[(5)]{HBLV}, and when $a\geqslant 2$ we see by summing over translates by $p^{a-1}$ that the noncritical classes make no contribution. At a critical residue $z$ of multiplicity
$e_z$, the common valuation $\nu$ of the coefficients of
$G(z+py)-G(z)$, meaning their minimum, is at most $e_z+1$.
The contribution from this residue has modulus at most $p^{-1}$ when $a\leqslant\nu$. In the remaining case we apply the induction hypothesis to the polynomial obtained after division by $p^\nu$, whose reduction has degree at most $\nu$. On including the factor $p^{-1}$ we obtain a bound of $e_zp^{-a/(m_*+1)}$ in both cases, and on summing over $z$ we obtain \eqref{eq:hbcritical}.
Taking $m_*=d-1$ and multiplying the prime-power bounds gives
$U=R^{1/2-1/d}$.

For the more precise estimate we put $v=v_p(T)$. When $v\geqslant 2a/d$ the argument just given yields a bound of $O_d(p^{-a/3+(d-3)v/6})$ for the normalised sum, where $v$ is truncated at $a$. In the remaining case we put $l=\lceil v/2\rceil$, and for each $0\leqslant s<l$ we make the substitution $n=p^s y$ with $y$ a unit.
The non-linear terms have common valuation $ds<a$, with reduction
a nonzero multiple of $y^d$ after division.
If the linear term has smaller valuation, we divide by that smaller
power instead and the reduction is linear.
In either case all critical points on the units are simple,
so the normalised contribution is
\[
 \ll_d p^{-s-(a-ds)/2}\leqslant p^{-a/3+(d-3)v/6}.
\]
For modulus $p$ it suffices to remove the term at zero in Weil's estimate, and for higher powers we restrict the first step of the preceding induction to the unit classes. In the remaining sum, over $p^l\mid n$, we substitute $n=p^l y$, so that the common valuation of the non-linear terms is $B=(d-2)l+v$.
After division by $p^B$ the reduction, if the linear term allows
this division, has derivative of root multiplicity at most two.
Indeed its non-linear part is either a unit times $y^{d-2}$ or
$u(y^d+T' y^{d-2})$ with $T'$ a unit.
In the latter case the second derivative has only simple zeros
for $d\in\{4,5\}$. A smaller valuation of the linear term gives a linear
reduction instead. By \eqref{eq:hbcritical} the contribution is
\[
 \ll_d p^{-l-(a-B)/3}\leqslant p^{-a/3+(d-3)v/6},
\]
using the trivial estimate $p^{-l}$ if $B\geqslant a$.
Summing over $s$ and multiplying over prime powers now gives
$U=R^{1/6}(R,T)^{(d-3)/6}$, with the divisor losses included in
$R^\eta$. This proves the lemma.
\end{proof}

\subsection*{The unconditional averages}

For the parameters in the left-hand half of the table in Theorem~\ref{th:hb} one has
\[
 \sigma=\frac{2r+4-k-t}{2(2^{r+2}-2)},\qquad c=2-2w.
\]
In averaging over the last of the differencing steps we use $G=H_r\gg X^{w-O(\delta)}$ and write $g=h_r$.
In degree four Lemma~\ref{lem:hbcompletion} with $d=3$ and
\eqref{eq:hbgcd} already give the desired average, since $c/3\geqslant w$.

For later use, a quadratic polynomial with leading coefficient $a_2$
has at most
\begin{equation}\label{eq:hbroot}
 \ll_\delta L^\delta\left(1+J\sqrt{(a_2,L)/L}\right)
\end{equation}
zeros modulo $L$ in an interval of $J$ consecutive integers.
Indeed, for each prime power $p^s\parallel L$ let $v=\min(s,v_p(a_2))$. Then the roots lie in at most two residue classes modulo $p^{\lceil(s-v)/2\rceil}$.
For if there were three roots in distinct classes, we could recover the leading coefficient by Lagrange interpolation at these roots. The valuation of each term in this expression would be strictly greater than $v$ when $v<s$, which is impossible. Combining these estimates by means of the Chinese remainder theorem gives \eqref{eq:hbroot}.

We consider first the cases $6\leqslant k\leqslant 9$, in which $d=4$ or $5$, and we put $E=(C,\prod_{i<r}h_i)$, with $a_*=(d-3)/6$ and $v_*=1/3-1/d$. We may apply Lemma~\ref{lem:hbcompletion} with
$T=d(d-1)S/6$ interpreted modulo $R$. Thus, on writing $B=(g,C)$, we obtain
\[
 |T(\mathbf{h})|\ll X^{O(\delta)}
 \left(\sqrt C+XC^{-1/3}
 \min\big((EB)^{1/3}(C,S)^{a_*},(EB)^{1/d} C^{v_*}\big)\right).
\]
For a fixed $B\mid C$ write $g=Bj'$ with $1\leqslant j'\leqslant J=\lfloor G/B\rfloor$,
omitting empty ranges. For each $L=(C,S)$ the density of these $j'$
is $\ll X^{O(\delta)}(\min(1,B/\sqrt L)+1/J)$
by \eqref{eq:hbroot} and $(A_r,C)=1$.
For the first term of the density estimate we use
$L^{a_*}\min(1,B/\sqrt L)\leqslant B^{2a_*}$ and for the other term we use the second bound in the minimum. After multiplying by $J/G$ the
contribution to the average of the minimum for this pair $(B,L)$ is
\[
 \ll X^{O(\delta)}
 \left(E^{1/3}B^{-2/3+2a_*}
   + E^{1/d} C^{v_*}G^{1/d-1}\right).
\]
Here $-2/3+2a_*\leqslant 0$ and
$w\geqslant c(d-3)/(3(d-1))$ for $6\leqslant k\leqslant 9$ in the left-hand half of Theorem~\ref{th:hb}, so that
$C^{v_*}G^{1/d-1}\ll X^{O(\delta)}$. Summing over divisors
and averaging $E$ as in \eqref{eq:hbgcd} proves the required estimate,
since $c/3\geqslant w$.

For $k=5$ the inner phase, up to a constant, is
\[
 \frac{Wn^3+V(g)n}{C}+\gamma_h g n,\qquad
 W=80a'hg,\quad V(g)=W(A_1^2h^2+A_2^2g^2),\quad h=h_1,
\]
where the real number $\gamma_h$ arises from the cubic term of $P$. In this instance we complete the sum modulo $C$ before cancelling common factors. For each integer $m$ we put
\[
 m_0(g)=\lfloor C\gamma_h g\rfloor,\qquad
 L=(C,V(g)+m_0(g)+m).
\]
The complete sum with the coefficients $W$ and $V(g)+m_0(g)+m$ vanishes unless $D_0$ divides $m_0(g)+m$. When this divisibility condition holds we may reduce the modulus by $D_0$, and the cubic estimate \cite[(1)]{HBthree} of Loxton and Vaughan, together with \eqref{eq:hbcritical}, shows that the absolute value of this sum is
\begin{equation}\label{eq:hbcub}
 \ll X^{O(\delta)}\sqrt C
 \min\big((D_0 L)^{1/4},D_0^{1/3} C^{1/6}\big).
\end{equation}
As before, we write $E=(h,C)$ and $B=(g,C)$, with $g=Bj'$. For fixed values of $(h,m,B)$ the proportion of these integers giving a specified value of $L$ is
\begin{equation}\label{eq:hbdensity}
 \ll X^{O(\delta)}
   \left((EB^3/L)^{1/4}+J^{-1/2}\right).
\end{equation}
In order to see this, we square the number of solutions and group the pairs of distinct solutions by their positive difference $v$. Since the difference of the integral parts takes at most two values for each $v$, we are left in each case with a quadratic congruence having leading coefficient $240va'hA_2^2B^3$. On applying \eqref{eq:hbroot} and making use of the bound
\[
 \sum_{v\leqslant J}(v,L)^{1/2}\leqslant J\sum_{u\mid L}1,
\]
we obtain $O(X^{O(\delta)}(J+J^2(EB^3/L)^{1/2}))$ as an upper bound for the square of the number of solutions, which establishes \eqref{eq:hbdensity}.
We apply the two bounds in \eqref{eq:hbcub} to the two terms of \eqref{eq:hbdensity}, respectively. Since $D_0\leqslant EB$, multiplying by
$J/G$ gives a contribution to the average of the minimum of at most
\[
 X^{O(\delta)}\left(E^{1/2}
  + E^{1/3}B^{-1/6} C^{1/6}G^{-1/2}\right).
\]
Here $w\geqslant c/3$ and hence $G\gg C^{1/3}X^{-O(\delta)}$. On summing over $B$ and $L$ and averaging over $h$, we therefore find that the mean of the absolute values of the complete sums is $\ll X^{O(\delta)}\sqrt C$, uniformly in the offset $m$. The weights in the Fourier inversion are bounded
by $O(X/C)$ for $|m|\leqslant 1$ and $O(1/|m|)$ for $2\leqslant|m|\leqslant C/2$ when the representatives are centred at $m_0(g)$. Thus we obtain for the mean of $|T(\mathbf{h})|$ the bound $\ll X^{O(\delta)}(\sqrt C+X/\sqrt C)$. Since $c=2-2w\geqslant 1$, this completes the proof of the unconditional assertion of \eqref{eq:hbsum} by an application of \eqref{eq:hbvdC}.

\subsection*{A second Fourier transformation under the abc conjecture}

We turn next to the estimates in the right-hand half of the table in Theorem~\ref{th:hb}. References to Wu and Xi \cite{HBWX} use their arXiv version~5.
For a periodic function $K$ modulo $M$ we define the normalised Fourier transform by
\[
 \widehat K(m)=M^{-1/2}\sum_{n\bmod M} K(n)e_M(mn).
\]
For $N\geqslant 1$ and any interval $I$ of at most $N$ integers one has
\begin{equation}\label{eq:hbdual}
 \sup_{\gamma\in\mathbb{R}}\left|\sum_{n\in I}K(n)e(\gamma n)\right|
 \ll\frac{N\log(2M)}{\sqrt M}
 \sup_{J,\nu}\left|\sum_{m\in J}\widehat K(m)e(\nu m)\right|,
\end{equation}
where $J$ has at most $1+M/N$ integers and $\nu$ is real.
Indeed, we use Fourier inversion and translate $I$ to start at one,
absorbing a linear twist on the dual side. We group the frequencies
by distance from $M\gamma$ modulo $M$ into consecutive blocks of
length $\max(1,\lfloor M/N\rfloor)$ on either side.
Numbering these blocks from zero, we find that the sum of the supremum and the total variation of the geometric sum on the $i$th block is $\ll N/(1+i)$.
For blocks of length at least two this follows by differentiating
the geometric series quotient away from the centre, and using the
trivial derivative bound $O(N^2/M)$ at the centre. We now obtain \eqref{eq:hbdual} by partial summation over the individual blocks.

We give the details of the iteration underlying
\cite[Proposition~4.1]{HBWX} to track the primes discarded at each
stage. In the terminology of \cite[Definition~2.4]{HBWX},
an irreducible local factor is $l$-amiable when it is not geometrically
an Artin--Schreier sheaf of a polynomial of degree at most $l$.
Let $p$ be a prime divisor of $R$, and let $F$ be the polynomial of degree $d$ in the
arithmetic part of $T(\mathbf{h})$ modulo $p$, incorporating the local
unit from the Chinese remainder theorem. Its normalised Fourier
transform, that of $e_p(F(n))$, is an Airy trace function.
The sheaf is lisse on the affine line, geometrically irreducible
of rank $d-1\geqslant 2$, with unique slope $d/(d-1)$ at infinity, by
\cite[\S7.12 and Theorem~7.4.1]{HBKatz}, as also used in
\cite[Lemmas~2.2, 2.3 and B.5]{HBWX}. Dilations by local units have no
effect on these properties. Thus the first transform is
$l$-amiable for every fixed $l$ and its Fourier transform is
$1$-amiable.

We take $j$ differences of the first transform
before applying Fourier transformation a second time. At each admissible local shift $u$,
the product $K(n+u)\overline{K(n)}$ decomposes by
\cite[Lemma~2.1]{HBWX} into a bounded sum of trace functions, reducing
the available order of amiability by at most one. It therefore suffices to start
with order $j+1$. The shift is admissible if it is nonzero and
the two factors have disjoint finite singular sets over the
algebraic closure. This excludes only a bounded number of classes,
and ensures that the tensor product is already a middle extension,
as in \cite[proof of Lemma~B.6]{HBWX}.
At each step we use the geometrically isotypic summands as in
\cite[Remark~3]{HBWX}, taking absolute values and summing over
the choices of summands before the next shift. The number of choices in this procedure is
$X^{O(\delta)}$ by the divisor bound.
Throughout these first $j$ differences the sheaves remain lisse on
the affine line since the original factors are lisse there.
Their slopes at infinity remain at most $d/(d-1)$.
Indeed translations preserve the upper ramification filtration
at infinity, and duals, tensors and constituents preserve the
property that all higher ramification groups above this bound act
trivially. All conductors are bounded in terms of the parameters of Theorem~\ref{th:hb},
so the lower bound on the primes in $C$ may be chosen large enough
at the outset.

After these $j$ differences, the Fourier transform of each summand
is compositely $(d-1)$-amiable. To see this, Fourier inversion and
\cite[Lemma~2.2]{HBWX} give the Fourier sheaf property, excluding
constant and linear Artin--Schreier constituents. A constituent
of polynomial degree $2\leqslant m\leqslant d-1$ would, on taking the inverse
transform, give a constituent of slope
$m/(m-1)>d/(d-1)$ by the same local Fourier formula, contrary to the bound for the slopes just established. The reverse transform is $1$-amiable by construction, and so we may take $b$ further differences at admissible shifts, since $b+1\leqslant d-1$ for all the conditional estimates of Theorem~\ref{th:hb}. At the last stage \cite[Proposition~2.1]{HBWX} gives a bound for the normalised Fourier transform at each prime by a constant.

\subsection*{The choice of the factors on the Fourier side}

In order to specify the sizes of the factors after the first transformation, we put
\[
 x=c-1,\qquad \eta=c/2-1+w,\qquad
 y=c-jx+(2^{j+1}-2)\eta,\qquad z=y-x.
\]
For $k\geqslant 5$ put $\xi=((b+2)z-y)/(2^{b+2}-2)$, and put $\xi=0$
for $k=4$. The identities and inequalities needed are
\begin{equation}\label{eq:hbparam}
 \begin{gathered}
 \eta>0,\quad x-2^j\eta=y/2-\xi>0,\quad z>0,\\
 \xi>0,\quad z\geqslant 2^{b+1}\xi\qquad(k\geqslant 5).
 \end{gathered}
\end{equation}
It suffices to check these relations by substitution at $t=0$ and at $t=\rho$, since the expressions in question are affine functions of $t$. For example, when $k=5$ and $t=0$ we have $(c,x,\eta,y,z,\xi)=(19/11,8/11,1/11,13/11,5/11,1/22)$, and for $k=5$ and $t=5/46$ the corresponding parameters are $(163/92,71/92,19/184,111/92,10/23,7/184)$.

The factorisation in \eqref{eq:hbblocks} now permits us to write $C=U_1\cdots U_j V$, where the factors have sizes
\[
 U_i=X^{x-2^i\eta+O(\delta)},\qquad V=X^{y+O(\delta)} .
\]
When $k\geqslant 5$ we further decompose $V=V_1\cdots V_b V_0$ into factors satisfying
\[
 V_i=X^{z-2^i\xi+O(\delta)}\quad(1\leqslant i\leqslant b),
 \qquad V_0=X^{2z-2^{b+1}\xi+O(\delta)} .
\]
The exponents sum to $y$ by the definition of $\xi$.

We apply \eqref{eq:hbdual} for the first time with $M=R=C/D_0$ and $N=X$. The resulting Airy sum extends over at most $X^{x+O(\delta)}$ terms, and we shall show that it is
\begin{equation}\label{eq:hbairy}
 \ll X^{x-\eta+O(\delta)}D_0^{1/2}.
\end{equation}
The following induction deals with both groups of differences,
including primes at which finite singular sets meet.

Consider $s$ successive differences at scale $X^u$ with gain $v$,
using the blocks $B_1,\ldots,B_s$ of sizes $X^{u-2^iv+O(\delta)}$
and residual block $B_0$. We write $M_i=B_{i+1}\cdots B_s B_0$ for $0\leqslant i\leqslant s$ and fix a divisor $Q_*\mid M_0$. At stage $i$ the modulus is $M_i/(Q_i E)$, where $Q_i=(M_i,Q_*)$ and $E$ is the product of the additional primes discarded in the course of differencing, with $(E,Q_i)=1$. On intervals of length at most
$1+X^{u+O(\delta)}/Q_*$, allowing arbitrary real linear twists,
the bound to propagate from $i=s$ back to $i=0$ is
\begin{equation}\label{eq:hbback}
 \ll X^{u-2^i v+O(\delta)} E^{1/2}.
\end{equation}
All assertions are for products of the local summands described above.

In deducing the estimate at stage $i-1$ from that at stage $i$, we write $E$ for the additional divisor at stage $i-1$. We average over shifts with step $B_i'=B_i/(B_i,Q_*E)$ and length $H=\lfloor X^{2^i v}\rfloor$, so that the resulting sum is supported on an interval of length at most $X^{u+O(\delta)}$.
The factor modulo $B_i'$ is unchanged by the shifts, and bounded
by $X^{O(\delta)}$, so it can be removed by Cauchy's inequality
before opening the square. The contribution of the diagonal is $\ll X^{2u+O(\delta)}/H$, and that of the remaining terms is at most $X^{u+O(\delta)}$ times the average absolute correlation for shifts $hB_i'$ with $1\leqslant h\leqslant H$. The intersection intervals arising in these correlations satisfy the original bound for the length, and the residual modulus is $M_i/(Q_i E')$ with $E'=(E,M_i)$.

Let $Z$ be the product of the primes in this residual modulus where
$hB_i'$ is inadmissible. For fixed $Z$ the Chinese remainder theorem
gives $\ll X^{O(\delta)}(1+H/Z)$ such $h$, since $B_i'$ is a unit at
each of these primes. Thus $Z>H$ occurs for $\ll X^{O(\delta)}$
shifts in all, and the trivial estimate bounds their contribution by
$\ll X^{2u+O(\delta)}/H$ in the square.
When $Z\leqslant H$, the product of the factors at the primes dividing $Z$ is periodic modulo $Z$ with supremum $\ll X^{O(\delta)}$. On expanding this product in a Fourier series we find by Parseval's identity that the sum of the absolute values of the coefficients is $\ll Z^{1/2}X^{O(\delta)}$. At all the other primes the shifts are admissible, and the decomposition described above enables us to apply the induction hypothesis to bound the correlation by
\[
 X^{u-2^iv+O(\delta)} Z^{1/2}(E'Z)^{1/2}.
\]
The counting estimate for $h$ gives a bound of $X^{O(\delta)}$ for the mean contribution of the factor $Z$ over these shifts, with normalisation by the full length of the range.
Taking square roots proves \eqref{eq:hbback} at $i-1$, even with
$E^{1/4}$ in place of $E^{1/2}$.

In applying this argument to the first group of differences we take $(s,u,v)=(j,x,\eta)$, with
$B_i=U_i$ for $i\geqslant 1$ and $B_0=V$, and with $Q_*=1$ and initial $E=D_0$.
To prove the terminal bound at $i=j$ we apply \eqref{eq:hbdual}
at modulus $M=V/E$ with $N=X^{x+O(\delta)}$.
The sum obtained after the second transformation has length at most $1+X^{z+O(\delta)}/E$, and we claim that it is
\begin{equation}\label{eq:hbsecond}
 \ll X^{z-\xi+O(\delta)}.
\end{equation}
For $k=4$ this follows from the bounded normalised Fourier transform
and $\xi=0$. For $k\geqslant 5$ we apply the induction a second time with
$(s,u,v)=(b,z,\xi)$ and $B_i=V_i$ for $0\leqslant i\leqslant b$, with
$Q_*=E$ and initial additional divisor one.
At the terminal stage let $F_*$ denote the additional divisor, so
$M'=V_0/((V_0,Q_*)F_*)$. Using \eqref{eq:hbdual} and the bounded
normalised Fourier transform, the terminal sum is
\[
 \ll X^{O(\delta)}
 \left(\sqrt{M'}+\frac{1+X^z/Q_*}{\sqrt{M'}}\right)
 \ll X^{z-2^b\xi+O(\delta)}F_*^{1/2},
\]
since $V_0=X^{2z-2^{b+1}\xi+O(\delta)}\gg X^{z-O(\delta)}$.
We thus obtain \eqref{eq:hbsecond} on applying the induction argument in reverse order through this second group of differences.
With the prefactor $N/\sqrt M$ for the second transform,
\eqref{eq:hbsecond} gives
$\ll X^{y/2-\xi+O(\delta)}E^{1/2}$, the desired terminal bound for
the first group by \eqref{eq:hbparam}. The induction with the
$U_i$ now proves \eqref{eq:hbairy}.

Inserting the estimate \eqref{eq:hbairy} into the Fourier inversion bound \eqref{eq:hbdual} we conclude that
\[
 |T(\mathbf{h})|\ll X^{1-c/2+x-\eta+O(\delta)}D_0
   =X^{1-w+O(\delta)}D_0 .
\]
Equations \eqref{eq:hbgcd} and \eqref{eq:hbvdC} prove the
conditional assertion of \eqref{eq:hbsum} upon taking $\delta$
sufficiently small.

\subsection*{The deduction for fractional parts}

We apply \eqref{eq:hbsum} with $t=\rho$ on the interval $X/2<n\leqslant X$, replacing
$P$ by $\ell P$. The Erd\H{o}s--Tur\'an discrepancy inequality
with cutoff $\lfloor X^\rho\rfloor$ gives normalised discrepancy
$\ll X^{-\rho+\varepsilon}$, absorbing a logarithm by starting with a
smaller $\varepsilon$. Hence an interval around zero of sufficiently
large constant times this length contains at least one value
modulo one. This proves \eqref{eq:hbfrac} and completes the proof
of Theorem~\ref{th:hb}.

\section{Quintic sums and the factorisation of the denominator}\label{sec:hbfactors}

For a general real number $\alpha$ we have no reason to expect the approximation afforded by Pell's equation in \S\ref{sec:hb}. We can, however, make use of a factorisation of the denominator in a given approximation. In order to do so we shorten the two ranges of differencing, and postpone the removal of the error in the approximation until both differences have been taken. The implied constants in this section are independent of $\alpha$.

\begin{theorem}\label{th:hbwindow}
Suppose that $1/12<\sigma\leqslant 1/10$, that $(a,q)=1$ and
$|\alpha-a/q|\leqslant q^{-2}$, and that $q=ABC$ in positive integers with
\[
 A\leqslant X^{1-2\sigma},\qquad B\leqslant X^{1-4\sigma},\qquad
 X^{12\sigma}\leqslant C\leqslant X^{2-8\sigma},\qquad qC\geqslant X^{3+6\sigma}.
\]
There is no coprimality condition on the factors.
For every real polynomial $P$ of degree at most three one has
\[
 \left|\sum_{1\leqslant n\leqslant X}e(\alpha n^5+P(n))\right|
   \ll_{\varepsilon}X^{1-\sigma+\varepsilon}.
\]
In particular the saving $1/11$ holds throughout
$X^{311/132}\leqslant q\leqslant X^{169/66}$ when all primes dividing $q$
are at most $X^{1/12}$.
\end{theorem}

\begin{proof}
We apply \eqref{eq:hbvdC} to the original real phase with $r=2$, with
$A_1=A$ and $A_2=B$, and with $H_1\asymp X^{2\sigma}$ and
$H_2\asymp X^{4\sigma}$, taking the lengths small enough that
$2A_iH_i\leqslant X$. With these choices the contribution of the diagonal terms to the right hand side is $O(X^{-4\sigma})$.
After the differences, the total variation of the exponential
coming from $\alpha-a/q$ is
\[
 \ll q^{-2} ABH_1H_2 X^3\ll X^{3+6\sigma}/(qC)\leqslant 1.
\]
This estimate follows on expanding the twice-differenced quintic and making use of the inequalities $Ah_1\leqslant X$ and $Bh_2\leqslant X$. We may therefore remove this exponential by partial summation, leaving a cubic polynomial with leading coefficient $80ah_1h_2/C$, an arbitrary real linear term and no quadratic term.
By \cite[Lemma~2]{HBfour} the sum over any subinterval is
$\ll R^\varepsilon(\sqrt R+XR^{-1/3})$ for
$R=C/(80h_1h_2,C)$. For a real linear coefficient the same proof
works by centring the completion frequencies at the nearest
integer to $R$ times that coefficient, as in
Lemma~\ref{lem:hbcompletion}. The estimates of \cite{HBfour}
apply at every modulus, including those with small prime factors.
In applying the divisor estimate \eqref{eq:hbgcd} we must allow for a factor of at most $80$ arising from the fixed integer in the leading coefficient. We thus obtain for the mean of the cubic sums in absolute value the estimate $\ll X^\varepsilon(\sqrt C+XC^{-1/3})\ll X^{1-4\sigma+\varepsilon}$, as required.

For the last assertion we form $C$ by multiplying prime factors of the denominator with their multiplicities until the next factor would take the product above $X^{14/11}$. We then choose $B$ from the factors of $q/C$ in the same way, stopping before exceeding $X^{7/11}$. The lower bound on $q$ ensures that there are enough factors in each case, so that $C\geqslant X^{14/11-1/12}$ and $B\geqslant X^{7/11-1/12}$. We now obtain from the lower bound on $q$ the inequality $qC\geqslant X^{3+6/11}$, and from the upper bound we deduce that $A=q/(BC)\leqslant X^{9/11}$.
\end{proof}

\subsection*{A weighted second difference}

We can enlarge the range in Theorem~\ref{th:hbwindow} by introducing a weight in the second application of Cauchy's inequality. The purpose of the weight is to compensate for the prime powers common to the second step and the final~modulus.

\begin{theorem}\label{th:weightedwindow}
Let $1/12<\sigma\leqslant 3/28$, and suppose that $(a,q)=1$ and that $q=ABC$ in positive integers. Suppose that these factors satisfy the inequalities
\begin{equation}\label{eq:weightedconditions}
 A\leqslant X^{1-2\sigma},\qquad B\leqslant X^{1-4\sigma},\qquad
 X^{8\sigma}\leqslant C\leqslant X^{2-8\sigma},\qquad
 |q\alpha-a|\leqslant C X^{-3-6\sigma}.
\end{equation}
No coprimality conditions are imposed on the three factors. Uniformly for every real polynomial $P$ of degree at most three, and every interval $I\subset[1,X]$, one has
\[
 \left|\sum_{n\in I}e(\alpha n^5+P(n))\right|
 \ll_{\varepsilon} X^{1-\sigma+\varepsilon}.
\]
In particular, when $|\alpha-a/q|\leqslant q^{-2}$ the last condition of
\eqref{eq:weightedconditions} follows from $qC\geqslant X^{3+6\sigma}$.
\end{theorem}

\begin{proof}
It suffices to treat the case $C\leqslant X^{12\sigma}$, since otherwise $\sigma\leqslant 1/10$ and the argument of Theorem~\ref{th:hbwindow} applies without change. Indeed the only bound required there for the error in the approximation is $|\alpha-a/q|AB X^{3+6\sigma}\leqslant 1$. To carry out the weighted differencing we put
\[
 H=\lfloor X^{2\sigma}/4\rfloor,\qquad
 G=\lfloor X^{4\sigma}/4\rfloor,\qquad
 \omega(z)=\gcd(z,B,C)^{-1/2}.
\]
We may suppose that $X$ is sufficiently large, and we apply the first shift of
\eqref{eq:hbvdC} with step $A$ and length $H$.
For each resulting sum with terms $b_h(n)$, extended by zero outside its interval, we use the identity
$\sum_n b_h(n)=\sum_n G^{-1}\sum_{1\leqslant j\leqslant G}b_h(n+2Bj)$.
Cauchy's inequality bounds the squared modulus by
\[
 \left(\sum_{|n|\leqslant 3X}\omega(n)^{-1}\right)
 \sum_{|n|\leqslant 3X}\omega(n)
    \left|G^{-1}\sum_{1\leqslant j\leqslant G} b_h(n+2Bj)\right|^2 .
\]
The first factor is $O_\varepsilon(X^{1+\varepsilon})$ by summing
$d^{1/2}(1+6X/d)$ over $d\mid\gcd(B,C)$, since $B\leqslant X$.
In the second factor the diagonal terms contribute $O(X/G)$. For unequal shifts, translation to the midpoint preserves the weight $\omega$, since this weight is periodic modulo $B$. The effect of the support conditions is merely to restrict the summation to an interval, and consequently, writing $S$ for the original sum, we obtain
\begin{equation}\label{eq:weightedvdC}
 |S/X|^4\ll_\varepsilon X^\varepsilon
 \left(H^{-2}+G^{-1}+X^{-1}\operatorname*{Av}_{h,g}|T_{h,g}|\right),
\end{equation}
where $1\leqslant h\leqslant H$ and $1\leqslant g\leqslant G$, and $T_{h,g}$ is the twice-differenced sum with weight $\omega(z)$. As in Theorem~\ref{th:hbwindow}, the error from replacing $\alpha$ by $a/q$ has bounded total variation in the exponential, by \eqref{eq:weightedconditions}. It thus suffices to estimate on arbitrary subintervals the corresponding sums, which, apart from a constant phase, have the form
\[
 \sum_z\omega(z)e_C(Wz^3+V(g)z)e(\gamma_h g z),\qquad
 W=80ahg,\qquad V(g)=W(A^2h^2+B^2g^2),
\]
where $\gamma_h$ is real.

\smallskip
\noindent\emph{Local weighted complete sums.}
In completing the weighted sum we shall require, for each integer $m$, the quantities $m_0=\lfloor C\gamma_h g\rfloor$ and $J_0=V(g)+m_0+m$, together with
\[
 \mathcal{B}_{h,g}(m)=\sum_{z\bmod C}\omega(z)e_C(Wz^3+J_0z).
\]
For the duration of the local calculation at $p^a\parallel C$ we use $a$ to denote the exponent of the prime power, and we put $b=\operatorname{ord}_p B$, with $f=\min(a,\operatorname{ord}_p W)$ and $l=\min(a,\operatorname{ord}_p J_0)$, allowing infinite valuations. The Chinese remainder theorem introduces the same unit factor in both coefficients of the polynomial. We shall show that the absolute value of the resulting local factor divided by $p^a$ is
\begin{equation}\label{eq:weightedlocal}
 \ll (a+1)\min\left(
 p^{-a/2+f/2+(l-f-2b)_+/4},\ p^{-a/3+f/3}\right),
\end{equation}
where $x_+=\max(0,x)$.

Indeed a normalised complete sum restricted to units for a cubic
$u y^3+v y$ modulo $p^m$, with at least one coefficient a unit and $m\geqslant 1$,
is $O(p^{-m/2})$ with an absolute implied constant. For $p\geqslant 5$ and $m=1$ this follows on deleting the zero term in Weil's bound. For these same primes, when $m=2r$ with $r\geqslant 1$, summation over translates by $p^r$ imposes the congruence $3u y^2+v\equiv0$ modulo $p^r$, which admits at most two unit classes modulo $p^r$. For $m=2r+1$ with $r\geqslant 1$, we write $y=y_0+p^r t$ with $y_0$ running over the residues modulo $p^r$. On summing over $t$ modulo $p^{r+1}$ we recover the same congruence modulo $p^r$.
Then $u$ is a unit and the quadratic sum modulo $p$ with leading
coefficient $3u y_0$ gives the additional factor $p^{-1/2}$.
When $p\in\{2,3\}$, translation by $p^{\lceil m/2\rceil}$ suffices, since the derivative has at most six unit roots modulo $p^{\lfloor m/2\rfloor}$ when $\lfloor m/2\rfloor\geqslant 1$. This follows from the bounds for the number of unit square roots on removing a possible factor $3$ in the derivative, and the resulting loss of $\sqrt p$ is bounded by an absolute constant.

On writing $z=p^j y$ with $y$ a unit and $0\leqslant j<a$, the normalised
contribution is therefore
\[
 \ll p^{-j-\min(j,b)/2-(a-\min(f+3j,l+j))_+/2}.
\]
The exponent is at most $-a/2+\tfrac12(\min(f+j,l-j)-\min(j,b))$,
which gives the first bound of \eqref{eq:weightedlocal} by separating
$j\leqslant b$ from $j>b$. We also obtain the upper bound $-(a-f)/3$ for this exponent by distinguishing the cases $3j\leqslant a-f$ and $3j>a-f$. These estimates, together with the contribution of at most $p^{-a}$ from the residue zero, establish \eqref{eq:weightedlocal}.

\smallskip
\noindent\emph{Averaging and completion.}
Let $C_1$ be the product of the prime powers $p^a\parallel C$
for which $l>f+2b$, and let $C_2=C/C_1$. On writing $D_i=(W,C_i)$ and $L=(J_0,C_1)$ and multiplying the local estimates \eqref{eq:weightedlocal} we obtain
\begin{equation}\label{eq:weightedglobal}
 |\mathcal{B}_{h,g}(m)|\ll_\varepsilon X^\varepsilon\sqrt C
 \min\left(D_2^{1/2}\left(\frac{D_1 L}{(L,B^2)}\right)^{1/4},
                 (D_1 D_2)^{1/3} C^{1/6}\right).
\end{equation}
For fixed values of $h$ and $m$ we group the integers $g$ according to $C_1$ and $L$ and $U=(g,C)$, writing $g=Uj$ with $1\leqslant j\leqslant J=\lfloor G/U\rfloor$ and omitting empty ranges. If we put $U_i=(U,C_i)$ and $E_i=(h,C_i)$ then $D_i\leqslant 80E_iU_i$, and just as in \eqref{eq:hbdensity} we find that the proportion of these integers $j$ satisfying the specified congruence modulo $L$ is
\[
 \ll_\varepsilon X^\varepsilon
 \left(\left(\frac{E_1 U_1^3(L,B^2)}{L}\right)^{1/4}+J^{-1/2}\right).
\]
Indeed, for a pair of arguments differing by $v>0$, the difference of the two integral parts takes
at most two values for that $v$, and the polynomial difference
has quadratic coefficient $240ah B^2U^3v$, with $a$ now the original
numerator. The greatest common divisor of this coefficient with $L$ is at most $240E_1 U_1^3(L,B^2)(v,L)$. We may therefore apply \eqref{eq:hbroot} and sum over $v$ by means of the inequality $\sum_{v\leqslant J}(v,L)^{1/2}\leqslant J\sum_{d\mid L}1$. The assertion follows on including the $J$ diagonal pairs and taking square roots.

The first term in the density estimate contains precisely the factor needed to cancel the denominator in the first entry of the minimum in \eqref{eq:weightedglobal}. On cancelling the common factor involving $(L,B^2)$ and multiplying by $J/G\leqslant 1/U$, we find that the result, apart from $X^{O(\varepsilon)}\sqrt C$, is at most a constant times $(E_1E_2)^{1/2}U_2^{-1/2}$. For the second term of the density estimate we use the second entry of the minimum and obtain at most
\[
 (E_1E_2)^{1/3} U^{-1/6} C^{1/6}G^{-1/2}
 \ll (E_1E_2)^{1/3},
\]
since $C\leqslant X^{12\sigma}$. We now sum over all the choices of the divisors and average
over $h$, using $E_1E_2=(h,C)$ and the divisor estimate
\eqref{eq:hbgcd}. This proves
$\operatorname*{Av}_{h,g}|\mathcal{B}_{h,g}(m)|\ll X^{O(\varepsilon)}\sqrt C$
uniformly in $m$. Fourier inversion with frequencies centred at
$m_0$ has weights $O(X/C)$ at offsets $|m|\leqslant 1$ and $O(1/|m|)$
at larger offsets $|m|\leqslant C/2$, just as in the unconditional
quintic calculation. Applying these bounds for the Fourier coefficients to the average just obtained gives
\[
 \operatorname*{Av}_{h,g}|T_{h,g}|
 \ll X^{O(\varepsilon)}(\sqrt C+X/\sqrt C)
 \ll X^{1-4\sigma+O(\varepsilon)} .
\]
Equation~\eqref{eq:weightedvdC} now yields the required estimate after a suitable rescaling of $\varepsilon$.
\end{proof}

\begin{corollary}\label{cor:weightedwindow}
Let $1/12<\sigma<3/28$ and $\delta>0$, and suppose that $(a,q)=1$ and
$|\alpha-a/q|\leqslant q^{-2}$. Suppose
\[
 X^{1+14\sigma+\delta}\leqslant q\leqslant X^{4-14\sigma-2\delta},
 \qquad q=A_0 B_0 C_0 q_1,
\]
where the four factors are positive integers, every prime dividing
$q_1$ is at most $X^\delta$, and
\[
 A_0\leqslant X^{1-2\sigma},\qquad B_0\leqslant X^{1-4\sigma},\qquad
 C_0\leqslant X^{2-8\sigma},\qquad
 A_0 B_0\leqslant q^2 X^{-3-6\sigma}.
\]
Then the conclusion of Theorem~\ref{th:weightedwindow} holds. In particular, for a denominator in the stated range with $q=C_0q_1$ as above one may take $A_0=B_0=1$, and for $q\geqslant X^{5/2}$ the product condition is automatic.
\end{corollary}

\begin{proof}
Starting with $C_0$, we multiply in the prime factors of $q_1$ with multiplicity, stopping immediately before the product would exceed $X^{2-8\sigma}$. If all the factors are exhausted, we may take $A=A_0$ and $B=B_0$, in which case $qC=q^2/(A_0B_0)\geqslant X^{3+6\sigma}$. If there are factors remaining, we have $C\geqslant X^{2-8\sigma-\delta}$, and so we obtain from the lower bound on $q$ the same inequality $qC\geqslant X^{3+6\sigma}$.
In the latter case we choose $B$ similarly, with upper bound $X^{1-4\sigma}$ and initial value $B_0$. If no factors remain we put $A=A_0$. Otherwise we have $B\geqslant X^{1-4\sigma-\delta}$, and the upper bound on $q$ implies that $A=q/(BC)\leqslant X^{1-2\sigma}$. In either case we obtain $C^2\geqslant X^{3+6\sigma}/(AB)\geqslant X^{1+12\sigma}$, so that $C\geqslant X^{8\sigma}$ as required.
\end{proof}

\section{Cubic sums and prime powers}\label{sec:hbcubic}

We return to the case in which $\alpha$ is a fixed real quadratic irrational. In the proof of his cubic estimate, Heath-Brown \cite{HBthree} applies an estimate of Bombieri and Sperber, observing also that Weil's bound suffices for this purpose. The use of the $abc$ conjecture in that argument enables one to remove the squarefull part of a denominator at a cost of $O(X^\varepsilon)$. We shall retain the prime powers in the denominator and estimate the resulting complete sums by considering the multiplicities of the critical points of a rational function.

The complete sum occurring after two applications of differencing on the Fourier side is a product of four translates summed over a complete residue system. We first establish a bound for each pair of shifts in Lemma~\ref{lem:fourairy}. For the proof of Theorem~\ref{thm:uncub} it is the average of these sums over the shifts that is required, and Lemma~\ref{lem:airyav} supplies a stronger estimate for this average.

For $(c,R)=1$ and $(R,6)=1$ we introduce the normalised cubic sum and the product
\[
 K_R(y)=R^{-1/2}\sum_{n\bmod R} e_R(cn^3+yn),\qquad
 A_h(y)=K_R(y+h)\overline{K_R(y)}.
\]

\begin{lemma}\label{lem:fourairy}
With this notation we have, for all integer triples $(h,g,t)$, the estimate
\begin{equation}\label{eq:fourairy}
 \left|\sum_{y\bmod R} A_h(y+g)\overline{A_h(y)}e_R(ty)\right|
 \ll_\varepsilon R^{3/4+\varepsilon}(h,R)^{1/4}(g,R)^{1/4}.
\end{equation}
The estimate also holds with $K_R(y)$ replaced by $K_R(uy+v)$
for $(u,R)=1$.
\end{lemma}

\begin{proof}
The last assertion follows from the first on making an affine substitution. By the Chinese remainder theorem the sum factors into local sums of the same form, with unit changes in the coefficients, and so it suffices to consider $R=p^a$ with $p\geqslant 5$. The $p$-adic fractions that occur in the additive characters are integral and are evaluated modulo the indicated power of $p$.

With the positive sign in the exponential of the normalised Fourier transform, we obtain by Fourier inversion and orthogonality
\begin{equation}\label{eq:airyconv}
 \sum_{y\bmod R}A_h(y+g)\overline{A_h(y)}e_R(ty)
 =\sum_{s\bmod R}\widehat A_h(s)
                \overline{\widehat A_h(s-t)}e_R(-gs).
\end{equation}
Indeed the transform $\widehat A_h(s)$ itself equals
\[
 R^{-1/2}\sum_{z\bmod R}
 e_R\left(-3csz^2+hz-\frac{cs^3}4-\frac{hs}2\right),
\]
since the two variables in the cubic sums differ by $s$ and $z$ is their midpoint. We write $v$ for $v_p$, with the convention that $v(0)=+\infty$. When $j=v(s)<a$ this expression vanishes unless $p^j\mid h$, and when the divisibility condition holds the evaluation of the quadratic Gauss sum gives
\begin{equation}\label{eq:airygauss}
 \widehat A_h(s)=
 \zeta_j p^{j/2}
 \left(\frac{s/p^j}{p}\right)^{a-j}
 e_R\left(-\frac{cs^3}4-\frac{hs}2+\frac{h^2}{12cs}\right),
\end{equation}
where $|\zeta_j|=1$ depends only on $(p,a,c,j)$.
This follows on dividing the quadratic and linear coefficients by
$p^j$, completing the square modulo $p^{a-j}$, and using the usual
quadratic Gauss sum evaluation. At $s=0$ the value is $\sqrt R$
if $R\mid h$ and zero otherwise. Consequently Parseval's identity gives
\begin{equation}\label{eq:airyparseval}
 \sum_{y\bmod R}|A_h(y)|^2
 =\sum_{s\bmod R}|\widehat A_h(s)|^2\leqslant (a+1)R.
\end{equation}
This proves the required estimate when $R\mid h$ or $R\mid g$ on applying Cauchy's inequality. We may therefore suppose in what follows that $b=v(h)<a$ and $e=v(g)<a$.

\smallskip
\noindent\emph{A rational phase estimate.}
Suppose that $U$ and $V$ in $\mathbb{Z}_p[Y]$ have degrees at most $4$ and $2$,
respectively, with $V$ nonzero modulo $p$, and $F=U/V$ reduces
to a nonconstant rational function modulo $p$.
We restrict the sum to residues for which $V(y)$ is a unit, and take $\chi(y)$ to be a product of at most two quadratic characters of nonzero affine polynomials modulo $p$, allowing the empty product. Then for every $n\geqslant 1$ we have
\begin{equation}\label{eq:airyrational}
 p^{-n}\left|\sum_{y\bmod p^n,\ p\nmid V(y)}
       \chi(y)e_{p^n}(F(y))\right|\ll p^{-n/4}.
\end{equation}
At $n=1$ this is immediate from the mixed Weil bound
\cite[Theorem~C.6.4]{HBKow}. A nonconstant rational function of
degree at most four has a pole of order between one and four,
possibly at infinity, and removing the additional excluded residues changes the sum by at most $O(1)$.

For $n\geqslant 2$ shifts by $p^{n-1}$ show that the only classes of $z$ modulo $p$ that contribute are the critical ones, for which $F'(z)\equiv0$ modulo $p$.
There are at most five, by the degree of $U'V-UV'$,
which is nonzero modulo $p$ since the degree of $F$ is less than $p$.
At a nonpole the multiplicity $m_z$ of this derivative zero
is at most three, since $U(Y)-F(z)V(Y)$ reduces to a nonzero
polynomial of degree at most four with a zero of order $m_z+1$.
On writing $y=z+pw$, let $\nu$ denote the least valuation of the coefficients of $U(z+pw)-F(z)V(z+pw)$, so that $1\leqslant\nu\leqslant m_z+1\leqslant 4$. When $n\leqslant\nu$ the normalised contribution is at most $p^{-1}$. Otherwise we subtract the constant and divide by $p^\nu$, obtaining a denominator whose reduction is a nonzero constant and a phase whose reduction is a nonconstant polynomial of degree at most $\nu$. The character is constant on the whole of the residue class under consideration.

For detail on the iteration, when the denominator reduces to
a unit constant and the reduction of the phase is a polynomial of
degree $D$ between one and four, the normalised untwisted bound is
$(D-1)p^{-n/4}$. At $n=1$ this follows from the polynomial Weil bound.
In the induction step the contribution from a critical class is
at most $m_z p^{-n/4}$, by the previous paragraph and
$p^{-1}p^{-(n-\nu)/4}\leqslant p^{-n/4}$, since the new degree is at most
$\nu\leqslant m_z+1$. Since the sum of the multiplicities is at most $D-1$ for a polynomial and at most five for the initial rational phase, we obtain \eqref{eq:airyrational} with an absolute implied constant.

\smallskip
\noindent\emph{The valuation classes.}
We group the terms in \eqref{eq:airyconv} according to the values of $j=v(s)$ and $l=v(s-t)$, both of which are at most $b$ by \eqref{eq:airygauss}. We put $L=\max(j,l)$ and $m=\min(j,l)$, so that $v(t)\geqslant m$, and make the substitution $s=s_0+p^L y$ with $s_0=0$ if $j\geqslant l$ and $s_0=t$ otherwise. Then
\[
 V(y)=\frac{s}{p^j}\frac{s-t}{p^l}
\]
is an integral polynomial whose reduction is nonconstant of degree
one or two, and the two exact valuation conditions are precisely
$p\nmid V(y)$. The quadratic characters in \eqref{eq:airygauss}
now have the form allowed in \eqref{eq:airyrational}.
Up to a constant the phase is
\begin{gather*}
 -\frac{3ct}{4}s(s-t)-gs-\frac{h^2t}{12c\,s(s-t)}
 = A y^2+B y+\frac{D}{V(y)}+\text{constant},\\
 A=-\frac{3ct}4 p^{2L},\qquad
 B=p^L\left(\frac{3ct}4(t-2s_0)-g\right),\qquad
 D=-\frac{h^2t}{12c p^{j+l}} .
\end{gather*}
In particular $D$ is integral. For $r=\min(v(A),v(B),v(D))$ we shall use the inequality
\begin{equation}\label{eq:airycontent}
 r\leqslant 2L+e-m .
\end{equation}
Indeed, when $e\ne2v(t)$ we have $v(B)\leqslant L+e$, and when $e=2v(t)$ we have
\[
 v(A)=2L+v(t)\leqslant 2L+e-m.
\]
The first of these alternatives covers also the case $t=0$.
After division by $p^r$ the phase without its constant reduces to a
nonconstant rational function, since a nonzero multiple of $1/V$
cannot cancel a polynomial modulo $p$.

Although the sum in $y$ is initially taken modulo $p^{a-L}$, we may lift the normalised average to $p^a$ without changing its value, since the summand depends only on the class of $s$ modulo $p^a$ with the indicated valuations. Thus
\eqref{eq:airyrational} at conductor $p^{a-r}$ bounds this average
by $O(p^{-(a-r)/4})$ if $r<a$, and the bound holds trivially for
$r\geqslant a$. Including the amplitudes from \eqref{eq:airygauss},
this pair of valuation classes contributes at most
\[
 \ll p^{a-L+(j+l)/2-(a-r)/4}
 \leqslant p^{3a/4+(m+e)/4}\leqslant p^{3a/4+(b+e)/4}.
\]
There are at most $(a+1)^2$ pairs to consider, so that on multiplying these bounds over the prime powers and using the divisor bound we obtain \eqref{eq:fourairy}.
\end{proof}

\subsection*{Averaging the complete correlations}

By retaining both shift variables we shall obtain a stronger completion estimate that permits the exponent $2/7$ with no squarefree hypothesis. Let $\mathcal{C}_R(h,g;t)$ denote the complete sum on the left of \eqref{eq:fourairy} before taking absolute values.

\begin{lemma}\label{lem:airyav}
Suppose that all prime factors of $R$ exceed $11$, and that $U$ and $W$ are integers prime to $R$. Then for $\min\{H,G\}\geqslant 1$ and any $t\in\mathbb{Z}$ one has
\begin{align}
 \operatorname*{Av}_{1\leqslant i\leqslant H,\,1\leqslant j\leqslant G}
 |\mathcal{C}_R(Ui,Wj;t)|
 &\ll_\varepsilon R^{1/2+\varepsilon}(t,R)^{5/6}
 \left(1+\frac{R^{1/6}}G\left(1+\frac{R^{1/12}}{H^{2/3}}\right)\right).
 \label{eq:averagefour}
\end{align}
The same holds with an affine change of the argument of $K_R$ with unit linear coefficient.
\end{lemma}

\begin{proof}
We first refine the stationary phase argument used to establish \eqref{eq:airyrational}, taking as our rational function
\[
 F(y)=A_0 y^2+B_0 y+D_0/V(y)
\]
with $\min(v(A_0),v(D_0))=0$, and with $V$ nonconstant modulo $p$ of degree at most two, and integral $p$-adic coefficients. We allow only the linear coefficient $B_0$ to vary for the moment, and consider the normalised sum modulo $p^n$ with $n\geqslant 1$. As in the proof of Lemma~\ref{lem:fourairy}, we follow a succession of critical residue classes, replacing the conductor exponent $n'$ at each step by $n'-\nu$, with $\nu$ truncated to $n'$ if necessary. Since we make a further substitution only for $n'\geqslant 2$, we have $2\leqslant\nu\leqslant 4$. The sums that terminate at exponent one are $O(p^{-1/2})$, and those that terminate at exponent zero have absolute value at most one. The number of terminal contributions is bounded by an absolute constant. In fact the sum of the multiplicities of the initial derivative roots is at most five. At each further stage we obtain a polynomial of degree at most one more than the multiplicity of the root under consideration. The sum of the new multiplicities is thus at most the multiplicity of that root, even when we include the classes for which the process terminates immediately.

For each such sequence of critical classes we put
\[
 E=\sum(\nu-2),\qquad r=\#\{\nu=4\}.
\]
The normalised contribution is $O(p^{-n/2+E/2})$, and
\begin{equation}\label{eq:airypath}
 E\leqslant n/3+2r/3,\qquad r\leqslant n/4.
\end{equation}
The first inequality follows on comparing the summands on the two sides. The steps with $\nu=4$ must all occur at the beginning of the sequence, since a smaller step reduces the available degree. In particular there is an allowed argument $y_0\in\mathbb{Z}_p$ in the terminal class with
\[
 v(F'(y_0))\geqslant E,\qquad v(F''(y_0))\geqslant E .
\]
Indeed, after $l$ substitutions the phase on the new parameter line differs by a constant from $F(y_0+p^l z)$ divided by $p^{\sum\nu}$ and is integral on this class. Equivalently, the numerator of the difference with its constant, over a denominator that is a unit there, has all coefficients divisible by $p^{\sum\nu}$. We obtain the asserted divisibilities by differentiating once and twice, respectively. The same argument applied after the first $r$ steps gives
\begin{equation}\label{eq:airytriple}
 v(F''(y_0))\geqslant 2r,\qquad v(F'''(y_0))\geqslant r .
\end{equation}

For a specified $E$, the coefficient $B_0$ is therefore restricted to $O(1)$ classes modulo $p^E$. To justify this for $E>0$, the numerator of $F''$ over $V^3$ is primitive of degree at most six and is independent of $B_0$. Primitivity follows from the nonconstant reduction of $V$ and the presence of a unit among $A_0$ and $D_0$. We choose a root $\xi$ of this numerator closest to $y_0$ in $\overline{\mathbb{Q}}_p$. Factoring the primitive polynomial shows that $s=v(\xi-y_0)\geqslant E/6$ and $V(\xi)$ is a unit. In the case $\xi=y_0$ the next estimate is immediate, and in the remaining case we shall show that
\[
 v(F'(\xi)-F'(y_0))\geqslant E.
\]
Indeed, we integrate the Taylor expansion of $F''(y_0+(\xi-y_0)z)$ formally from $0$ to $1$, multiplying by $\xi-y_0$. Every coefficient of the substituted numerator has valuation at least $E$ by the nearest-root choice, with coefficients of index $l$ also of valuation at least $ls$. The reciprocal denominator has coefficients of valuation at least $ls$ at index $l$. Thus the $l$th integrated term has valuation at least $\max(E,ls)+s-v_p(l+1)$, which is at least $E$ for $l<6$ and for $l\geqslant 6$, using $E\leqslant 6s$ and $s\geqslant 1/6$, and $v_p(l+1)\leqslant(l-5)/6$ for $l\geqslant 6$ and $p>11$. Since the terms tend to zero $p$-adically, this proves the asserted inequality. We now observe that $F'(\xi)-B_0$ is independent of $B_0$, so each possible root gives at most one residue class of $B_0$.

\smallskip
\noindent\emph{The two shift conditions.}
In the local calculation at $p^a\parallel R$ we allow unit factors from the Chinese remainder theorem in the local $(h,g,t)$ and write
\[
 b=\min(a,v(h)),\qquad \lambda=\min(a,v(t)).
\]
We show that, up to a factor polynomial in $a+1$, each local contribution is at most
$p^{a/2}p^\omega$. The number of choices for the parameters is also bounded by a polynomial in $a+1$, and for each choice the following conditions hold for certain nonnegative integers $J$ and $r$, with $4r\leqslant a$.
\begin{enumerate}
\item Given $h$ and $t$, the shift $g$ lies in $O(1)$ classes modulo $p^J$. Given $t$, the shift $h$ lies in $O(1)$ classes modulo $p^{b+r}$, and is divisible by $p^b$.
\item The excess exponent satisfies
\begin{equation}\label{eq:airydouble}
 \omega\leqslant (J+b)/2,\qquad
 \omega\leqslant a/6+5\lambda/6+b/3+r/3 .
\end{equation}
\end{enumerate}
When $b=a$, Parseval gives these claims with $J=r=0$ and $\omega=a/2$. When $\lambda=a$ and $b<a$ we may use the calculation below with $d=a$ and zero nonlinear coefficients.

We use the valuation classes of \eqref{eq:airyconv}, with $(j,l,L,m)$ as in Lemma~\ref{lem:fourairy} (these $j$ and $l$ are local valuations). In the displayed rational phase of that proof put
\[
 d=\min(a,v(A),v(D))=\min(a,\lambda+2L,\lambda+2b-L-m).
\]
We have $L\leqslant d\leqslant\lambda+2L$ and $v(B)\geqslant L$. If $v(B)<d$, division by $p^{v(B)}$ gives a linear reduction. The sum then vanishes by the critical class test unless $v(B)=a-1$, in which case the normalised bound is $O(p^{-1/2})$ by the mixed Weil estimate. In this last case we take $J=a-1-L$ and $r=0$, with $\omega=(J+m)/2$. If $v(B)\geqslant d=a$, we take $J=a-L$ and $r=0$, with $\omega=(J+m)/2$, by trivial estimation. The congruence in $g$ follows from the formula for $B$.

In the remaining case $v(B)\geqslant d<a$, and we divide the phase by $p^d$ and apply the preceding analysis of the critical residue classes with $n=a-d$. Here $A_0=A/p^d$ and $B_0=B/p^d$, while $D_0=D/p^d$. The restriction on $B_0$ just proved gives the required congruence in $g$ with
\[
 J=d-L+E,\qquad
 \omega=-L+(j+l)/2+d/2+E/2=(J+m)/2 .
\]
This includes the measure of the valuation class and both Gauss factors. In every case the first inequality of \eqref{eq:airydouble} follows from $m\leqslant b$, and the second follows from
\[
 \omega\leqslant a/6+d/3-L/2+m/2+r/3
 \leqslant a/6+5\lambda/6+b/6+r/3 ,
\]
since $m\leqslant\lambda$ and $L\leqslant b$.

It remains to check the additional congruence on $h$ for $r>0$. In this case the reduction of the phase must have degree four as a rational map, since the first derivative root has multiplicity three. Hence $V$ has degree two modulo $p$ and $A_0$ and $D_0$ are units. Thus $j=l=L$ and $d=\lambda+2L=\lambda+2b-2L$, giving $b=2L$. We translate to the centred coordinate $x=(s-t/2)/p^L$, in which $V=x^2-\delta_0$ with $\delta_0=(t/(2p^L))^2$. The coefficients of the quadratic and reciprocal terms remain $A_0$ and $D_0$, and on differentiating we obtain
\[
 F''=2A_0+2D_0(3x^2+\delta_0)/(x^2-\delta_0)^3,\qquad
 F'''=-24D_0x(x^2+\delta_0)/(x^2-\delta_0)^4 .
\]
If $\delta_0$ were a nonunit the third derivative would be a unit throughout the allowed set, and consequently $\lambda=L$. By \eqref{eq:airytriple} we have either $x\equiv0$ or $x^2\equiv-\delta_0$ modulo $p^r$. In either case the condition on $F''$ fixes $D_0/A_0$ modulo $p^r$ to a unit determined by $t$ and the valuation class. Since this ratio is a fixed unit times $(h/p^{2L})^2$, there are at most four classes for $h$ modulo $p^{b+r}$, proving the remaining condition.

\smallskip
\noindent\emph{Summation.}
We multiply the local estimates, writing $D_1=\prod p^b$ and $D_2=\prod p^r$, and $D_3=\prod p^J$, with the products taken over $p^a\parallel R$. The divisor bound absorbs the choices of parameters and the constants per prime into $R^\varepsilon$. In particular $D_1\leqslant H$ since it divides the nonzero index $i$, and $D_2\leqslant R^{1/4}$. Given $i$, the fraction of second indices in the required classes is
$\ll R^\varepsilon(D_3^{-1}+G^{-1})$. The fraction of first indices is
$\ll R^\varepsilon((D_1D_2)^{-1}+H^{-1})$ and also at most $1/D_1$ just by divisibility. We use the first inequality of \eqref{eq:airydouble} for the term $D_3^{-1}$, giving a bounded factor apart from $R^\varepsilon$. For the term involving $G^{-1}$ we use the second inequality of the same estimate. After extracting $R^{1/2+\varepsilon}(t,R)^{5/6}$ the remaining bound is
\[
 \frac{R^{1/6}}G (D_1D_2)^{1/3}
  \left(\frac1{D_1D_2}+\frac1H\right)
 \leqslant \frac{R^{1/6}}G\left(1+\frac{R^{1/12}}{H^{2/3}}\right).
\]
This proves the assertion of the lemma on choosing a sufficiently small initial value of $\varepsilon$.
\end{proof}

\subsection*{The cubic Weyl sum}

\begin{theorem}\label{thm:uncub}
For any fixed real quadratic irrational $\alpha$, arbitrary real $\gamma$, any subinterval $I\subset[1,X]$ and $0\leqslant t\leqslant 1/4$, one has
\[
 \max_{1\leqslant\ell\leqslant X^t}
 \left|\sum_{n\in I}e(\ell\alpha n^3+\gamma n)\right|
 \ll_{\alpha,\varepsilon}X^{1-(2-t)/7+\varepsilon}.
\]
In particular, on taking the multiplier to be one we obtain the pointwise saving $2/7$. Uniformly for real $\gamma$ and $\beta$ one also has
\[
 \min_{X/2<n\leqslant X}\|\alpha n^3+\gamma n+\beta\|
 \ll_{\alpha,\varepsilon} X^{-1/4+\varepsilon}\qquad(X\geqslant 2).
\]
\end{theorem}

\begin{proof}
We use the Pell approximation preceding \eqref{eq:hbblocks} with $k=3$, reduce the fraction after multiplication by $\ell$ and remove the error of size $O(X^{-3})$ by partial summation. The product of the prime powers in the reduced denominator belonging to primes at most $11$ is $X^{O(\delta)}$. On expanding the corresponding factor in a finite Fourier series we change only the linear term, and the sum of the absolute values of the Fourier coefficients is $X^{O(\delta)}$. The remaining modulus $q_0$ and its reduced numerator $c_0$ satisfy
\[
 q_0=X^{c+O(\delta)},\qquad (3-t)/2\leqslant c\leqslant (3+t)/2,\qquad (c_0,q_0)=1.
\]
We first consider the case $3/2\leqslant c\leqslant 13/8$, for which we choose the parameters
\[
 x=c-1,\qquad v=(3c-4)/14,\qquad
 y=2-c+6v=2(c+1)/7,\qquad L=X^x .
\]
We factor the modulus into pairwise coprime blocks $q_0=ABR$ with
\[
 A=X^{x-2v+O(\delta)},\qquad B=X^{x-4v+O(\delta)},\qquad
 R=X^{y+O(\delta)}
\]
by the prime-power property of the approximation. By \eqref{eq:hbdual} it suffices to bound the sum of $K_{q_0}(m)e(\nu m)$ over an arbitrary interval of at most $1+X^{x+O(\delta)}$ integers by
\begin{equation}\label{eq:airytarget}
 X^{x-v+O(\delta)}.
\end{equation}
Here the cubic coefficient in the definition of $K_{q_0}$ is $c_0$. In fact, on introducing the factor $X^{1-c/2+O(\delta)}$ from \eqref{eq:hbdual}, we see that the saving in the original sum is
\[
 1-c/2+v=(5-2c)/7\geqslant (2-t)/7.
\]
In factoring $K_{q_0}$ by means of the Chinese remainder theorem, the numerators and the arguments of the local factors are multiplied by units at the corresponding moduli.

For these factors we record bounds over any interval of length $O(L X^{O(\delta)})$ for $M\mid q_0$, namely
\begin{equation}\label{eq:airyshort}
 \sum_m|K_M(m)|^2\ll X^{O(\delta)}(L+M^{1/3}),\qquad
 \sum_m|K_M(m)|^4\ll X^{O(\delta)}(L+M^{2/3}).
\end{equation}
At $p^a\parallel M$ the local absolute value is
$\ll\min(p^{a/6},(m,p^a)^{1/4})$, by \eqref{eq:hbcritical} and the estimate of Loxton and Vaughan for simple roots used in the proof of Lemma~\ref{lem:hbcompletion}. Indeed the second derivative at a stationary root has valuation $v_p(m)/2$ when $m\ne0$. For each divisor $D=(m,M)$, there are $O(1+L X^{O(\delta)}/D)$ terms. We apply the $M^{1/6}$ bound to the first term in this count and the $D^{1/4}$ bound to the second, and sum. The bounds are unchanged for unit affine changes of $m$, using the corresponding congruence classes.

We write $S$ for the dual sum and average the translates of $S$, with the characteristic function of the interval included, by the positive shifts $Ai$ with $1\leqslant i\leqslant H=\lfloor X^{2v}\rfloor$. The factor $K_A$ is unchanged by these translations, so that we may remove it by Cauchy's inequality. Its squared norm is $\ll L X^{O(\delta)}$ by \eqref{eq:airyshort}, since the support has length at most $L X^{O(\delta)}$. On opening the square the diagonal uses the same bound with $M=BR$, valid since $(c-x+2v)/3\leqslant x$. Since the linear twist is constant in each of the correlations, we thus obtain
\[
 |S|^2\ll X^{O(\delta)}\left(L^2/H+ L\operatorname*{Av}_{i\leqslant H}|S_i|\right),
\]
where $S_i$ is an interval sum of $K_{BR}(m+Ai)\overline{K_{BR}(m)}$ over an interval of length at most $1+X^{x+O(\delta)}$. The differences of two translate indices have triangular weights bounded by $1/H$.

We now shift each $S_i$ by $Bj$ for $1\leqslant j\leqslant G=\lfloor X^{4v}\rfloor$, and remove its factor modulo $B$ in the same way. For the squared norm of this factor, and for the diagonal modulo $R$, we use Cauchy's inequality and the fourth powers in \eqref{eq:airyshort}. Both contributions are $\ll L X^{O(\delta)}$ since $2y/3\leqslant x$. Consequently
\[
 |S|^4\ll X^{O(\delta)}
 \left(L^4/H^2+L^4/G+L^3\operatorname*{Av}_{i\leqslant H,j\leqslant G}|T_{i,j}|\right),
\]
where $T_{i,j}$ is an interval restriction of $\mathcal{C}_R(Ai,Bj;0)$ with a possible unit change of the argument.

On completing the sum over the interval we obtain a weight of $O(L X^{O(\delta)}/R)$ at the zero frequency. We claim that the mean of the absolute value of the corresponding complete sum is $\ll R^\varepsilon$ for every $\varepsilon>0$. In fact \eqref{eq:airygauss} and \eqref{eq:airyconv} at frequency zero give
\[
 \mathcal{C}_R(h,g;0)=\sum_{d\mid(h,R)}d\,c_{R/d}(g)
\]
with $c_s$ the Ramanujan sum. This follows locally by grouping $s$ in \eqref{eq:airyconv} by its valuation, including zero, and then by multiplicativity. We now use $|c_s(g)|\leqslant(s,g)$ and average both greatest common divisors as in \eqref{eq:hbgcd}, an argument which is unchanged by a unit substitution.

At all other frequencies $1\leqslant |l|\leqslant R/2$, the weight attached to the complete sum is $O(1/|l|)$. Lemma~\ref{lem:airyav} gives the average bound $X^{O(\delta)}R^{1/2}(l,R)^{5/6}$ since
\[
 y/6\leqslant 4v,\qquad y/4\leqslant 4v+4v/3
\]
throughout this range of $c$, as is verified at its two endpoints. We use the lemma with the exponent of the error factor chosen sufficiently small in terms of $\delta$. The sum of $(l,R)^{5/6}/|l|$ over the nonzero frequencies is $O_\delta(R^\delta)$ by grouping multiples of divisors. Thus the average of $|T_{i,j}|$ is
\[
 \ll X^{O(\delta)}\bigl(L/R+\sqrt R\bigr)
 \ll X^{x-4v+O(\delta)},
\]
since $y/2=x-4v$ and $y\geqslant x$. On inserting this estimate into the two preceding differencing inequalities we obtain \eqref{eq:airytarget}.

For $c<3/2$ we take $x=c/3$ and $v=c/42$, with $y=10c/21$, which are the parameters for $c=3/2$ multiplied by $2c/3$. The actual dual interval of length $\ll X^{c-1+O(\delta)}$ is contained in the allowed range since $c-1\leqslant x$. All exponent identities and inequalities used in bounding the dual sum are homogeneous in $(c,x,y,v)$, with $y=c-2x+6v$, with $c-x+2v$ the exponent of $BR$, and $x$ the length exponent. Thus \eqref{eq:airytarget} holds also in this case, and the saving on the original sum is $c/2-x+v=4c/21\geqslant(2-t)/7$ since $c\geqslant(3-t)/2$. We conclude by taking $\delta$ sufficiently small in terms of $\varepsilon$ and applying the discrepancy argument used for \eqref{eq:hbfrac} with $t=1/4$ to obtain the last assertion.
\end{proof}

\begin{remark}
Even without Lemma~\ref{lem:airyav}, Lemma~\ref{lem:fourairy} gives an unconditional pointwise saving of $9/34$. Indeed, for $t=0$ we take $x=1/2$ and $v=1/68$, with $y=1/2+6v$. With these choices we have $3y/4=x-4v$, and direct completion suffices by averaging the two gcd factors separately.
\end{remark}

\section{Further cubic and quartic estimates under the abc conjecture}\label{sec:hbsmall}

In \S\ref{sec:hbcubic} we retained the full prime powers dividing the denominator of the rational approximation. On assuming the $abc$ conjecture we may, by Fourier inversion, reduce the problem to one in which the denominator is squarefree. We can then make further applications of differencing by exploiting the independence of distinct translates of the cubic Fourier transform. We give the details of the independence argument, since we shall have occasion to use it again in \S\ref{sec:hbairy}.

\begin{theorem}\label{th:hbsmall}
Assume the $abc$ conjecture over $\mathbb{Q}$, and let $\alpha$ be a fixed real quadratic irrational. Then on any subinterval $I$ of $[1,X]$ one has
\begin{align*}
 \left|\sum_{n\in I} e(\alpha n^3+P_1(n))\right|
     &\ll_{\alpha,\varepsilon} X^{265/372+\varepsilon},\\
 \left|\sum_{n\in I} e(\alpha n^4+P_2(n))\right|
     &\ll_{\alpha,\varepsilon} X^{451/544+\varepsilon},\\
 \max_{1\leqslant\ell\leqslant X^{25/99}}
 \left|\sum_{n\in I} e(\ell\alpha n^3+P_1(n))\right|
     &\ll_{\alpha,\varepsilon} X^{74/99+\varepsilon}.
\end{align*}
The estimates are uniform in the coefficients of the real polynomials $P_i$ of degree at most $i$. In particular, for $X\geqslant 2$ we have
$\min_{X/2<n\leqslant X}\|\alpha n^3+P_1(n)\|\ll_{\alpha,\varepsilon} X^{-25/99+\varepsilon}$.
\end{theorem}

\begin{proof}
For the pointwise bounds we take $t=0$, and in the argument of Theorem~\ref{th:hb} we use the additional rows
\[
\begin{array}{c|ccc|c|cccccc}
 k&r&j&b&\sigma&c&x&\eta&y&z&\xi\\ \hline
 3&0&2&3&107/372&3/2&1/2&7/186&45/62&7/31&5/372\\
 4&1&3&3&93/544&365/272&93/272&7/544&135/272&21/136&5/544
\end{array}
\]
In both degrees we put
\[
 \xi=\frac{(b+2)z-y}{2^{b+2}-2}
\]
and make the same subdivision into factors $V_i$ as we did for $k\geqslant 5$. On substituting the entries of the table in \eqref{eq:hbparam} we find that the conditions there for $\xi>0$ are satisfied. A slight modification is needed when $k=3$, since there is then no initial differencing. We write $q'=C C'$ with $(C,C')=1$, collecting in $C'$ the prime powers with exponent at least two and the powers of the bounded primes. By our choice of approximation we have $C'\leqslant X^{O(\delta)}$, so that we may expand the factor modulo $C'$ in a Fourier series at a cost of $O(\sqrt{C'})$. This merely alters the real linear term, and we have $D_0=1$ in the first Fourier transformation.

In either degree the polynomial occurring in the first Fourier transformation at a prime $p$ is, apart from a constant, of the form $a n^3+f n$ with $p\nmid a$. By \cite[Proposition~7.5 and Example~7.2]{HBPG} the geometric monodromy group of the cubic Airy sheaf is $\mathrm{SL}_2$. To see that the lower bound required of $p$ is independent of $a$ and $f$, we apply the result to $n^3$. It then suffices to dilate by a cube root of $a$ over $\overline{\mathbb{F}}_p$ and to translate the Fourier variable by $f$.

We claim that two distinct translates of this sheaf are geometrically inequivalent even up to a twist of rank one. Indeed, on comparing determinants we see that the square of such a twist would be geometrically trivial. The twist must be lisse on the affine line, and in odd characteristic the Riemann--Hurwitz formula precludes a connected quadratic \'etale cover of the affine line. Thus the twist itself would be geometrically trivial. On applying the inverse Fourier transformation we should then obtain an isomorphism of the original Artin--Schreier sheaf with its twist by a nonconstant linear additive character, which is impossible. Since the standard representation of $\mathrm{SL}_2$ is self-dual, the translates satisfy the independence criterion of \cite[Definition~2.1 and Lemma~2.4]{HBFKM}. It follows that the geometric monodromy group of their direct sum is the full product.

In the course of the $j$ differences applied to the first Fourier transform we discard also the primes for which two of the subset sums of the shifts coincide. At each stage this excludes only a bounded number of residue classes for the new shift, as is permitted in \eqref{eq:hbback}. By the description of the monodromy group just obtained, the tensor product of the $2^j$ distinct translates or their duals is geometrically irreducible of rank $2^{2^j}$. We deduce that its Fourier transform is $4$-amiable. Indeed, the latter is a Fourier sheaf, and a polynomial Artin--Schreier constituent of degree $2\leqslant m\leqslant 4$ would give on inversion an Airy sheaf of rank $m-1\leqslant 3$. This contradicts the irreducibility and the rank of the tensor product. We may therefore carry out the $b=3$ further differences, and the induction of Theorem~\ref{th:hb} gives the first two estimates.

We turn now to the cubic sum containing the multiplier $\ell$. Taking $t=25/99$ and removing the factor $C'$ as above, we write $C=X^{c+O(\delta)}$ with $136/99\leqslant c\leqslant 161/99$. At the upper end of this range we shall apply differencing to each of three successive Fourier transforms. We describe how the parameters in \eqref{eq:hbback} change on passing from one transform to the next.

Let $m$ be the exponent of the nominal modulus $M_0$, let $u$ be the exponent of the length and $v$ the saving sought. After $s$ differences the exponent of the remaining factor is
\[
 m'=m-su+(2^{s+1}-2)v.
\]
Thus on applying Fourier inversion we must take for the new length and saving the exponents
\[
 u'=m'-u,\qquad v'=m'/2-u+2^s v.
\]
To verify this when primes have been discarded, recall that the last modulus in the present group of differences is $B_0/(Q_s E)$, where $B_0=X^{m'+O(\delta)}$. When $Q_*>X^u$ the sum contains at most $X^{O(\delta)}$ terms, so we may suppose that $Q_*\leqslant X^u$. We apply \eqref{eq:hbdual} with $N=X^{u+O(\delta)}/Q_*$ and subdivide the dual interval into $O(Q_*/Q_s)$ intervals of length at most $1+X^{u'+O(\delta)}/E$. In the next group of differences the initial fixed divisor is therefore $E$, and the additional divisor discarded is $Q_s$. The estimate on each subinterval is consequently $\ll X^{u'-v'+O(\delta)}\sqrt{Q_s}$. On summing over the subintervals and including the factor in \eqref{eq:hbdual}, we obtain the required bound $\ll X^{u-2^sv+O(\delta)}\sqrt E$. For the last group of differences the completion used in the proof of \eqref{eq:hbsecond} suffices provided that $m'=2u-2^{s+1}v\geqslant u$.

To obtain a saving $w$ in the original sum, the first application of \eqref{eq:hbdual} requires that we start with $m=c$ and $u=c-1$, and with $v=c/2-1+w$. For $c\leqslant 160/99$ a single group of $s=2$ differences suffices, with $w=(5-2c)/7\geqslant 25/99$. Indeed we then have $v=(3c-4)/14>0$ and $m'-u=(9-5c)/7>0$, and the required equality for $m'$ holds. For $160/99\leqslant c\leqslant 161/99$ we put $w=9/22-(c-1)/4\geqslant 25/99$ and take successively $s=1$, then $s=1$ again, and finally $s=2$. Since the exponents of the lengths and the savings are affine functions of $c$, it suffices to give their values at the endpoints, which are those in the table
\[
\begin{array}{c|cc|cc|cc|c}
 &u_1&v_1&u_2&v_2&u_3&v_3&m'_{\mathrm{final}}\\ \hline
 160/99&61/99&25/396&101/198&29/396&25/99&7/396&4/11\\
 161/99&62/99&13/198&50/99&7/99&26/99&2/99&4/11
\end{array}
\]
Thus the exponents of all the required factors are positive and the condition on the last modulus is satisfied.

To justify the third Fourier transformation we examine the effect of a single difference on the local factor
\[
 K(y)=p^{-1/2}\sum_{n\bmod p}e_p(an^3+yn).
\]
For $h\ne0$ the normalised Fourier transform of $K(y+h)\overline{K(y)}$ vanishes at $s=0$, and for $s\ne0$ is, apart from a constant of modulus one, equal to
\[
 \left(\frac{s}{p}\right)
 e_p\left(-\frac{a s^3}{4}-\frac{hs}{2}+\frac{h^2}{12as}\right).
\]
Indeed, summation over $y$ forces the second variable in the cubic sums to be $n+s$, leaving a quadratic sum in $n+s/2$. Multiplication of the local variables by units merely rescales this formula. On multiplying a nonzero translate of this trace function by the conjugate of the original function, we obtain the trace of a sheaf of rank one. The two simple poles of the additive phase give ramification at two distinct finite points, where the trace vanishes as required for the middle extension. The Fourier transform of this sheaf is a Fourier sheaf, and any polynomial Artin--Schreier constituent of degree two or three would give on inversion a sheaf lisse on the affine line. The ramification just noted excludes this possibility, so that we may carry out the last two differences. The final assertion of the theorem now follows by the discrepancy argument following Theorem~\ref{th:hb}.
\end{proof}

\section{Cubic sums with a quadratic term}\label{sec:hbtwists}

In applying the estimates of \S\ref{sec:hbcubic} after $k-3$ differences of a polynomial of degree $k$, we have required that the resulting cubic have no quadratic term. When working modulo a prime which does not divide the leading coefficient we can remove the quadratic term by translation. In our application, however, the coefficient of this term may be any real number. We therefore make a second rational approximation, and show that the quadratic phase to which it gives rise in the dual sum becomes linear on taking one further difference.

We give first the argument under the $abc$ conjecture, and then in Theorem~\ref{thm:uncondtwist} remove this hypothesis at the expense of a smaller saving.

\begin{theorem}\label{thm:cubictwist}
Assume the classical $abc$ inequality over $\mathbb{Q}$, and let $\alpha$ be a fixed real quadratic irrational. Then uniformly for real $\beta$ and $\gamma$ and intervals $I\subset[1,X]$ we have
\[
 \left|\sum_{n\in I} e(\alpha n^3+\beta n^2+\gamma n)\right|
 \ll_{\alpha,\varepsilon} X^{3/4-1/328+\varepsilon}.
\]
\end{theorem}

\begin{proof}
We put $\eta=1/328$ and adopt the convention concerning factors $X^{O(\delta)}$ used in the proof of \eqref{eq:hbsum}. As in that proof, we take the Pell approximation at $X^{3/2}$ and remove the error by partial summation. By a finite Fourier expansion we can remove also the squarefull part of the denominator and the primes at most $11$, at a cost of $X^{O(\delta)}$ and a change in the linear term. Thus we may take the cubic coefficient to be $c/q$ with $(c,q)=1$, where $q=X^{3/2+O(\delta)}$ is squarefree and $11<p\leqslant X^\delta$ for $p\mid q$. We now apply Dirichlet's approximation theorem to $q\beta$, obtaining coprime integers $a$ and $d$ with
\[
 1\leqslant d\leqslant X^{1/4},\qquad |dq\beta-a|\ll X^{-1/4}.
\]
We write $M=qd$ and $\rho=\beta-a/M$, and put $D=d(1+X^2|\rho|)$. Then $1\leqslant D\leqslant X^{1/4+O(\delta)}$. The complete sum which occurs on applying Fourier inversion is
\[
 K(m)=M^{-1/2}\sum_{n\bmod M}e_M(cd n^3+a n^2+mn).
\]

\smallskip
\noindent\emph{The first transform.}
We shall show that, with $L=X^{1/2}D$, the sum to which we have reduced the problem is bounded, apart from an error $O(X^{-2})$, by
\begin{equation}\label{eq:twistfirst}
 X^{1/4+O(\delta)}D^{-1/2}
 \sup_{J,\kappa,\nu}\left|\sum_{m\in J} K(m)e(\kappa m^2+\nu m)\right|,
\end{equation}
where $J$ runs over intervals with $|J|\leqslant L X^{O(\delta)}$ and $\kappa$ and $\nu$ are real, as in subsequent suprema of this kind. To this end let $\psi$ be a smooth function of compact support which is identically one on $[0,1]$. We insert the weight $\psi(n/X)$, recovering the restriction to $I$ by Fourier inversion of its characteristic function. This costs a logarithmic factor and alters only the coefficient of the linear term. By Poisson summation the sum with the smooth weight is
\[
 M^{-1/2}\sum_{m\in\mathbb{Z}}K(m)\, X F(X(\gamma-m/M)),\qquad
 F(w)=\int_{\mathbb{R}}\psi(u)e(Bu^2+wu)\,\mathrm{d}u,
 \qquad B=X^2\rho.
\]
Repeated integration by parts, in conjunction with the trivial estimate $|K(m)|\leqslant\sqrt M$, permits us to discard the terms with $|w|>X^\delta(1+|B|)$ at the cost of the stated error. When $|B|\geqslant 1$, a change of variable gives
\[
 e(w^2/(4B))F(w)=\int_{\mathbb{R}}\psi(u-w/(2B))e(Bu^2)\,\mathrm{d}u.
\]
The second derivative estimate for integrals bounds the right hand side by $O(|B|^{-1/2})$. On differentiating with respect to $w$ we may apply the same estimate with $\psi'$ in place of $\psi$, obtaining $O(|B|^{-3/2})$ on account of the factor $1/(2B)$. When $|B|<1$ we use the trivial bounds for $F$ and $F'$. Thus in either case the sum of the supremum and the total variation of the remaining weight is $\ll X^\delta(1+|B|)^{-1/2}$. Absorbing the extracted phase into the quadratic twist, we now obtain \eqref{eq:twistfirst} by partial summation.

\smallskip
\noindent\emph{The factors of $K$.}
We choose a divisor $A$ of $q$ containing $(q,d)$ with
\[
 A=X^{1/2-2\eta+O(\delta)},\qquad R=q/A=X^{1+2\eta+O(\delta)}.
\]
The bounds on $d$ and the prime factors of $q$ ensure that such a divisor exists. With this choice we shall obtain a factorisation of the form
\[
 K(m)=e(\kappa_0 m^2+\nu_0m)\,U(m)K_R(um+v),
\]
where $U$ has period $2A$ and supremum $\ll X^{O(\delta)}$, where $(u,R)=1$, and $K_R$ is a cubic Fourier factor as in Lemma~\ref{lem:fourairy}, with a suitable unit cubic coefficient. We apply the Chinese remainder theorem, which introduces unit multiples of the coefficients and of the linear arguments in the local sums. At a prime $p\mid q$ with $p\nmid d$, a translation removes the quadratic term, leaving a cubic Fourier factor with affine argument, a linear twist and a constant of modulus one. The absolute value of this Fourier factor is at most two by Weil's bound. At an odd prime $p\mid d$ with $p\nmid q$ the quadratic Gauss sum gives a quadratic twist times a constant of modulus one.

Suppose next that $p\mid(q,d)$, and write $p^b\parallel d$, so that the polynomial in the sum modulo $p^{b+1}$ has the form
\[
 p^b c_1 n^3+a_1 n^2+u_1mn,\qquad p\nmid c_1a_1u_1.
\]
On completing the square by putting $n=z-u_1m/(2a_1)$, we see that translation of $z$ by $p^b$ leaves the cubic part unchanged. Summing over these translates gives zero unless $p\mid z$, in which case the cubic factor has the same value as at $z=0$. The usual evaluation of the quadratic Gauss sum now gives a quadratic twist times a factor of modulus one and period $p$.

There remains the quadratic Gauss sum at $2^b\parallel d$, which for $b=1$ has period two. When $b\geqslant 2$ the translation by $2^{b-1}$ shows that the sum vanishes for odd $m$. For even $m$ completion of the square gives a quadratic twist in $m$ times a constant of modulus $\sqrt2$, completing the proof of the factorisation.

\smallskip
\noindent\emph{The first difference and second transform.}
Let $S$ denote a sum in \eqref{eq:twistfirst}, with the twists arising from the factorisation incorporated into the phase. We average over the shifts $2Ai$ with $1\leqslant i\leqslant H=\lfloor D X^{2\eta}\rfloor$, and eliminate $U$ by Cauchy's inequality as in \eqref{eq:hbvdC}. The translates are supported on an interval of length $\ll L X^{O(\delta)}$ and, since $R$ is squarefree, we have $K_R\ll X^{O(\delta)}$ pointwise. Taking account of the fact that the difference of the quadratic phase is linear, we obtain
\[
 |S|^2\ll X^{O(\delta)}
 \left(L^2/H+L\operatorname*{Av}_{i\leqslant H}|S_i|\right)
\]
where $S_i$ is a sum of $A_h(um+v)$ with a linear twist over an interval containing at most $L X^{O(\delta)}$ integers, and $h=2uAi$. The estimate we require for these sums is
\begin{equation}\label{eq:twistsecond}
 \operatorname*{Av}_{i\leqslant H}|S_i|\ll X^{1/2-2\eta+O(\delta)}.
\end{equation}

We apply \eqref{eq:hbdual} with $N=L X^{O(\delta)}$, and put $Z=X^{42/164}$, so that $R/L\geqslant Z X^{-O(\delta)}$. We thus require sums of the Fourier transform of $A_h(um+v)$ with a linear twist over intervals of length at most $1+R/N$. Apart from a unit multiple of the frequency and a further linear twist, this transform is given by \eqref{eq:airygauss}. We subdivide the intervals into pieces of length at most $Z$ and shall show that the sum over each piece is
\begin{equation}\label{eq:twistpiece}
 X^{O(\delta)}(h,R)^{1/2}Z X^{-3\eta}.
\end{equation}
To deduce \eqref{eq:twistsecond} we observe that the number of pieces is $O(X^{O(\delta)}R/(NZ))$. On multiplying by the factor in \eqref{eq:hbdual} and applying \eqref{eq:twistpiece}, we obtain the bound
\[
 \ll X^{O(\delta)}\frac{R}{NZ}\frac{N}{\sqrt R}(h,R)^{1/2}Z X^{-3\eta}
 \ll (h,R)^{1/2}X^{1/2-2\eta+O(\delta)} .
\]
It remains only to average $(h,R)^{1/2}$, whose mean is $O(X^{O(\delta)})$ by \eqref{eq:hbgcd}.

\smallskip
\noindent\emph{Three differences of a rational function.}
On writing $D_0=(h,R)=(i,R)$ we remove the factors at the primes dividing $D_0$ by a finite Fourier expansion. The sum of the absolute values of the coefficients is $\ll X^{O(\delta)}\sqrt{D_0}$, since the inverse normalised transform is a product of two bounded cubic factors. At each remaining prime $p$, equation \eqref{eq:airygauss} gives, apart from a constant of modulus one and a unit change of argument, a factor of the form
\[
 f_p(s)=\left(\frac{s}{p}\right)e_p(a_p s^3+b_p s+c_p/s)
 \quad(s\ne0),\qquad f_p(0)=0,\qquad p\nmid c_p,
\]
and we may still allow an arbitrary linear twist in the sum over the interval.

We factor $R/D_0=B_1 B_2 B_3 M_0$ so that
\[
 M_0=X^{60/164+O(\delta)},\qquad
 B_i\leqslant Z X^{-2^i 3\eta+O(\delta)}\quad(1\leqslant i\leqslant 3).
\]
The upper bounds for the exponents of $B_1$ and $B_2$ are respectively $39/164$ and $36/164$, and that for $B_3$ is $30/164$. Since
\[
 (39+36+30+60)/164=1+2\eta,\qquad
 D_0\leqslant H\leqslant X^{42/164+O(\delta)},
\]
we may first choose $M_0$ and then distribute the remaining primes amongst the factors $B_i$, allowing factors of $X^{O(\delta)}$.

We now apply \eqref{eq:hbvdC} three times, with centred shifts $B_i j_i$ for $1\leqslant j_i\leqslant\lfloor X^{2^i 3\eta}\rfloor$. At the $i$th stage we use Cauchy's inequality to remove the factor modulo $B_i$, which has absolute value at most one. Each difference replaces the remaining factors by products of translates and their conjugates, the support throughout having length $O(Z X^{O(\delta)})$. Hence, denoting by $T$ the sum after removal of the factors at the primes dividing $D_0$, we have
\[
 |T/Z|^8\ll X^{O(\delta)}
 \left(X^{-24\eta}+Z^{-1}\operatorname*{Av}_{\mathbf{j}}|T(\mathbf{j})|\right),
\]
where $T(\mathbf{j})$ is the terminal interval sum modulo $M_0$.

Suppose that $p\mid M_0$ and $p\nmid j_1j_2j_3$. We show that the local phase of $T(\mathbf{j})$ has a simple pole, whatever the linear twist introduced in completing the sum. Indeed the residues of the reciprocal terms at their translated poles are a common unit times the coefficients of the convolution of the three signed measures $\delta_{w_i}-\delta_{-w_i}$ on $\mathbb{F}_p$, where $w_i$ is a unit multiple of $B_i j_i$. The Fourier coefficient of this convolution at frequency one is a product of three nonzero numbers. Since the coefficients of the convolution are integers of absolute value at most eight, at least one remains nonzero modulo $p>11$. Thus the mixed Weil bound \cite[Theorem~C.6.4]{HBKow} gives $O(\sqrt p)$ for the local complete sum. At the primes dividing $j_1j_2j_3$ we use the trivial bound, and since $M_0>Z$ we obtain by completion and the Chinese remainder theorem
\[
 |T(\mathbf{j})|\ll X^{O(\delta)}
  \sqrt{M_0}\,(j_1j_2j_3,M_0)^{1/2}.
\]
On averaging by \eqref{eq:hbgcd} and noting that $\sqrt{M_0}=Z X^{-24\eta+O(\delta)}$, we obtain \eqref{eq:twistpiece} and hence \eqref{eq:twistsecond}. The resulting estimate $|S|\ll X^{1/2-\eta+O(\delta)}D^{1/2}$ gives the theorem on substitution in \eqref{eq:twistfirst}, provided that $\delta$ is sufficiently small.
\end{proof}

\subsection*{The unconditional estimate}

\begin{theorem}\label{thm:uncondtwist}
Let $\alpha$ be a fixed real quadratic irrational. Then uniformly for real $\beta$ and $\gamma$ and intervals $I\subset[1,X]$ we have the unconditional estimate
\[
 \left|\sum_{n\in I}e(\alpha n^3+\beta n^2+\gamma n)\right|
 \ll_{\alpha,\varepsilon}X^{3/4-1/2008+\varepsilon}.
\]
\end{theorem}

\begin{proof}
We follow the proof of Theorem~\ref{thm:cubictwist} with $\eta=1/2008$, removing from the Pell denominator only the powers of the primes at most $37$. Thus $q$ may now contain prime powers $p^a\leqslant X^\delta$ with $a>1$. The approximation to $q\beta$ and the first transformation \eqref{eq:twistfirst} are unchanged, and we continue to write $D=d(1+X^2|\rho|)$ and $L=X^{1/2}D$. In the local calculations we use $a$ and $b$ for the valuations of $q$ and $d$ at $p$, respectively.

\smallskip
\noindent\emph{A common prime.}
If $p^a\parallel q$ and $p^b\parallel d$ with $\min\{a,b\}\geqslant 1$, the local factor of $K(m)$, up to a unit change of argument, is
\[
 E(m)=p^{-(a+b)/2}\sum_{n\bmod p^{a+b}}
 e_{p^{a+b}}(p^b c n^3+u n^2+mn),\qquad p\nmid cu,
\]
where $c$ and $u$ are local units. We put $U(m)=e_{p^{a+b}}(m^2/(4u))E(m)$, so that the change of variable $n=z-m/(2u)$ shows that $U$ has period $p^a$. To see that $|U|=1$, we square the modulus of the original complete sum and fix the difference $w$ of the two variables. The quadratic and linear coefficients in the resulting inner sum are $3p^b c w$ and $w(2u+3p^b c w)$, respectively. Unless $w\equiv0$ modulo $p^{a+b}$, the linear coefficient has valuation smaller than both $a+b$ and the valuation of the quadratic coefficient. Orthogonality therefore leaves just the contribution from $w\equiv0$ modulo $p^{a+b}$, giving the assertion.

For $p\mid q$ with $p\nmid d$ a translation again gives a cubic Fourier factor with affine argument, and the primes dividing $d$ alone are dealt with as in Theorem~\ref{thm:cubictwist}. On removing the real quadratic and linear twists we are consequently left with a product of factors of periods $p^a$ for $p^a\parallel q$, together possibly with a bounded factor of period two.

\smallskip
\noindent\emph{Local transforms of correlations.}
For a factor $U$ of period $p^a$, put
\[
 F_h(s)=p^{-a/2}\sum_{m\bmod p^a}U(m+h)\overline{U(m)} e_{p^a}(sm),
 \qquad j=\min(a,v_p(h)).
\]
Multiplication of $s$ and $h$ by units and the introduction of linear terms through changes of origin do not affect the estimate
\[
 |F_h(s)|\leqslant p^{j/2}
\]
that we now establish. When $b=0$ this follows from \eqref{eq:airygauss} and the value at zero given there. For $b>0$ we expand the product in terms of $E$, summing over $m$ modulo $p^{a+b}$ and including a factor $p^{-b}$ to allow for the repetitions. Orthogonality fixes the difference of the two variables at $t=h/(2u)+p^b s$, and taking their midpoint $z$ as the new variable we obtain
\[
 F_h(s)=p^{-a/2}\sum_{z\bmod p^a}
 e_{p^a}(-3ctz^2-2us z-ct^3/4-hs/2).
\]
The assertion follows at once from $|U|=1$ when $j=a$, so that we may suppose $j<a$. The quadratic Gauss sum vanishes unless $\min(v_p(t),a)\leqslant v_p(s)$, which requires $p^j\mid s$ and gives $v_p(t)=j$. On this support the evaluation of the Gauss sum yields
\begin{equation}\label{eq:ctcommon}
 p^{j/2}\zeta e_{p^a}\left(-ct^3/4-hs/2+\frac{u^2s^2}{3ct}\right)
\end{equation}
where $|\zeta|=1$. Since the residue class of $t/p^j$ modulo $p$ is fixed, the number $\zeta$ is independent of $s$, and the desired estimate follows.

\smallskip
\noindent\emph{The blocks and differences.}
The estimate needed for the last complete sum will depend on the relative sizes of $a$ and $b$. We therefore reserve a product $M_0=X^{1/4+38\eta+O(\delta)}$ of whole prime powers $p^a\parallel q$ for which $a\geqslant 4b$. This is possible since the product of those with $a<4b$ is at most $d^4\leqslant X$. From the remaining factors we form $A=X^{1/2-2\eta+O(\delta)}$, put $R=q/A$ and average over the shifts $2Ai$ with $i\leqslant H=\lfloor D X^{2\eta}\rfloor$, as in Theorem~\ref{thm:cubictwist}.

We require the sums of squares on the support both for the factor of period $2A$ removed by Cauchy's inequality and for the factor of period $R$ occurring on the diagonal. Each is $\ll L X^{O(\delta)}$ by \eqref{eq:airyshort}, since $R^{1/3}\leqslant L$ and the factors at primes common to $q$ and $d$ have modulus one. We thus recover the bound for the first difference used in Theorem~\ref{thm:cubictwist}, and it suffices once more to establish \eqref{eq:twistsecond}. Here the summand in $S_i$ contains the product of the local correlations at shift $h=2Ai$, with unit changes of the local variables allowed.

We use \eqref{eq:hbdual} as before and take $Z=X^{1/4+2\eta}$, since $R/L\geqslant Z X^{-O(\delta)}$. It suffices to bound the dual sums on intervals of at most $Z$ integers by
\begin{equation}\label{eq:ctpiece}
 X^{O(\delta)}(h,R)^{5/6}Z X^{-3\eta}.
\end{equation}
Indeed, the deduction of \eqref{eq:twistsecond} from this estimate is precisely that from \eqref{eq:twistpiece}, with the exponent $5/6$ in the application of \eqref{eq:hbgcd}.

We divide each local transform by $p^{j/2}$, extracting a factor $(h,R)^{1/2}$ and leaving factors of absolute value at most one. We may write $R/M_0=B_1 B_2 B_3$ as a product of coprime integers satisfying $B_i\leqslant Z X^{-2^i 3\eta+O(\delta)}$, since the three upper exponents sum to $3/4-36\eta$, the exponent of $R/M_0$. We now take three centred differences with shifts $w_i=B_i l_i$ for $1\leqslant l_i\leqslant\lfloor X^{2^i3\eta}\rfloor$, removing the corresponding factors by Cauchy's inequality. Denoting by $T$ the sum after division by $(h,R)^{1/2}$, we obtain from \eqref{eq:hbvdC} the estimate
\[
 |T/Z|^8\ll X^{O(\delta)}
 \left(X^{-24\eta}+Z^{-1}\operatorname*{Av}_{\mathbf{l}}|T(\mathbf{l})|\right),
\]
where $T(\mathbf{l})$ is the terminal interval sum modulo $M_0$.

\smallskip
\noindent\emph{The terminal complete sum.}
For $p^a\parallel M_0$ we put $W=\sum_i v_p(w_i)$, and shall show that the local complete sum obtained after three differences, with any additive twist and divided by $p^a$, is
\begin{equation}\label{eq:ctlocal}
 \ll p^{-(a-20j-4W)_+/9}.
\end{equation}
We use the argument of \eqref{eq:airyrational} with the degree of both numerator and denominator bounded by $9$, the exponent $1/9$ and a product of at most eight quadratic characters of affine functions. The initial derivative has numerator of degree at most $17$, and the polynomial obtained at subsequent stages has degree at most $9$. Thus the proof applies for $p>37$, even on excluding a bounded number of additional residue classes modulo $p$. For an integral rational phase $P/Q$ with $Q$ a unit on the allowed classes, we may first subtract a constant $C\in\mathbb{Z}_p$ chosen to maximise the power $p^v$ dividing every coefficient of $P-CQ$. If $v<a$, maximality ensures that the reduction after division is nonconstant, and we apply the estimate with modulus $p^{a-v}$.

Suppose first that $b=0$ and $j<a$, so that we may use \eqref{eq:airygauss}. The polynomial terms become constant on taking three centred differences. Writing
$z_{\boldsymbol{\epsilon}}=\sum_{i=1}^3\epsilon_i w_i$ and
$\sigma_{\boldsymbol{\epsilon}}=\prod_i\epsilon_i$ for $\epsilon_i=\pm1$,
we find that, apart from an arbitrary affine phase, the result is a unit times
\[
 h^2\sum_{\boldsymbol{\epsilon}}\frac{\sigma_{\boldsymbol{\epsilon}}}{s+z_{\boldsymbol{\epsilon}}}.
\]
On expanding at infinity we see that, over the monic denominator $Q=\prod_{\boldsymbol{\epsilon}}(s+z_{\boldsymbol{\epsilon}})$ of degree eight, the numerator has degree four and leading coefficient $2^3\cdot3!h^2\prod_i w_i$, up to a unit. The minimum valuation of the coefficients of the numerator remains at most $2j+W$ on adding any affine phase. Indeed, divisibility by a higher power would first force both coefficients of the affine phase to be divisible by this power, on considering the two highest coefficients of the new numerator.

When $j=0$ we restrict to unit denominators and apply the rational sum estimate directly. For $j>0$ we split the sum into classes modulo $p^{j+1}$, omitting those in which some denominator has valuation exceeding $j$. On each remaining class the amplitudes and characters depending on the valuations are constant and have modulus at most one. The inverse affine substitution shows that putting $s=s_0+p^{j+1}y$ increases the minimum valuation of the coefficients of the numerator by at most $9(j+1)$. We divide both numerator and denominator by the power of $p$ whose exponent is the sum of the valuations of the eight denominators. The coefficients remain integral, since each omitted denominator has valuation at most $j$ and the factor $h^2$ supplies $2j$. The denominator is now everywhere a unit, and for any choice of the constant subtracted the minimum valuation for the numerator is at most $20j+W$. Applying the rational sum estimate on each class, with $y$ running modulo $p^a$ to allow for repetitions, gives \eqref{eq:ctlocal}.

We next suppose that $b>0$ and $j<a$. By \eqref{eq:ctcommon} all the shifted arguments must be divisible by $p^j$, whence $p^j\mid w_i$ for each $i$. We write $s=p^j y$ and $w_i=p^j v_i$, and put $H_0=h/(2up^j)$, so that $H_0$ is a unit. The cubic terms again become constant and, apart from a unit factor, the reciprocal part is the third centred difference with steps $v_i$ of
\[
 p^j\frac{y^2}{H_0+p^b y}.
\]
Expanding the fraction as a geometric series, we see that the quadratic Taylor coefficient at zero has valuation exactly $\lambda=j+3b+\sum_i v_p(v_i)$. Indeed the terms of degree less than five make no contribution to this coefficient, whilst the term of degree five contributes
\[
 -p^{j+3b}H_0^{-4} 2^3(5!/2!)\prod_i v_i.
\]
Each term of higher degree contains the same product of the steps and at least one further power of $p$, since every step must occur in the signed expansion. For the same reason all Taylor coefficients of order at least three are divisible by $p^{\lambda+1}$. We add the linear twist and subtract the constant term. Since the denominator reduces to a unit constant modulo $p$, division by the greatest common power of $p$ in the numerator, of exponent at most $\lambda$, gives a polynomial of degree one or two on reduction. In this case the argument for polynomial reductions in the proof of \eqref{eq:airyrational} gives the sharper exponent $1/2$. Indeed there is at most one critical class, any critical point is simple and the next reduction again has degree at most two. Averaging over $y$ with repetitions we thus obtain the bound $O(p^{-(a-\lambda)_+/2})$. Since $a\geqslant 4b$ and $\lambda\leqslant j+3b+W$, we have $(a-\lambda)_+/2\geqslant(a-4j-4W)_+/8$, giving \eqref{eq:ctlocal}. When $j=a$ the trivial estimate suffices in either case.

Finally, we complete the sum over the last interval and multiply the local bounds. Since $M_0>Z$ this gives
\[
 |T(\mathbf{l})|\ll X^{O(\delta)} M_0^{8/9}
 (h,M_0)^{20/9}\prod_{i=1}^3(l_i,M_0)^{4/9}.
\]
Here we have used the fact that $p\nmid B_i$ and that $W$ may be replaced by $\min(W,a)$ in \eqref{eq:ctlocal}. On averaging by \eqref{eq:hbgcd} and recalling that $M_0^{8/9}=Z X^{-24\eta+O(\delta)}$, we obtain \eqref{eq:ctpiece} on taking eighth roots, since $1/2+20/(8\cdot9)<5/6$. The theorem now follows from \eqref{eq:twistsecond} and \eqref{eq:twistfirst}.
\end{proof}

\section{Arbitrary lower coefficients in degrees four and five}\label{sec:hbany}

We now apply the argument of \S\ref{sec:hbtwists} to the cubic sums arising from one or two differences of a polynomial of degree four or five, respectively. Since the denominator of the leading coefficient depends on the differencing steps, we shall need to keep track of its common factors with the denominator of the auxiliary approximation. We first give estimates valid throughout a range of multipliers, and then improve the unconditional estimates at the two ends of the range in Theorem~\ref{th:quinttiny}.

\begin{theorem}\label{th:fulltwist}
Let $\alpha$ be a fixed real quadratic irrational, and let $P$ be a polynomial of degree at most $k-1$ with real coefficients. Then for any interval $I\subset[1,X]$ one has
\[
 \max_{1\leqslant\ell\leqslant X^t}\left|\sum_{n\in I}
 e(\ell\alpha n^k+P(n))\right|
 \ll_{\alpha,\varepsilon} X^{1-\sigma+\varepsilon}
 \qquad (0\leqslant t\leqslant\rho),
\]
uniformly in the coefficients of $P$, where for the two right-hand columns we assume the $abc$ conjecture over $\mathbb{Q}$, and where the parameters are chosen according to the table
\[
\begin{array}{c|cc|cc}
 &\multicolumn{2}{c|}{\text{Unconditional}}&
   \multicolumn{2}{c}{\text{With }abc}\\
 k&\sigma&\rho&\sigma&\rho\\ \hline
 4&(4-t)/28&4/29&(110-27t)/764&110/791\\
 5&(5-t)/60&5/61&(137-27t)/1636&137/1663
\end{array}
\]
In particular, with the corresponding values of $\rho$ we have
\[
 \min_{X/2<n\leqslant X}\|\alpha n^k+P(n)\|\ll_{\alpha,\varepsilon}X^{-\rho+\varepsilon}.
\]
For the quintic sum at $t=0$ the conditional saving $137/1636$ exceeds $1/12$ by $1/2454$.
\end{theorem}

\begin{proof}
We apply \eqref{eq:hbvdC} with $r=k-3$ differences, choosing the factors as in \eqref{eq:hbblocks} and putting
\[
 \tau=2^r\sigma,\qquad a=1-2\tau,\qquad
 c=(k+t)/2-r+(2^{r+1}-2)\sigma .
\]
Thus $c=3a$ in the unconditional estimates and $c=82a/27$ in those depending on the $abc$ conjecture. Since $1-2\sigma-t>0$, the construction of \eqref{eq:hbblocks} permits us to require that every prime dividing $C$ exceed $37$. The effect of allowing an arbitrary polynomial $P$ of degree at most $k-1$ is that its $r$th difference may now have degree two. Writing $g=(W,C)$ and $q=C/g$ as before, we shall show that each resulting cubic sum with reduced leading coefficient $c_0/q$, where $(c_0,q)=1$, is bounded by
\begin{equation}\label{eq:fullcub}
 X^{1-\tau+O(\delta)}g^{1/2}
\end{equation}
on any subinterval, uniformly in the real quadratic and linear coefficients. This suffices in view of \eqref{eq:hbgcd}, which bounds the mean of $g$ by $O(X^{O(\delta)})$. The trivial estimate disposes of the case $g\geqslant X^{2\tau}$, so that we may suppose $g<X^{2\tau}$. Since $c\geqslant 1$ and $c-2\tau=c+a-1\geqslant a$ for each choice in Theorem~\ref{th:fulltwist}, we then have $q\geqslant X^{a-O(\delta)}$.

\smallskip
\noindent\emph{Transforming the cubic.}
We denote the quadratic coefficient of the cubic by $\beta$ and choose coprime integers $u$ and $d$ satisfying
\[
 d\leqslant X/\sqrt q,\qquad |dq\beta-u|\ll\sqrt q/X.
\]
It follows on putting $D=d(1+X^2|\beta-u/(dq)|)$ and $L=qD/X$ that
\[
 D\ll X/\sqrt q,\qquad L\ll\sqrt q,\qquad
 L\geqslant X^{-O(\delta)}/g .
\]
As in the proof of \eqref{eq:twistfirst}, we apply Poisson summation followed by partial summation. The factor arising from the integral is $X/\sqrt{qD}$ before allowance for losses, and the frequencies lie in an interval of length $O(X^\delta qD/X)$. Thus, apart from an error $O(X^{-2})$, the cubic sum is bounded by $X^{O(\delta)}\sqrt{X/L}$ times the supremum of dual sums $S$ over intervals of length $O(L X^{O(\delta)})$. Such an interval contains at most $1+O(L X^{O(\delta)})$ integers, and accordingly we put $N=\max(1,L)$. The summand in $S$ consists of the periodic factors described in the proof of Theorem~\ref{thm:uncondtwist}, together with an arbitrary real quadratic and linear twist.

Since $N/L\leqslant g X^{O(\delta)}$, it will suffice for \eqref{eq:fullcub} to show that $|S|^2\ll X^{a+O(\delta)}N$. In the unconditional argument the sum of squares of any subproduct of the periodic factors over an interval containing at most $N X^{O(\delta)}$ integers is
\[
 \ll X^{O(\delta)}(N+q^{1/3})
 \ll X^{O(\delta)}(N+X^a)
\]
by \eqref{eq:airyshort}, since the factors at the odd primes common to $q$ and $d$ have modulus one. Under the $abc$ conjecture we have chosen $C$ squarefree, and the same estimate follows from Weil's bound applied at each prime. In particular Cauchy's inequality gives the required estimate for $S$ when $L\leqslant X^a$.

We may therefore suppose that $L>X^a$. We take a divisor $A=X^{a+O(\delta)}$ of $q$ composed of whole prime powers and put $R=q/A$, reserving where necessary a divisor of $R$ before choosing $A$, as described below. Averaging over shifts $2Ai$ with $1\leqslant i\leqslant H=\lfloor L/X^a\rfloor$, we eliminate the factor of period $2A$ by Cauchy's inequality as in Theorem~\ref{thm:uncondtwist}. Using the preceding estimates for the sums of squares both here and in the diagonal contribution, we obtain
\[
 |S|^2\ll X^{O(\delta)}
 \left(LX^a+L\operatorname*{Av}_{i\leqslant H}|S_i|\right),
\]
where the summand in $S_i$ is the product of the correlations at shift $h=2Ai$ of the factors of period dividing $R$, together with a real linear twist. By the local formulae in the proof of Theorem~\ref{thm:uncondtwist} the normalised Fourier transform of this product of correlations is bounded by $(h,R)^{1/2}$, whence \eqref{eq:hbdual} gives
\[
 |S_i|\ll X^{O(\delta)} (h,R)^{1/2}
 \left(\sqrt R+L/\sqrt R\right).
\]
Since $L/\sqrt R\ll\sqrt A$ and the mean of $(h,R)$ is $O(X^{O(\delta)})$, this estimate suffices whenever $R\leqslant X^{2a+O(\delta)}$. The latter condition holds for $g\geqslant X^{c-3a}$ and thus in particular throughout the unconditional argument, where $c=3a$.

\smallskip
\noindent\emph{Additional cancellation under $abc$.}
It remains to consider the case $c=82a/27$ and $g<X^{c-3a}$, in which $q\geqslant X^{3a-O(\delta)}$. We write
\[
 y=c-a=55a/27,\qquad z=c/2-a=14a/27,\qquad v=y/2-a=a/54,
\]
and put $m=20a/27$ and $Z=X^z$. In order to use the estimate at a simple pole from Theorem~\ref{thm:cubictwist}, we first reserve a divisor $M_0=X^{m+O(\delta)}$ of $q$ coprime to $d$. This is possible because $q$ is squarefree and one has
\[
 q/(d,q)\geqslant q/d\geqslant X^{9a/2-1-O(\delta)},
\]
while $9a/2-1>m$ for both degrees, as $a\geqslant 135/409$. The inequality $m+a<3a$ leaves us free to choose $A$ from the remaining prime factors of $q$. We then write $R/M_0=B_1 B_2 B_3$, choosing the factors to satisfy
\[
 B_j\leqslant Z X^{-2^j v+O(\delta)}\quad(1\leqslant j\leqslant 3).
\]
The required subdivision is possible in view of the identity $m+3z-14v=y$ and the bound $R\leqslant X^{y+O(\delta)}$.

On any dual interval of length at most $Z$, the sum of the transformed correlations with an arbitrary linear twist is
\begin{equation}\label{eq:fullpiece}
 \ll X^{O(\delta)}(h,R)^{9/16} Z X^{-v}.
\end{equation}
We first divide out a factor $(h,R)^{1/2}$ as in Theorem~\ref{thm:uncondtwist}, so that each local factor has absolute value at most one. We then take three centred differences with steps $B_j l_j$ for $1\leqslant l_j\leqslant\lfloor X^{2^j v}\rfloor$, eliminating the factor modulo $B_j$ by Cauchy's inequality at the $j$th stage. At every prime $p\mid M_0$ with $p\nmid hl_1l_2l_3$ we have $p\nmid d$ by construction, so that the transform is given by \eqref{eq:airygauss}. The argument with the simple poles in Theorem~\ref{thm:cubictwist} therefore gives square-root cancellation at such primes. Using the trivial estimate at the remaining primes, we find on completing the last interval sum that it is
\[
 \ll X^{O(\delta)}\sqrt{M_0}\,(hl_1l_2l_3,M_0)^{1/2},
\]
since $m>z$. We now average over the $l_j$ by \eqref{eq:hbgcd} and recall that $m/2=z-8v$. Taking eighth roots and restoring the factor $(h,R)^{1/2}$ gives precisely \eqref{eq:fullpiece}.

On subdividing the interval in \eqref{eq:hbdual} into $O(X^{O(\delta)}(1+R/(LZ)))$ intervals of length at most $Z$, we deduce from \eqref{eq:fullpiece} that
\[
 |S_i|\ll X^{O(\delta)}(h,R)^{9/16}
          (\sqrt R+LZ/\sqrt R)X^{-v}
 \ll X^{a+O(\delta)}(h,R)^{9/16}.
\]
Here we have used $LZ/\sqrt R\ll\sqrt A Z$ and the identity $a/2+z=y/2=a+v$. Averaging over $i$ now gives the required estimate for $S$ and hence \eqref{eq:fullcub}. The bounds for the original sums follow on taking $\delta$ sufficiently small in terms of $\varepsilon$. Finally, with $t=\rho$ the argument used to deduce \eqref{eq:hbfrac} gives the asserted estimates for fractional parts.
\end{proof}

\subsection*{A further estimate with arbitrary lower coefficients}

\begin{theorem}\label{th:quinttiny}
Let $\alpha$ be a fixed real quadratic irrational, let $k=4$ or $5$, and let $P$ have arbitrary real coefficients and degree at most $k-1$. Set $\theta=10^{-5}$ and take either row for the chosen degree in the table
\[
\begin{array}{c|cc}
 k&t&\sigma\\\hline
 4&0&1/7+\theta\\
 4&4/29+\theta&4/29+\theta\\
 5&0&1/12+\theta\\
 5&5/61+\theta&5/61+\theta
\end{array}
\]
Then uniformly on intervals $I\subset[1,X]$ one has
\[
 \max_{1\leqslant\ell\leqslant X^t}\left|\sum_{n\in I}e(\ell\alpha n^k+P(n))\right|
 \ll_{\alpha,\varepsilon}X^{1-\sigma+\varepsilon}.
\]
In particular $\min_{X/2<n\leqslant X}\|\alpha n^k+P(n)\|\ll_{\alpha,\varepsilon}X^{-\sigma+\varepsilon}$ for the rows with $t=\sigma$.
\end{theorem}

\begin{proof}
We retain the notation of the proof of Theorem~\ref{th:fulltwist}, taking $r_0=k-3$ and putting
\[
 \tau=2^{r_0}\sigma,\quad a=1-2\tau,\quad
 c=\max\{3\tau,(k+t)/2-r_0+(2^{r_0+1}-2)\sigma\}.
\]
The only case in which $c$ exceeds the second entry in the maximum is that of the pointwise quintic estimate. In this case we shorten the first factor $A_1$ in \eqref{eq:hbblocks} by a factor $X^{6\theta}$ and leave $A_2$ unchanged. This increases the range of the first differencing parameter, so that the estimates for the diagonal terms in \eqref{eq:hbvdC} still suffice. As before we require all the prime factors of $C$ to exceed $37$, and take $\delta$ arbitrarily small compared with $\theta$. For both degrees and both values of $t$ we have $c\geqslant 1$ and $c-2\tau\geqslant a$.

Once again it suffices to establish \eqref{eq:fullcub} for $g<X^{2\tau}$, with $q=X^{c+O(\delta)}/g$. We transform the cubic sum as in the preceding proof, defining $(d,D,L,N)$ as there. For $L\leqslant X^a$ we estimate the first absolute moment directly, obtaining from the local bounds used in \eqref{eq:airyshort} the estimate
\[
 |S|\ll X^{O(\delta)}(N+q^{1/6}).
\]
Indeed, let $q_1\mid q$ be the modulus of the subproduct of cubic Fourier factors with affine arguments. After a unit affine change we group the terms according to the greatest common divisor $f$ of the argument and $q_1$. There are $O(1+N X^{O(\delta)}/f)$ such terms, to which we apply the bounds $q_1^{1/6}$ and $f^{1/4}$ for the two contributions respectively, apart from divisor losses. The remaining factors are bounded, and we have $N^2\ll X^{a+O(\delta)}Lg$ and
\[
 q^{1/3}/L\leqslant Xq^{-2/3}\ll X^{a+O(\delta)} g^{2/3}
\]
by our choice of $c\geqslant 3\tau$, so that \eqref{eq:fullcub} follows for these lengths.

Suppose now that $L>X^a$. We choose $A=X^{a+O(\delta)}$ and put $R=q/A$, again reserving a divisor of $R$ before choosing $A$ where necessary. The sums of squares occurring in the application of Cauchy's inequality concern the moduli $A$ and $R$ separately. Since $\max\{A^{1/3},R^{1/3}\}\leqslant X^{a+O(\delta)}$, both sums are still $O(L X^{O(\delta)})$. Thus, with $h=2Ai$ and $H=\lfloor L/X^a\rfloor$, we require $\operatorname*{Av}_{i\leqslant H}|S_i|\ll X^{a+O(\delta)}$, just as in the preceding proof. The completion used there suffices when $g\geqslant X^{c-3a}$.

\smallskip
\noindent\emph{The remaining parameters.}
For the remainder of the proof we suppose that $g<X^{c-3a}$ and put
\[
 y=c-a,\quad z=c/2-a,\quad v=y/2-a,\quad Z=X^z.
\]
In the order of the four rows of Theorem~\ref{th:quinttiny}, the number $10^6 v$ equals $70$ and $72.5$, and then $180$ and $152.5$. In particular $0<v\leqslant 0.00018$ and $0.1668<z<0.225$, and $a\geqslant 1/3-8\theta$. All terminating decimals in the argument are exact rational numbers.
Following the argument leading to \eqref{eq:fullpiece}, we apply \eqref{eq:hbdual} and subdivide the dual interval into intervals of length at most $Z$. On extracting $(h,R)^{1/2}$ we obtain local factors of absolute value at most one. We denote by $T$ the sum over one such interval of the product of these factors with a linear twist. It will suffice to establish the estimate
\begin{equation}\label{eq:tinyT}
 |T|\ll X^{O(\delta)}Z X^{-v}
 \qquad\text{when }(h,R)\leqslant X^{0.0004}.
\end{equation}
Indeed, after summation over the subintervals the factor multiplying our estimate is at most $X^{O(\delta)}(\sqrt R+LZ/\sqrt R)/Z\ll X^{a+v+O(\delta)}/Z$, apart from the factor $(h,R)^{1/2}$. For the shifts for which $(h,R)>X^{0.0004}$ we use the trivial bound $|T|\ll Z$ together with
\[
 \operatorname*{Av}_{i\leqslant H}(h,R)^{1/2}
  \mathbf{1}_{(h,R)>X^{0.0004}}
 \ll X^{-0.0002+O(\delta)}
\]
by \eqref{eq:hbgcd}, which gives the required saving since $v\leqslant 0.00018$.

According to the factorisation of $q$ we shall take $(s,\lambda)$ to be either $(3,0.0015)$ or $(2,0.045)$, and in each case we put $U=\lfloor X^\lambda\rfloor$. Writing $u$ for $\log q/\log X$, we have
\[
 3a-O(\delta)\leqslant u\leqslant c+O(\delta).
\] We first reserve a factor $M$ composed of whole prime powers of $q$, with
\[
 M=X^{m+O(\delta)},\qquad m=u-a-s(z-\lambda).
\]
Since $m-(4-s)z=s\lambda+u+3a-2c$, we have
\[
 s\lambda-4v-O(\delta)\leqslant m-(4-s)z\leqslant s\lambda-2v+O(\delta).
\]
We shall also use the inequalities $m/u>0.16$ for $s=3$ and $m/u>0.39$ for $s=2$. These follow on noting that $z=a/2+v$ and that the minimum of each ratio occurs at $u=3a$, up to $O(\delta)$. In either case the choice of $\lambda$ ensures that $\lambda>2^s v$.

Having reserved $M$, we can choose $A$ and write $R/M=B_1\cdots B_s$, with $B_i=X^{z-\lambda+O(\delta)}$. We take the $s$ centred differences of \eqref{eq:hbvdC} with steps $w_i=B_i l_i$ for $1\leqslant l_i\leqslant U$, removing the bounded factor modulo $B_i$ at the $i$th stage. We obtain
\[
 |T/Z|^{2^s}\ll X^{O(\delta)}
 \left(U^{-1}+Z^{-1}\operatorname*{Av}_{\mathbf{l}}|T(\mathbf{l})|\right),
\]
where $T(\mathbf{l})$ is the sum over an interval of the product modulo $M$ obtained on differencing, the linear twist having disappeared. In estimating this sum we shall write $J=(h,M)$, so that $J\leqslant X^{0.0004}$.

\smallskip
\noindent\emph{Prime-power selection.}
For each $p^r\parallel q$ we put $b=v_p(d)$, and denote by $G$ the product of the $p^r$ for which $r\geqslant 4b$. When $G\geqslant X^{0.065}$ we take $s=3$ and include in $M$ a divisor of $G$ of size at least $X^{0.064}$. We may do this by taking the prime powers in succession, since each is at most $X^\delta$. At these primes we use \eqref{eq:ctlocal} with $r$ as the local exponent, and at the remaining primes we use the trivial estimate. Since $M>Z$, completion of the interval sum gives
\[
 |T(\mathbf{l})|\ll X^{O(\delta)}M X^{-0.064/9}
 J^{20/9}\prod_{i=1}^3(l_i,M)^{4/9}.
\]
Its average is $\ll Z X^{-0.0016+O(\delta)}$ by \eqref{eq:hbgcd}, since
$0.0045-0.064/9+0.0004\cdot20/9<-0.0016$.
As $8v\leqslant 0.00144$ this proves \eqref{eq:tinyT} in this case.

We may henceforth suppose that $G<X^{0.065}$ and select $M$ entirely from the prime powers dividing $q/G$. At every prime of $M$ we then have $b>0$ and $r<4b$. The choice between two and three differences will depend on the size of the product
\[
 P_2=\prod_{p^r\parallel q/G}p^{(r-2b)_+}.
\]
When $P_2\geqslant X^{0.067}$ we take $s=3$ and select the prime powers in decreasing order of $(r-2b)_+/r$, obtaining
\begin{equation}\label{eq:tiny3}
 \prod_{p^r\parallel M}p^{(r-2b)_+}\geqslant X^{0.0107}.
\end{equation}
Indeed, with weights $r\log p$ the mean of the selected ratios is at least the mean over all the prime factors of $q/G$, and $\log M/\log(q/G)>0.16$.

When $P_2<X^{0.067}$ we take $s=2$, selecting the prime powers in decreasing order of $(r-b)_+/r$. The same argument now gives
\begin{equation}\label{eq:tiny2}
 \prod_{p^r\parallel M}p^{(r-b)_+}\geqslant X^{0.168},
 \qquad \prod_{p^r\parallel M}p^{(r-2b)_+}<X^{0.067}.
\end{equation}
For the first inequality the corresponding product over $q/G$ is at least $q/(Gd)\geqslant X^{0.434}$ by $d\leqslant X/\sqrt q$ and $u\geqslant 3a-O(\delta)$, and $\log M/\log(q/G)>0.39$.

\smallskip
\noindent\emph{The residual linear phase.}
At each prime dividing $M$ we put $j=\min(r,v_p(h))$. By \eqref{eq:ctcommon} the local factor before differencing is supported on the multiples of $p^j$. This holds also for $j=r$, since the correlation before transformation is then identically one. For a summand of $T(\mathbf{l})$ to be nonzero, all the signed translates of its argument must therefore be multiples of $J$. Comparing two translates which differ in the sign of $w_i$ and recalling that $J$ is odd, we deduce that $J\mid w_i$ and hence $J\mid l_i$ for every $i$. The summation variable is consequently divisible by $J$ also. We write $l_i=J n_i$, put $J Y$ for the summation variable and define
\[
 Q=\prod_{p^r\parallel M}p^{(r-j-(s-1)b)_+},
 \qquad E=\prod_{p^r\parallel M}p^{(r-j-sb)_+}.
\]
We claim that after differencing, up to a constant, the summand in $Y$ is
\begin{equation}\label{eq:tinyslope}
 e_Q(c_* n_1\cdots n_s Y)\,V_{\mathbf{n}}(Y),\qquad
 (c_*,Q)=1,\quad |V_{\mathbf{n}}|\leqslant 1,\quad
 V_{\mathbf{n}}(Y+E)=V_{\mathbf{n}}(Y),
\end{equation}
where $c_*$ is independent of the $n_i$.

To verify this we may suppose that $j<r$. After the substitution and multiplication by a unit, the argument in \eqref{eq:ctcommon} is $p^j u_0 Y$ with $u_0$ a unit. The quantity denoted there by $t$ is consequently $p^j(H_0+p^b u_0 Y)$ with $H_0$ a unit, so that the reciprocal part of the phase is a unit times
\[
 p^j Y^2/(H_0+p^b u_0Y).
\]
On expanding as a geometric series, we see that the coefficient of degree $s+1$ has valuation $j+(s-1)b$, and that the coefficients of all higher terms are divisible by $p^{j+sb}$. For $s=2$ the cubic polynomial in \eqref{eq:ctcommon} changes the cubic coefficient by a multiple of $p^{3j+3b}$, leaving its valuation unchanged. For $s=3$ the contribution of this polynomial is constant after differencing. The $s$ centred differences of the monomial of degree $s+1$ give a linear coefficient $2^s(s+1)!\prod_i B_i n_i$, whilst the terms of lower degree give constants. By the divisibility just established, the higher terms give an exponential periodic modulo $p^{(r-j-sb)_+}$. Since the Gauss factor is constant on the support, the Chinese remainder theorem now gives \eqref{eq:tinyslope}.

On putting $K=Q/E$ we see that, provided $K>U^s$, we may split $Y$ into classes modulo $E$ and sum the resulting geometric series to obtain
\[
 |T(\mathbf{l})|\ll E
 \left\|c_*n_1\cdots n_s/K\right\|^{-1}.
\]
When $s=3$ we have $r<4b$ at every prime of $M$, whence
\[
 (r-j-2b)_+-(r-j-3b)_+
 \geqslant \tfrac12(r-2b)_+-j .
\]
Hence \eqref{eq:tiny3} gives $K\geqslant X^{0.00495}>U^3$, so that the geometric sum is $O(Q)$. Since $Q\leqslant\sqrt M\leqslant Z X^{-0.08}$, this establishes \eqref{eq:tinyT} when $s=3$.

In the case $s=2$ the estimates $E<X^{0.067}$ and $Q\geqslant X^{0.168}/J$ give $K>U^2$. Comparing the local exponents we obtain $Q^2\leqslant M E$, whence $Q\leqslant Z X^{0.0785+O(\delta)}$. Each product $n_1n_2\leqslant U^2$ occurs at most $X^{O(\delta)}$ times by the divisor bound. Since multiplication by $c_*$ permutes the nonzero residues modulo $K$, we obtain on averaging
\[
 \operatorname*{Av}_{\mathbf{l}}|T(\mathbf{l})|
 \ll X^{O(\delta)} E U^{-2}
       \sum_{n=1}^{K-1}\|n/K\|^{-1}
 \ll X^{O(\delta)} Q U^{-2}
 \ll Z X^{-0.0115+O(\delta)} .
\]
This gives \eqref{eq:tinyT} in the remaining case $s=2$, and hence establishes \eqref{eq:fullcub}. The estimates for the sums now follow on applying \eqref{eq:hbvdC} with the initial $r_0$ differences and taking $\delta$ sufficiently small. The assertions concerning fractional parts follow by the discrepancy argument used for \eqref{eq:hbfrac}.
\end{proof}

\section{Further unconditional estimates in degrees four and five}\label{sec:hbairy}

We return to the quartic and quintic sums of Theorem~\ref{th:hb}, in which $P$ has degree at most two and three respectively, with a view to improving on the unconditional savings $1/6$ and $3/28$. Since the cubic obtained by differencing has no quadratic term, we can apply several further differences to its Fourier transform. On taking $s$ such differences we are led to complete sums involving a product of $2^s$ translates. In \S\ref{sec:hbcubic} we estimated the average of these sums for $s=2$. For our present purpose a small saving for each fixed $s$ suffices, provided that we can control its dependence on the differences between the translates.

In Lemma~\ref{lem:manyairy} we use Newton's identities to estimate the complete sums at prime powers, and from this we deduce an estimate for short intervals in Lemma~\ref{lem:airymanyshort}. We give the applications in degrees four and five in Theorems~\ref{th:unquartic} and~\ref{th:unquintic}, retaining the notation of \S\ref{sec:hbcubic}.

For $d\mid M$ define
\[
 K_{M,d}(y)=d^{-1/4}K_M(y)\mathbf 1_{(y,M)=d},
\]
where the numerator of the cubic is a unit at every prime dividing $M$. By the local estimates used in the proof of \eqref{eq:airyshort} we have $|K_{M,d}|\ll_\varepsilon M^\varepsilon$. Thus on separating the terms according to $(y,M)$ we obtain a uniform bound whilst retaining the factorisation over the prime powers dividing $M$.

\begin{lemma}\label{lem:manyairy}
Let $m\geqslant 2$ be a fixed even integer, put $\kappa=1/(m/2+1)$, and suppose that all prime factors
of $M$ exceed a sufficiently large constant depending on $m$.
For integers $u_1,\ldots,u_m$ and $t$ put
\[
 Z=\operatorname*{lcm}_{i<j}\gcd(M,u_i-u_j).
\]
Then
\begin{equation}\label{eq:manyairy}
 \frac1M\left|\sum_{y\bmod M}e_M(ty)
          \prod_{i=1}^m K_{M,d}(y+u_i)\right|
 \ll_\varepsilon M^{-\kappa+\varepsilon}Z.
\end{equation}
Since the factors are real we may conjugate any of them, and the estimate is unchanged on multiplying all their arguments by a common unit.
\end{lemma}

\begin{proof}
By the Chinese remainder theorem it suffices to consider $M=p^a$, and we write $v=v_p$ and $d=p^j$, with $w=v(Z)$. The trivial estimate suffices when $w=a$, so we may suppose that $w<a$.

Suppose first that $a=1$ and $j=w=0$. As in the proof of Theorem~\ref{th:hbsmall}, the monodromy group of the direct sum of the distinct translates is the full product. Thus their tensor product is geometrically irreducible of rank $2^m$ and has bounded conductor. Applying \cite[Proposition~2.1]{HBWX} with the linear twist, we obtain the bound $O_m(p^{-1/2})$ for the normalised sum. The omission of the at most $m$ residues on which one of the arguments vanishes costs $O_m(1/p)$ by Weil's bound.

We next consider the case $j=0$ and $a\geqslant 2$, in which we retain only those $y$ for which every $y+u_i$ is a unit. For a unit $z$ the exact formula obtained by stationary phase is
\begin{equation}\label{eq:airybranch}
 K_{p^a}(z)=\sum_{3c r^2+z=0}\zeta_a(r\bmod p)\,
                     e_{p^a}(cr^3+zr),
\end{equation}
where $r$ runs through the roots in $\mathbb{Z}_p$, where $c$ is the local cubic numerator and $|\zeta_a|=1$. To verify this we put $l=\lfloor a/2\rfloor$ and sum in each residue class modulo $p^l$ by substituting $n=n_0+p^l b$. The linear term forces $3c n_0^2+z\equiv0$ modulo $p^l$, as we see in the case $a=2l+1$ by first fixing the class of $b$ modulo $p$. Each such root lifts uniquely to a root $r$ by Hensel's lemma. Taking $r$ as representative, we find that the remaining normalised factor is one for even $a$ and a normalised quadratic Gauss sum with coefficient $3cr$ for odd $a$, as asserted in \eqref{eq:airybranch}.

We fix a class modulo $p$ and a choice of roots in
\eqref{eq:airybranch}. Each root $r_i(y)$ for the argument $y+u_i$
varies analytically there by the binomial series for the square root.
At any centre $y_0$ in this class the phase
\[
 f(y)=ty+\sum_{i=1}^m\big(c r_i(y)^3+(y+u_i)r_i(y)\big)
\]
has integral Taylor coefficients $c_n$ in $y-y_0$, since the binomial coefficients of the square root are $p$-integral for odd $p$. On differentiating the phase we obtain $f'(y)=t+\sum_i r_i(y)$, whence
\begin{equation}\label{eq:airyvand}
 (n+1)c_{n+1}=\binom{1/2}{n}
        \sum_{i=1}^m r_i(y_0)(y_0+u_i)^{-n}
        \qquad(1\leqslant n\leqslant m).
\end{equation}
By taking $p>2m+3$ we ensure that the binomial coefficients occurring here are units. Put $z_i=(y_0+u_i)^{-1}$ and consider the inverse of the matrix $(z_i^n)_{1\leqslant n,i\leqslant m}$. By Lagrange interpolation the denominators of the entries are $\prod_{k\ne i}(z_i-z_k)$, apart from units. Since $v(z_i-z_k)=v(u_i-u_k)\leqslant w$, the entries have valuation at least $-(m-1)w$. Recalling that each $r_i(y_0)$ is a unit, we deduce that
\begin{equation}\label{eq:airycoef}
 \min_{2\leqslant n\leqslant m+1}v(c_n)\leqslant (m-1)w .
\end{equation}

For use in estimating the contribution from each residue class, we record an elementary estimate for power series. Suppose that $P$ is an integral power series whose coefficients tend $p$-adically to zero and whose reduction is a nonconstant polynomial of degree $D<p$. Then
\begin{equation}\label{eq:airyseries}
 p^{-b}\left|\sum_{z\bmod p^b} e_{p^b}(P(z))\right|
 \leqslant (D-1)p^{-b/D}\qquad (b\geqslant 1).
\end{equation}
For $D=1$ the sum vanishes by orthogonality when $b=1$ and by translation by $p^{b-1}$ when $b>1$. For $D>1$ we follow the proof of \eqref{eq:hbcritical}, starting with Weil's bound when $b=1$. If $b\geqslant 2$, only the critical classes $z_0$ modulo $p$ can contribute. Suppose that the derivative has a zero of multiplicity $e$ at $z_0$. By the binomial expansion, which applies also to the power series considered here, the coefficients of $P(z_0+pY)-P(z_0)$ have content $p^\nu$ with $\nu\leqslant e+1\leqslant D$. After division by this power we obtain a nonconstant polynomial of degree at most $\nu$ on reduction. The contribution of this class to the normalised sum is at most $e p^{-b/D}$, by induction when $b>\nu$ and trivially otherwise. The result follows on summing the multiplicities over the critical classes.

We now put $k_*=m/2+1$ and $D_*=(m/2)w$, and may suppose $a>k_*w$ since otherwise the trivial bound suffices. We shall show that only $O_m(1)$ residue classes modulo $p$ can contribute, allowing for the possibility that some of the shifts coincide modulo $p$.

We group the shifts according to their residue modulo $p$, choosing one shift $U$ as representative of each cluster of size $b_U$. Let $r_U(y)$ denote a branch of the square root of $-(y+U)/(3c)$ on the class under consideration. For each $i$ in this cluster we then have
\[
 r_i(y)=\epsilon_i r_U(y)
 \left(1+\frac{u_i-U}{y+U}\right)^{1/2},
 \qquad \epsilon_i\in\{1,-1\}.
\]
For a fixed choice of the signs we form the sums $S_{U,n}=\sum_{i\text{ in cluster }U}\epsilon_i(u_i-U)^n$, interpreting zeroth powers as one. We first establish the inequality
\[
 e_U=\min_{0\leqslant n<b_U}v(S_{U,n})\leqslant (b_U/2)w.
\]
If the two signs occur with different frequencies then $S_{U,0}$ is a unit and the assertion follows. Otherwise the two lists obtained by separating the offsets $u_i-U$ according to sign have length $b_U/2$, and their power sums through degree $b_U/2$ agree modulo $p^{e_U}$. Since $p>m$, Newton's identities show that the monic polynomials having these lists of roots have the same coefficients modulo $p^{e_U}$. On evaluating the second polynomial at a root of the first we obtain a product of $b_U/2$ differences of valuation at most $w$. This proves the inequality and at the same time rules out exact equality of all the power sums.

For $n\geqslant b_U$ we have $v(S_{U,n})>e_U$, as follows from the monic recurrence with characteristic polynomial $\prod_{i\text{ in cluster }U}(T-(u_i-U))$. Indeed, each nonleading coefficient is divisible by $p$, the coefficient of index $b_U-k$ being divisible by $p^k$. The convergence of the series below follows also from the bound $v(S_{U,n})\geqslant n$ for $n\geqslant 1$.

On putting $e=\min(v(t),\min_U e_U)\leqslant D_*$ we obtain the expansion
\begin{equation}\label{eq:airyclusters}
 p^{-e}f'(y)=p^{-e}t+\sum_U r_U(y)\sum_{n\geqslant 0}
      \binom{1/2}{n}\frac{p^{-e}S_{U,n}}{(y+U)^n}.
\end{equation}
Both the expansion and its Taylor coefficients on the allowed classes are integral, and modulo $p$ each inner sum terminates before $b_U$. By the choice of $e$, at least one coefficient of the resulting expression in the radicals is nonzero as a rational function. Indeed the binomial coefficients in question are units and the powers of $(y+U)^{-1}$ are linearly independent over $\mathbb{F}_p$. The distinct linear factors $-(Y+U)/(3c)$ have independent square classes in $\mathbb{F}_p(Y)$, as is seen by considering their simple zeros. Thus the signs of the radicals can be changed independently in the multiquadratic extension, and the expression is nonzero in this field. The product of its sign conjugates is consequently a nonzero rational function of degree bounded solely in terms of $m$. Taking all the choices of signs and branches together, we conclude that the reduction of \eqref{eq:airyclusters} vanishes on at most $O_m(1)$ allowed classes.

To see that all the other classes give zero, observe that the Taylor coefficients of $f'$ have valuation at least $e$, whence $v(c_n)\geqslant e-v_p(n)$ for $n\geqslant 1$. On a class with $v(f'(y_0))=e$ the series
\[
 p^{-e-1}\big(f(y_0+pz)-f(y_0)\big)
\]
has integral coefficients tending to zero and has linear reduction, since $n-v_p(n)>1$ for every $n\geqslant 2$. As $a\geqslant 2$ and $a>k_*w$ imply $a\geqslant e+2$, the contribution of this class vanishes by \eqref{eq:airyseries}.

In order to estimate the contribution of the $O_m(1)$ exceptional classes we put
\[
 z_i=(y_0+u_i)^{-1},\qquad x_i=1/r_i(y_0),\qquad
 T_n=\sum_i r_i(y_0)z_i^n \quad(n\geqslant 1).
\]
Then each $x_i$ is a unit and $T_n=(-1/(3c))^n\sum_i x_i^{2n-1}$. For the valuations of these sums we shall use the two bounds
\[
 E:=\min_{1\leqslant n\leqslant m/2}v(T_n)\leqslant D_*,
 \qquad v(T_n)\geqslant E\quad (n>m/2).
\]
By definition the odd power sums through order $m-1$ vanish modulo $p^E$. It follows by induction from Newton's identities that all the odd elementary symmetric functions vanish modulo the same power of $p$. The polynomial $P(X)=\prod_i(X-x_i)$ is therefore even modulo $p^E$, and its monic recurrence for the power sums gives the assertion for all subsequent odd exponents.

We now choose $i$ from a residue class modulo $p$ containing as many of the $x_i$ as possible. Since $-x_i$ lies in a different class, at most $m/2$ of the $x_j$ are congruent to $-x_i$ modulo $p$. The evenness of $P$ modulo $p^E$ gives $v(P(-x_i))\geqslant E$. On the other hand every nonunit factor of this product has valuation at most $w$, since $v(x_i^2-x_j^2)=v(u_i-u_j)$ for $j\ne i$. This gives the asserted upper bound for $E$ and excludes also the possibility $E=+\infty$.

The differentiation leading to \eqref{eq:airyvand} gives, for every $n\geqslant 1$, the identity $c_{n+1}=\tfrac23\binom{3/2}{n+1} T_n$. The coefficient of $T_n$ is integral for all $n$, and is a unit for $1\leqslant n\leqslant m$. Consequently the coefficients of $f(y_0+pz)-f(y_0)$ have content $p^\nu$ with $\nu\leqslant E+k_*$, and every term of degree exceeding $k_*$ has strictly greater valuation. After division by $p^\nu$ we obtain a nonconstant reduction of degree at most $k_*$. Hence by \eqref{eq:airyseries} the contribution of each class is
\[
 \ll_m p^{-1-(a-\nu)/(k_*)}
 \leqslant p^{-a/(k_*)+D_*/(k_*)}
 \leqslant p^{-a\kappa+w},
\]
where the same estimate follows trivially when $\nu\geqslant a$. This establishes the desired bound when all the arguments are units.

It remains to consider $j>0$, in which case the normalised product is bounded and is supported on at most a proportion $p^{-j}$ of the arguments. For the support to be nonempty all the shifts must be congruent modulo $p^j$, whence $w\geqslant j$. Thus for $a\leqslant 4j$ the trivial estimate suffices, since $a\kappa\leqslant 2j$.

Suppose then that $a>4j$, so that each argument must have valuation exactly $j$. We use the identity
\[
 K_{p^a}(p^2 z)=p^{1/2}K_{p^{a-3}}(z)\qquad(a\geqslant 4).
\]
Indeed the critical class test restricts the summation to $p\mid n$, and the identity follows on substituting $n=pn'$. When the argument has valuation one this substitution gives a phase modulo $p^{a-2}$ with linear reduction and unit coefficient, so that the sum vanishes for $a\geqslant 3$. Repeated application of the identity therefore gives zero for odd $j$. If $j=2l$ the factor $p^{l/2}$ obtained after $l$ applications cancels the factor $p^{-j/4}$ in each term.

On substituting $y=-u_1+p^j z$ we obtain a product restricted to units modulo $p^{a-3l}$ with shifts $(u_i-u_1)/p^j$. Since the sum in $z$ runs modulo $p^{a-j}$, the additive twist either makes the sum vanish or descends to a twist modulo $p^{a-3l}$. We can now apply the estimate for unit arguments with no increase in $w$. The additional factor $p^{-j}$ from the change of variable absorbs the loss from the reduction in the modulus, since $3l\kappa\leqslant j$. This completes the proof at prime powers, and the divisor bound absorbs the constants for the separate primes into $M^\varepsilon$.
\end{proof}

\begin{lemma}\label{lem:airymanyshort}
Let $s\geqslant 3$ be a fixed integer and put $m=2^s$ and $\kappa=1/(m/2+1)$. For a fixed triple $(c,x,v)$ of positive numbers we write
\[
 a_*=mv,\qquad y=\max(x,c-sx+sa_*) .
\]
Assume that $x>a_*$ and $c-2v\geqslant x$, and that
\begin{equation}\label{eq:manyparams}
 \kappa y\geqslant y-x+mv.
\end{equation}
For $\delta>0$ sufficiently small, suppose that $M=X^{c'+O(\delta)}$ with $c-2v\leqslant c'\leqslant c$, that every prime power exactly dividing $M$ is at most $X^\delta$ and that all its prime factors exceed a sufficiently large constant depending on $m$.
For any $d\mid M$ with $d\leqslant X^{4v/3}$, any real $\nu$, and
any interval $I$ of length at most $X^{x+O(\delta)}$, one has
\begin{equation}\label{eq:manyshort}
 \left|\sum_{n\in I,\ (n,M)=d} K_M(n)e(\nu n)\right|
 \ll X^{x-v+O(\delta)}.
\end{equation}
\end{lemma}

\begin{proof}
To take advantage of the restriction $(n,M)=d$ we first remove the common divisor from the summation variable. With this in view we put
\[
 b=\log_X d,\qquad x_b=x-b,\qquad a_b=m(v-3b/4),\qquad
 y_b=\max(x_b,c'-b-sx_b+sa_b).
\]
Here $0\leqslant b\leqslant 4v/3$ and $x_b>a_b\geqslant 0$, and
\begin{equation}\label{eq:compressed}
 (1-\kappa)y_b-x_b+2b+a_b\leqslant 0.
\end{equation}
To verify the last inequality we note that it holds at $b=0$ by \eqref{eq:manyparams}. Both affine functions occurring in the maximum defining $y_b$ decrease with $b$, whilst the slope of $-x_b+2b+a_b$ is $3-3m/4<0$.

We put $N=X^{x_b}$ and $H=\lfloor X^{a_b}\rfloor$, and make the substitution $n=dz$ in \eqref{eq:manyshort}. Denote by $S$ the resulting sum divided by $d^{1/4}$. Apart from a linear twist its summand is $K_{M,d}(d z)$, a product of local factors bounded up to divisor losses and incorporating the conditions on the valuations. For $p^\alpha\parallel M$ and $p^j\parallel d$, allowing $j=0$, the corresponding factor has period dividing $p^{\alpha-j}$. We may discard the constant factors at a cost of $X^{O(\delta)}$. We choose a factorisation
\[
 M/d=U_1\cdots U_s V,\qquad
 U_i\leqslant X^{x_b-a_b+O(\delta)},\qquad V=X^{y_b+O(\delta)}
\]
into pairwise coprime integers by allocating whole prime powers first to $V$ and then to the $U_i$ subject to the indicated upper bounds. Such a choice is possible because
\[
 0\leqslant c'-b-y_b\leqslant s(x_b-a_b),
\]
and we allow some of the factors to be one.
As in \eqref{eq:hbback}, we take successive differences with steps $U_i$ and common length $H$, eliminating the factor modulo $U_i$ at the $i$th stage by Cauchy's inequality. In this way we obtain
\begin{equation}\label{eq:manydiff}
 |S/N|^m\ll X^{O(\delta)}
 \left(H^{-1}+N^{-1}\operatorname*{Av}_{\mathbf{h}}|T(\mathbf{h})|\right).
\end{equation}
Indeed each translation enlarges the support to at most $NX^{O(\delta)}$, and the contribution of the diagonal to the normalised square is $O(X^{O(\delta)}/H)$. Away from the diagonal the triangular weights are bounded by a constant multiple of $1/H$. Iteration, with Cauchy's inequality applied to the preceding differencing parameters at each stage, gives \eqref{eq:manydiff}, in which the $h_i$ run independently from one to $H$. Since the linear twist becomes constant after one difference, each $T(\mathbf{h})$ is an interval sum of a product of $m$ translates of the factor modulo $V$ obtained after the substitution $n=dz$. Apart from a common unit dilation the shifts are
\[
 u_E=\sum_{i\in E}U_i h_i,\qquad E\subseteq\{1,\ldots,s\}.
\]

To apply Lemma~\ref{lem:manyairy} we must account for the change in the modulus occasioned by the substitution $n=dz$. At $p^{\alpha-j}\parallel V$ we average over $z$ modulo $p^{\alpha-j}$ with an arbitrary additive character. The substitution identifies these residues with the multiples of $p^j$ modulo $p^\alpha$, and the character extends to an additive character of $n$ modulo $p^\alpha$. Since the shifts are $d u_E$ and the valuation conditions require divisibility by $p^j$, the product vanishes outside these multiples. It follows that we incur a factor $p^j$ on passing to the normalised average over all $n$. A second factor $p^j$ arises in the least common multiple of Lemma~\ref{lem:manyairy} on replacing the shifts $u_E$ modulo $p^{\alpha-j}$ by $d u_E$ modulo $p^\alpha$. These two factors are unaffected by multiplication of the argument by a unit. Thus on multiplying the local estimates of Lemma~\ref{lem:manyairy} we obtain for the normalised complete sum modulo $V$ the bound
\[
 \ll X^{O(\delta)}d^2 V^{-\kappa}Z.
\]
Here $Z$ is the least common multiple in Lemma~\ref{lem:manyairy}
with modulus $V$ and the shifts $u_E$. For a fixed divisor $Z_0\mid V$, we have
\begin{equation}\label{eq:manycrt}
 \operatorname*{Prob}(Z_0\mid Z)\ll X^{O(\delta)}(Z_0^{-1}+H^{-1}).
\end{equation}
Indeed, for each $p^b\parallel Z_0$ there must be a pair of distinct subsets with $u_E-u_F\equiv0$ modulo $p^b$. By the divisor bound there are at most $X^{O(\delta)}$ ways of assigning such a pair to each prime. For a given assignment we group the prime powers according to the last index at which the two subsets differ, denoting the corresponding products by $Z_1,\ldots,Z_s$. On choosing the $h_i$ in order, the Chinese remainder theorem restricts $h_i$ to a single class modulo $Z_i$, since $(U_i,V)=1$. The proportion of admissible choices is therefore at most $\prod_i(Z_i^{-1}+H^{-1})$, which on expansion gives \eqref{eq:manycrt}.

We may now estimate trivially the terms for which $Z>H$. On summing \eqref{eq:manycrt} over the divisors of $V$ exceeding $H$ we find that their contribution to \eqref{eq:manydiff} is $O(X^{O(\delta)}/H)$. For the remaining terms \eqref{eq:manycrt} gives $\operatorname*{Av}_{\mathbf{h}} Z\mathbf1_{Z\leqslant H}\ll X^{O(\delta)}$. By Fourier inversion the sum over the interval is at most $X^{O(\delta)}(N+V)$ times the largest absolute value of the normalised complete sums modulo $V$. Combining these estimates we obtain
\[
 |S/N|^m\ll X^{O(\delta)}\left(
 H^{-1}+d^2(1+V/N)V^{-\kappa}\right)
 \ll X^{-a_b+O(\delta)},
\]
where the last step follows from \eqref{eq:compressed} since $y_b\geqslant x_b$. Taking $m$th roots and restoring $d^{1/4}$ proves \eqref{eq:manyshort}, since $x_b-a_b/m+b/4=x-v$.
\end{proof}

\begin{theorem}\label{th:unquartic}
Let $\alpha$ be a fixed real quadratic irrational and $P$ any real
polynomial of degree at most two. Put
\[
 \sigma_0=32/191,\qquad \rho=128/819,\qquad
 \sigma=(1-t/\rho)\sigma_0+t\quad (0\leqslant t\leqslant\rho).
\]
Then unconditionally and uniformly on subintervals $I\subset[1,X]$ one has
\[
 \max_{1\leqslant\ell\leqslant X^t}
 \left|\sum_{n\in I}e(\ell\alpha n^4+P(n))\right|
 \ll_{\alpha,\varepsilon}X^{1-\sigma+\varepsilon}.
\]
In particular
$\min_{X/2<n\leqslant X}\|\alpha n^4+P(n)\|
\ll_{\alpha,\varepsilon}X^{-128/819+\varepsilon}$.
\end{theorem}

\begin{proof}
We apply \eqref{eq:hbblocks} and \eqref{eq:hbvdC} with $k=4$ and $r=1$, and with the indicated values of $\sigma$ and $t$, and put
\[
 c=1+t/2+2\sigma,\qquad x=c-1,\qquad v=c/2-1+2\sigma.
\]
Since $1-2\sigma-t>0$, we may choose $C=X^{c+O(\delta)}$ as before, excluding the bounded primes specified in Lemma~\ref{lem:airymanyshort}. We shall use that lemma with $s=3$, together with the inequality $c/6<x-v$. By linearity and convexity it suffices to verify the requisite inequalities at the endpoints of the range of $t$. For $t=0$ we have $v=1/382$, with $x=64/191$ and $y=75/191$, whilst for $t=\rho$ we have $v=1/126$, with $x=320/819$ and $y=335/819$. In each case the hypotheses of Lemma~\ref{lem:airymanyshort} hold, with equality in \eqref{eq:manyparams}.

After the first difference the arithmetic modulus is $M=C/D_0$ in the notation of \eqref{eq:hbgcd}. Apart from a real linear term and a constant, the phase is a cubic monomial modulo $M$ with unit coefficient. Thus \eqref{eq:hbdual} bounds the sum over the remaining interval by
\[
 X^{1-c/2+O(\delta)}D_0^{1/2}
 \sup_{J,\nu}\left|\sum_{n\in J}K_M(n)e(\nu n)\right|
\]
with $|J|\leqslant X^{x+O(\delta)}$. In order to separate off the larger common divisors, we note that for $Y\geqslant 1$ the bounds used in \eqref{eq:airyshort} give
\[
 \sum_{n\in J,\ (n,M)\geqslant Y}|K_M(n)|
 \ll X^{O(\delta)}\left(X^x Y^{-3/4}+M^{1/6}\right).
\]
Indeed, for each $d\mid M$ there are $O(X^{x+O(\delta)}/d+1)$
integers with $(n,M)=d$, and one applies the bounds $d^{1/4}$
and $M^{1/6}$ to the two terms respectively, allowing divisor losses.
When $D_0\geqslant X^{2v}$ we take $Y=1$ and obtain the bound $X^{x-v+O(\delta)}D_0^{1/2}$ for the dual sum. For smaller $D_0$ we take $Y=X^{4v/3}$ and apply Lemma~\ref{lem:airymanyshort} separately to each of the remaining divisor classes. On summing over these divisors we again obtain the bound $X^{x-v+O(\delta)}D_0^{1/2}$, so that the original differenced sum is $\ll X^{1-2\sigma+O(\delta)}D_0$. The required estimate follows on averaging by \eqref{eq:hbgcd} and applying \eqref{eq:hbvdC}, and the assertion concerning fractional parts follows as in the proof of \eqref{eq:hbfrac}.
\end{proof}

\subsection*{The quintic sum}

In applying the preceding argument to the quintic sum we encounter the difficulty that a single complete sum may exceed the length of the dual interval on which it occurs. We overcome this difficulty by estimating simultaneously the contribution of all the offsets belonging to a given interval.

\begin{theorem}\label{th:unquintic}
Let $\alpha$ be a fixed real quadratic irrational and $P$ a real polynomial of degree at most three. For either row of the table
\[
 \begin{array}{c|c|c|c}
 t&\sigma&v&s\\\hline
 0&49535/462324&1/231162&8\\
 3167/30611&3167/30611&5/61222&6
 \end{array}
\]
unconditionally and uniformly on subintervals $I\subset[1,X]$ one has
\[
 \max_{1\leqslant \ell\leqslant X^t}\left|\sum_{n\in I}e(\ell\alpha n^5+P(n))\right|
 \ll_{\alpha,\varepsilon} X^{1-\sigma+\varepsilon}.
\]
In particular, on taking the second choice of parameters we obtain
\[
 \min_{X/2<n\leqslant X}\|\alpha n^5+P(n)\|
 \ll_{\alpha,\varepsilon} X^{-3167/30611+\varepsilon}.
\]
The saving in the pointwise estimate given by the first row is $3/28+1/1618134$.
\end{theorem}

\begin{proof}
As in the quintic part of Theorem~\ref{th:hb} take $r=2$ and
\[
 c=(1+t)/2+6\sigma,\quad w=4\sigma,\quad x=c-1,\quad
 v=c/2-1+w.
\]
We use the same approximation, factorisation and differencing as in the proof of Theorem~\ref{th:hb} up to \eqref{eq:hbgcd}, requiring the prime factors of $C$ to be sufficiently large for Lemma~\ref{lem:airymanyshort}. We retain the notation $h=h_1$ and $g=h_2$, with $G=H_2=X^{w+O(\delta)}$ and $D_0=(W,C)$, and
\[
 W=80a'hg,\qquad V(g)=W(A_1^2h^2+A_2^2g^2),\qquad
 m_0(g)=\lfloor C\gamma_h g\rfloor.
\]
We write $M=C/D_0$ and $Y=\lceil C/X\rceil=X^{x+O(\delta)}$, and for each integral offset $z$ put
\[
 \mathcal{B}_{h,g}(z)=C^{-1/2}\sum_{n\bmod C}
 e_C\big(Wn^3+(V(g)+m_0(g)+z)n\big).
\]
We claim, for each fixed consecutive block $\mathcal{I}$ of at most $Y$ offsets, that
\begin{equation}\label{eq:quintblock}
 \operatorname*{Av}_{h,g}\sup_{\mathcal{J}\subseteq\mathcal{I},\ \nu\in\mathbb{R}}
 \left|\sum_{z\in\mathcal{J}}\mathcal{B}_{h,g}(z)e(\nu z)\right|
 \ll X^{x-v+O(\delta)},
\end{equation}
where $\mathcal{J}$ runs over subintervals.

To see that \eqref{eq:quintblock} suffices, we complete the differenced sum $T(h,g)$ at the full modulus $C$ as in \eqref{eq:hbdual}, using the frequencies $m_0(g)+z$. Taking representatives $-C/2<z\leqslant C/2$, we divide the offsets on either side of zero into blocks of $Y$ consecutive integers, allowing the last block to be shorter. On removing the linear phase arising from the initial point of the interval, the weight supplied by the geometric series has supremum plus total variation $\ll X/(1+i)$ on the $i$th block, starting at $i=0$. Since the blocks are independent of $h$ and $g$, we may apply partial summation on each block and then average, obtaining
\[
 \operatorname*{Av}_{h,g}|T(h,g)|\ll
 X^{1-c/2+x-v+O(\delta)}=X^{1-w+O(\delta)} .
\]
The asserted estimates now follow from \eqref{eq:hbvdC} on taking $\delta$ sufficiently small and applying the discrepancy argument as before.

To establish \eqref{eq:quintblock} we put $L=(V(g)+m_0(g)+z,C)$ and observe that only the terms with $D_0\mid L$ can contribute. For these terms, on writing $n_z=(V(g)+m_0(g)+z)/D_0$ and $d=L/D_0$, we have
\[
 \mathcal{B}_{h,g}(z)=D_0^{1/2}K_M(n_z),\qquad
 (n_z,M)=d ,
\]
where the numerator in $K_M$ is $W/D_0$.

We consider first the terms with $D_0\leqslant X^{2v}$ and $d\leqslant X^{4v/3}$. Before we impose the condition $(n_z,M)=d$, the integers $n_z$ run through an interval of length at most $Y$ and the twist is again linear. Putting $m=2^s$ in Lemma~\ref{lem:airymanyshort}, we find on substitution that $x>a_*$ and $y=x$ for both choices in Theorem~\ref{th:unquintic}. Indeed $x=5504/38527$ and $x=5280/30611$ respectively, and in each case $x=m(m/2+1)v$, giving equality in \eqref{eq:manyparams}. Thus Lemma~\ref{lem:airymanyshort} gives the bound $O(D_0^{1/2}X^{x-v+O(\delta)})$ for each divisor class, uniformly in the interval. The required contribution follows on summing over the divisors and averaging by \eqref{eq:hbgcd}.

It remains to consider $D_0>X^{2v}$ or $d>X^{4v/3}$. When $L\leqslant Y$, there are at most $2Y/L$ offsets on this class for each fixed $h$ and $g$. By \eqref{eq:hbcub} their total contribution is
\[
 \ll X^{O(\delta)}Y D_0^{-1/2}d^{-3/4}
 \ll X^{x-v+O(\delta)}
\]
per divisor. For $L>Y$, each $g$ allows at most one offset in $\mathcal{I}$ for this $L$. We bound their contribution without any further restrictions on $D_0$ and $d$.

We fix $h$ and put $E=(h,C)$, and we write $g=Bj$ for each $B=(g,C)$, where $1\leqslant j\leqslant J=\lfloor G/B\rfloor$. Omitting the empty ranges, we shall show that the proportion of indices $j$ for which such an offset exists is
\begin{equation}\label{eq:quintdensity}
 \ll X^{O(\delta)}Y^{1/2}\left((EB^3/L)^{1/4}+J^{-1/2}\right).
\end{equation}
To this end we count pairs of admissible indices with a given positive difference $l$. The difference of the two integer parts takes at most two values, and the difference of the two offsets takes at most $2Y$ values independently of the position of the block. Each choice gives a quadratic congruence modulo $L$ with leading coefficient $240a'h A_2^2 B^3 l$. Applying \eqref{eq:hbroot} and summing $(l,L)^{1/2}$ over $l\leqslant J$ as in \eqref{eq:hbdensity}, we find on including the diagonal that the square of the count is at most
\[
 \ll X^{O(\delta)}\big(J+YJ+YJ^2(EB^3/L)^{1/2}\big).
\]
Taking square roots and dividing by $J$ gives the asserted estimate \eqref{eq:quintdensity}.

We now multiply the estimate for the proportion in \eqref{eq:quintdensity} by the minimum in \eqref{eq:hbcub} for the normalised complete sum. For the first term of \eqref{eq:quintdensity} we use the first entry in the minimum, and for the second term we use the second entry. Since $D_0\leqslant EB$ and $J/G\leqslant 1/B$, the contribution to the mean over $g$ for each pair $(B,L)$ is
\[
 \ll X^{O(\delta)}Y^{1/2}
 \left(E^{1/2}+E^{1/3}B^{-1/6} C^{1/6}G^{-1/2}\right).
\]
Here $w>c/3$ for both choices in Theorem~\ref{th:unquintic}. Summing over the choices of the divisors and averaging over $h$ by the divisor bound, we find that the contribution of these terms is $\ll X^{x/2+O(\delta)}$, which suffices since $v<x/2$. This proves the estimate for each block and completes the proof of Theorem~\ref{th:unquintic}.
\end{proof}

\subsection*{Statement on the use of artificial intelligence}
The second author used Claude (Anthropic) to prepare an earlier version of this paper, starting from his unpublished notes mentioned in the introduction. The authors revised that version in the light of referee reports generated by Gemini, Claude Opus~5.5 and ChatGPT Astra, and checked the arguments in it. ChatGPT (OpenAI) assisted in developing the further estimates obtained by two differences, the arguments with prime common differences and the results in small degrees, and in preparing the present revision, which Claude then reviewed and edited. The arguments in this paper have not been formally verified.

\bibliographystyle{amsbracket}

\end{document}